%% file: main.tex
\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\input{style}

\begin{document}
\shorthandoff{"}
\input{cover}
\input{contents}
\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{Original}{English}
\bookmark[dest=Dedekind-de-1,level=0]{AI-transcribed original text}
\input{original}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{Original}
\bookmark[dest=Dedekind-en-1,level=0]{English AI translation}
\input{english}

\clearpage\endgroup
\pagestyle{guide}
\input{appendix}

\end{document}

%% file: style.tex
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Richard Dedekind, Papers and Reviews, 1852–1912. Original text with an AI translation into English},
pdfsubject={Dedekind's papers on Eulerian integrals, probability, higher congruences, cyclotomy, spherical harmonics, hydrodynamics, complex quantities and quadratic reciprocity, two reviews, and three pieces from his papers on spaces and mappings, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Richard Dedekind},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Dedekind-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Dedekind}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Dedekind}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Year\hfil\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{dedekind}
\input{names}

%% file: names.tex
\UnitName{de}{E52}{1852\enspace Eulersche Integrale}
\UnitName{de}{E53}{1853\enspace Ein Eulersches Integral}
\UnitName{de}{E55a}{1855a\enspace Aufgabe der Wahrscheinlichkeitsrechnung}
\UnitName{de}{E55b}{1855b\enspace Dreiaxige Coordinatensysteme}
\UnitName{de}{E57a}{1857a\enspace Höhere Congruenzen}
\UnitName{de}{E57b}{1857b\enspace Kreistheilungs-Gleichungen}
\UnitName{de}{E59}{1859\enspace Mathematische Mittheilungen}
\UnitName{de}{E60a}{1860a\enspace Elemente der Wahrscheinlichkeitsrechnung}
\UnitName{de}{E60b}{1860b\enspace Präzision einer Beobachtungsmethode}
\UnitName{de}{E60c}{1860c\enspace Maxima und Minima}
\UnitName{de}{H61}{1861\enspace Zusatz zu Dirichlet}
\UnitName{de}{B73}{1873\enspace Bachmanns Kreistheilung}
\UnitName{de}{R76}{1876\enspace Riemanns gesammelte Werke}
\UnitName{de}{K85}{1885\enspace Complexe Größen}
\UnitName{de}{K87}{1887\enspace Erläuterungen}
\UnitName{de}{N34}{1912\enspace Zellers Beweis}
\UnitName{de}{N35}{XXXV\enspace Sätze über Räume}
\UnitName{de}{N36}{XXXVI\enspace Stetige Gebiete}
\UnitName{de}{N37}{XXXVII\enspace System aller Abbildungen}
\UnitName{en}{E52}{1852\enspace Eulerian Integrals}
\UnitName{en}{E53}{1853\enspace An Eulerian Integral}
\UnitName{en}{E55a}{1855a\enspace A Problem in Probability}
\UnitName{en}{E55b}{1855b\enspace Systems with Three Axes}
\UnitName{en}{E57a}{1857a\enspace Higher Congruences}
\UnitName{en}{E57b}{1857b\enspace Cyclotomic Equations}
\UnitName{en}{E59}{1859\enspace Mathematical Communications}
\UnitName{en}{E60a}{1860a\enspace Elements of Probability}
\UnitName{en}{E60b}{1860b\enspace Precision of Observations}
\UnitName{en}{E60c}{1860c\enspace Maxima and Minima}
\UnitName{en}{H61}{1861\enspace Supplement to Dirichlet}
\UnitName{en}{B73}{1873\enspace Bachmann on Cyclotomy}
\UnitName{en}{R76}{1876\enspace Riemann's Collected Works}
\UnitName{en}{K85}{1885\enspace Complex Quantities}
\UnitName{en}{K87}{1887\enspace Explanations}
\UnitName{en}{N34}{1912\enspace Zeller's Proof}
\UnitName{en}{N35}{XXXV\enspace Theorems on Spaces}
\UnitName{en}{N36}{XXXVI\enspace Continuous Domains}
\UnitName{en}{N37}{XXXVII\enspace System of All Mappings}

%% file: cover.tex
\Drop{cover}{0}{Richard Dedekind}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1852 to 1912}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Richard Dedekind}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Abhandlungen und Besprechungen\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Papers and Reviews\par}
\vskip 4.5mm
\noindent{\large\color{Ink}1852--1912, with three pieces from his papers\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large This volume holds the papers of Dedekind that do not belong to his books on numbers or to his theory of ideals. It begins with the dissertation on Eulerian integrals that he wrote under Gauss at the age of twenty. In 1857 he set out the theory of polynomials modulo a prime number, on which much of the later arithmetic of function fields rests, and proved that the cyclotomic equations are irreducible. Shorter papers of these years deal with probability, coordinates, spherical harmonics and the involutes of the circle, and in 1861 he found the law of reciprocity for the motions of a liquid ellipsoid. Later come his review of Bachmann's book on cyclotomy, his notice of Riemann's collected works, two papers on complex quantities, written in answer to Weierstrass, and in 1912 Zeller's proof of the law of quadratic reciprocity. The three pieces from his papers are on open sets of points, on a general theorem about continuous domains, and on the order of all mappings of the natural numbers into themselves.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German, after the first printings or the collected works}
\ReadingChoice{en-1}{English translation}{AI translation of all nineteen pieces}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the pieces year by year}\par\smallskip
\Go{en-E52}{The dissertation (1852)}\par\smallskip
\Go{en-E57a}{Higher congruences (1857)}\par\smallskip
\Go{en-H61}{Liquid ellipsoids (1861)}\par\smallskip
\Go{en-B73}{On Bachmann's book on cyclotomy (1873)}\par\smallskip
\Go{en-N35}{Theorems on spaces (from his papers)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same piece in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

%% file: contents.tex
\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The pieces in the order of the years}
\THead
\URow{E52}{1852}{Über die Elemente der Theorie der Eulerschen Integrale}{On the Elements of the Theory of Eulerian Integrals}{Dissertation, Göttingen 1852; here after the \emph{Gesammelte mathematische Werke}~I (1930), pp.~1--26}
\URow{E53}{1853}{Über ein Eulersches Integral}{On an Eulerian Integral}{\emph{Journal für die reine und angewandte Mathematik}~45 (1853), pp.~370--374}
\URow{E55a}{1855a}{Bemerkungen zu einer Aufgabe der Wahrscheinlichkeitsrechnung}{Remarks on a Problem in the Calculus of Probabilities}{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~268--271}
\URow{E55b}{1855b}{Ein Satz aus der Theorie der dreiaxigen Coordinatensysteme}{A Theorem from the Theory of Coordinate Systems with Three Axes}{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~272--275}
\URow{E57a}{1857a}{Abriss einer Theorie der höhern Congruenzen in Bezug auf einen reellen Primzahl-Modulus}{Outline of a Theory of Higher Congruences with Respect to a Real Prime Modulus}{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~1--26}
\URow{E57b}{1857b}{Beweis für die Irreductibilität der Kreistheilungs-Gleichungen}{Proof of the Irreducibility of Cyclotomic Equations}{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~27--30}
\URow{E59}{1859}{Mathematische Mittheilungen: I. Ableitung der allgemeinen Form der Kugelfunctionen. II. Ueber Kreisevolventen}{Mathematical Communications: I. Derivation of the General Form of the Spherical Harmonics. II. On Involutes of a Circle}{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~4 (1859), pp.~346--365}
\URow{E60a}{1860a}{Über die Elemente der Wahrscheinlichkeitsrechnung}{On the Elements of the Calculus of Probabilities}{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~66--75; here after the \emph{Werke}~I, pp.~88--94}
\URow{E60b}{1860b}{Über die Bestimmung der Präzision einer Beobachtungsmethode nach der Methode der kleinsten Quadrate}{On Determining the Precision of a Method of Observation by the Method of Least Squares}{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~76--83; here after the \emph{Werke}~I, pp.~95--100}
\URow{E60c}{1860c}{Zur Theorie der Maxima und Minima}{On the Theory of Maxima and Minima}{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~84--88; here after the \emph{Werke}~I, pp.~101--104}
\URow{H61}{1861}{Zusatz zu der vorstehenden Abhandlung (Dirichlet, \emph{Untersuchungen über ein Problem der Hydrodynamik})}{Supplement to the Preceding Paper (Dirichlet, \emph{Untersuchungen über ein Problem der Hydrodynamik})}{\emph{Journal für die reine und angewandte Mathematik}~58 (1861), pp.~217--228}
\URow{B73}{1873}{Anzeige von Paul Bachmann, \emph{Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie} (1872)}{Review of Paul Bachmann, \emph{Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie} (1872)}{\emph{Zeitschrift für Mathematik und Physik}~18 (1873), Literaturzeitung, pp.~14--24}
\URow{R76}{1876}{Anzeige der ersten Auflage von Riemanns gesammelten Werken}{Notice of the First Edition of Riemann’s Collected Works}{\emph{Göttingische gelehrte Anzeigen} 1876, pp.~961--965; here after the \emph{Werke}~III (1932), pp.~421--423}
\URow{K85}{1885}{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Größen}{On the Theory of Complex Quantities Formed from \(n\) Principal Units}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1885, pp.~141--159}
\URow{K87}{1887}{Erläuterungen zur Theorie der sogen. allgemeinen complexen Größen}{Explanations on the Theory of So-Called General Complex Quantities}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1887, pp.~1--7}
\URow{N34}{1912}{Über den Zellerschen Beweis des quadratischen Reziprozitätssatzes}{On Zeller’s Proof of the Law of Quadratic Reciprocity}{\emph{Festschrift Heinrich Weber zu seinem siebzigsten Geburtstag} (Leipzig and Berlin: Teubner, 1912), pp.~23--36; here after the \emph{Werke}~II (1931), pp.~340--352}
\URow{N35}{XXXV}{Allgemeine Sätze über Räume}{General Theorems on Spaces}{From his papers; first printed in the \emph{Werke}~II (1931), pp.~353--355}
\URow{N36}{XXXVI}{Beweis und Anwendungen eines allgemeinen Satzes über mehrfach ausgedehnte stetige Gebiete}{Proof and Applications of a General Theorem on Continuous Domains of Several Dimensions}{From his papers; first printed in the \emph{Werke}~II (1931), pp.~356--369}
\URow{N37}{XXXVII}{Stetiges System aller Abbildungen der natürlichen Zahlenreihe \(N\) in sich selbst}{Continuous System of All Mappings of the Natural Number Sequence \(N\) into Itself}{From his papers; first printed in the \emph{Werke}~II (1931), pp.~371--372}
\ContentsFoot\clearpage

%% file: original.tex
\selectlanguage{german}\frenchspacing
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{E52}{1}{1852. Eulersche Integrale}{1}
\Source{Dissertation, Göttingen 1852; here after the \emph{Gesammelte mathematische Werke}~I (1930), pp.~1--26}
\NFolio{E52}{1}\ChapTitle{Über die Elemente der Theorie der \Name{Euler}schen Integrale.}
Es ist bekannt, daß die Ausführung der indirekten Operationen in der Analysis meist auf viel bedeutendere Schwierigkeiten stößt, als die der direkten; aber gerade dieser scheinbar unglückliche Umstand hat auf die Entwicklung der Mathematik stets den günstigsten Einfluß ausgeübt. Nicht nur, daß die Besiegung dieser Schwierigkeiten, wenn sie möglich, immer einen eigentümlichen Reiz für den Mathematiker darbietet, sondern auch gerade die Fälle, in welchen dies mit den früher eingeführten Begriffen und Hilfsmitteln nicht möglich war, haben immer der weiteren Ausbildung der Mathematik ganz neue Felder eröffnet; so führen z. B. die Operationen der Subtraktion, Division und Wurzelausziehung auf die Begriffe der negativen, gebrochenen und imaginären Zahlen, von denen jeder das Gebiet der Mathematik so außerordentlich erweitert hat. Ganz ähnlich verhält es sich nun auch in der höheren Analysis mit dem ihr zugrunde liegenden Begriff der Funktion, welcher sich anfangs nur auf die in der Elementarmathematik gelehrten Operationen (die ihnen entsprechenden Funktionen könnte man füglich Elementarfunktionen nennen) und auf deren Zusammensetzung stützt. Die Differentialrechnung, der mächtigste Hebel zur Entwicklung der Theorie der Funktionen, findet in ihrer Ausführung keine Schwierigkeiten, d. h. das Differentiieren der aus den Operationen der Elementarmathematik gebildeten Funktionen führt wieder auf eben solche Funktionen. Dagegen ist es der umgekehrten Rechnungsart, welche in ihrer Gesamtheit die Integralrechnung bildet, nur in verhältnismäßig wenigen Fällen gelungen, dasselbe zu leisten; in den meisten ist es bisher nicht geglückt, oder vielleicht auch ganz unmöglich, die Integrale \NFolio{E52}{2}gegebener Funktionen mit Hilfe eben solcher darzustellen. Aber gerade dieser Umstand hat zu einer beträchtlichen Erweiterung des Begriffs der Funktion geführt, indem man solchen nicht darstellbaren Integralen neue Namen und Bezeichnungen beigelegt, und sie dadurch in den Kreis der früheren Funktionen eingeführt hat. Bei der Entwicklung der Theorie solcher Integralfunktionen sind nun namentlich die Fälle von der größten Wichtigkeit, in denen sie sich auf die bisher allein gebräuchlichen Funktionen zurückführen lassen, indem dadurch ihr Verlauf deutlicher hervortritt, und auch oft Mittel an die Hand gegeben werden, ihre Berechnung zu erleichtern. Die Zusammenstellung dieser Fälle für die \Name{Euler}schen Integrale, mit besonderer Rücksicht auf die dabei anzuwendende Methode, ist der Hauptzweck der folgenden Abhandlung.

\Head{\SecMark{E52-s1}{1}1.}
Es ist zuerst erforderlich, die Fundamentaleigenschaften der \Name{Euler}schen Integrale kurz in Erinnerung zu bringen. Die Definitionen dieser Funktionen liegen in den Gleichungen
\[B(a,b)=\int_{0}^{1}x^{a-1}(1-x)^{b-1}dx;\quad \Gamma(\mu)=\int_{0}^{\infty}x^{\mu-1}e^{-x}dx.\tag{1}\]
Die Integrale rechts heißen \Name{Euler}sche Integrale der ersten und der zweiten Art; die ersteren lassen sich leicht auf die letzteren zurückführen. Führt man nämlich in dem Doppelintegral
\[\int_{0}^{\infty}\int_{0}^{\infty}e^{-(x+y)}x^{a-1}y^{b-1}dydx=\Gamma(a)\Gamma(b)\]
für \(x\) und \(y\) zwei neue Variabeln \(r\) und \(w\) ein, indem man \(x+y=r\) und \(x=rw\) setzt, woraus \(dydx=rdrdw\) folgt, so erhält man
\[\int_{0}^{\infty}e^{-r}r^{a+b-1}dr\int_{0}^{1}w^{a-1}(1-w)^{b-1}dw=\Gamma(a)\Gamma(b)\]
und daraus zufolge der Definitionen von \(B\) und \(\Gamma\)
\[B(a,b)=\frac{\Gamma(a)\Gamma(b)}{\Gamma(a+b)},\tag{2}\]
woraus sich zugleich ergibt, daß \(B(b,a)=B(a,b)\) eine symmetrische Funktion von \(a\) und \(b\) ist, was man auch direkt zeigen kann, wenn man in dem Integral \(B\) \((1-x)\) statt \(x\) setzt.

\NFolio{E52}{3}Setzt man in dem Integral \(\Gamma\) \(rx\) statt \(x\), und nimmt \(r\) als eine positive Konstante an, so erhält man
\[\int_{0}^{\infty}x^{\mu-1}e^{-rx}dx=\frac{\Gamma(\mu)}{r^{\mu}}\tag{3}\]
und hieraus durch \(n\)malige partielle Differentiation in bezug auf \(r\) die wichtige Relation
\[\Gamma(\mu+n)=(\mu+n-1)(\mu+n-2)\ldots(\mu+1)\mu\Gamma(\mu).\tag{4}\]
Es leuchtet ein, daß man \(\Gamma(\mu)\) nur für jedes \(\mu\) innerhalb eines Intervalls zu berechnen braucht, welches eine Einheit umfaßt, um daraus mit Hilfe dieser Gleichung \(\Gamma(\mu)\) für jedes andere \(\mu\) zu finden.

\Head{\SecMark{E52-s2}{2}2.}
Aus den eben entwickelten Formeln lassen sich wichtige Folgerungen für die Theorie der \Name{Euler}schen Integrale ziehen, namentlich in bezug auf die Fälle, in denen sie sich ohne Hilfe neuer Funktionen darstellen lassen. Da die der ersten Art auf die der zweiten zurückgeführt werden können, so beginnen wir mit der Untersuchung der letzteren. Nun ist bekannt, daß sich bestimmte Integrale jedesmal ermitteln lassen, wenn man die unbestimmten Integrale allgemein darstellen kann (vgl. \Go{de-E52-s6}{Art. 6}); die Integralrechnung lehrt aber, daß dies bei dem Integral
\[\int x^{\mu-1}e^{-x}dx\]
nur dann möglich ist, wenn \(\mu\) eine positive ganze Zahl \(n\) ist; wir können also im voraus schließen, daß dann auch \(\Gamma(n)\) sich wird angeben lassen. Nun haben wir aber in der Gleichung (4) eine Reduktionsformel gewonnen, welche uns lehrt, wie eine Gammafunktion durch eine andere dargestellt werden kann, wenn ihre Argumente um eine ganze Zahl differieren; nehmen wir also am einfachsten \(\mu=1\), so erhalten wir aus der unbestimmten Integration
\[\Gamma(1)=\int_{0}^{\infty}e^{-x}dx=1\text{ und folglich }\Gamma(n)=(n-1)(n-2)\ldots 2.1.\tag{5}\]
Dies ist aber auch der einzige Fall, in welchem a priori einleuchtet, daß \(\Gamma(\mu)\) sich darstellen läßt.

\NFolio{E52}{4}Einen ähnlichen Weg können wir auch bei den \Name{Euler}schen Integralen der ersten Art einschlagen, indem wir zunächst die Darstellbarkeit des unbestimmten Integrals
\[\int x^{a-1}(1-x)^{b-1}dx\]
untersuchen; dieses gehört bekanntlich zu der Klasse der Integrale von sogenannten binomischen Differentialen, welche unter der allgemeinen Form
\[\int x^{m}(a+bx^{n})^{p}dx\]
stehen; es ist aber bekannt, daß das binomische Differential jedesmal rational und folglich auch integrabel gemacht werden kann, wenn entweder \(\frac{m+1}{n}\) oder \(\frac{m+1}{n}+p\) eine ganze Zahl ist, und \(m\), \(n\) und \(p\) rational sind. Damit also das obige unbestimmte Integral darstellbar sei, muß entweder \(a\) [oder auch \(b\), da ja \(B(a,b)=B(b,a)\) ist] oder \(a+b\) eine ganze Zahl sein. Der erste Fall folgt aber auch unmittelbar aus den Formeln (2) und (4); denn wenn \(a\) eine ganze Zahl \(m\) ist, so geben diese Formeln
\[B(m,b)=\frac{\Gamma(m)\Gamma(b)}{\Gamma(m+b)}=\frac{\Gamma(m)}{(m-1+b)(m-2+b)\ldots(1+b)b}\]
und folglich mit Hilfe von der Formel (5)
\[B(m,b)=\frac{(m-1)(m-2)\ldots 2.1}{(m-1+b)(m-2+b)\ldots(1+b)b}.\tag{6}\]
Ebenso erhält man, wenn \(n\) eine positive ganze Zahl bedeutet:
\[\begin{aligned}B(a,n)&=\frac{(n-1)(n-2)\ldots 2.1}{(n-1+a)(n-2+a)\ldots(1+a)a},\\ B(m,n)&=\frac{(m-1)\ldots 2.1.(n-1)\ldots 2.1}{(m+n-1)(m+n-2)\ldots 2.1}.\end{aligned}\]
Dagegen liefert der zweite Fall, in welchem \(a+b\) eine ganze Zahl, ohne daß \(a\) und \(b\) gleichzeitig ganze Zahlen sind, unabhängig von den \Name{Euler}schen Integralen der zweiten Art, eine neue Klasse von Integralen, von denen man a priori behaupten kann, daß sie sich darstellen lassen; doch können sie alle folgendermaßen auf ein einziges zurückgeführt werden. Ist nämlich \(a+b\) eine ganze positive Zahl (positive, weil als bekannt vorauszusetzen ist, daß die \Name{Euler}schen Integrale für negative Argumente stets unendlich groß ausfallen), \NFolio{E52}{5}so kann man immer \(a=m+r\), \(b=n-r\) setzen, worin \(m\) und \(n\) positive ganze Zahlen, und \(r\) ein positiver echter Bruch ist. Mit Benutzung der Reduktionsformel (4) findet man dann leicht
\[\begin{aligned}&B(m+r,n-r)=\frac{\Gamma(m+r)\Gamma(n-r)}{\Gamma(m+n)}\\ &=\frac{(m-1+r)(m-2+r)\ldots r\Gamma(r).(n-1-r)(n-2-r)\ldots(1-r)\Gamma(1-r)}{(m+n-1)(m+n-2)\ldots 3.2.1}\end{aligned}\]
oder, da aus den Gleichungen (2) und (5) \(\Gamma(r)\Gamma(1-r)=B(r,1-r)\) folgt,
\[B(m+r,n-r)=\frac{(m-1+r)\ldots r.(n-1-r)\ldots(1-r)}{(m+n-1)(m+n-2)\ldots 2.1}B(r,1-r).\tag{7}\]
Das Integral \(B(r,1-r)\), auf welches hierdurch die Integrale
\[B(m+r,n-r)\]
zurückgeführt werden, ist eines der interessantesten der Integralrechnung und namentlich von der größten Wichtigkeit für die Theorie der \Name{Euler}schen Integrale beider Arten, wie schon aus der letzten Gleichung hervorgeht. So einfach aber die Form ist, in welcher der Wert desselben dargestellt werden kann, so verschiedenartig untereinander und kompliziert sind die Methoden, welche diesen Wert kennen lehren. Mit diesem Integral sollen sich daher die folgenden Artikel beschäftigen.

\Head{\SecMark{E52-s3}{3}3.}
Der Gleichmäßigkeit in der Bezeichnung wegen will ich \(b\) statt \(r\) schreiben, und \(B(b,1-b)=\Gamma(b)\Gamma(1-b)\) kurz mit \(B\) bezeichnen, so daß \(B\) als Funktion der einen Veränderlichen \(b\) aufgefaßt wird; zwischen \(b\) und \(B\) besteht also folgende Gleichung:
\[\left\{\begin{aligned}B&=\int_{0}^{1}\left(\frac{x}{1-x}\right)^{b}\frac{dx}{x}=\int_{0}^{1}\left(\frac{x}{1-x}\right)^{1-b}\frac{dx}{x}\\ &=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}=\int_{0}^{\infty}\frac{x^{-b}dx}{x+1}\end{aligned}\right.\tag{8}\]
Die beiden letzten Formen erhält man, wenn man in den beiden ersten \(x\) für \(\frac{x}{1-x}\) schreibt. Wenn nun schon im vorigen Artikel \(b\) auf das Intervall zwischen \(0\) und \(1\) beschränkt ist, weil sonst das Integral \(B\) als \Name{Euler}sches Integral ein negatives Argument und damit \NFolio{E52}{6}einen unendlich großen Wert erhielte, so soll in diesem Artikel die Notwendigkeit dieser Beschränkung unabhängig von der Theorie der \Name{Euler}schen Integrale in aller Strenge erwiesen werden. Größerer Allgemeinheit wegen will ich diese Untersuchung nicht unmittelbar an das Integral \(B\), sondern an das allgemeinere
\[\int_{0}^{\infty}\frac{1+x+xx+\cdots+x^{m-1}}{1+x+xx+\cdots+x^{n-1}}x^{b-1}dx=\int_{0}^{\infty}\frac{1-x^{m}}{1-x^{n}}x^{b-1}dx\]
anknüpfen, welches für \(m=1\), \(n=2\) in das Integral \(B\) übergeht. Die Form rechts erfordert auch nicht einmal, daß \(m\) und \(n\) ganze Zahlen sind; ich will daher gleich zu der Betrachtung des Integrals
\[\varphi(b)=\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx,\tag{9}\]
worin \(b\), \(\mu\), \(\nu\) beliebige reelle Konstanten bedeuten sollen, übergehen.

Zuerst wird man leicht einsehen, daß man \(\mu\) und \(\nu\) stets positiv annehmen darf, ohne die Allgemeinheit des Integrals zu beeinträchtigen, indem man statt \(1-x^{\mu}\) und \(1-x^{\nu}\) auch \(x^{\mu}(x^{-\mu}-1)\) und \(x^{\nu}(x^{-\nu}-1)\) schreiben kann. Zerlegt man dann \(\varphi(b)\) in zwei Integrale von derselben Funktion, deren Grenzen bzw. \(0\), \(1\) und \(1\), \(\infty\) sind, und setzt in dem zweiten Integral \(\frac{1}{x}\) für \(x\), so erhält auch dieses die Grenzen \(0\), \(1\), und beide lassen sich in
\[\varphi(b)=\int_{0}^{1}\frac{1-x^{\mu}}{1-x^{\nu}}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}\tag{10}\]
zusammenziehen. Da nun nach der Voraussetzung \(\mu\) und \(\nu\) positiv sind, so ist innerhalb der Integrationsgrenzen für \(x\), d. h. wenn \(x\) ein positiver echter Bruch ist, der Quotient \(\frac{1-x^{\mu}}{1-x^{\nu}}\) fortwährend eine positive endliche Zahl; denn auch für \(x=1\) erhält dieser Quotient einen endlichen Wert, nämlich \(\frac{\mu}{\nu}\). Bezeichnet man daher den größten und kleinsten Wert desselben mit \(M\) und \(N\), so sind dies ebenfalls endliche positive Zahlen, und es ist im ganzen Integrationsintervall \NFolio{E52}{7}\(M>\frac{1-x^{\mu}}{1-x^{\nu}}>N\), und folglich auch, nach einem bekannten Satze aus der Theorie der bestimmten Integrale
\[M\int_{0}^{1}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}>\varphi(b)>N\int_{0}^{1}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}.\]
Da nun das Integral, welches zu beiden Seiten von \(\varphi(b)\) mit den Faktoren \(M\) und \(N\) vorkommt, die Werte \(\frac{\nu-\mu}{b(\nu-\mu-b)}\), \(\pm\infty\), oder \(-\infty\) erhält, je nachdem sowohl \(b\) als \(\nu-\mu-b\) positiv, oder eins von beiden \(0\), oder negativ ist, so folgt, daß nur im ersten Falle \(\varphi(b)\) einen endlichen, und zwar positiven, in jedem andern aber einen unendlich großen Wert erhält; es ist daher erforderlich, daß sowohl \(b\) als auch \(\nu-\mu-b\) eine positive Zahl sei, was man durch die Bedingung \(\nu-\mu>b>0\) ausdrücken kann; hieraus geht zugleich hervor, daß \(\nu>\mu\) sein muß. Wird \(b=0\) oder \(b=\nu-\mu\), so wird \(\varphi(b)\) nicht nur unendlich groß, sondern auch unstetig, indem \(\varphi(b)\) von \(+\infty\) in \(-\infty\) überspringt.

Aus der Gleichung (10) läßt sich noch eine interessante Folgerung ziehen; setzt man nämlich \(\nu-\mu-b\) statt \(b\), so erhält man unmittelbar
\[\varphi(\nu-\mu-b)=\varphi(b),\tag{11}\]
und wenn man hierin \(b=\frac{\nu-\mu}{2}+b'\) setzt, in bezug auf \(b'\) differentiiert und dann \(b'=0\) setzt, so folgt \(\varphi'\left(\frac{\nu-\mu}{2}\right)=0\), worin \(\varphi'(b)=\frac{d\varphi(b)}{db}\) ist; um zu entscheiden, ob der Wert \(b=\frac{\nu-\mu}{2}\) einem Maximum oder Minimum von \(\varphi(b)\) entspricht, muß man das zweite Differentialverhältnis \(\varphi''(b)\) bilden; da dieses durch das Integral
\[\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx(lx)^{2}\]
dargestellt wird, worin \(lx\) den natürlichen Logarithmen von \(x\) bezeichnet, und folglich in dem ganzen Intervall von \(b\) positiv ist, so \NFolio{E52}{8}wird \(\varphi\left(\frac{\nu-\mu}{2}\right)\) ein Minimum von \(\varphi(b)\) sein, und zwar das einzige. Dieses Minimum wird demnach
\[\varphi\left(\frac{\nu}{2}-\frac{\mu}{2}\right)=\int_{0}^{\infty}\frac{x^{\frac{\mu}{2}}-x^{-\frac{\mu}{2}}}{x^{\frac{\nu}{2}}-x^{-\frac{\nu}{2}}}\frac{dx}{x}=2\int_{0}^{\infty}\frac{x^{\mu}-x^{-\mu}}{x^{\nu}-x^{-\nu}}\frac{dx}{x}.\tag{12}\]
Wenden wir das Bisherige auf unseren Fall an, in welchem \(\mu=1\), \(\nu=2\) zu setzen ist, so ergibt sich, daß das Integral \(B\) nur dann einen endlichen, und zwar positiven Wert besitzt, wenn \(b\) ein positiver echter Bruch ist; ferner das\Sic{e001} \(B=\varphi(b)=\varphi(1-b)\) ist und für \(b=\frac{1}{2}\) ein Minimum
\[\varphi(\frac{1}{2})=2\int_{0}^{\infty}\frac{x-\frac{1}{x}}{xx-\frac{1}{xx}}\frac{dx}{x}=2\int_{0}^{\infty}\frac{dx}{xx+1}=\pi\tag{13}\]
erreicht.

\Head{\SecMark{E52-s4}{4}4.}
Es sollen jetzt die hauptsächlichsten Beweise angegeben werden, welche bisher für den Wert des Integrals \(B\) aufgestellt sind; indessen wird es genügen, kurz den Gang derselben anzudeuten, und nur da, wo eine strengere Begründung nötig scheint, näher ins Detail zu gehen.

Da schon in \Go{de-E52-s2}{Art. 2} gezeigt ist, daß sich der Wert des Integrals \(B(m+r,n-r)\), von welchem \(B\) nur ein spezieller Fall ist, aus der unbestimmten Integration ergeben muß, wenn \(r\) ein echter rationaler Bruch ist, so ist es am natürlichsten, mit dieser Methode den Anfang zu machen. Nimmt man daher \(b=\frac{m}{n}\) an, worin \(m\) und \(n\) positive ganze Zahlen sind, und \(m<n\), so kommt es zunächst darauf an, in dem Integral
\[B=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}=\int_{0}^{\infty}\frac{{}^{\frac{m}{n}-1}dx}{x+1}=n\int_{0}^{\infty}\frac{x^{m-1}dx}{x^{n}+1}\text{\Sic{e002}}\tag{14}\] \NFolio{E52}{9}die unbestimmte Integration auszuführen, welche bekanntlich die Zerlegung der unter dem Integralzeichen stehenden Funktion in Partialbrüche erfordert. Setzt man zur Abkürzung \(\vartheta=e^{\frac{\pi}{n}i}\), worin \(i=\sqrt{-1}\) ist, so ist
\[x^{n}+1=(x-\vartheta)(x-\vartheta^{3})\ldots(x-\vartheta^{2k-1})\ldots(x-\vartheta^{2n-1});\]
führt man danach die Zerlegung in Partialbrüche mit linearen Nennern und die Integration jedes einzelnen Gliedes aus, so findet man
\[n\int\frac{x^{m-1}dx}{x^{n}+1}=-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l(\vartheta^{2k-1}-x).\tag{15}\]

Die Summe rechts kann man auch so schreiben:
\[-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l\left(\frac{\vartheta^{2k-1}}{x}-1\right)-lx\cdot\sum_{k=1}^{k=n}\vartheta^{m(2k-1)},\]
worin \(\sum\vartheta^{m(2k-1)}=\vartheta^{m}\sum(\vartheta^{2m})^{k-1}=\vartheta^{m}\frac{\vartheta^{2mn}-1}{\vartheta^{2m}-1}=0\) ist, so daß auch
\[n\int\frac{x^{m-1}dx}{x^{n}+1}=-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l\left(\frac{\vartheta^{2k-1}}{x}-1\right)\tag{16}\]
ist; hierbei ist wohl zu bemerken, daß die Summen in (15) und (16) vollkommen gleich, nicht etwa um eine Konstante verschieden sind. Setzt man daher in (16) \(x=\infty\) und in (15) \(x=0\), so gibt die Differenz das bestimmte Integral \(B\), nämlich
\[\left\{\begin{aligned}&B=\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l(\vartheta^{2k-1})\\ &=\frac{\pi i}{n}\sum_{k=1}^{k=n}(2k-1)\vartheta^{m(2k-1)}=\frac{\pi}{\sin b\pi},\end{aligned}\right.\tag{17}\]
womit also der Wert von \(B\) für rationale \(b\) gefunden ist. Durch die Umformung von (15) in (16) glaube ich am kürzesten gezeigt zu haben, daß die Summe in (15) für \(x=\infty\) verschwindet, und hinsichtlich seiner Strenge scheint dieser Weg denen wenigstens nicht nachzustehen, welche in den meisten Lehrbüchern der Integralrechnung befolgt sind.

\NFolio{E52}{10}\Head{\SecMark{E52-s5}{5}5.}
Ein zweiter Beweis ist der folgende, welcher, so viel mir bekannt ist, von \Name{Schlömilch} gegeben ist. Aus der Gleichung
\[B=\int_{0}^{1}\frac{x^{b-1}+x^{-b}}{x+1}dx,\]
welche sich aus der Formel (10) in \Go{de-E52-s3}{Art. 3} ergibt, wenn man \(\mu=1\), \(\nu=2\) setzt, erhält man durch Entwicklung von \(\frac{1}{x+1}\) nach Potenzen von \(x\) mit Berücksichtigung des Restes und durch Ausführung der Integrationen für \(B\) die \(n\)gliedrige Reihe
\[\frac{1}{b}+\frac{2b}{1-bb}-\frac{2b}{4-bb}+\frac{2b}{9-bb}-\cdots+(-1)^{n}\frac{2b}{(n-1)^{2}-bb}\tag{18}\]
nebst dem Reste
\[\frac{(-1)^{n-1}}{n-b}+(-1)^{n}\int_{0}^{1}\frac{(x^{b-1}+x^{-b})x^{n}}{x+1}dx.\]
Durch ähnliche Betrachtungen, wie die in \Go{de-E52-s3}{Art. 3} über die Endlichkeit von \(\varphi(b)\) angestellten, läßt sich zeigen, daß dieser Rest für unendlich wachsende \(n\) gleich Null wird, so daß \(B\) der unendlich fortgesetzten Reihe (18) gleich zu setzen ist. Nimmt man aber in der als bekannt vorausgesetzten Formel
\[\operatorname{cosec} u=\frac{1}{u}+\frac{2u}{\pi\pi-uu}-\frac{2u}{4\pi\pi-uu}+\text{ usw.}\]
\(u=b\pi\), so findet man unmittelbar für \(B\) denselben Wert, wie im vorigen Artikel.

\Head{\SecMark{E52-s6}{6}6.}
Ein dritter Beweis (von \Name{Cauchy}) stützt sich auf einen Satz über die sogenannte Umkehrung der Integrationsordnung bei Doppelintegralen. Da die hierhergehörigen Betrachtungen sehr feiner Natur sind, und sich öfters noch Unklarheiten darüber finden, so möge es mir vergönnt sein, hier etwas weiter auszuholen, um ein sicheres Fundament für diese Untersuchung zu gewinnen. Dazu ist aber erforderlich, auf die Grundlagen der Theorie der bestimmten Integrale zurückzugehen.

Das bestimmte Integral wird meistens definiert als Differenz zweier Werte des unbestimmten Integrals, welche zwei speziellen \NFolio{E52}{11}Werten der Integrationsvariabelen entsprechen; die letztern heißen die Grenzen des Integrals. So einfach aber diese Definition scheint, so wenig kann sie strengeren Anforderungen Genüge leisten, die immer gemacht werden müssen, wenn es sich um die Festlegung einer Basis für eine ganze Theorie handelt. Der Hauptgrund für die Verwerfung dieser Definition liegt vorzüglich in dem Umstande, daß sie nicht unmittelbar auf der eigentlich gegebenen Funktion fußt, sondern als Mittelglied noch eine andere Funktion, nämlich das unbestimmte Integral voraussetzt; und dies ist ein Übelstand in mehrfacher Hinsicht. Einmal ist die Existenz des bestimmten Integrals nicht eher evident, als bis die des unbestimmten nachgewiesen ist; gesetzt aber auch, daß dies allgemein möglich wäre, so fragt sich andererseits, ob nach dieser Definition das bestimmte Integral wirklich ein bestimmtes zu nennen ist, d. h. ob es nur von der gegebenen Funktion und den Grenzen abhängt. Es ist schon mehrfach gezeigt, daß dies keineswegs der Fall ist, und es sind Fälle bekannt, in welchen diese Definition zu Zweideutigkeiten führt, welche auf diesem Wege allein gar nicht zu heben sind. Ich hoffe nun zeigen zu können, daß das nach dieser Definition aufgefaßte bestimmte Integral \Sp{in jedem Falle} vollkommen so unbestimmt ist wie das sogenannte unbestimnte\Sic{e003} Integral.

Während nämlich die obige Definition schon zu Zweifeln Anlaß gibt, wenn es nicht möglich ist, mit Hilfe der bekannten Methoden das unbestimmte Integral darzustellen, so geschieht dies noch in viel höherem Maße, wenn es mehrere, ja unendlich viele Funktionen gibt, deren Differential die gegebene Funktion ist. Es läßt sich zwar strenge beweisen, daß diese Funktionen nur um sogenannte Konstanten voneinander verschieden sein können, und darauf fußt gerade die obige Definition, indem sie stillschweigend voraussetzt, daß der konstante Unterschied solcher Funktionen wirklich für alle Werte der Veränderlichen derselbe bleibt. Aber gerade dies ist durchaus nicht notwendig; man kann sich hingegen denken, daß diese Konstante in verschiedenen endlichen Intervallen der Veränderlichen \(x\) verschiedene Werte besitzt, und doch wird in jedem das Differentialverhältnis von \(f(x)+C\) dieselbe Funktion \(f'(x)\) sein, vorausgesetzt daß \(C\) seinen Wert nicht stetig mit \(x\) verändert, weil dann \(C\) nicht mehr eine Konstante wäre. Dies leuchtet namentlich geometrisch ein, wenn man \(f(x)\) als Ordinate einer krummen Linie betrachtet; man kann beliebige Stücke dieser Linie parallel der Ordinatenachse \NFolio{E52}{12}verschieben, ohne daß dadurch \(f'(x)\) geändert würde. Mit andern Worten, das erste Differentialverhältnis einer Funktion gibt nicht den geringsten Aufschluß über die Stetigkeit derselben. Solche Unstetigkeiten lassen sich auch analytisch darstellen, namentlich mit Hilfe der \Name{Fourier}schen Integrale, noch einfacher aber mit ganz elementaren Hilfsmitteln.

Bei der Zweideutigkeit, welche jeder Quadratwurzel hinsichtlich ihres Zeichens anhaftet, ist es durchaus erforderlich, durch ein bestimmtes Zeichen immer nur die eine Wurzel zu bezeichnen. So ist man auch darin übereingekommen, unter \(\sqrt{x}\) stets die positive Quadratwurzel aus \(x\) zu verstehen. Die Notwendigkeit hiervon leuchtet namentlich ein, wenn statt einer Wurzelgröße ein anderer Ausdruck, z. B. die binomische Reihe gesetzt wird, welche jedenfalls immer nur \Sp{eine} Wurzel ausdrückt. Dies vorausgesetzt, läßt sich leicht ein Ausdruck bilden, welcher zwar mit \(x\) sich nicht stetig ändert, also eine Konstante ist, aber doch in verschiedenen Intervallen verschiedene Werte erhält. Ein solcher Ausdruck ist z. B. \(C\frac{x-c}{\sqrt{(x-c)^{2}}}\), welcher gleich \(+C\) oder \(-C\) ist, je nachdem \(x\) größer oder kleiner als \(c\) genommen wird. Durch Differentiation findet man natürlich
\[\frac{d\left(C\frac{x-c}{\sqrt{(x-c)^{2}}}\right)}{dx}=C\frac{\sqrt{(x-c)^{2}}-(x-c)\frac{x-c}{\sqrt{(x-c)^{2}}}}{(x-c)^{2}}=0\]
und folglich ist auch
\[\frac{d}{dx}\left(f(x)+C\frac{x-c}{\sqrt{(x-c)^{2}}}\right)=\frac{df(x)}{dx}=f'(x).\]
Wollte man daher die obige Definition des bestimmten Integrals zur Anwendung bringen, so müßte man aus dem unbestimmten Integral
\[\int f'(x)dx=f(x)+C\frac{x-c}{\sqrt{(x-c)^{2}}}\]
das bestimmte Integral
\[\int_{a}^{b}f(x)dx=f(b)-f(a)+C\frac{b-c}{\sqrt{(b-c)^{2}}}-C\frac{a-c}{\sqrt{(a-c)^{2}}}\text{\Sic{e004}}\]
erhalten; nimmt man hierin \(a<c<b\), so ist die Summe der beiden letzten Glieder gleich \(2C\), so daß das bestimmte Integral noch eine völlig willkürliche Konstante enthält.

\NFolio{E52}{13}Hiermit ist wohl das Ungenügende dieser Definition des unbestimmten\Sic{e005} Integrals dargetan, und wir wenden uns nun zu einer anderen, welche direkt von den gegebenen Größen ausgeht; nach ihr ist nämlich das bestimmte Integral als die Summe aller der unendlich kleinen Werte des gegebenen Differentials aufzufassen, wenn man der Veränderlichen \(x\) stetig alle Werte beilegt, welche zwischen den gegebenen Grenzen des Integrals liegen. Diese Definition läßt wenigstens keine anderen Zweideutigkeiten zu, als solche, welche schon in der Natur der gegebenen Funktion liegen. Es läßt sich ferner zeigen, daß sie mit der ersteren stets identisch ist, sobald nur das unbestimmte Integral so gewählt ist, daß es innerhalb des Integrationsintervalls keine Unstetigkeit enthält; denn dann ist die Summe, welche nach der zweiten Definition das Integral bildet, gerade die Summe aller der unendlich kleinen Inkremente, welche das unbestimmte Integral \(f(x)\) erhält, wenn \(x\) das Intervall von \(a\) bis \(b\) stetig durchläuft. Ist aber \(f(x)\) an irgend einer Stelle \(c\) zwischen \(a\) nnd\Sic{e006} \(b\) unstetig, so kann man sich eine stetige Funktion \(f_1(x)\) substituiert denken, deren Differential ebenfalls \(f'(x)dx\) ist. Dann ist das bestimmte Integral \(=f_1(b)-f_1(a)\), und diese Differenz unterscheidet sich von \(f(b)-f(a)\) nur um den Betrag des Sprunges, welchen \(f(x)\) an der Stelle \(x=c\) macht, und es wird daher
\[\int_{a}^{b}f'(x)dx=f(b)-f(a)+\lim(f(c-\delta)-f(c+\varepsilon))\]
werden,\Sic{e007}worin \(\delta\) und \(\varepsilon\) unendlich kleine, mit \((b-a)\) gleichstimmige Größen bedeuten; und statt dieser Gleichung kann man auch die folgende schreiben:
\[\int_{a}^{b}f'(x)dx=\lim\left(\int_{a}^{c-\delta}f'(x)dx+\int_{c+\varepsilon}^{b}f'(x)dx\right).\]

\Head{\SecMark{E52-s7}{7}7.}
Die eben angestellten Betrachtungen sind vorzüglich wichtig bei solchen bestimmten Integralen, die noch eine andere Veränderliche enthalten, also bei Integralen von der Form
\[\int_{a}^{b}f(x,\xi)dx,\] \NFolio{E52}{14}worin \(\xi\) eine von \(x\) unabhängige Veränderliche bedeutet. Es kann nämlich der Fall eintreten, daß das unbestimmte Integral, wenn es im allgemeinen auch für alle Werte von \(x\) stetig ist, doch diese Eigenschaft verliert, wenn man der Veränderlichen \(\xi\) einen bestimmten Wert beilegt. Dies ist namentlich dann zu berücksichtigen, wenn das bestimmte Integral, als Funktion von \(\xi\) angesehen, einer zweiten Integration in bezug auf \(\xi\) unterworfen wird, und zwar zwischen Grenzen, innerhalb deren auch der spezielle Wert von \(\xi\) liegt, welcher.\Sic{e008} das in bezug auf \(x\) genommene unbestimmte Integral unstetig macht\Sic{e009} Sind \(\alpha\), \(\beta\) diese Grenzen, \(c\) und \(\gamma\) die Werte von \(x\) und \(\xi\), für welche das Integral in bezug auf \(x\) unstetig wird, so muß man zufolge des vorigen Artikels
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{b}f(x,\xi)dx=\lim\int_{\alpha}^{\beta}d\xi\int_{a}^{c-\varepsilon}f(x,\xi)dx+\int_{\alpha}^{\beta}d\xi\int_{c+\varepsilon}^{b}f(x,\xi)dx\tag{19}\]
setzen; denn man muß erst die Integration in bezug auf \(x\) so ausführen, daß sie für alle Werte von \(\xi\), welche bei der zweiten Integration in Betracht kommen, gültig bleibt. Ich habe diese Formel angeführt, um dadurch der unrichtigen Auffassung eines Satzes zu begegnen, der sich auf die Umkehrung der Integrationsordnung bei Doppelintegralen bezieht. In einem solchen Doppelintegral kann man nämlich die Ordnung vertauschen, also
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{b}f(x,\xi)dx=\int_{a}^{b}dx\int_{\alpha}^{\beta}f(x,\xi)dx\text{\Sic{e010}}\tag{20}\]
setzen, wenn \(f(x,\xi)\) für alle Werte von \(x\) und \(\xi\) innerhalb der Integration endlich und stetig bleibt; wird aber \(f(x,\xi)\) für \(x=c\), \(\xi=\gamma\) unstetig, so kann man noch immer
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{c-\varepsilon}f(x,\xi)dx+\int_{\alpha}^{\beta}d\xi\int_{c+\varepsilon}^{b}f(x,\xi)dx=\int_{a}^{c-\varepsilon}dx\int_{\alpha}^{\beta}f(x,\xi)d\xi+\int_{c+\varepsilon}^{b}dx\int_{\alpha}^{\beta}f(x,\xi)d\xi\]
setzen; bezeichnet man die unbestimmten Integrale in bezug auf \(x\) und \(\xi\) bzw. mit \(F(x,\xi)\) und \(\varphi(x,\xi)\) und setzt diese als stetig zwischen den Grenzen der einzelnen Integrale voraus, so geht die letzte Gleichung in
\[\begin{aligned}&\int_{\alpha}^{\beta}[F(b,\xi)-F(a,\xi)]d\xi-\int_{\alpha}^{\beta}[F(c+\varepsilon,\xi)-F(c-\varepsilon,\xi)]d\xi\\ &=\int_{a}^{c-\varepsilon}[\varphi(x,\beta)-\varphi(x,\alpha)]dx+\int_{c+\varepsilon}^{b}[\varphi(x,\beta)-\varphi(x,\alpha)]dx\end{aligned}\] \NFolio{E52}{15}über; und wenn man hierin \(\varepsilon\) Null werden läßt, so erhält man
\[\left\{\begin{gathered}\int_{\alpha}^{\beta}[F(b,\xi)-F(a,\xi)]d\xi-\lim\int_{\alpha}^{\beta}[F(c+\varepsilon,\xi)-F(c-\varepsilon,\xi)]d\xi\\ =\int_{a}^{b}[\varphi(x,\beta)-\varphi(x,\alpha)]dx\end{gathered}\right.\tag{21}\]
Diese Formel wird meistens so aufgefaßt, als gäbe das zweite Glied auf der linken Seite den Unterschied zwischen den beiden Doppelintegralen in (20) an; aus dem im Anfang dieses Artikels Gesagten erhellt aber, daß dies nicht richtig ist, indem erst beide Glieder der linken zusammengenommen das auf der linken Seite in (20) stehende Doppelintegral darstellen. Doch wird hierdurch die Richtigkeit der Gleichung (21) nicht beeinträchtigt, und diese ist es gerade, auf welche sich der von \Name{Cauchy} gegebene Beweis stützt. Nimmt man nämlich
\[f(x,\xi)=if'(x+\xi i)\]
an, worin \(i=\sqrt{-1}\) und \(f'(z)=\frac{df(z)}{dz}\) ist, so wird
\[F(x,\xi)=if(x+\xi i)\text{ und }\varphi(x,\xi)=f(x+\xi i)\]
und die Gleichung (21) geht in die folgende über:
\[\left\{\begin{gathered}i\int_{\alpha}^{\beta}[f(b+\xi i)-f(a+\xi i)]d\xi\\ -i\lim\int_{\alpha}^{\beta}[f(c+\varepsilon+\xi i)-f(c-\varepsilon+\xi i)]d\xi\\ =\int_{a}^{b}[f(x+\beta i)-f(x+\alpha i)]dx.\end{gathered}\right.\tag{22}\]
Führt man in dem zweiten Gliede links eine neue Variabele \(\eta\) durch die Gleichung \(\xi=\gamma+\varepsilon\eta\) ein, worin der Annahme nach \(\alpha<\gamma<\beta\) ist, und setzt
\[f(z)=\frac{F(z)}{z-c-\gamma i},\tag{23}\]
so findet man leicht
\[i\lim\int_{\alpha}^{\beta}[f(c+\varepsilon+\xi i)-f(c-\varepsilon+\xi i)]d\xi=2\pi iF(c+\gamma i).\tag{24}\]

\NFolio{E52}{16}\Head{\SecMark{E52-s8}{8}8.}
Aus den eben entwickelten Formeln hat nun \Name{Cauchy} den Wert des Integrals \(B\) abgeleitet, aber auf eine Weise, welche in einzelnen Punkten einer strengeren Begründung sehr bedürftig erscheint. Sie besteht in folgendem: Wenn die Funktion \(f(z)\) so beschaffen ist, daß für jeden Wert von \(\xi\) \(f(\pm\infty+\xi i)=0\) und für jeden Wert von \(x\) \(f(x+\infty i)=0\) ist, so folgt aus den Gleichungen (22), (23) und (24), wenn man \(\alpha=0\), \(\beta=\infty\), \(a=-\infty\), \(b=\infty\) setzt,
\[\int_{-\infty}^{+\infty}f(x)dx=2\pi iF(c+\gamma i),\tag{25}\]
worin nun \(\gamma\) zufolge der Bedingung \(\alpha<\gamma<\beta\) notwendig positiv sein muß. Setzt man jetzt \(f(z)=\frac{(-zi)^{\mu-1}}{zz+1}\), worin \(\mu\) eine zwischen \(0\) und \(2\) liegende Zahl ist (unmotiviert), so sind die Bedingungen \(f(\pm\infty+\xi i)=0\) und \(f(x+\infty i)=0\) erfüllt; die Werte von \(x\) und \(\xi\), welche \(f(x+\xi i)\) unendlich machen, sind \(c=0\), \(\gamma=1\); es ist daher
\[F(z)=(z-i)\frac{(-zi)^{\mu-1}}{zz+1};\quad F(c+\gamma i)=F(i)=\frac{1}{2i}\]
und folglich
\[\int_{-\infty}^{+\infty}\frac{(-xi)^{\mu-1}}{xx+1}dx=\pi.\tag{26}\]
Zerlegt man dies Integral in zwei andere, deren Grenzen \(0\), \(\infty\) und \(-\infty\), \(0\) sind, und setzt in dem zweiten \((-x)\) statt \(x\), so findet man
\[\int_{0}^{\infty}\frac{x^{\mu-1}dx}{xx+1}=\frac{\pi}{(+i)^{\mu-1}+(-i)^{\mu-1}}=\frac{\pi}{2\cos(\mu-1)\frac{\pi}{2}}=\frac{\pi}{2\sin\mu\frac{\pi}{2}},\]
und hierin braucht man bloß \(x\) statt \(xx\), und \(\mu=2b\) (wo \(b\) zwischen \(0\) und \(1\) liegt, wenn \(0<\mu<2\) ist) zu setzen, um die Gleichung (17) wieder zu erhalten.

Hierin scheint mir namentlich die Ableitung der Gleichung (25) nicht ganz streng zu sein; denn wenn auch die Bedingungen \(f(\pm\infty+\xi i)=0\), \(f(x+\infty i)=0\) für jedes zwischen \(0\) und \(2\) liegende \(\mu\) erfüllt sind (eigentlich ist dazu nur erforderlich, daß \NFolio{E52}{17}\(\mu<3\) ist, so daß \(\mu\) auch negativ sein kann), so ist doch bekannt, daß das Verschwinden der Funktion unter dem Integralzeichen das des Integrals nicht immer zur Folge hat, namentlich dann, wenn die eine Grenze unendlich groß ist. Ich will daher versuchen, durch die folgende Darstellung diese Zweifel zu heben und zugleich zu beweisen, daß \(\mu\) zwischen den Grenzen \(0\) und \(2\) liegen muß.

Setzt man in der Gleichung (22) \(\alpha=0\), \(b=\beta=-a=k\), so geht sie mit Berücksichtigung der Gleichung (24) in folgende über
\[\begin{gathered}i\int_{0}^{k}[f(k+\xi i)-f(-k+\xi i)]d\xi-2\pi iF(c+\gamma i)\\ =\int_{-k}^{+k}f(x+ki)dx-\int_{-k}^{+k}f(x)dx,\end{gathered}\]
und wenn man in dem ersten Integral \(\xi=k\eta\), im zweiten \(x=ky\) setzt:
\[\begin{gathered}i\int_{0}^{1}[f(k(1+\eta i))-f(-k(1-\eta i))]kd\eta-2\pi iF(c+\gamma i)\\ =\int_{-1}^{+1}f(k(y+i))kdy-\int_{-k}^{+k}f(x)dx.\end{gathered}\]
Wenn nun bei unendlichem Wachsen von \(k\) die Funktionen unter den Integralzeichen verschwinden, und zwar für jeden Wert der Variabelen, so werden die Integrale selbst gleich Null. Nun ist für unseren Fall
\[kf(k(1+\eta i))=(-i)^{\mu-1}\frac{k^{\mu}(1+\eta i)^{\mu-1}}{kk(1+\eta i)^{2}+1}\]
und ähnlich die anderen Funktionen; damit diese Ausdrücke bei dem unendlichen Wachsen von \(k\) verschwinden, ist erforderlich, daß \(\mu<2\) sei, wodurch aber nicht ausgeschlossen ist, daß \(\mu\) auch negativ sein kann. Jedenfalls erhält man unter dieser Annahme die Gleichung (25). Aus dem Gange des Beweises im vorigen Artikel leuchtet aber ein, daß, wenn es mehrere Paare von Werten, wie \(c\) und \(\gamma\) gibt, für welche \(f(x,\xi)\) unendlich wird, in Gleichung (25) die Summe der ihnen entsprechenden Ausdrücke zu nehmen ist (nur mit der Bemerkung, daß, wenn \(\gamma=\alpha\) ist, in Gleichung (24) \(\pi iF(c+\gamma i)\) statt \(2\pi iF(c+\gamma i)\) gesetzt werden muß). In unserem Falle ist aber \(f(x,\xi)=if'(x+\xi i)\) und nach der obigen Spezialisierung von \(f(z)\):
\[f'(z)=(-i)^{\mu-1}\frac{(\mu-3)z^{\mu}+(\mu-1)z^{\mu-2}}{(zz+1)^{2}},\] \NFolio{E52}{18}und hierin sind die komplexen Werte von \(z\) aufzusuchen, welche diese Funktion unendlich machen; die ersten erhält man aus der Gleichung \(zz+1=0\), woraus die beiden Systeme \((c=0,\gamma=1)\) und \((c=0,\gamma=-1)\) folgen, deren erstes oben schon behandelt ist; das zweite muß aber ausgeschlossen werden, weil dies \(\gamma\) der Bedingung \(\alpha<\gamma<\beta\) nicht entspricht. Wenn aber, wie eben gezeigt ist, \(\mu<2\) sein muß, so ist auch \((c=0,\gamma=0)\) ein solches System, und wir hätten demnach noch die Korrektion \(\pi iF(0)\) anzubringen, worin \(F(z)=(z-c-\gamma i)f(z)\), also in diesem Falle
\[F(z)=(-i)^{\mu-1}\frac{z^{\mu}}{zz+1}\]
ist; für \(z=0\) wird \(F(z)\) nun entweder unendlich groß oder Null, je nachdem \(\mu\) negativ oder positiv ist. Soll daher der Wert des Integrals in (25) endlich sein, so müssen wir das letztere annehmen, und dann ist in (26) eine Korrektion nicht mehr hinzuzufügen, da \(F(0)=0\) wird. Durch diese Betrachtung ist daher die Gültigkeit der Gleichung (26), aus welcher unmittelbar der Wert des Integrals \(B\) folgt, auf die Bedingung \(0<\mu<2\) oder \(0<b<1\) beschränkt.

\Head{\SecMark{E52-s9}{9}9.}
Ein von den bisher angeführten wesentlich verschiedener Beweis ist endlich noch in der Abhandlung „Disquisitiones generales circa seriem infinitam etc. Auctore C. F. \Name{Gauss}“ enthalten. Die ganze Anlage derselben macht es aber unmöglich, diesen Beweis hier darzustellen, indem die Grundlagen, auf welche er sich stützt, mit einem Schlage eine vollständige Theorie der \Name{Euler}schen Integrale ergeben, deshalb aber auch zu bedeutend sind, um hier bloß zu diesem einzigen Zwecke entwickelt zu werden.

Zu diesen will ich nun noch einen, so viel mir bekannt ist, neuen Beweis hinzufügen, der eben nicht viel Zurüstungen erfordert und sich stets in dem Gebiete der Integralrechnung hält, wenn auch die Methode nicht eben neu ist, die darauf hinaus läuft, die Aufgabe auf die Integration einer Differentialgleichung zweiter Ordnung zurückzuführen. Setzt man in der Gleichung
\[BB=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}\int_{0}^{\infty}\frac{y^{b-1}dy}{y+1}=\int_{0}^{\infty}\frac{dx}{x+1}\int_{0}^{\infty}\frac{(xy)^{b-1}}{y+1}dy\] \NFolio{E52}{19}\(y=\frac{z}{x}\), \(dy=\frac{dz}{x}\), kehrt dann die Integrationsordnung um, und führt die Integration in bezug auf \(x\) aus, so findet man leicht
\[BB=\int_{0}^{\infty}\frac{z^{b-1}lz}{z-1}dz=\frac{d}{db}\int_{0}^{\infty}\frac{z^{b-1}dz}{z-1}.\tag{27}\]
Durch unbestimmte Integration in bezug auf \(b\) erhält man daher
\[\int BBdb=\int_{0}^{\infty}\frac{z^{b-1}dz}{z-1},\]
worin das Integral rechts sich bloß durch die Form des Nenners von dem Integral \(B\) unterscheidet; und es ist leicht vorauszusehen, daß man das Integral \(B\) wiedererhält, wenn man das eben gewonnene derselben Behandlung unterwirft. In der Tat findet man
\[B\int BBdb=\int_{0}^{\infty}\frac{dz}{z-1}\int_{0}^{\infty}\frac{(zy)^{b-1}}{y+1}dy,\]
und wenn man \(y=\frac{x}{z}\), \(dy=\frac{dx}{z}\) setzt, dann zufolge \Go{de-E52-s6}{Art. 6} und 7 das in bezug auf \(z\) genommene Integral in zwei Integrale zerlegt, deren Grenzen \(0\), \(1-\delta\) und \(1+\varepsilon\), \(\infty\) sind, die Integrationsordnung umkehrt, und die Integration in bezug auf \(z\) ausführt, so erhält man
\[B\int BBdb=\int_{0}^{\infty}\frac{x^{b-1}lx}{x+1}dx+\lim\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}l\left(\frac{\delta}{\varepsilon}\right).\]
Hierin ist nun zwar \(\lim l\left(\frac{\delta}{\varepsilon}\right)\) unbestimmt, jedenfalls aber unabhängig von \(x\) und \(b\), und mag mit \(k\) bezeichnet werden. Dann gibt die letzte Gleichung
\[B\int BBdb=\frac{dB}{db}+kB\]
oder, wenn man bedenkt, daß in dem Integral links doch schon eine willkürliche Konstante enthalten ist,
\[B\int BBdb=\frac{dB}{db},\tag{28}\] \NFolio{E52}{20}woraus man durch Division mit \(B\) und Differentiation in bezug auf \(b\) die Differentialgleichung zweiter Ordnung
\[BB=\frac{1}{B}\frac{ddB}{db^{2}}-\frac{1}{BB}\left(\frac{dB}{db}\right)^{2}\]
erhält, welche die Eigentümlichkeit besitzt, daß die unabhängige Variabele \(b\) nicht vorkommt, und sich deshalb bekanntlich auf eine Differentialgleichung erster Ordnung zurückführen läßt, wenn man das erste Differentialverhältnis als neue Variabele einführt. Bezeichnen wir dieses mit \(B'\), so ist
\[\frac{dB}{db}=B',\quad \frac{ddB}{db^{2}}=\frac{dB'}{db}=\frac{B'dB'}{dB},\]
und führen wir diese Transformationen in die obige Differentialgleichung ein, so geht diese in
\[BB=\frac{B'dB'}{BdB}-\frac{B'B'}{BB}\]
oder in
\[d(BB)=\frac{BBd(B'B')-B'B'd(BB)}{(BB)^{2}}=d\frac{B'B'}{BB}\]
über, deren Integral
\[BB=cc+\frac{B'B'}{BB}=cc+\frac{1}{BB}\left(\frac{dB}{db}\right)^{2}\]
ist. Zu der Bestimmung der Konstanten ist nun die Kenntnis zweier Eigenschaften des Integrals erforderlich; diese nehmen wir aus \Go{de-E52-s3}{Art. 3}, wo gezeigt ist, das\Sic{e011} \(B\) für \(b=\frac{1}{2}\) ein Minimum \(=\pi\) erreicht; da gleichzeitig \(\frac{dB}{db}=0\) wird, so ergibt sich unmittelbar \(cc=\pi\pi\). Man erhält dann weiter
\[\pm db=\frac{dB}{B\sqrt{(BB-\pi\pi)}}=\frac{1}{\pi}\frac{-d\frac{\pi}{B}}{\sqrt{\left(1-\frac{\pi\pi}{BB}\right)}},\]
folglich durch Integration
\[\pm(b+c)=\frac{1}{\pi}\operatorname{arc\,cos}\frac{\pi}{B},\quad B=\frac{\pi}{\cos(b+c)\pi}.\]
Da \(B\) für \(b=\frac{1}{2}\) den Wert \(\pi\) erhält, so muß
\[\cos(\frac{1}{2}+c)\pi=-\sin c\pi=1,\quad \cos c\pi=0\] \NFolio{E52}{21}sein; folglich ist
\[\cos(b+c)\pi=\cos b\pi \cos c\pi-\sin b\pi \sin c\pi=\sin b\pi,\]
wodurch man wieder \(B=\frac{\pi}{\sin b\pi}\) findet.

\Head{\SecMark{E52-s10}{10}10.}
Weil der im vorigen Artikel gegebene Beweis den Anforderungen der größten Strenge doch noch nicht Genüge leistet, namentlich insofern das Integral \(\int_{0}^{\infty}\frac{x^{b-1}dx}{x-1}\) darin eine Rolle spielt, so ist es wohl nicht unangemessen, hier eine solche Modifikation noch folgen zu lassen, in welcher die unbestimmte Integration in bezug auf \(b\) ganz vermieden wird. Da die Gleichung (28) sich auch so schreiben läßt
\[\int BBdb=\frac{dlB}{db},\]
so läßt sich vermuten, daß eine Entwicklung des rechts stehenden Ausdrucks ebenfalls zum Ziele führt. Da \(B=\Gamma(b)\Gamma(1-b)\) ist, so reicht es hin, ein Integral für \(\frac{dl\Gamma(\mu)}{d\mu}\) zu finden, was sich bekanntlich auf folgendem Wege erreichen läßt. Aus der Definition von \(\Gamma(\mu)\) folgt
\[\frac{d\Gamma(\mu)}{d\mu}=\int_{0}^{\infty}x^{\mu-1}e^{-x}dxlx.\]
Setzt man hierin für \(lx\) das Integral
\[lx=\int_{0}^{\infty}\frac{e^{-z}-e^{-zx}}{z}dx,\text{\Sic{e012}}\]
welches sich aus dem Integral \(\int_{0}^{1}y^{x-1}dy=\frac{1}{x}\) durch Integration in bezug auf \(x\) zwischen den Grenzen \(1\) und \(x\), und durch Substitution von \(e^{-z}\) für \(y\) ergibt, so findet man durch Umkehrung der Integrationsordnung und mit Hilfe von Gleichung (3) sehr leicht
\[\frac{dl\Gamma(\mu)}{d\mu}=\int_{0}^{\infty}\frac{dz}{z}\left(e^{-z}-\frac{1}{(z+1)^{\mu}}\right).\] \NFolio{E52}{22}Setzt man hierin \(b\) und \((1-b)\) für \(\mu\), so ergibt sich
\[\frac{dlB}{db}=\int_{0}^{\infty}\frac{dz}{z}\left(\frac{1}{(z+1)^{1-b}}-\frac{1}{(z+1)^{b}}\right),\]
und wenn man hierin \(z=x-1\) oder \(z=\frac{1}{x}-1\) setzt:
\[\frac{dlB}{db}=\int_{1}^{\infty}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x}=\int_{0}^{1}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x},\]
also auch
\[2\frac{dlB}{db}=\int_{0}^{\infty}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x}.\]
Vergleicht man dies mit Gleichung (27), so ergibt sich augenblicklich
\[2\frac{dlB}{db}=\int_{1-b}^{b}BBdB=2\int_{\frac{1}{2}}^{b}BBdb,\text{\Sic{e013}}\tag{29}\]
indem ja zufolge \Go{de-E52-s3}{Art. 3} \(B\) für \(b=\frac{1}{2}+b'\) und \(b=\frac{1}{2}-b'\) dieselben Werte erhält; durch Differentiation dieser Gleichung in bezug auf \(b\) erhält man wieder die im vorigen Artikel behandelte Differentialgleichung.

\Head{\SecMark{E52-s11}{11}11.}
Nachdem durch die angegebenen Beweise die Richtigkeit der Gleichung
\[B(r,1-r)=\int_{0}^{\infty}\frac{x^{r-1}dx}{x+1}=\frac{\pi}{\sin r\pi},\]
worin \(r\) einen positiven echten Bruch bezeichnet, außer Zweifel gesetzt ist, ergibt sich unmittelbar aus \Go{de-E52-s2}{Art. 2}, daß die \Name{Euler}schen Integrale der ersten Art, deren beide Argumente eine ganze positive Zahl zur Summe haben, sich wirklich darstellen lassen; man findet
\[\left\{\begin{gathered}B(m+r,n-r)\\ =\frac{(m+r-1)\cdots(1+r)r\cdot(n-1-r)\cdots(2-r)(1-r)}{(m+n-1)(m+n-2)\cdots 2\cdot 1}\frac{\pi}{\sin r\pi}.\end{gathered}\right.\tag{30}\] \NFolio{E52}{23}Man kann hiervon auch noch einen wichtigen Rückschluß auf die \Name{Euler}schen Integrale der ersten\Sic{e014} Art machen; setzt man nämlich \(m=0\), \(n=1\), \(r=\frac{1}{2}\), so findet man
\[\Gamma\left(\frac{1}{2}\right)=\int_{0}^{\infty}e^{-x}\frac{dx}{\sqrt{x}}=2\int_{0}^{\infty}e^{-xx}dx=\sqrt{\pi}\tag{31}\]
und folglich nach Gleichung (4):
\[\Gamma\left(n+\frac{1}{2}\right)=(2n-1)(2n-3)\ldots 5.3.1\frac{\sqrt{\pi}}{2^{n}}.\tag{32}\]

\Head{\SecMark{E52-s12}{12}12.}
Nachdem in Artt. 2 und 11 die Fälle zusammengestellt sind, in welchen die \Name{Euler}schen Integrale beider Arten ohne Hilfe neuer Funktionen dargestellt werden können, will ich zum Schluß noch einmal zu dem Integral \(B\) zurückkehren, um noch einige Beziehungen desselben zu anderen Integralen zu entwickeln. Unter den verschiedenen Formen, in welchen es auftritt, sind die beiden folgenden
\[\int_{-\infty}^{+\infty}\frac{e^{(2b-1)z}+e^{-(2b-1)z}}{e^{z}+e^{-z}}dz\text{ und }2\int_{0}^{\frac{\pi}{2}}(\operatorname{tg}\varphi)^{2b-1}d\varphi=2\int_{0}^{\frac{\pi}{2}}(\operatorname{tg}\varphi)^{1-2b}d\varphi\]
ganz interessant; wichtiger sind aber die Verallgemeinerungen desselben durch Einführung neuer Konstanten. Dahin gehört das Integral
\[\int_{0}^{\infty}\frac{x^{b-1}dx}{x+c}=\frac{\pi c^{b-1}}{\sin b\pi},\tag{33}\]
worin \(c\) positiv sein muß; doch läßt sich nachträglich beweisen, daß \(c\) auch imaginär sein darf; multipliziert man nämlich Zähler und Nenner der Funktion \(\frac{x^{b-1}}{x+i}\)\Sic{e015} mit \((x\mp i)\), so zerfällt das entsprechende Integral in zwei andere, welche sich durch die Substitution \(xx=y\) auf das Integral \(B\) reduzieren lassen, und so findet man die Gültigkeit der Gleichung (33) für imaginäre \(c\). Durch Differentiation und Integration in bezug auf \(c\) kann man dann wieder eine Reihe von anderen Integralen ableiten.

\NFolio{E52}{24}Sind \(c_1\), \(c_2\), \ldots, \(c_n\) voneinander verschiedene positive oder imaginäre Konstanten, ferner \(0<b<n\) und
\[f(x)=(x+c_1)(x+c_2)\ldots(x+c_n),\quad f'(x)=\frac{df(x)}{dx},\]
so findet man auch
\[\int_{0}^{\infty}\frac{x^{b-1}dx}{f(x)}=\frac{\pi}{\sin b\pi}\sum_{k=1}^{k=n}\frac{c_k^{b-1}}{f'(-c_k)},\tag{34}\]
indem man \(\frac{x^{\beta}}{f(x)}\) in Partialbrüche zerlegt, worin \(\beta\) die größte in \(b\) enthaltene ganze Zahl bedeutet.

Ein Vorzug des in \Go{de-E52-s10}{Art. 10} gegebenen Beweises besteht auch noch darin, daß er unmittelbar eine verwandte Klasse von Integralen bestimmen lehrt. Aus den Gleichungen (27) und (29) folgt nämlich unmittelbar
\[\int_{0}^{\infty}\frac{x^{b}-x^{\frac{1}{2}}}{1-x}\frac{dx}{x}=\pi \cot b\pi,\]
folglich auch
\[\int_{0}^{\infty}\frac{x^{a}-x^{b}}{1-x}\frac{dx}{x}=\pi(\cot a\pi-\cot b\pi),\tag{35}\]
und hieraus ergiebt sich auch das in \Go{de-E52-s3}{Art. 3} mit \(\varphi(b)\) bezeichnete Integral
\[\begin{gathered}\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx=\frac{1}{\nu}\int_{0}^{\infty}\frac{x^{\frac{b}{\nu}}-x^{\frac{\mu+b}{\nu}}}{1-x}\frac{dx}{x}\\ =\frac{\pi}{\nu}\frac{\sin\frac{\mu\pi}{\nu}}{\sin\frac{b\pi}{\nu}\sin\frac{(\mu+b)\pi}{\nu}}=\frac{2\pi}{\nu}\frac{\sin\frac{\mu\pi}{\nu}}{\cos\frac{\mu\pi}{\nu}-\cos\frac{(\mu+2b)\pi}{\nu}}\end{gathered}\]
und das Minimum desselben
\[\int_{0}^{\infty}\frac{x^{\frac{\mu}{2}}-x^{-\frac{\mu}{2}}}{x^{\frac{\nu}{2}}-x^{-\frac{\nu}{2}}}\frac{dx}{x}=\frac{2\pi}{\nu}\operatorname{tg}\frac{\mu\pi}{2\nu}.\]

\NFolio{E52}{25}Die meisten der hierher gehörigen Integrale finden sich in der im Auftrage des preußischen Ministeriums von \Name{Minding} herausgegebenen „Sammlung von Integraltafeln“ (Berlin 1849), im Anfang der vierten Abteilung. Vielleicht ist hier der Ort, um einige Fehler, welche sich daselbst finden, anzuzeigen und zu verbessern. Durch Zerlegung von \(\frac{1}{(x-1)(x+c)}\) in Partialbrüche und Anwendung der Formeln dieses Artikels findet man leicht
\[\int_{0}^{\infty}\frac{x^{a}-1}{(x-1)(x+c)}dx=\frac{\pi}{c+1}\left(\frac{c^{a}-\cos a\pi}{\sin a\pi}-\frac{lc}{\pi}\right),\]
und diese Gleichung gilt für positive und negative echt gebrochene \(a\), wovon man sich leicht überzeugt, wenn man \(\frac{1}{x}\) und \(\frac{1}{c}\) statt \(x\) und \(c\) schreibt. Differentiiert man in bezug auf \(a\) und setzt dann \(a=0\), so erhält man eine Reihe von Integralen, welche in jenen Tafeln unrichtig angegeben sind. Um die lästigen Differentiationen möglichst zu erleichtern, kann man folgenden Kunstgriff anwenden. Setzt man
\[\frac{lc}{\pi}+\frac{c+1}{\pi}\int_{0}^{\infty}\frac{x^{a}-1}{(x-1)(x+c)}dx=\frac{c^{a}-\cos a\pi}{\sin a\pi}=J,\quad \frac{d^{n}J}{da^{n}}=\overset{n}{J},\]
so erhält man für \(a=0\)
\[\int_{0}^{\infty}\frac{(lx)^{n}dx}{(x-1)(x+c)}=\frac{\pi}{c+1}\overset{n}{J}_{0}.\]
Man findet aber leicht
\[\begin{gathered}J\pi^{n}\sin\left(a+\frac{n}{2}\right)\pi+n\overset{1}{J}\pi^{n-1}\sin\left(a+\frac{n-1}{2}\right)\pi+\cdots\\ \cdots+n\overset{n-1}{J}\pi \sin(a+\frac{1}{2})\pi+\overset{n}{J}\sin a\pi\\ =\frac{d^{n}(J \sin a\pi)}{dx^{n}}=c^{a}(lc)^{n}-\pi^{n}\cos\left(a+\frac{n}{2}\right)\pi,\end{gathered}\text{\Sic{e016}}\] \NFolio{E52}{26}und für \(a=0\) erhält man Rekursionsformeln für die \(J_0\) mit geraden und die mit ungeraden Indizes. So findet man
\[\begin{gathered}\int_{0}^{\infty}\frac{lxdx}{(x-1)(x+c)}=\frac{(lc)^{2}+\pi\pi}{2(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{2}dx}{(x-1)(x+c)}=\frac{lc((lc)^{2}+\pi\pi)}{3(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{3}dx}{(x-1)(x+c)}=\frac{((lc)^{2}+\pi\pi)^{2}}{4(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{4}dx}{(x-1)(x+c)}=\frac{lc((lc)^{2}+\pi\pi)(3(lc)^{2}+7\pi\pi)}{5(c+1)\cdot 3},\\ \int_{0}^{\infty}\frac{(lx)^{5}dx}{(x-1)(x+c)}=\frac{((lc)^{2}+\pi\pi)^{2}((lc)^{2}+3\pi\pi)}{6(c+1)},\end{gathered}\]
während in jenen Tafeln statt der Divisoren \(2\), \(3\), \(4\), \(5\), \(6\) die Divisoren \(1\cdot 2\), \(1\cdot 2\cdot 3\), \(1\cdot 2\cdot 3\cdot 4\), \(1\cdot 2\cdot 3\cdot 4\cdot 5\), \(1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\) angegeben sind.

\selectlanguage{german}\frenchspacing
\UnitStart{E53}{1}{1853. Ein Eulersches Integral}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~45 (1853), pp.~370--374}
\NFolio{E53}{370}\ChapTitle{Über ein \Name{Euler}sches Integral.}
\Center{(Von Herrn Dr. phil. \Name{Dedekind} zu Braunschweig.)}
Die von \Name{Gauss} und \Name{Legendre} in die Analysis eingeführten Functionen \(\Pi\) und \(\Gamma\) stehen bekanntlich in dem Zusammenhange, dass \(\Gamma(a)\) mit \(\Pi(a-1)\) identisch ist, so lange \(a\) einen positiven Werth hat; für negative \(a\) ist \(\Gamma(a)\) stets unendlich gross, während \(\Pi(a-1)\) eine bestimmte Function bleibt und nur dann unendlich und unstetig wird, wenn \(a\) einen der Werthe \(0\), \(-1\), \(-2\) u. s. w. erhält. Die Function \(\Pi\) wird als unendliches Product, \(\Gamma\) als bestimmtes Integral definirt. Unstreitig ist die erstere Definition umfassender, und gewährt eine tiefere Einsicht in das wahre Wesen dieser Functionen; indessen ist es für die Integralrechnung wichtig, ohne Hülfe jener Entwickelungen in unendliche Producte und Reihen, selbstständig eine Theorie dieser Functionen aufzustellen. Dies ist auch in der That nach und nach vollständig gelungen, seitdem namentlich \Name{Dirichlet} (im 15. Bande dieses Journals) das berühmte Multiplicationstheorem von \Name{Gauss} so elegant bewiesen hat. In dieser Abhandlung wird auch der Lehrsatz
\[\Pi(a-1).\Pi(-a)=\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}=\frac{\pi}{\sin a\pi}\]
angewendet, für welchen sehr verschiedene Beweise von verschiedenen Mathematikern gegeben sind, die aber fast alle ihren Weg über Entwickelungen in unendliche Reihen nehmen. In meiner, Ostern 1852 gedruckten Inaugural-Dissertation (Über die Elemente der Theorie der \Name{Euler}schen Integrale) sind die hauptsächlichsten zusammengestellt; auch habe ich schon dort einen neuen Weg hinzugefügt, welcher sich ganz im Gebiete der bestimmten Integrale hält, dem ich aber eine vollkommene Strenge nur dadurch zu verleihen vermochte, dass ich die Entstehung dieses Integrals aus der Multiplication von \(\Pi(a-1)\) und \(\Pi(-a)\), und den Ausdruck für \(\frac{d\log\Pi(a)}{da}\) als bekannt voraussetzte. Im Folgenden soll nun ein, zwar auf ganz derselben Idee beruhender, aber von andern Theorieen ganz unabhängiger Beweis gegeben werden, der nur die allgemeinsten Sätze über die bestimmten Integrale zu Hülfe nimmt.

\NFolio{E53}{371}Zuerst muss an einen Hülfssatz erinnert werden, der nachher einige Male gebraucht wird. Es ist bekanntlich
\[\int\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log\left(\frac{\alpha w+\beta)}{\alpha' w+\beta'}\right)}{\alpha\beta'-\alpha'\beta},\text{\Sic{e017}}\]
wo die Logarithmen hyperbolische sind. Sind nun \(\frac{\beta}{\alpha}\) und \(\frac{\beta'}{\alpha'}\) positive Grössen, so folgt hieraus
\[\int_{0}^{\infty}\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log\frac{\alpha\beta'}{\alpha'\beta}}{\alpha\beta'-\alpha'\beta},\]
oder, wenn der Logarithme immer nur von dem absoluten Werthe genommen wird:
\[\int_{0}^{\infty}\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log(\alpha\beta')-\log(\alpha'\beta)}{\alpha\beta'-\alpha'\beta};\tag{1.}\]
und diese Gleichung gilt selbst für den Fall, in welchem \(\frac{\alpha}{\beta}=\frac{\alpha'}{\beta'}\) ist, wenn man den unter die Form \(\frac{0}{0}\) tretenden Werth nach den Regeln der Differentialrechnung behandelt.

Gehen wir nun zu dem eigentlichen Gegenstande über, so ist erstens leicht zu sehen, dass das gegebene Integral
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}=A=\varphi(a)\tag{2.}\]
nur dann einen endlichen, und zwar positiven Werth hat, wenn \(a\) ein positiver echter Bruch ist. Zerlegt man nämlich das Integral in zwei andere mit den Grenzen \(0\), \(1\) und \(1\), \(\infty\), und schreibt im Letztern \(\frac{1}{x}\) statt \(x\), so findet man
\[A=\int_{0}^{1}\frac{x^{a-1}+x^{-a}}{x+1}dx.\tag{3.}\]
Da nun im ganzen Intervalle der Integration \(\frac{1}{x+1}\) zwischen den Grenzen \(1\) und \(\frac{1}{2}\) liegt, so liegt auch \(A\) zwischen den Grenzen
\[\int_{0}^{1}(x^{a-1}+x^{-\alpha})dx\text{ und }\frac{1}{2}\int_{0}^{1}(x^{a-1}+x^{-a})dx.\text{\Sic{e056}}\]
Dieses Integral hat aber nur dann einen endlichen und positiven Werth, \(=\frac{1}{a(1-a)}\), wenn \(a\) ein positiver echter Bruch ist. Dieselbe Bedingung ist daher auch für die Endlichkeit des Integrals \(A\) nöthig.

\NFolio{E53}{372}Ferner ergiebt sich unmittelbar aus der Gleichung (3.) der Satz
\[\varphi(a)=\varphi(1-a).\tag{4.}\]
Differentiirt man diese Gleichung in Bezug auf \(a\), und setzt dann \(a=\frac{1}{2}\), so findet man
\[\varphi'(\frac{1}{2})=0.\tag{5.}\]
Da ferner, wie leicht zu sehen, \(\varphi''(\frac{1}{2})\) positiv ist, so erreicht \(\varphi(a)\) für \(a=\frac{1}{2}\) einen Minimumwerth
\[\varphi(\frac{1}{2})=\int_{0}^{\infty}\frac{x^{-\frac{1}{2}}dx}{x+1}=2\int_{0}^{\infty}\frac{d(\sqrt{x})}{1+(\sqrt{x})^{2}}=\pi.\tag{6.}\]

Bezeichnet \(w\) eine positive Grösse, so erhält man, wenn man in der Gleichung (2.) \(\frac{x}{w}\) statt \(x\) schreibt:
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+w}=Aw^{a-1},\tag{7.}\]
und wenn man \(\frac{1}{w}\) statt \(w\) setzt,
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{xw+1}=Aw^{-a}.\tag{8.}\]

Multiplicirt man die Gleichung (7.) mit \(\frac{dw}{w+1}\), integrirt in Bezug auf \(w\) zwischen den Grenzen \(0\) und \(\infty\), und bedenkt, dass\Sic{e018} zufolge,\Sic{e019} des Hülfssatzes (1.),
\[\int_{0}^{\infty}\frac{dw}{(w+1)(w+x)}=\frac{\log x}{x-1}\]
ist, so erhält man
\[AA=\int_{0}^{\infty}\frac{x^{a-1}dx}{x-1}\log x.\]
Integrirt man jetzt in Bezug auf \(a\) zwischen den Grenzen \((1-a)\) und \(a\), so erhält man
\[\int_{1-a}^{a}AAda=\int_{0}^{\infty}\frac{x^{a-1}-x^{-a}}{x-1}dx=\int_{0}^{\infty}\frac{w^{a-1}-w^{-a}}{w-1}dw.\]
Subtrahirt man die Gleichung (8.) von (7.), so findet man leicht:
\[A\frac{w^{a-1}-w^{-a}}{w-1}=\int_{0}^{\infty}\frac{x^{a-1}(x-1)}{(xw+1)(w+x)}dx,\]
und wenn man zwischen den Grenzen \(w=0\) und \(w=\infty\) integrirt und \NFolio{E53}{373}erwägt, dass
\[\int_{0}^{\infty}\frac{dw}{(xw+1)(w+x)}=\frac{2\log x}{xx-1}\]
ist, so folgt unmittelbar:
\[A\int_{1-a}^{a}AAda=A\int_{0}^{\infty}\frac{w^{a-1}-w^{-a}}{w-1}dw=2\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}\log x.\]

Zufolge der Eigenschaft von \(A\), dass \(A=\varphi(a)=\varphi(1-a)\) ist, ergiebt sich aber
\[\int_{a-1}^{a}AAda=2\int_{\frac{1}{2}}^{a}AAda.\text{\Sic{e020}}\]
Ferner ist
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}\log x=\frac{dA}{da},\]
und so erhält man endlich die Gleichung
\[A\int_{\frac{1}{2}}^{a}AAda=\frac{dA}{da},\]
aus welcher sich durch Division mit \(A\) und Differentiation in Bezug auf \(a\) die folgende ableiten lässt:
\[AA=\frac{1}{A}\frac{ddA}{da^{2}}-\frac{1}{AA}\left(\frac{dA}{da}\right)^{2}.\]

Da in derselben die unabhängige Variable \(a\) nicht vorkommt, so führe man \(\frac{dA}{da}=A'\) als neue Variabel ein. Dies giebt
\[AA=\frac{A'dA'}{AdA}-\frac{A'A'}{AA};\quad AdA=\frac{AA.A'dA'-A'A'.AdA}{A^{4}}\]
oder
\[d(AA)=\frac{AA.d(A'A')-A'A'.d(AA)}{(AA)^{2}}\]
und das Integral dieser Gleichung ist offenbar
\[AA=\text{Const.}+\frac{A'A'}{AA}=\text{Const.}+\frac{1}{AA}\left(\frac{dA}{da}\right)^{2}.\]

Um die Constante zu bestimmen, setze man \(a=\frac{1}{2}\), wofür nach Gleichung (5. und 6.) \(\frac{dA}{da}=0\) und \(A=\pi\) ist; daraus folgt \(\pi\pi\) als Werth der Constante, und
\[da=\pm\frac{dA}{A\sqrt{(AA-\pi\pi)}}=\mp\frac{1}{\pi}\frac{d\left(\frac{\pi}{A}\right)}{\sqrt{\left(1-\frac{\pi\pi}{AA}\right)}}.\]

\NFolio{E53}{374}Bezeichnet man mit \(c\) eine Constante, so ergiebt sich
\[a+c=\pm\frac{1}{\pi}\operatorname{arc}\cos\frac{\pi}{A},\quad A=\frac{\pi}{\cos(a+c)\pi}.\]
Um die Constante \(c\) zu finden, setze man wieder \(a=\frac{1}{2}\), woraus
\[1=\cos(\frac{1}{2}\pi+c\pi)=-\sin c\pi;\quad \cos c\pi=0\]
und
\[\cos(a+c)\pi=\sin a\pi\]
folgt. Man erhält daher
\[A=\frac{\pi}{\sin a\pi};\]
was zu beweisen war. Ausserdem ergeben sich aus diesem Beweise sehr leicht noch mehre verwandte Integrale; was ich hier nicht weiter ausführe.

Braunschweig im September 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{E55a}{1}{1855a. Aufgabe der Wahrscheinlichkeitsrechnung}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~268--271}
\NFolio{E55a}{268}\ChapTitle{Bemerkungen zu einer Aufgabe der Wahrscheinlichkeitsrechnung.}
\Center{(Von Herrn Dr. phil. \Name{Dedekind} zu Göttingen.)}
In einem der früheren Hefte des „Philosophical Magazine” für 1854 hat \Name{G. Boole} eine von \Name{C.\Sic{e021} Cayley} gegebene Auflösung einer Wahrscheinlichkeits-Aufgabe angegriffen. Wiewohl nicht zu zweifeln, dass der in diesem Angriff enthaltene Irrthum auch von Andern schon erkannt sei, so kommen doch die folgenden Bemerkungen Denen, welche sich für diese schöne Theorie interessiren, vielleicht nicht unerwünscht.

Die Aufgabe lautet: Gegeben ist die Wahrscheinlichkeit \(\alpha\), dass eine Ursache \(A\) (welche ein gewisses Ereigniss hervorbringen kann) zur Wirkung kommt, und die Wahrscheinlichkeit \(p\), dass, wenn \(A\) wirkt, das Ereigniss eintritt; eben so die Wahrscheinlichkeit \(\beta\), dass eine Ursache \(B\) zur Wirkung gelangt, und die Wahrscheinlichkeit \(q\), dass, wenn \(B\) wirkt, das Ereigniss eintritt: gesucht wird die Wahrscheinlichkeit \(u\) des Ereignisses, unter der Annahme, dass dasselbe von keiner andern Ursache als von \(A\) und \(B\) hervorgebracht werden kann.

\Name{Cayley} löset die Aufgabe auf folgende Weise: Es sei \(\lambda\) die Wahrscheinlichkeit, dass, wenn \(A\) wirkt, das Ereigniss auch durch \(A\) hervorgebracht wird; \(\mu\) die Wahrscheinlichkeit, dass, wenn \(B\) wirkt, das Ereigniss auch durch \(B\) hervorgebracht wird; dann ist
\[p=\lambda+(1-\lambda)\mu\beta;\quad q=\mu+(1-\mu)\lambda\alpha.\]
Hieraus werden \(\lambda\), \(\mu\) bestimmt; und die gesuchte Wahrscheinlichkeit ist
\[u=\lambda\alpha+\mu\beta-\lambda\mu\alpha\beta.\]

Nachdem nun \Name{Boole} diese Auflösung bei mehren Specialisirungen als richtig bewährt fand, sucht er nachzuweisen, dass sie in dem Falle \(p=1\), \(q=0\) zu einem falschen Resultat führe. Er sagt: \Sic{e022}Es ist einleuchtend, dass die Wahrscheinlichkeit des Ereignisses in diesem Fall \(=\alpha\) sein muss. Denn wenn die Ursache \(A\) das Ereigniss \emph{stets} hervorbringt, die Ursache \(B\) \emph{niemals,} und das Eintreten des Ereignisses keiner andern Ursache zugeschrieben \NFolio{E55a}{269}werden kann, so muss die Wahrscheinlichkeit des „\Sic{e023}Ereignisses gleich der des Eintretens der Ursache \(A\) sein.” Da sich gegen diesen Satz natürlich Nichts einwenden lässt, und nun die Auflösung, wie sie \Name{Cayley} darstellt, in diesem Falle entweder \(u=1\), oder \(u=\alpha(1-\beta)\) giebt, so schliesst \Name{Boole}, dass die ganze Auflösung fehlerhaft sein müsse, und giebt die Endformel seiner eigenen Auflösung, mit Hinzufügung besonderer Beschränkungen, aus denen sich allerdings für diesen Fall das gewünschte Resultat \(u=\alpha\) ableiten lässt.

Man sieht indessen durchaus nicht, wo \Name{Cayley} einen Fehler gemacht hätte; und in der That ist seine Auflösung auch (bis auf gewisse Beschränkungen, durch welche sie erst \emph{eindeutig} gemacht werden muss) streng richtig, selbst in dem eben angeführten Fall; denn man findet leicht, dass \(\alpha(1-\beta)\) mit \(\alpha\) übereinstimmt, indem \(\alpha\) Nichts Anderes als Null sein kann. Wäre nämlich die Möglichkeit des Eintretens der Ursache \(A\) offen gelassen, d. h. wäre \(\alpha\) nicht Null, so könnte auch unmöglich die Wahrscheinlichkeit \(q\) des Ereignisses (unter der Annahme des Eintretens der Ursache \(B\)) gänzlich verschwinden, mag \(p\) noch so klein, nur nicht Null sein (in diesem Falle war aber \(p=1\) angenommen). Die gestellte Aufgabe ist daher \emph{widersinnig,} wenn \(q=0\), \(\alpha\) und \(p\) dagegen beide von Null verschieden angenommen werden. Dies ergiebt sich auch durch einen Blick auf die Gleichungen von \Name{Cayley}. Wenn man nämlich beachtet, dass \(\mu\), \((1-\mu)\), \(\lambda\), \(\alpha\), \emph{der Natur ihrer Bedeutung nach,} nicht \emph{negativ} sein können, so folgt aus der \emph{einen} Gleichung \(q=0\), sowohl \(\mu=0\), als auch \(\lambda\alpha=0\), und die andere Gleichung geht in \(p=\lambda\) über. Ist nun \(p\) von Null verschieden (es ist nicht nöthig dass \(p\) gerade \(=1\) sei), so muss auch \(\alpha=0\) sein; und die gesuchte Wahrscheinlichkeit \(u\) muss stets \(=0\) sein, mag \(q\) oder \(p\), oder mögen beide \(=0\) sein; wie man es nicht anders erwarten darf.

Wenn nun aber dieser Vorwurf auch die obige Auflösung nicht trifft, so ist sie doch wenigstens noch \emph{unvollständig} zu nennen, da die Bedingungen nicht angegeben sind, unter welchen die Aufgabe wirklich einen reellen Sinn hat, und da ferner zu entscheiden übrig bleibt, welchen der beiden Werthe von \(u\), die den obigen Gleichungen genügen, man zu wählen habe. Dies soll hier geschehen.

Man verfährt mit der meisten Symmetrie, wenn man \(\mu\) aus den Gleichungen für \(q\) und \(u\), und eben so \(\lambda\) aus den Gleichungen für \(p\) und \(u\) eliminirt. Dies giebt
\[u-\beta q=(1-\beta)\lambda\alpha;\quad u-\alpha p=(1-\alpha)\mu\beta,\tag{1.}\] \NFolio{E55a}{270}und wenn man diese Werthe von \(\lambda\alpha\), \(\mu\beta\) in die Gleichung für \(u\) substituirt, so erhält man eine quadratische Gleichung, durch deren Auflösung sich
\[u=\frac{1}{2}(1-\alpha\beta+\alpha p+\beta q-\varrho)\tag{2.}\]
ergiebt, worin \(\varrho\) die \emph{noch zweideutige} Quadratwurzel aus
\[\varrho\varrho=\left\{\begin{aligned}&(1-\alpha\beta+\alpha p+\beta q)^{2}-4(1-\beta)\alpha p,\\ &-4(1-\alpha)\beta q-4\alpha p.\beta q\end{aligned}\right.\text{\Sic{e024}}\]
ist. Damit aber die Aufgabe lösbar sei, ist \emph{nöthig:} zuerst, dass \(\varrho\) \emph{reell,} und weiter, dass \(u\) (als eine Wahrscheinlichkeit) ein \emph{positiver echter Bruch} sei. Aber auch Dies ist noch nicht \emph{genügend;} und darin liegt eigentlich das Haupt-Interesse der ganzen Aufgabe. Sie würde immer noch ohne Sinn bleiben, wenn die Hülfs-Wahrscheinlichkeiten \(\lambda\), \(\mu\) nicht ebenfalls zwischen den Grenzen \(0\) und \(1\) enthalten wären, und es ist klar, dass mit diesen \emph{letzten} Bedingungen auch zugleich die \emph{ersten} erfüllt werden müssen. Es kommt daher nur darauf an, die Bedingungen aufzustellen, welche ausdrücken, dass \(\lambda\), \(\mu\) nicht ausserhalb der genannten Grenzen liegen. Dies ist leicht, da man die Werthe von \(\lambda\), \(\mu\) aus den Gleichungen (1.) erhält, wenn man in ihnen für \(u\) den in (2.) gefundenen Ausdruck substituirt. Bei dieser Untersuchung kommt man auf die folgenden Gleichungen:
\[\begin{aligned}\varrho\varrho&=(1-2\alpha+\alpha\beta+\alpha p-\beta q)^{2}+4\alpha(1-\alpha)(1-\beta)(1-p)\\ &=(1-2\beta+\alpha\beta-\alpha p+\beta q)^{2}+4\beta(1-\beta)(1-\alpha)(1-q)\\ &=(1-\alpha\beta+\alpha p-\beta q)^{2}-4\alpha(1-\beta)(p-\beta q)\\ &=(1-\alpha\beta-\alpha p+\beta q)^{2}-4\beta(1-\alpha)(q-\alpha p).\end{aligned}\]

Aus den beiden ersten Formen für \(\varrho\varrho\) geht hervor, dass es keiner besondern Bedingung für die Realität von \(\varrho\) bedarf. Setzt man aber die Formen in Verbindung mit den Forderungen für \(\lambda\), \(\mu\), so ergiebt sich, dass in dem Ausdrucke (2.) für \(u\) stets die \emph{positive} Quadratwurzel für \(\varrho\) genommen werden muss. Vergleicht man endlich die beiden letzten Formen für \(\varrho\varrho\) mit den Forderungen für \(\lambda\) und \(\mu\), so erhält man, als die einzigen nothwendig \emph{erforderlichen,} aber auch vollständig \emph{genügenden} Bedingungen, dass die beiden Differenzen
\[p-\beta q\text{ und }q-\alpha p\tag{3.}\]
\emph{nicht negativ} sein dürfen.

Wenn man also, um ein Beispiel zu der Aufgabe zu geben, für \(\alpha\), \(\beta\), \(p\), \(q\) vier beliebige Zahlen innerhalb der Grenzen \(0\) und \(1\) angenommen hat, \NFolio{E55a}{271}so muss man erst untersuchen, ob sie den beiden Bedingungen in (3.) Genüge leisten. Beiläufig bemerkt, kann man bei einer solchen willkürlichen Wahl eben so oft ein widersinniges Beispiel wie ein passendes treffen; denn der Werth des vierfachen Integrals \(\int\int\int\int d\alpha d\beta dpdq\) ist \(=1\), wenn man die Integrationen über \emph{alle} Werthe der Veränderlichen zwischen \(0\) und \(1\) ausdehnt; dagegen \(=\frac{1}{2}\), wenn man diejenigen Werthe ausschliesst, welche den Bedingungen (3.) nicht Genüge leisten. Man kann sich hiervon auch leicht durch \emph{geometrische} Betrachtungen überzeugen.

In dem von \Name{Boole} untersuchten Falle \(q=0\) reduciren sich die Bedingungen (3.) auf \(\alpha p=0\); dann wird \(\varrho=1-\alpha\beta\), und folglich \(u-0\)\Sic{e025}: ganz in Übereinstimmung mit den obigen Resultaten. Auch der Fall \(\alpha=0\) ist von Interesse. Dann ist \(\varrho=1-\beta q\), und folglich \(u=\beta q\) offenbar das richtige Resultat. Hierbei ist natürlich \(u\) von \(q\)\Sic{e026} unabhängig, und dennoch bleibt die Bedingung \(p-\beta q\geqq 0\) in voller Kraft, und obgleich zur Bestimmung von \(u\) auf den Werth von \(p\) gar kein Gewicht fällt, so wäre es doch widersinnig, die Wahrscheinlichkeit \(p\) des Ereignisses \emph{unter der Annahme,} dass die Ursache \(A\) zur Wirkung gelangt, kleiner als die Wahrscheinlichkeit \(\beta q\) anzunehmen, wenn auch diese Annahme durch die Bestimmung \(\alpha=0\) \emph{factisch verboten} ist. Und mit dieser Bemerkung, die, wie ich glaube, dazu geeignet ist, auf die Eigenthümlichkeit dieser Art von Aufgaben ein frappantes Licht zu werfen, will ich meine Betrachtungen abbrechen.

Göttingen, 22. Juli 1854.

\selectlanguage{german}\frenchspacing
\UnitStart{E55b}{1}{1855b. Dreiaxige Coordinatensysteme}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~272--275}
\NFolio{E55b}{272}\ChapTitle{Ein Satz aus der Theorie der dreiaxigen Coordinatensysteme.}
\Center{(Von Herrn Dr. phil. \Name{Dedekind} zu Göttingen.)}
Wenn die Winkel \(YOZ\), \(ZOX\), \(XOY\) eines dreiaxigen Coordinatensystems durch \(a\), \(b\), \(c\) bezeichnet werden, so wird der convexe Winkel \(w\) zwischen zwei beliebigen Richtungen \(OM\) und \(OM'\) durch folgende Gleichung bestimmt:
\[\left\{\begin{aligned}&\alpha\alpha'\sin a^{2}+\beta\beta'\sin b^{2}+\gamma\gamma'\sin c^{2}+(\beta\gamma'+\gamma\beta')(\cos b\cos c-\cos a)\\ &+(\gamma\alpha'+\alpha\gamma')(\cos c\cos a-\cos b)+(\alpha\beta'+\beta\alpha')(\cos a\cos b-\cos c)\end{aligned}\right\}=D\cos w,\tag{1.}\]
in welcher \(\alpha\), \(\beta\), \(\gamma\) die Cosinus der concaven Winkel \(MOX\), \(MOY\), \(MOZ\), eben so \(\alpha'\), \(\beta'\), \(\gamma'\) die Cosinus der concaven Winkel \(M'OX\), \(M'OY\), \(M'OZ\) sind, und \(D\) folgende Bedeutung hat:
\[D=1-\cos a^{2}-\cos b^{2}-\cos c^{2}+2\cos a\cos b\cos c.\tag{2.}\]
Dieser bekannte Satz schliesst den andern ein, dass drei solche Richtungs-Cosinus, wie \(\alpha\), \(\beta\), \(\gamma\), stets der Bedingung
\[\left\{\begin{aligned}&\alpha\alpha\sin a^{2}+\beta\beta\sin b^{2}+\gamma\gamma\sin c^{2}+2\beta\gamma(\cos b\cos c-\cos a)\\ &+2\gamma\alpha(\cos c\cos a-\cos b)+2\alpha\beta(\cos a\cos b-\cos c)\end{aligned}\right\}=D\tag{3.}\]
Genüge leisten müssen.

Ist das Coordinatensystem rechtwinklig, so gehen die Gleichungen (1.) und (3.) in die beiden folgenden über:
\[\begin{aligned}\alpha\alpha'+\beta\beta'+\gamma\gamma'&=\cos w,\\ \alpha\alpha+\beta\beta+\gamma\gamma&=1.\end{aligned}\]
Um daher auszudrücken, dass dann die drei Linien \(OM\), \(OM'\), \(OM''\) ein zweites rechtwinkliges Coordinatensystem bilden, sind folgende sechs Gleichungen \emph{nöthig:}
\[\left\{\begin{aligned}\alpha\alpha+\beta\beta+\gamma\gamma&=1;\quad&\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''&=0;\\ \alpha'\alpha'+\beta'\beta'+\gamma'\gamma'&=1;\quad&\alpha''\alpha+\beta''\beta+\gamma''\gamma&=0;\\ \alpha''\alpha''+\beta''\beta''+\gamma''\gamma''&=1;\quad&\alpha\alpha'+\beta\beta'+\gamma\gamma'&=0.\end{aligned}\right.\tag{4.}\] \NFolio{E55b}{273}Sie sind auch \emph{hinreichend} zu diesem Zweck, \emph{wenn angenommen wird, dass das erste System rechtwinklig sei.}

Der in der Überschrift angekündigte Satz besteht nun darin, dass diese letztere Beschränkung \emph{weggelassen} werden darf, indem die Gleichungen (4.) unzweifelhaft ausdrücken, \emph{dass beide Systeme durchaus rechtwinklig sein müssen.} Der Beweis dieses merkwürdigen Theorems bildet den Gegenstand des gegenwärtigen Aufsatzes.

Zunächst mögen hier ohne weitern Beweis die bekannten Folgerungen aus den Gleichungen (4.) Platz finden; nämlich:
\[\left\{\begin{aligned}\alpha\alpha+\alpha'\alpha'+\alpha''\alpha''&=1;\quad&\beta\gamma+\beta'\gamma'+\beta''\gamma''&=0;\\ \beta\beta+\beta'\beta'+\beta''\beta''&=1;\quad&\gamma\alpha+\gamma'\alpha'+\gamma''\alpha''&=0;\\ \gamma\gamma+\gamma'\gamma'+\gamma''\gamma''&=1;\quad&\alpha\beta+\alpha'\beta'+\alpha''\beta''&=0;\end{aligned}\right.\tag{5.}\]
und
\[\left\{\begin{aligned}\beta'\gamma''-\beta''\gamma'&=\varepsilon\alpha;\quad&\gamma'\alpha''-\gamma''\alpha'&=\varepsilon\beta;\quad&\alpha'\beta''-\alpha''\beta'&=\varepsilon\gamma;\\ \beta''\gamma-\beta\gamma''&=\varepsilon\alpha';\quad&\gamma''\alpha-\gamma\alpha''&=\varepsilon\beta';\quad&\alpha''\beta-\alpha\beta''&=\varepsilon\gamma';\\ \beta\gamma'-\beta'\gamma&=\varepsilon\alpha'';\quad&\gamma\alpha'-\gamma'\alpha&=\varepsilon\beta'';\quad&\alpha\beta'-\alpha'\beta&=\varepsilon\gamma'';\end{aligned}\right.\tag{6.}\]
wo bekanntlich \(\varepsilon\varepsilon=1\) ist.

Die ternäre quadratische Form
\[F\equiv xx+yy+zz+2yz\cos a+2zx\cos b+2xy\cos c,\]
(welche bekanntlich das Quadrat der Entfernung eines beliebigen Punctes \((xyz)\) von dem Nullpuncte \(O\) des Coordinatensystems \(OXYZ\) ausdrückt) hat zur \emph{Determinante} den oben (2.) mit \(D\) bezeichneten Ausdruck (das Quadrat des Volumens des von den drei Axen \(OX=OY=OZ=1\) als Kanten gebildeten Parallelepipedums), und zur \emph{adjungirten} Form:
\[\begin{aligned}F_1\equiv{}&xx\sin a^{2}+yy\sin b^{2}+zz\sin c^{2}+2yz(\cos b\cos c-\cos a)\\ &+2zx(\cos c\cos a-\cos b)+2xy(\cos a\cos b-\cos c).\end{aligned}\]
Es ist dann bekanntlich die Determinante von \(F_1\) das Quadrat der von \(F\), also \(=DD\), und die adjungirte Form \(F_2\) von \(F_1\) ist \(\equiv DF\).

Wenn man folgende Bezeichnung einführt:
\[\begin{gathered}\left\{\begin{aligned}&xx'\sin a^{2}+yy'\sin b^{2}+zz'\sin c^{2}+(yz'+zy')(\cos b\cos c-\cos a)\\ &+(zx'+xz')(\cos c\cos a-\cos b)+(xy'+yx')(\cos a\cos b-\cos c)\end{aligned}\right\}\\ \equiv F_1\begin{pmatrix}x,&y,&z\\ x',&y',&z'\end{pmatrix},\end{gathered}\] \NFolio{E55b}{274}so ist aus der Theorie der ternären Formen weiter bekannt, dass
\[\begin{gathered}F_1\begin{pmatrix}x,&y,&z\\ x,&y,&z\end{pmatrix}F_1\begin{pmatrix}x',&y',&z'\\ x',&y',&z'\end{pmatrix}-\left[F_1\begin{pmatrix}x,&y,&z\\ x',&y',&z'\end{pmatrix}\right]^{2}\\ \equiv F_2\begin{pmatrix}yz'-zy',&zx'-xz',&xy'-yx'\\ yz'-zy',&zx'-xz',&xy'-yx'\end{pmatrix},\end{gathered}\]
also im gegenwärtigen Falle
\[\equiv D.F\begin{pmatrix}yz'-zy',&zx'-xz',&xy'-yx'\\ yz'-zy',&zx'-xz',&xy'-yx'\end{pmatrix}\tag{7.}\]
ist.

Nach diesen Vorbemerkungen ist es nun leicht, den obigen Satz zu beweisen. \(OXYZ\) sei das eine Coordinatensystem mit den Winkeln \(a\), \(b\), \(c\); \(OMM'M''\) das andere mit den Winkeln \(m\), \(m'\), \(m''\). \(OM\) bilde mit den drei Axen \(OX\), \(OY\), \(OZ\) Winkel, deren Cosinus \(\alpha\), \(\beta\), \(\gamma\) u. s. w. sind. Dann finden folgende sechs Gleichungen Statt:
\[\left\{\begin{aligned}&F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha,&\beta,&\gamma\end{pmatrix}=D;\quad F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha',&\beta',&\gamma'\end{pmatrix}=D;\quad F_1\begin{pmatrix}\alpha'',&\beta'',&\gamma''\\ \alpha'',&\beta'',&\gamma''\end{pmatrix}=D;\\ &F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha'',&\beta'',&\gamma''\end{pmatrix}=D\cos m;\quad F_1\begin{pmatrix}\alpha'',&\beta'',&\gamma''\\ \alpha,&\beta,&\gamma\end{pmatrix}=D\cos m';\\ &F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha',&\beta',&\gamma'\end{pmatrix}=D\cos m'',\end{aligned}\right.\tag{8.}\]
welche allgemein die Beziehung zwischen irgend zwei dreiaxigen Coordinatensystemen ausdrücken. Wenn nun aber ausserdem die Gleichungen (4.), und folglich auch die (5. und 6.) gelten, so erhält man durch Addition der drei ersten Gleichungen in (8.):
\[\sin a^{2}+\sin b^{2}+\sin c^{2}=3D.\tag{9.}\]
Ferner ergiebt sich aus dem in (7.) enthaltenen Theorem:
\[\begin{gathered}F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha,&\beta,&\gamma\end{pmatrix}F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha',&\beta',&\gamma'\end{pmatrix}-\left[F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha',&\beta',&\gamma'\end{pmatrix}\right]^{2}\\ \equiv D.F\begin{pmatrix}\beta\gamma'-\beta'\gamma,&\gamma\alpha'-\gamma'\alpha,&\alpha\beta'-\alpha'\beta\\ \beta\gamma'-\beta'\gamma,&\gamma\alpha'-\gamma'\alpha,&\alpha\beta'-\alpha'\beta\end{pmatrix}=D.F\begin{pmatrix}\varepsilon\alpha'',&\varepsilon\beta'',&\varepsilon\gamma''\\ \varepsilon\alpha'',&\varepsilon\beta'',&\varepsilon\gamma''\end{pmatrix}\end{gathered}\]
oder
\[\begin{gathered}DD-DD\cos m''^{2}\\ =D(\alpha''\alpha''+\beta''\beta''+\gamma''\gamma''+2\beta''\gamma''\cos a+2\gamma''\alpha''\cos b+2\alpha''\beta''\cos c),\end{gathered}\] \NFolio{E55b}{275}also
\[\begin{aligned}D\sin m^{2}&=1+2\beta\gamma\cos a+2\gamma\alpha\cos b+2\alpha\beta\cos c;\\ D\sin m'^{2}&=1+2\beta'\gamma'\cos a+2\gamma'\alpha'\cos b+2\alpha'\beta'\cos c;\\ D\sin m''^{2}&=1+2\beta''\gamma''\cos a+2\gamma''\alpha''\cos b+2\alpha''\beta''\cos c;\end{aligned}\]
und hieraus durch Addition:
\[D(\sin m+\sin m'^{2}+\sin m''^{2})=3.\text{\Sic{e027}}\]
Vergleicht man diese Relation mit der in (9.) enthaltenen, so ergiebt sich
\[(\sin a^{2}+\sin b^{2}+\sin c^{2})(\sin m^{2}+\sin m'^{2}+\sin m''^{2})=3.3,\]
und hieraus
\[\sin a^{2}=\operatorname{siu}b^{2}=\sin c^{2}=\sin m^{2}=\sin m'^{2}=\sin m''^{2}=1;\text{\Sic{e028}}\]
d. h. alle sechs Coordinatenwinkel müssen \emph{rechte} Winkel sein.

Bei diesem Beweise wurde natürlich vorausgesetzt, dass \(D\) von Null verschieden sei, d. h. dass \(OX\), \(OY\), \(OZ\) nicht in einer Ebene enthalten sind.

Göttingen, 15. Juli 1854.

\selectlanguage{german}\frenchspacing
\UnitStart{E57a}{1}{1857a. Höhere Congruenzen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~1--26}
\NFolio{E57a}{1}\ChapTitle{Abriss einer Theorie der höhern Congruenzen in Bezug auf einen reellen Primzahl-Modulus.}
\Center{(Von Herrn \Name{Dedekind} in Göttingen.)}
Es ist meine Absicht, dem in der Ueberschrift bezeichneten Gegenstande, welcher, von \Name{Gauss} zuerst angeregt, später mit Erfolg von \Name{Galois}, \Name{Serret}, \Name{Schönemann} wieder aufgenommen ist, eine einfache zusammenhängende Darstellung zu widmen, welche sich streng an die Analogie mit den Elementen der Zahlentheorie binden soll. Diese ist in der That so durchgreifend, dass es mit Ausnahme einiger unserm Gegenstande eigenthümlicher Untersuchungen nur einer Wortänderung in den Beweisen der Zahlentheorie bedarf. Ich folge genau dem Gange, welchen \Name{Dirichlet} in seinen Vorlesungen über die Zahlentheorie (oder in seiner kurzen Darstellung der Theorie der complexen Zahlen im 24sten Bande dieses Journals) eingeschlagen hat. In Rücksicht hierauf wird man es nicht tadeln, dass ich meist nur die Hauptmomente der Beweise hervorhebe, da grössere Ausführlichkeit für den Kenner der Zahlentheorie, welche hier vorausgesetzt wird, ermüdend sein müsste.

Die hier dargestellte Theorie, deren Erweiterungen auf der Hand liegen, ist vielfacher Anwendungen fähig, namentlich auf die Algebra, wie ich in einer spätern Abhandlung zeigen werde; zunächst schien es mir zweckmässig, dieselbe ohne alle Einmischung algebraischer Principien abzuhandeln.

\ShortRule
\Head{\SecMark{E57a-h88}{Gebiet der Untersuchung; Definitionen und Fundamentalsätze}Gebiet der Untersuchung; Definitionen und Fundamentalsätze.}
\Head{\SecMark{E57a-s1}{1}1.}
Unter einer \emph{Function} einer Variabeln \(x\) wird hier immer eine ganze rationale Function von \(x\) verstanden, deren Coefficienten reelle ganze Zahlen sind. Es werden die Eigenschaften solcher Functionen untersucht in Bezug auf einen \emph{Modulus}, der eine reelle \emph{Primzahl} \(p\) ist. Zwei Functionen \(A\), \(B\) heissen \emph{congruent} in Bezug auf den Modul \(p\), in Zeichen
\[A\equiv B\Mod{p},\] \NFolio{E57a}{2}wenn sämmtliche Coefficienten der nach Potenzen von \(x\) geordneten Differenz \(A-B\) durch \(p\) theilbar sind, oder, was dasselbe sagt, wenn die Coefficienten gleich hoher Potenzen von \(x\) in den beiden Functionen paarweise einander congruent sind in Bezug auf den Modulus \(p\). Es ist daher diese Congruenz nur ein Ausdruck für die \emph{Identität}
\[A=B+p.C,\]
in welcher \(C\) eine beliebige Function bedeutet. Hieraus gehen sogleich die beiden folgenden Sätze hervor:

Man darf in jeder Congruenz zwischen zwei Functionen die Variabeln \(x\) durch eine beliebige Function von \(x\) ersetzen.

Man darf jede Congruenz beliebig oft nach der Variabeln \(x\) differentiiren.

Ebenso leuchten folgende Sätze ein, in welchen der Modulus \(p\) unveränderlich beibehalten wird:

Ist \(A\equiv A'\), \(B\equiv B'\); so ist auch \(A\pm B\equiv A'\pm B'\), ferner \(AB\equiv A'B'\), ferner \(A^n\equiv A'^n\), wo \(n\) eine positive ganze Zahl bedeutet; und allgemein: Sind die beiden Seiten einer Congruenz ganze rationale Functionen (mit ganzen Zahlcoefficienten) von einer Reihe von Functionen \(A\), \(B\), \(C\) etc. der Variabeln \(x\), so darf man dieselben (an beliebigen Stellen) durch ihnen resp. congruente Functionen \(A'\), \(B'\), \(C'\) etc. ersetzen.

\Head{\SecMark{E57a-s2}{2}2.}
Der Exponent der höchsten Potenz von \(x\) in einer Function, deren Coefficient nicht durch den Modul theilbar ist, heisse der \emph{Grad} der Function. Aus dieser Definition, welche für alle Functionen gilt, die nicht \(\equiv 0\Mod{p}\) sind, ergiebt sich, dass alle die unendlich vielen einander congruenten Functionen einen und denselben Grad haben. Ist ferner \(\alpha\) der Grad von \(A\), \(\beta\) der Grad von \(B\), so ist \(\alpha+\beta\) der Grad von \(AB\); denn das Product zweier durch eine Primzahl \(p\) nicht theilbaren Zahlen-Coefficienten ist ebenfalls nicht theilbar durch \(p\). Hieraus folgt weiter: Ist \(AB\equiv 0\Mod{p}\), so ist mindestens eine der beiden Functionen \(A\), \(B\equiv 0\Mod{p}\); und ferner: Ist \(AB\equiv A'B'\), und \(A\equiv A'\) \emph{nicht} \(\equiv 0\Mod{p}\), so ist \(B\equiv B'\Mod{p}\); denn es ist \(AB\equiv AB'\), oder \(A(B-B')\equiv 0\Mod{p}\). Dieser Satz giebt daher die Bedingung für die Berechtigung zur Division einer Congruenz durch eine andere. Ferner ist leicht zu sehen, dass die Anzahl der einander nicht congruenten (\emph{incongruenten}) Functionen vom Grade \(\alpha\) gleich \((p-1)p^{\alpha}\) ist; denn der Coefficient von \(x^{\alpha}\) kann \(p-1\), der jeder niedrigern Potenz kann \(p\) \NFolio{E57a}{3}nach dem Modul \(p\) incongruente Werthe haben, und der Coefficient jeder höhern Potenz ist \(\equiv 0\Mod{p}\). Dies Resultat gilt auch für den Fall \(\alpha=0\), insofern bei den Functionen, welche \(\equiv 0\) sind, überhaupt von einem Grade keine Rede ist.

\Head{\SecMark{E57a-s3}{3}3.}
Sind \(A\), \(B\), \(C\) drei solche Functionen von \(x\), dass \(A\equiv BC\Mod{p}\), so heissen \(B\), \(C\) (oder alle diesen congruente Functionen) \emph{Divisoren} oder \emph{Factoren} von \(A\) (oder jeder mit \(A\) congruenten Function) in Bezug auf den Modul \(p\). Gleichbedeutend sind die Ausdrücke: \(A\) ist ein \emph{Multiplum} von \(B\), \(C\); oder: \(A\) ist \emph{theilbar} durch \(B\), \(C\). Diese Theilbarkeit nach einem Modulus ist natürlich nicht mit der algebraischen Theilbarkeit zu verwechseln, obwohl aus der letztern stets die erstere folgt. Offenbar kann der Grad eines Divisors \(B\) von \(A\) nicht höher sein als der Grad von \(A\). Jede Function ist theilbar durch jede der \(p-1\) incongruenten Functionen vom Grade Null; denn jede der letztern ist einer durch \(p\) nicht theilbaren Zahl \(a\) congruent; bestimmt man nun \(a'\) so, dass \(aa'\equiv 1\Mod{p}\), so ist \(A\equiv a.a'A\), wo \(A\) jede beliebige Function bedeutet. Ausser diesen \(p-1\) Functionen vom Grade Null hat keine andere die Eigenschaft, Divisor von jeder beliebigen Function zu sein; denn eine Function, deren Grad höher als Null ist, kann nicht mehr Divisor der Functionen vom Grade Null sein. Man kann deshalb (zufolge der Analogie mit ähnlichen Untersuchungen) diese \(p-1\) incongruenten Functionenclassen vom Grade Null \emph{Einheiten} nennen.

Man kann jede Function vom Grade \(\alpha\) congruent setzen dem Producte aus einer bestimmten Function vom Grade Null und einer Function vom Grade \(\alpha\), in welcher der Coefficient von \(x^{\alpha}\equiv 1\Mod{p}\) ist (solche Functionen sollen \emph{primäre} heissen); denn ist \(a\) der durch \(p\) nicht theilbare Coefficient von \(x^{\alpha}\) in \(A\), und \(aa'\equiv 1\Mod{p}\), so ist \(A\equiv a.a'A\), worin \(a'A\) eine primäre Function ist. --- Die Anzahl der incongruenten primären Functionen vom Grade \(\alpha\) ist gleich \(p^{\alpha}\).

Aus der Definition der Multipla ergeben sich unmittelbar die beiden folgenden Sätze: Ist eine Function ein Multiplum von einer zweiten, diese ein Multiplum von einer dritten, diese von einer vierten u. s. w., so ist jede frühere in der Reihe dieser Functionen ein Multiplum von jeder spätern. --- Die Summe und die Differenz zweier Multipla von einer Function sind selbst wieder Multipla derselben Function.

\NFolio{E57a}{4}\Head{\SecMark{E57a-s4}{4}4.}
Von grosser Bedeutung für die spätern Untersuchungen ist folgende \emph{Aufgabe:} Zu untersuchen, ob zwei gegebene Functionen \(A\), \(A'\) nach dem Modul \(p\) gemeinschaftliche Divisoren haben.

Zunächst lässt sich zeigen, dass man stets eine Congruenz von der Form
\[A\equiv QA'+A''\Mod{p}\]
aufstellen kann, in welcher \(Q\), \(A''\) zwei neue Functionen sind, deren letztere \(A''\) einen niedrigern Grad als \(A'\) hat, oder gar \(\equiv 0\Mod{p}\) ist. Denn es sei \(\alpha\) der Grad von \(A\), \(\alpha'\) der von \(A'\); im Fall nun \(\alpha<\alpha'\) ist, braucht man nur \(Q\equiv 0\), \(A''\equiv A\Mod{p}\) zu setzen; ist aber \(\alpha\geqq\alpha'\), so kann man die Zahl \(q\) so bestimmen, dass \(A-qx^{\alpha-\alpha'}.A'\) von niedrigerm Grade \(\alpha_1\) als \(\alpha\) ist; ist dann \(\alpha_1\) auch \(<\alpha'\), so ist das Ziel schon erreicht, wenn man \(Q\equiv qx^{\alpha-\alpha'}\) setzt; ist aber \(\alpha_1\geqq\alpha'\), so verfährt man mit der Function \(A-qx^{\alpha-\alpha'}.A'\) ebenso, wie bei dem ersten Schritte mit \(A\), man bestimmt \(q_1\) so, dass \(A-qx^{\alpha-\alpha'}.A'-q_1x^{\alpha_1-\alpha'}.A'\) von niedrigerm Grade ist als \(\alpha_1\) u. s. f. bis man zu einer Function von niedrigerm Grade als \(\alpha'\) gelangt, was nach einer endlichen Anzahl von Operationen geschehen muss. Man setzt dann
\[Q\equiv qx^{\alpha-\alpha'}+q_1x^{\alpha_1-\alpha'}+\text{etc.}\Mod{p}\]
und dann ist \(A''\equiv A-QA'\) von niedrigerm Grade als \(\alpha'\). W. Z. B. W.

Aus der so gebildeten Congruenz folgt nun unmittelbar, dass jeder gemeinschaftliche Divisor von \(A\), \(A'\) auch Divisor von \(A''\), und umgekehrt dass jeder gemeinschaftliche Divisor von \(A'\), \(A''\) auch Divisor von \(A\) sein muss. Man braucht daher die Operation nur fortzusetzen und ein System von Congruenzen zu bilden:
\[\left.\begin{aligned} A&\equiv QA'+A''\\ A'&\equiv Q'A''+A'''\\ \hdotsfor{2}\\ A^{(\nu-2)}&\equiv Q^{(\nu-2)}A^{(\nu-1)}+A^{(\nu)}\\ A^{(\nu-1)}&\equiv Q^{(\nu-1)}A^{(\nu)}\end{aligned}\right\}\Mod{p}\]
in welchem die Grade \(\alpha'\), \(\alpha''\) etc. eine abnehmende Reihe bilden, woraus von selbst folgt, dass nach einer endlichen Anzahl von Operationen es geschehen muss, dass eine Function \(A^{(\nu-1)}\) durch die nächstfolgende \(A^{(\nu)}\) theilbar ist. Schreitet man von der ersten bis zur letzten Congruenz fort, so ergiebt sich, dass jeder gemeinschaftliche Divisor von \(A\), \(A'\) auch Divisor von \(A^{(\nu)}\) sein muss; verfolgt man den umgekehrten Weg, so ergiebt sich, dass \(A^{(\nu)}\) Divisor \NFolio{E57a}{5}aller vorhergehenden Functionen und folglich auch gemeinschaftlicher Divisor der beiden Functionen \(A\), \(A'\) ist. Es heisse daher \(A^{(\nu)}\) ein \emph{grösster} gemeinschaftlicher Divisor von \(A\), \(A'\). Multiplicirt man \(A^{(\nu)}\) mit einer beliebigen Function vom Grade Null (mit einer Einheit), so hat das Product offenbar dieselbe Eigenschaft wie \(A^{(\nu)}\); es giebt daher \(p-1\) incongruente grösste gemeinschaftliche Divisoren desselben Grades, und ein einziger unter diesen ist primär.

Drückt man vermöge der vorletzten Congruenz \(A^{(\nu)}\) durch \(A^{(\nu-1)}\) und \(A^{(\nu-2)}\), diese vermöge der vorhergehenden Congruenzen durch die vorhergehenden Functionen aus, so kommt man zuletzt auf eine Congruenz von der Form
\[G.A+G'.A'\equiv A^{(\nu)}\Mod{p},\]
welche also stets möglich ist, wenn \(A^{(\nu)}\) grösster gemeinschaftlicher Divisor von \(A\), \(A'\) ist.

\Head{\SecMark{E57a-s5}{5}5.}
Ist der grösste gemeinschaftliche Divisor \(A^{(\nu)}\) der Functionen \(A\), \(A'\) vom Grade Null (also \(\equiv 1\Mod{p}\), wenn er primär ist), so heissen \(A\), \(A'\) \emph{relativ prim} gegen einander.

Aus dieser Definition folgt der \emph{Hauptsatz:} Sind \(A\), \(A'\) zwei relative Primfunctionen, und ist \(M\) eine beliebige Function, so ist jeder gemeinschaftliche Divisor der beiden Functionen \(AM\), \(A'\) zugleich gemeinschaftlicher Divisor von \(M\), \(A'\). Denn multiplicirt man die Reihe der Congruenzen, durch welche die Functionen \(A\), \(A'\), \(A''\ldots A^{(\nu)}\) zusammenhängen, mit \(M\), so ergiebt sich unmittelbar, dass jeder gemeinschaftliche Divisor von \(AM\), \(A'\) auch Divisor von \(A''M\), \(A'''M\ldots A^{(\nu)}M\) und folglich auch (da der Annahme nach \(A^{(\nu)}\) vom Grade Null ist) von \(M\), also gemeinschaftlicher Divisor von \(M\), \(A'\) ist. (Dies folgt auch unmittelbar aus der Congruenz \(GAM+G'MA'\equiv A^{(\nu)}M\).)

Die wichtigsten Specialfälle dieses Satzes sind die folgenden: Ist auch \(M\) relativ prim gegen \(A'\), so ist der grösste gemeinschaftliche Divisor von \(M\) und \(A'\), und folglich auch der von \(AM\) und \(A'\) eine Function vom Grade Null, d. h. \(AM\) und \(A'\) sind relativ prim gegen einander; und hieraus ergiebt sich der Satz: Wenn zwei Reihen von Functionen so beschaffen sind, dass jede Function der einen Reihe relativ prim gegen jede Function der andern Reihe ist, so ist das Product aus sämmtlichen Functionen der einen Reihe relativ prim gegen das Product aus sämmtlichen Functionen der andern Reihe.

Eine zweite Specialisirung ist die folgende. Ist wieder \(A\) relativ prim gegen \(A'\), und ist \(AM\) durch \(A'\) theilbar, so ist \(A'\) als gemeinschaftlicher \NFolio{E57a}{6}Divisor von \(AM\), \(A'\) auch gemeinschaftlicher Divisor von \(M\), \(A'\), also Divisor von \(M\).

Hieraus folgt weiter: Ist jede der Functionen \(A\), \(B\), \(C\) etc. relativ prim gegen jede der andern, und ist ferner eine Function \(M\) durch jede der Functionen \(A\), \(B\), \(C\) etc. theilbar, so ist \(M\) auch durch das Product \(ABC\ldots\) theilbar. Denn der Annahme nach ist \(M\equiv GA\) durch \(B\) theilbar, folglich ist, da \(A\) relativ prim gegen \(B\), \(G\equiv HB\), also \(M\equiv HAB\) u. s. w.

\Head{\SecMark{E57a-s6}{6}6.}
Eine Function, welche nach dem Modul \(p\) nur solche Divisoren hat, die entweder ihr selbst, oder Functionen vom Grade Null (d. h. Einheiten), oder Producten aus beiden congruent sind (denn jede Function hat alle diese Divisoren), heisst (\emph{irreductibel} oder) eine \emph{Primfunction} nach dem Modul \(p\); jede andere heisst (\emph{reductibel} oder) \emph{zusammengesetzt}. Es leuchtet ein, dass eine beliebige Function entweder durch eine bestimmte Primfunction theilbar, oder relativ prim gegen dieselbe ist. Ist daher ein Product \(AB\) durch eine Primfunction \(P\) theilbar, so ist mindestens einer der Factoren \(A\), \(B\) für sich allein durch \(P\) theilbar; denn ist \(A\) nicht durch \(P\) theilbar, so ist \(A\) relativ prim gegen \(P\), und folglich \(B\) durch \(P\) theilbar. Derselbe Satz gilt für ein Product aus beliebig vielen Functionen.

Es leuchtet ein, dass jede beliebige Function \(M\) sich darstellen lässt als Product aus Potenzen von Primfunctionen, welche unter einander incongruent sind, und deren Anzahl eine endliche ist (wenn der Grad von \(M\) endlich ist); und zwar ist \emph{wesentlich} nur eine einzige solche Darstellung möglich; d. h. wenn in der einen Zerfällung \(a\) Factoren vorkommen, welche einer und derselben Primfunction \(A\) congruent sind, so werden auch in jeder andern Zerfällung \(a\) Factoren vorkommen, welche derselben Primfunction \(A\) oder einem Product aus \(A\) in eine Einheit congruent sind. Man kann die Primfunctionen sämmtlich primär annehmen; ist dann
\[M\equiv zA^aB^bC^c\ldots\Mod{p}\]
wo \(z\) eine Einheit, \(A\), \(B\), \(C\) etc. incongruente primäre Primfunctionen, \(a\), \(b\), \(c\) etc. positive ganze Zahlen bedeuten, so ist jeder primäre Divisor \(D\) von \(M\) von der Form
\[D\equiv A^{a'}B^{b'}C^{c'}\ldots\Mod{p}\]
wo \(a'\), \(b'\), \(c'\) etc. die Null oder positive ganze Zahlen bedeuten, welche resp. \NFolio{E57a}{7}nicht grösser als \(a\), \(b\), \(c\) etc. sind. Die Anzahl der incongruenten primären Divisoren von \(M\) ist demnach \(=(a+1)(b+1)(c+1)\)\Sic{e029}.

Wenn eine Function \(M\) einen Divisor \(D\) \(m\)mal enthält, d. h. wenn \(M\equiv GD^m\Mod{p}\), so folgt durch Differentiation
\[\frac{dM}{dx}\equiv\left(G.m\frac{dD}{dx}+D\cdot\frac{dG}{dx}\right)D^{m-1}\Mod{p};\]
also enthält die Derivirte von \(M\) denselben Divisor \(D\) mindestens \((m-1)\)mal (sie kann ihn auch öfter enthalten). Ist daher eine Function relativ prim gegen ihre erste Derivirte, so ist sie einem Product aus lauter incongruenten Primfunctionen congruent.

\ShortRule
\Head{\SecMark{E57a-h117}{Allgemeine Sätze über die Congruenzen, welche sich auf einen doppelten Modulus beziehen}Allgemeine Sätze über die Congruenzen, welche sich auf einen doppelten Modulus beziehen.}
\Head{\SecMark{E57a-s7}{7}7.}
Die vorhergehenden Sätze entsprechen vollständig denen über die Theilbarkeit der Zahlen in der Weise, dass das ganze System der unendlich vielen einander nach dem Modulus \(p\) congruenten Functionen einer Variabeln sich hier verhält, wie eine einzige bestimmte Zahl in der Zahlentheorie, indem jede einzelne Function eines solchen Systems jede beliebige andere desselben Systems in jeder Beziehung vollständig ersetzt; eine solche Function ist der Repräsentant der ganzen Classe; jede Classe hat ihren bestimmten Grad, ihre bestimmten Divisoren u. s. w., und alle diese Merkmale kommen jedem einzelnen Gliede einer Classe in derselben Weise zu. Das System der unendlich vielen incongruenten Classen --- unendlich vielen, da der Grad unbegrenzt wachsen kann --- entspricht der Reihe der ganzen Zahlen in der Zahlentheorie. Der Congruenz der Zahlen entspricht hier Congruenz von Functionenclassen nach einem doppelten Modulus in der folgenden Weise.

Zwei Functionenclassen oder deren Repräsentanten \(A\), \(B\) heissen \emph{congruent} in Bezug auf die Functionenclasse, deren Repräsentant \(M\), in Zeichen
\[A\equiv B\Modd{p, M}\text{ oder }A\equiv B\Mod{M},\]
wenn die Differenz \(A-B\) nach dem Modul \(p\) durch \(M\) theilbar ist.

Eine solche Congruenz zweier Functionen \(A\), \(B\) in Bezug auf eine dritte \(M\) ist also nur ein anderer Ausdruck für die Congruenz
\[A\equiv B+CM\Mod{p},\] \NFolio{E57a}{8}und hieraus ergiebt sich, dass man \(A\), \(B\), \(M\) durch beliebige Functionen \(A'\), \(B'\), \(M'\) ersetzen kann, welche resp. jenen nach dem Modul \(p\) congruent sind. Ferner leuchtet ein, dass man in einer solchen Congruenz die Variabele \(x\) in den drei Functionen \(A\), \(B\), \(M\) durch eine beliebige Function von \(x\) ersetzen kann.

Aus der Definition dieser Congruenzen ergeben sich folgende Sätze: Ist \(A\equiv A'\Mod{M}\), \(B\equiv B'\Mod{M}\); so ist \(A\pm B\equiv A'\pm B'\Mod{M}\), ferner \(AB\equiv A'B'\Mod{M}\), ferner \(A^n\equiv A'^n\Mod{M}\), wo \(n\) eine positive ganze Zahl bedeutet. Und allgemein: Sind die beiden Seiten einer Congruenz nach dem Modulus \(M\) ganze rationale Functionen (mit ganzen Zahlcoefficienten) von Functionen, so darf man jede der letztern (an beliebigen Stellen) durch eine andere ersetzen, welche ihr nach dem Modulus \(M\) congruent ist.

Ist ferner \(AB\equiv 0\Mod{M}\), und \(A\) relativ prim gegen \(M\), so ist auch \(B\equiv 0\Mod{M}\); allgemeiner: ist \(AB\equiv A'B'\Mod{M}\) und \(A\equiv A'\Mod{M}\) und \(A\) relativ prim gegen \(M\), so ist auch \(B\equiv B'\Mod{M}\).

Sind endlich \(A\), \(A'\) congruent nach dem Modul \(M\), und beide von niedrigerm Grade als \(M\), so müssen \(A\), \(A'\) auch nach dem einfachen Modul \(p\) einander congruent sein.

\Head{\SecMark{E57a-s8}{8}8.}
Man kann nun ein System von Functionen aufstellen, so dass irgend eine beliebige Function einer von diesen Functionen, aber auch nur einer einzigen nach dem Modulus \(M\) congruent ist. Es sei \(A\) eine beliebige Function, so kann man, wie früher gezeigt ist, stets eine Congruenz von der Form
\[A\equiv QM+A'\Mod{p}\]
aufstellen, in welcher \(A'\) von niedrigerm Grade ist als \(M\). Stellt man daher sämmtliche nach dem Modul \(p\) incongruente Functionen von niedrigerm Grade als \(M\) auf, so ist jede beliebige Function einer von diesen nach dem Modulus \(M\) congruent, aber auch nur einer einzigen von ihnen, weil zwei nach dem Modul \(p\) incongruente Functionen von niedrigerm Grade als \(M\) auch in Bezug auf \(M\) incongruent sind. Ist \(\mu\) der Grad von \(M\), so ist \(p^{\mu}\) die Anzahl dieser Functionen, welche also ein System der verlangten Art bilden. Jedes solche System heisse ein \emph{vollständiges System incongruenter Functionen} in Bezug auf den Modul \(M\). Multiplicirt man jedes Glied eines solchen Systems mit einer und derselben Function, welche gegen den Modulus \(M\) relativ prim ist, so bilden die Producte wieder ein solches System, wie sich leicht beweisen lässt.

\NFolio{E57a}{9}\Head{\SecMark{E57a-s9}{9}9.}
Seien \(N\), \(N'\) etc. beliebige Functionen, deren erste durch den Modulus \(M\) nicht theilbar ist, ferner \(n\) eine positive ganze Zahl, so heisst die Bedingung
\[Ny^n+N'y^{n-1}+\text{etc.}+N^{(n)}\equiv 0\Mod{M}\]
eine \emph{Congruenz vom Grade \(n\) mit einer Unbekannten \(y\);} und jede Function, welche für \(y\) substituirt diese Bedingung befriedigt, heisst eine \emph{Wurzel} derselben. Ist eine solche Wurzel gefunden, so ist jede mit ihr nach dem Modul \(M\) congruente Function ebenfalls eine Wurzel; die Hauptaufgabe ist daher, sämmtliche nach dem Modul \(M\) incongruente Wurzeln zu finden.

Wir betrachten zunächst die Congruenz \emph{ersten} Grades, welche auf die Form
\[Ay\equiv B\Mod{M}\]
gebracht werden kann. Nehmen wir zuerst an, \(A\) sei relativ prim gegen den Modul \(M\), so giebt es (zufolge der Schlussbemerkung des vorigen Artikels) in jedem vollständigen Systeme incongruenter Functionen eine, aber auch nur eine Function \(y\), für welche \(Ay\equiv B\) wird; die Congruenz hat daher in diesem Falle nur eine einzige Wurzel (d. h. alle Wurzeln sind dieser einen nach \(M\) congruent). Hat aber \(A\) mit \(M\) den grössten gemeinschaftlichen Divisor \(D\), so muss, wenn die Congruenz lösbar sein soll, auch \(B\) durch \(D\) theilbar sein; in diesem Falle sei \(A\equiv A'D\), \(B\equiv B'D\), \(M\equiv M'D\Mod{p}\), so folgt aus der obigen Congruenz
\[A'y\equiv B'\Mod{M'}\]
und umgekehrt jene aus dieser. Da nun hierin \(A'\) relativ prim gegen den Modulus \(M'\), so hat die letztere Congruenz eine aber auch nur eine einzige Wurzel \(W\) nach dem Modulus \(M'\). Alle Wurzeln der ersten Congruenz sind daher in der Form
\[y\equiv W+HM'\Mod{p}\]
enthalten, und alle in dieser Form enthaltenen Functionen \(y\) sind auch Wurzeln der ersten Congruenz; und zwei in dieser Form enthaltene Functionen \(W+HM'\), \(W+GM'\) sind stets, aber auch nur dann nach dem Modulus \(M\) incongruent, wenn \(H\) und \(G\) nach dem Modulus \(D\) incongruent sind. Mithin hat in diesem Falle die erste Congruenz ebensoviel nach \(M\) incongruente Wurzeln, als es nach dem Modul \(D\) incongruente Functionen giebt, also \(p^{\delta}\), wenn \(\delta\) der Grad von \(D\) ist.

Für die spätern Untersuchungen ist auch noch die Lösung der folgenden \emph{Aufgabe} wichtig: Seien \(M\), \(N\) relativ prim gegen einander; es soll die \NFolio{E57a}{10}allgemeine Form der Functionen \(y\) gefunden werden, welche die \emph{beiden} Congruenzen \(y\equiv A\Mod{M}\), \(y\equiv B\Mod{N}\) befriedigen. Aus der ersten Form folgt \(y\equiv A+zM\Mod{p}\), wo \(z\) eine beliebige Function ist, welche aber der Bedingung \(A+zM\equiv B\Mod{N}\) genügen muss; diese Congruenz hat nach dem Vorhergehenden eine einzige Wurzel nach dem Modul \(N\), und es folgt daraus die allgemeine Lösung \(y\equiv W\Mod{MN}\).

\Head{\SecMark{E57a-s10}{10}10.}
Hat man ein vollständiges System incongruenter Functionen in Bezug auf den Modul \(M\) aufgestellt, so drängen sich die beiden folgenden Fragen auf: Wieviele dieser Functionen haben mit \(M\) einen bestimmten Divisor \(D\) gemeinschaftlich? und: Wieviele unter diesen haben \(D\) zum grössten gemeinschaftlichen Divisor mit \(M\)? --- Die Beantwortung dieser Fragen ist unabhängig von der besondern Wahl des vollständigen Systems incongruenter Functionen, da jede von zwei einander nach \(M\) congruenten Functionen denselben grössten Divisor mit \(M\) gemeinschaftlich hat, wie die andere.

Die erste Frage ist im vorigen Artikel schon mit beantwortet; zwei Functionen \(GD\), \(HD\) sind stets, aber auch nur dann nach dem Modul \(M\equiv ND\) incongruent, wenn \(G\), \(H\) nach dem Modul \(N\) incongruent sind; ist daher \(\nu\) der Grad von \(N\), so giebt es \(p^{\nu}=p^{\mu-\delta}\) nach \(M\) incongruente Functionen, welche mit \(M\) den Divisor \(D\) gemeinsam haben.

Irgend eine dieser Functionen \(GD\) hat ferner stets, aber auch nur dann \(D\) zum grössten gemeinschaftlichen Divisor mit \(M\), wenn \(G\) relativ prim gegen \(N\) ist. Bezeichnen wir daher allgemein mit \(\varphi(A)\) die Anzahl der in Bezug auf \(A\) incongruenten Functionen, welche gegen \(A\) relativ prim sind, so ist die zweite von uns gesuchte Anzahl \(=\varphi(N)\).

Schreiben wir nun sämmtliche Divisoren von \(M\) auf, mit der Beschränkung, dass keiner von ihnen dem Producte aus einem andern in eine Einheit congruent ist, also z. B. sämmtliche incongruente \emph{primäre} Divisoren von \(M\); so hat irgend eine Function einen dieser Divisoren, aber auch nur einen einzigen zum grössten gemeinschaftlichen Divisor mit \(M\), woraus in Verbindung mit dem Vorhergehenden der Satz
\[\sum\varphi(N)=p^{\mu}\]
folgt, wo das Summenzeichen sich auf ein so definirtes System von Divisoren \(N\) der Function \(M\) bezieht.

\NFolio{E57a}{11}Aus diesem Satze ergiebt sich sogleich der Ausdruck für \(\varphi(M)\) in dem Fall, wenn \(M\) einer Potenz \(A^a\) einer einzigen Primfunction congruent ist. Ist \(\alpha\) der Grad von \(A\), so hat man zufolge des Satzes
\[\varphi(1)+\varphi(A)+\varphi(A^2)+\cdots+\varphi(A^{a-1})+\varphi(A^a)=p^{\alpha a}\]
und ebenso
\[\varphi(1)+\varphi(A)+\varphi(A^2)+\cdots+\varphi(A^{a-1})=p^{\alpha(a-1)};\]
folglich
\[\varphi(A^a)=p^{\alpha a}-p^{\alpha(a-1)}=p^{\alpha a}\left(1-\frac{1}{p^{\alpha}}\right).\]

Auf diesen Fall wird aber jeder andere durch folgenden Satz zurückgeführt: Sind \(M\), \(N\) relativ prim gegen einander, so ist \(\varphi(MN)=\varphi(M)\varphi(N)\); welcher sich so beweisen lässt. Man bilde das vollständige System der gegen \(M\) relativ primen und nach \(M\) incongruenten Functionen \(G\), deren Anzahl \(\varphi(M)\); ebenso bilde man in Bezug auf den Modulus \(N\) ein entsprechendes System von \(\varphi(N)\) Functionen \(H\), und in Bezug auf \(MN\) ein solches System von \(\varphi(MN)\) Functionen \(F\). Es ergiebt sich dann mit Hülfe der Schlussbemerkung des vorigen Artikels, dass allen \(\varphi(M)\varphi(N)\) Combinationen von Congruenzen \(y\equiv G\Mod{M}\) und \(y\equiv H\Mod{N}\) eine, aber auch nur eine Lösung von der Form \(y\equiv F\Mod{MN}\), und umgekehrt jeder der \(\varphi(MN)\) Congruenzen der letztern Form eine, aber auch nur eine Combination der erstern Form entspricht; woraus unmittelbar \(\varphi(MN)=\varphi(M)\varphi(N)\) folgt.

Seien nun \(A\), \(B\), \(C\) etc. sämmtliche einander incongruente Primfunctionen resp. von den Graden \(\alpha\), \(\beta\), \(\gamma\) etc., welche in einer Function \(M\) vom Grade \(\mu\) als Factoren enthalten sind, und zwar so, dass keine dieser Primfunctionen etwa einem Producte aus einer andern von ihnen in eine Einheit congruent ist, was man z. B. dadurch erreicht, dass man sie alle als primär annimmt; dann ist
\[\varphi(M)=p^{\mu}\left(1-\frac{1}{p^{\alpha}}\right)\left(1-\frac{1}{p^{\beta}}\right)\left(1-\frac{1}{p^{\gamma}}\right)\cdots,\]
wie sich aus den vorhergehenden Sätzen leicht ergiebt.

\Head{\SecMark{E57a-s11}{11}11.}
Man schreibe das vollständige System der gegen \(M\) relativ primen und in Bezug auf \(M\) incongruenten Functionen auf, deren Anzahl wir mit \(\varphi(M)\) bezeichnet haben. Multiplicirt man sie sämmtlich mit einer und derselben \(F\), welche sich in ihrem Complexe findet, so bilden die \(\varphi(M)\) Producte wieder ein solches System, so dass jedes Glied des einen Systems einem, \NFolio{E57a}{12}aber auch nur einem einzigen Gliede des andern Systems nach dem Modul \(M\) congruent ist. Multiplicirt man daher alle diese \(\varphi(M)\) Congruenzen mit einander, und berücksichtigt, dass das Product der \(\varphi(M)\) gegen \(M\) relativ primen Functionen ebenfalls gegen \(M\) relativ prim ist, so erhält man den Satz
\[F^{\varphi(M)}\equiv 1\Mod{M},\]
welcher dem verallgemeinerten Satz von \Name{Fermat} in der Zahlentheorie entspricht.

Ist \(M\) eine Primfunction \(P\) vom Grade \(\pi\), so ist \(\varphi(P)=p^{\pi}-1\), und folglich
\[F^{p^{\pi}-1}\equiv 1\Mod{P}\]
wenn \(F\) eine durch \(P\) nicht theilbare Function bedeutet, und allgemein ist ohne alle Beschränkung für \(F\)
\[F^{p^{\pi}}\equiv F\Mod{P},\]
wie unmittelbar einleuchtet.

Hieraus folgt, dass die Auflösung der Congruenz ersten Grades
\[Ay\equiv B\Mod{M}\]
in dem Falle, wo \(A\) gegen \(M\) relativ prim ist, durch die Formel
\[y\equiv BA^{\varphi(M)-1}\Mod{M}\]
gegeben wird.

\Head{\SecMark{E57a-s12}{12}12.}
Von nun an wenden wir uns zu dem besondern Fall, in welchem der Modulus der Congruenzen eine \emph{Primfunction} \(P\) vom Grade \(\pi\) ist. Dann besteht folgender \emph{Satz:} Eine Congruenz \(F(y)=Ny^n+N'y^{n-1}+\text{etc.}\equiv 0\Mod{P}\) kann nicht mehr als \(n\) nach dem Modul \(P\) incongruente Wurzeln haben. --- \emph{Beweis:} Wir nehmen an, der Satz sei für Congruenzen vom Grade \(n-1\) bewiesen, und zeigen, dass er dann auch für Congruenzen vom Grade \(n\) gilt. Gesetzt dann, unsere Congruenz \(n^{\text{ten}}\) Grades hätte mehr als \(n\) incongruente Wurzeln, also mindestens \(n+1\). Sei \(W\) eine derselben, so ist für jede andere von dieser verschiedene \(y\)
\[F(y)-F(W)=(y-W)F_1(y)\equiv 0\Mod{P},\]
wo \(F_1(y)\) ein Polynom vom Grade \(n-1\) ist, und folglich hätte, da \(y-W\) nicht \(\equiv 0\Mod{P}\) sein kann, die Congruenz \(F_1(y)\equiv 0\Mod{P}\) vom Grade \(n-1\) gegen unsere Annahme mindestens \(n\) Wurzeln. --- Nun ist der \NFolio{E57a}{13}Satz für die Congruenzen ersten Grades schon früher bewiesen, folglich gilt er für jeden Grad.

Hat aber unsere Congruenz \(n^{\text{ten}}\) Grades wirklich \(n\) incongruente Wurzeln \(W\), \(W'\), \(W''\) etc., so müssen die Coefficienten gleich hoher Potenzen von \(y\) in den beiden Polynomen
\[\begin{aligned} F(y)&=Ny^n+N'y^{n-1}+\text{etc.}\\ G(y)&=N(y-W)(y-W')(y-W'')\ldots\end{aligned}\]
einander paarweise nach dem Modul \(P\) congruent sein; denn sonst hätte die Congruenz
\[F(y)-G(y)\equiv 0\Mod{P},\]
deren Grad jedenfalls niedriger als \(n\) ist, \(n\) incongruente Wurzeln; sie darf daher gar keinen Grad haben, d. h. alle Coefficienten derselben müssen durch \(P\) theilbar sein.

Nun haben wir im vorigen Artikel gesehen, dass die Congruenz
\[y^{p^{\pi}-1}\equiv 1\Mod{P}\]
durch jede der \(p^{\pi}-1\) incongruenten gegen \(P\) relativ primen Functionen \(F\) befriedigt wird; mithin ist \emph{identisch}
\[y^{p^{\pi}-1}-1\equiv\prod(y-F)\Mod{P},\]
wo \(\prod(y-F)\) das Product aus allen Factoren \((y-F)\) bezeichnet. Daraus folgt als Analogon zu dem Satze von \Name{Wilson} in der Zahlentheorie das Theorem
\[\prod(F)+1\equiv 0\Mod{P},\]
wo \(\prod(F)\) das Product aus allen \(p^{\pi}-1\) nach \(P\) incongruenten und durch \(P\) nicht theilbaren Functionen bedeutet. Und umgekehrt muss \(P\) eine Primfunction sein, wenn dieser Satz gilt; denn hätte \(P\) einen von einer Einheit verschiedenen Divisor \(D\) von niedrigerm Grade als \(\pi\), so fände sich unter den \(p^{\pi}-1\) Functionen \(F\) eine (im \Go{de-E57a-s10}{Art. 10} bestimmte) Anzahl solcher, welche mit \(P\) den Divisor \(D\) gemeinsam hätten; daraus würde aber folgen, dass auch die Einheit diesen Divisor hätte, was unmöglich ist.

\ShortRule
\Head{\SecMark{E57a-h148}{Potenzreste}\Sp{Potenzreste}.}
\Head{\SecMark{E57a-s13}{13}13.}
Sei \(M\) wieder ein beliebiger Modulus, \(A\) relativ prim gegen denselben, so sind auch alle Glieder der Reihe \(1\), \(A\), \(A^2\ldots\) in inf. relativ prim gegen \NFolio{E57a}{14}\(M\); es muss daher geschehen, dass \(A^{m+n}\equiv A^m\Mod{M}\) und folglich \(A^n\equiv 1\Mod{M}\) wird. Sei \(a\) der kleinste Werth von \(n\), für welchen dies eintritt, so sagt man: \(A\) \emph{gehört} zum Exponenten \(a\); und es sind die \(a\) Functionen
\[1,\quad A,\quad A^2\quad\ldots\quad A^{a-1}\]
incongruent nach dem Modul \(M\), woraus folgt, dass jede Zahl \(n\), für welche \(A^n\equiv 1\Mod{M}\) wird, durch \(a\) theilbar ist. Zufolge des \Go{de-E57a-s11}{Art. 11} ist aber \(A^{\varphi(M)}\equiv 1\Mod{M}\), also ist \(a\) ein Divisor von \(\varphi(M)\). Doch kann dies leicht direct bewiesen werden, und daraus ergiebt sich dann ein neuer Beweis des Satzes \(A^{\varphi(M)}\equiv 1\Mod{M}\). Man braucht zu dem Zweck sich nur der bekannten Exhaustionsmethode zu bedienen, durch welche man die \(\varphi(M)\) gegen \(M\) relativ primen Functionen in \(\frac{\varphi(M)}{a}\) Gruppen, jede von \(a\) Gliedern zerfällt, deren allgemeine Form
\[F,\quad FA,\quad FA^2,\quad\ldots\quad FA^{a-1}\]
ist, wo \(F\) irgend eine gegen \(M\) relativ prime Function bedeutet; denn es ist leicht zu zeigen, dass zwei solche Gruppen entweder ganz identisch, oder ganz verschieden in Bezug auf den Modulus \(M\) sind.

Wir verlassen den allgemeinen Fall und nehmen nun an, dass der Modulus eine \emph{Primfunction} \(P\) vom Grade \(\pi\) ist. Ist dann \(A\) irgend eine durch \(P\) nicht theilbare Function, welche in Bezug auf \(P\) zum Exponenten \(a\) gehört, so ist \(a\) ein Divisor von \(p^{\pi}-1\); es fragt sich: gehören zu jedem Divisor \(a\) von \(p^{\pi}-1\) wirklich Functionen \(A\)? und wie viele?~---

Nehmen wir zuerst an, es gebe mindestens eine Function \(A\), welche zu \(a\) gehört, so sind die \(a\) incongruenten Functionen \(1\), \(A\), \(A^2\), \(\ldots A^{a-1}\) sämmtliche Wurzeln der Congruenz \(y^a\equiv 1\Mod{P}\); alle zum Exponenten \(a\) gehörenden Functionen müssen daher Gliedern dieser Gruppe congruent sein, und es ergiebt sich leicht, dass eine Function \(A^{a'}\) stets, aber auch nur dann zum Exponenten \(a\) gehört, wenn \(a'\) relativ prim gegen \(a\) ist. Wenden wir daher die Charakteristik \(\varphi\) in der Bedeutung an, wie sie in der Zahlentheorie gebräuchlich ist, so ist die Anzahl der zu einem Divisor \(a\) von \(p^{\pi}-1\) gehörenden Functionen entweder \(=0\), oder \(=\varphi a\). Da aber jede der \(p^{\pi}-1\) durch \(P\) nicht theilbaren Functionen zu einem, aber auch nur zu einem einzigen der Divisoren \(a\), \(a'\), \(a''\ldots\) von \(p^{\pi}-1\) gehören muss, und ausserdem bekanntlich \(\varphi a+\varphi a'+\varphi a''+\text{etc.}=p^{\pi}-1\) ist, so ergiebt sich leicht, dass zu jedem Divisor \(a\) von \(p^{\pi}-1\) wirklich \(\varphi a\) Functionen gehören.

\NFolio{E57a}{15}Es giebt daher auch \(\varphi(p^{\pi}-1)\) incongruente durch den Modul \(P\) nicht theilbare Functionen, welche zum Exponenten \(p^{\pi}-1\) gehören. Sei \(G\) irgend eine derselben, so sind die \(p^{\pi}-1\) Functionen
\[1, G, G^2, G^3,\ldots G^{p^{\pi}-2}\]
sämmtlich incongruent, und sie bilden daher das vollständige System der incongruenten durch \(P\) nicht theilbaren Functionen, so dass also jede durch \(P\) nicht theilbare Function einer von ihnen, aber auch nur einer einzigen congruent ist. Diese \(\varphi(p^{\pi}-1)\) Functionen \(G\) heissen \emph{primitive Wurzeln} der Primfunction \(P\). Nimmt man eine derselben \(G\) als \emph{Basis} an, und ist \(F\) eine beliebige durch \(P\) nicht theilbare Function, so kann man stets
\[F\equiv G^n\Mod{P}\]
setzen, wo \(n=0\) oder eine positive ganze Zahl \(<p^{\pi}-1\) ist. Diese Zahl \(n\) heisst dann der \emph{Index} der Function \(F\) bezüglich der Basis \(G\), in Zeichen
\[F\equiv G^{\operatorname{Ind.}F}\Mod{P}.\]

Dann leuchten folgende Sätze ein, in welchen \(A\), \(B\) Functionen bedeuten, welche durch \(P\) nicht theilbar sind, und in denen die Basis der Indices unverändert bleibt: \(\operatorname{Ind.}(AB)\equiv\operatorname{Ind.}A+\operatorname{Ind.}B\Mod{p^{\pi}-1}\), \(\operatorname{Ind.}(A^n)\equiv n\operatorname{Ind.}A\Mod{p^{\pi}-1}\); ferner folgt aus \(A\equiv B\Mod{P}\) nothwendig \(\operatorname{Ind.}A=\operatorname{Ind.}B\) und umgekehrt.

Ein anderer Satz\Sic{e030} welcher seiner Natur nach von der Wahl der Basis,\Sic{e031} unabhängig ist, lautet folgendermassen: Gehört eine Function \(A\) zum Exponenten \(a\), so ist \(\frac{p^{\pi}-1}{a}\) der grösste gemeinschaftliche Divisor von \(p^{\pi}-1\) und \(\operatorname{Ind.}A\); und umgekehrt.

\ShortRule
\Head{\SecMark{E57a-h157}{Binomische Congruenzen}Binomische Congruenzen.}
\Head{\SecMark{E57a-s14}{14}14.}
Soll die binomische Congruenz \(y^n\equiv A\Mod{P}\), in welcher \(A\) eine durch \(P\) nicht theilbare Function bedeutet, lösbar sein, so muss \(n\operatorname{Ind.}y\equiv\operatorname{Ind.}A\Mod{p^{\pi}-1}\) sein; ist nun \(\delta\) der grösste gemeinschaftliche Divisor von \(n\) und \(p^{\pi}-1\), so muss auch \(\operatorname{Ind.}A\) durch \(\delta\) theilbar sein, wenn diese Congruenz möglich sein soll, und dann hat sie in der That \(\delta\) nach dem Modul \(p^{\pi}-1\) incongruente Wurzeln \(\operatorname{Ind.}y\), denen ebenso viele nach dem Modul \(P\) incongruente Wurzeln \(y\) der binomischen Congruenz entsprechen.

\NFolio{E57a}{16}Die erforderliche und hinreichende Bedingung für die Möglichkeit dieser Congruenz, dass nämlich \(\operatorname{Ind.}A\) durch den grössten gemeinschaftlichen Divisor \(\delta\) von \(n\) und \(p^{\pi}-1\) theilbar sein muss, ist unabhängig von der Wahl der Basis und offenbar identisch mit der Bedingung, dass \(A\) eine Wurzel der Congruenz \(y^{\frac{p^{\pi}-1}{\delta}}\equiv 1\Mod{P}\) ist; und man hätte dieses Kriterium auch leicht ohne Hülfe der Theorie der Indices ableiten können. Zugleich leuchtet nun ein, dass die vorgelegte binomische Congruenz für \(\frac{p^{\pi}-1}{\delta}\) incongruente Functionen \(A\) möglich ist, und nur für diese.

\ShortRule
\Head{\SecMark{E57a-h162}{Quadratische Reste}\Sp{Quadratische Reste}.}
\Head{\SecMark{E57a-s15}{15}15.}
Wenden wir die letzten Resultate auf den Fall an, in welchem \(n=2\) und \(p\) ungerade ist (der Fall \(p=2\) ist leicht zu absolviren), so ergiebt sich, dass die Congruenz
\[y^2\equiv A\Mod{P}\]
stets, aber auch nur dann möglich ist, wenn \(A\) eine der \(\frac{1}{2}(p^{\pi}-1)\) Wurzeln der Congruenz
\[y^{\frac{1}{2}(p^{\pi}-1)}\equiv 1\Mod{P}\]
ist, die wir \emph{quadratische Reste} der Primfunction \(P\) nennen, während die übrigen \(\frac{1}{2}(p^{\pi}-1)\) incongruenten durch \(P\) nicht theilbaren Functionen quadratische \emph{Nichtreste} von \(P\) heissen; und jedes Mal, wenn \(A\) quadratischer Rest von \(P\) ist, hat die vorgelegte Congruenz zwei incongruente Wurzeln. Die \(\frac{1}{2}(p^{\pi}-1)\) Nichtreste sind offenbar die Wurzeln der Congruenz
\[y^{\frac{1}{2}(p^{\pi}-1)}\equiv -1\Mod{P}.\]

Doch lassen sich alle diese Sätze auch unmittelbar aus den ersten Elementen ableiten, und zugleich ergeben sich dann neue Beweise für die beiden Sätze, welche denen von \Name{Fermat} und \Name{Wilson} in der Zahlentheorie analog sind. Ist \(A\) eine bestimmte der \(p^{\pi}-1\) durch \(P\) nicht theilbaren Functionen, so gehört zu jeder beliebigen \(F\) derselben eine, aber auch nur eine \(F'\), so dass \(FF'\equiv A\Mod{P}\); wenn nun \emph{erstens} \(A\) quadratischer Nichtrest von \(P\) ist (d. h. wenn die Congruenz \(y^2\equiv A\Mod{P}\) unmöglich), so sind \(F\) und \(F'\) stets incongruent, und es zerfällt das System sämmtlicher \(p^{\pi}-1\) \NFolio{E57a}{17}Functionen \(F\) in \(\frac{1}{2}(p^{\pi}-1)\) Paare \(F\), \(F'\); woraus leicht folgt, dass
\[\prod(F)\equiv A^{\frac{1}{2}(p^{\pi}-1)}\Mod{P}\]
ist, wo das Zeichen \(\prod\) dieselbe Bedeutung hat, wie im \Go{de-E57a-s12}{Art. 12}. Ist aber \emph{zweitens} \(A\) quadratischer Rest, d. h. ist die Congruenz \(y^2\equiv A\Mod{P}\) möglich, so ist einleuchtend, dass diese zwei Wurzeln von der Form \(W\) und \(-W\) hat, und das Product dieser beiden Functionen ist \(\equiv -A\Mod{P}\); die übrigen \(p^{\pi}-3\) Functionen \(F\) zerfallen aber, wie im ersten Falle, in \(\frac{1}{2}(p^{\pi}-3)\) Paare incongruenter Functionen \(F\), \(F'\); woraus folgt, dass in diesem Falle
\[\prod(F)\equiv -A^{\frac{1}{2}(p^{\pi}-1)}\Mod{P}\]
ist. Da nun \(1\) quadratischer Rest von \(P\) ist, so folgt aus dem zweiten Fall zunächst der Satz
\[\prod(F)+1\equiv 0\Mod{P},\]
sodann, dass
\[A^{\frac{1}{2}(p^{\pi}-1)}\equiv +1\text{ oder }\equiv -1\Mod{P}\]
je nachdem \(A\) quadratischer Rest oder Nichtrest von \(P\) ist, und endlich, dass in beiden Fällen
\[A^{p^{\pi}-1}\equiv 1\Mod{P}\]
ist. Die Anzahl der quadratischen Reste bestimmt sich endlich folgendermassen. Man kann die \(p^{\pi}-1\) Functionen \(F\) in \(\frac{1}{2}(p^{\pi}-1)\) Paare von der Form \(F\), \(-F\) zerlegen, woraus folgt, dass es höchstens \(\frac{1}{2}(p^{\pi}-1)\) incongruente Quadrate, also auch höchstens ebenso viel incongruente quadratische Reste giebt; da aber ausserdem je zwei verschiedenen Paaren, wie leicht zu beweisen ist, wirklich incongruente Quadrate entsprechen, so giebt es in der That \(\frac{1}{2}(p^{\pi}-1)\) quadratische Reste und ebenso viele Nichtreste.

\Head{\SecMark{E57a-s16}{16}16.}
Das Zeichen \(\left(\frac{A}{P}\right)\) möge \(+1\) oder \(-1\) bedeuten, je nachdem (die durch die Primfunction \(P\) nicht theilbare Function) \(A\) quadratischer Rest oder Nichtrest von \(P\) ist. Dann leuchten folgende Sätze ein:

1) Ist \(A\equiv B\Mod{P}\), so ist \(\left(\frac{A}{P}\right)=\left(\frac{B}{P}\right)\).

2) \(\left(\frac{AB}{P}\right)=\left(\frac{A}{P}\right)\left(\frac{B}{P}\right)\) oder allgemeiner: das Product aus einer beliebigen Anzahl von Functionen (die durch \(P\) nicht theilbar sind) ist quadratischer \NFolio{E57a}{18}Rest oder Nichtrest, je nachdem die Anzahl der Factoren, welche Nichtreste sind, gerade oder ungerade ist.

Man kann auch noch ein anderes Kriterium aufstellen, um zu entscheiden, ob eine Function \(A\) quadratischer Rest oder Nichtrest von \(P\) ist. Theilt man nämlich sämmtliche \(p^{\pi}-1\) Functionen \(F\) in \(\frac{1}{2}(p^{\pi}-1)\) Paare von der Form \(F\), \(-F\), und nimmt aus jedem Paare willkürlich eine Function, so erhält man eine Gruppe von \(\frac{1}{2}(p^{\pi}-1)\) Functionen \(F\), deren Quadrate sämmtlich incongruent sind, und ebenso bilden die übrigen \(\frac{1}{2}(p^{\pi}-1)\) Functionen \(-F\) eine solche Gruppe. Nun bilde man die Producte aus jeder Function der einen Gruppe in die Function \(A\) und bezeichne mit \(\mu\) die Anzahl derjenigen unter diesen Producten, welche Functionen der andern Gruppe congruent sind; so ist leicht zu zeigen, dass
\[A^{\frac{1}{2}(p^{\pi}-1)}\equiv(-1)^{\mu}\Mod{P}\]
oder \(\left(\frac{A}{P}\right)=(-1)^{\mu}\) ist. Je nachdem also \(\mu\) gerade oder ungerade, ist \(A\) quadratischer Rest oder Nichtrest von \(P\).

\Head{\SecMark{E57a-s17}{17}17.}
Die Frage: „Von welchen Primfunctionen \(P\) ist eine gegebene Function \(A\) quadratischer Rest?”, welche für die Theorie der \emph{quadratischen Formen} (mit Functionen einer Variablen \(x\)) von Wichtigkeit ist, wird vermöge des vorigen Artikels auf den Fall reducirt, in welchem \(A\) eine Primfunction \(R\) (vom Grade \(\varrho\)) ist. Die analoge Frage in der Zahlentheorie wird bekanntlich durch den (zuerst von \Name{Gauss} bewiesenen) sogenannten Reciprocitäts-Satz von \Name{Legendre} beantwortet. Diese Analogie, welche sich bisher in allen Principien und Beweisen bewährt hat, lässt keinen Zweifel an der Existenz eines entsprechenden Satzes in unserer Theorie übrig. Dieses Theorem lautet in der That
\[\left(\frac{P}{R}\right)\left(\frac{R}{P}\right)=\left(\frac{-1}{p}\right)^{\pi.\varrho},\]
worin \(P\), \(R\) \emph{primäre} Primfunctionen resp. von den Graden \(\pi\), \(\varrho\) bedeuten, und \(\left(\frac{-1}{p}\right)=(-1)^{\frac{1}{2}(p-1)}\) das Zeichen von \Name{Legendre} ist. Der Fall, in welchem \(P\), \(R\) nicht primär sind, lässt sich unmittelbar auf diesen zurückführen. Denn bedeutet \(E\) irgend eine der \(p-1\) Einheiten, so ist stets \(\left(\frac{A}{EP}\right)=\left(\frac{A}{P}\right)\), wo \(A\) irgend eine durch \(P\) nicht theilbare Function ist; und ausserdem ist \(\left(\frac{E}{P}\right)=\left(\frac{e}{p}\right)^{\pi}\), \NFolio{E57a}{19}wo \(e\) eine Zahl \(\equiv E\Mod{p}\) und \(\left(\frac{e}{p}\right)\) das Zeichen von \Name{Legendre} ist. Beide Sätze sind leicht zu beweisen.

Der Beweis unseres Theorems kann ganz analog dem fünften \Name{Gauss}schen für den Satz von \Name{Legendre} geführt werden und stützt sich dann auf das am Schlusse des vorigen Artikels bewiesene Lemma. Man betrachtet die vollständigen Systeme incongruenter Functionen (mit Ausnahme derer, welche \(\equiv 0\) sind) in Bezug auf die drei Moduli \(P\), \(R\), \(PR\), und wählt dazu immer die incongruenten Functionen, deren Grade kleiner sind als der des entsprechenden Modul. Jedes dieser drei Systeme theilt man in zwei Gruppen von gleich viel Gliedern ein, deren erstere sämmtliche Functionen \(F\) enthält, deren höchster Coefficient einer der Zahlen \(1\), \(2\), \(\ldots\frac{1}{2}(p-1)\) congruent ist, während die andere Gruppe die übrigen Functionen \(-F\) enthält, deren höchster Coefficient einer der Zahlen \(-1\), \(-2\), \(\ldots -\frac{1}{2}(p-1)\) congruent ist. Die weitere Eintheilung der beiden Gruppen des dritten Systems, welches sich auf den Modulus \(PR\) bezieht, in jedesmal acht Classen mit Bezug auf die Moduli \(P\), \(R\) und die Schlussfolgerungen daraus bis zu dem letzten Resultat hin, in welchem der Beweis des Theorems enthalten ist, sind denen der citirten Abhandlung von \Name{Gauss} so ähnlich, dass die vollständige Durchführung Niemandem entgehen kann. Und hiermit wollen wir diesen Theil unserer Theorie verlassen, da seine weitere Entwicklung sich von selbst ergiebt.

\ShortRule
\Head{\SecMark{E57a-h175}{Bestimmung der Primfunctionen}Bestimmung der Primfunctionen.}
\Head{\SecMark{E57a-s18}{18}18.}
Sei \(P\) eine Primfunction vom Grade \(\pi\), \(A\) eine beliebige Function; bildet man die unendliche Reihe \(A\), \(A^p\), \(A^{p^2}\), \(A^{p^3}\ldots\), so muss es natürlich geschehen, dass ein Glied \(A^{p^{m+n}}\) einem frühern Gliede \(A^{p^m}\) nach dem Modul \(P\) congruent ist (im Fall \(A\) der Null oder einer Einheit congruent ist, wird schon \(A^p\equiv A\Mod{P}\)); da ferner allgemein \(A^{p^{\pi}}\equiv A\Mod{P}\) ist, so kann man annehmen, dass \(m<\pi\) ist; erhebt man daher die Congruenz \(A^{p^{m+n}}\equiv A^{p^m}\) zur Potenz \(p^{\pi-m}\), so ergiebt sich leicht \(A^{p^n}\equiv A\Mod{P}\). Sei nun \(\varrho>0\) der niedrigste Werth von \(n\), für welchen dies eintritt, so wollen wir sagen: die Function \(A\) \emph{passt} zur Zahl \(\varrho\). Dann sind die \(\varrho\) Functionen
\[A,\quad A^p,\quad A^{p^2},\quad\ldots\quad A^{p^{\varrho-1}}\tag{\(\mathfrak{A}\).}\] \NFolio{E57a}{20}sämmtlich incongruent, denn aus \(A^{p^{m+n}}\equiv A^{p^m}\) würde wieder \(A^{p^n}\equiv A\) folgen. Daraus ergiebt sich dann leicht, dass, wenn \(A^{p^n}\equiv A\) ist, \(n\) nothwendig durch \(\varrho\) theilbar sein muss. Also ist jedenfalls \(\varrho\) ein Divisor von \(\pi\).

Es fragt sich nun: Passen zu jedem Divisor \(\varrho\) von \(\pi\) wirklich Functionen? und wieviele? --- Zunächst leuchtet ein, dass die Anzahl der (incongruenten) Functionen, welche zu \(\varrho\) passen, ein Multiplum \(\varrho.\psi(\varrho)\) von \(\varrho\) sein muss (die Null vorläufig nicht ausgeschlossen). Denn wenn \(A\) zu \(\varrho\) passt, so passen auch die \(\varrho\) in dem Complex (\(\mathfrak{A}\).) enthaltenen Functionen zu \(\varrho\); ebenso die \(\varrho\) Functionen
\[B, B^p, B^{p^2},\ldots B^{p^{\varrho-1}},\tag{\(\mathfrak{B}\).}\]
wenn \(B\) zu \(\varrho\) passt; und endlich sind zwei solche Complexe (\(\mathfrak{A}\).) und (\(\mathfrak{B}\).) entweder ganz identisch, oder ganz verschieden in Bezug auf den Modulus \(P\).

Ferner ist klar, dass alle zu \(\varrho\) passenden Functionen unter den Wurzeln der Congruenz
\[y^{p^{\varrho}}\equiv y\Mod{P}\]
zu suchen sind, und jede Wurzel dieser Congruenz passt zu einem bestimmten Divisor von \(\varrho\). Endlich hat diese Congruenz in der That \(p^{\varrho}\) incongruente Wurzeln, was sich unmittelbar daraus ergiebt, dass \(y^{p^{\pi}}-y\) algebraisch durch \(y^{p^{\varrho}}-y\) theilbar ist. Und da unter diesen \(p^{\varrho}\) Wurzeln auch sämmtliche Functionen enthalten sind, die zu einem beliebigen Divisor \(\delta\) von \(\varrho\) passen, so ergiebt sich die Gleichung:
\[\sum\delta.\psi(\delta)=p^{\varrho},\]
wo sich das Summenzeichen auf sämmtliche Divisoren \(\delta\) von \(\varrho\) bezieht. Stellt man nun diese Gleichung für jeden Divisor \(\varrho\) von \(\pi\) auf, so erhält man offenbar ebensoviel Gleichungen, als unbekannte Zahlen \(\psi(\delta)\) zu bestimmen sind. Für den Fall, dass \(\pi\) eine Potenz \(a^{\alpha}\) einer Primzahl \(a\) ist, ergiebt sich die Auflösung unmittelbar; denn dann ist, wenn \(\alpha'\) eine der Zahlen \(1\), \(2\), \(3\ldots\alpha\) bedeutet,
\[\begin{aligned} 1.\psi(1)+a.\psi(a)+\cdots+a^{\alpha'}.\psi(a^{\alpha'})&=p^{a^{\alpha'}}\\ 1.\psi(1)+a.\psi(a)+\cdots+a^{\alpha'-1}\psi(a^{\alpha'-1})&=p^{a^{\alpha'-1}}\end{aligned}\]
folglich \(a^{\alpha'}.\psi(a^{\alpha'})=p^{a^{\alpha'}}-p^{a^{\alpha'-1}}\) die Anzahl der incongruenten Functionen, welche zu dem Divisor \(a^{a'}\)\Sic{e057} von \(\pi=a^{\alpha}\) passen.

Doch lässt sich auch die allgemeine Auflösung des Problems vermöge \NFolio{E57a}{21}des folgenden \emph{allgemeinen Theorems} leicht hinschreiben: Seien \(f(m)\) und \(F(m)\) zwei von der ganzen Zahl \(m\) in der Weise abhängige Functionen, dass die letztere gleich ist der Summe der Werthe der erstern für alle Divisoren von \(m\); so lässt sich umgekehrt \(f(m)\) als algebraische Summe einer Reihe von Werthen der Function \(F(m)\) darstellen. Seien \(a\), \(b\), \(c\ldots\) sämmtliche von einander verschiedenen Primzahlen, welche in \(m\) aufgehen, so ist
\[f(m)=F(m)-\sum F\left(\frac{m}{a}\right)+\sum F\left(\frac{m}{ab}\right)-\sum F\left(\frac{m}{abc}\right)+\cdots,\]
wo die Summenzeichen auf der rechten Seite sich der Reihe nach auf alle Combinationen zu 1, 2, 3 u. s. w. aus den Primzahlen \(a\), \(b\), \(c\ldots\) beziehen. Und es ist leicht zu sehen, dass dasselbe Theorem auch gilt, wenn die Functionen \(f\), \(F\) sich auf irgend welche Elemente \(m\) beziehen, denen jedesmal bestimmte andere Elemente nach denselben Principien entsprechen, wie die Divisoren einer ganzen Zahl dieser Zahl selbst entsprechen.

So folgt aus diesem Satze unmittelbar die Bestimmung der in der Zahlentheorie gebräuchlichen Function
\[\begin{aligned} \varphi(m)&=m-\sum\frac{m}{a}+\sum\frac{m}{ab}-\sum\frac{m}{abc}+\cdots\\ &=m\left(1-\frac{1}{a}\right)\left(1-\frac{1}{b}\right)\left(1-\frac{1}{c}\right)\cdots\end{aligned}\]
aus dem Satze \(\sum\varphi(\delta)=m\), wo \(\delta\) alle Divisoren von \(m\) zu durchlaufen hat.

Ebenso ergiebt sich aus dem in \Go{de-E57a-s10}{Art. 10} bewiesenen Satze \(\sum\varphi(N)=p^{\mu}\) die Umkehrung
\[\begin{aligned} \varphi(M)&=p^{\mu}-\sum p^{\mu-\alpha}+\sum p^{\mu-(\alpha+\beta)}-\sum p^{\mu-(\alpha+\beta+\gamma)}+\cdots\\ &=p^{\mu}\left(1-\frac{1}{p^{\alpha}}\right)\left(1-\frac{1}{p^{\beta}}\right)\left(1-\frac{1}{p^{\gamma}}\right)\cdots;\end{aligned}\]
denn in diesem Falle war \(F(M)=p^{\mu}\).

In unserm Falle haben wir \(f(m)=m.\psi(m)\) und \(F(m)=p^m\), und es ergiebt sich also
\[m.\psi(m)=p^m-\sum p^{\frac{m}{a}}+\sum p^{\frac{m}{ab}}-\sum p^{\frac{m}{abc}}+\cdots\]
als die Anzahl der nach dem Modul \(P\) incongruenten Functionen, welche zu dem Divisor \(m\) des Grades \(\pi\) von \(P\) passen; und hier bezeichnen wieder \(a\), \(b\), \(c\ldots\) sämmtliche von einander verschiedene Primzahlen, welche in \(m\) aufgehen.

\NFolio{E57a}{22}Die Unabhängigkeit dieses Ausdrucks von dem Multiplum \(\pi\) der Zahl \(m\) und der besondern Natur der Primfunction \(P\) lässt vermuthen, dass derselbe eine allgemeinere Bedeutung hat, was sich auch bald herausstellen wird.

\Head{\SecMark{E57a-s19}{19}19.}
\emph{Satz:} Die Function \(x^{p^{\pi}}-x\) ist nach dem Modul \(p\) congruent dem Producte aus allen primären incongruenten Primfunctionen, deren Grade Divisoren von \(\pi\) sind.~---

\emph{Beweis:} 1) Die vorgelegte Function kann keine einander congruenten Factoren enthalten, da ihre Derivirte einer Einheit congruent ist.

2) Sie ist durch jede Primfunction \(R\) theilbar, deren Grad \(\varrho\) ein Divisor von \(\pi\) ist. Denn es ist \(x^{p^{\varrho}}\equiv x\Mod{R}\), und wenn man beide Seiten immer wieder zur Potenz \(p^{\varrho}\) erhebt
\[x\equiv x^{p^{\varrho}}\equiv x^{p^{2\varrho}}\equiv\cdots\equiv x^{p^{\pi}}\Mod{R}.\]

3) Sie kann keinen Primfactor von höherm Grade als \(\pi\) enthalten. Denn bezeichnet \(f(x)\) eine beliebige Function, so ist, wie leicht zu zeigen, für jede positive ganze Zahl \(h\):
\[f(x)^{p^h}\equiv f(x^{p^h})\Mod{p}.\]
Ist nun \(Q\) irgend ein Primfactor von \(x^{p^{\pi}}-x\), so ist also
\[f(x)^{p^{\pi}}\equiv f(x^{p^{\pi}})\equiv f(x)\Mod{Q};\]
mithin sind alle in Bezug auf \(Q\) incongruenten Functionen \(f(x)\) Wurzeln der Congruenz \(y^{p^{\pi}}\equiv y\Mod{Q}\), und folglich kann die Anzahl dieser in Bezug auf \(Q\) incongruenten Functionen nicht grösser als \(p^{\pi}\), folglich der Grad von \(Q\) nicht grösser als \(\pi\) sein.

4) Der Grad jedes Primfactors von \(x^{p^{\pi}}-x\) ist ein Divisor von \(\pi\). Denn es folgt aus 3), dass die Function \(x\) in Bezug auf eine Primfunction \(Q\) vom Grade \(\mu\) zur Zahl \(\mu\) selbst passt (so dass die \(\mu\) Functionen \(x\), \(x^p\), \(x^{p^2}\), \(\ldots x^{p^{\mu-1}}\) in Bezug auf \(Q\) incongruent sind); ist daher \(x^{p^{\pi}}\equiv x\Mod{Q}\), so muss \(\mu\) ein Divisor von \(\pi\) sein.

5) Die Function \(x^{p^{\pi}}-x\) enthält daher alle Primfunctionen, deren Grade Divisoren von \(\pi\) sind, und nur solche, ferner jede nur ein Mal, und da ihr höchster Coefficient \(\equiv 1\Mod{p}\) ist, so ist sie dem Producte aus allen primären Primfunctionen congruent, deren Grade Divisoren von \(\pi\) sind. W. Z. B. W.

\NFolio{E57a}{23}\Head{\SecMark{E57a-s20}{20}20.}
Bezeichnet man daher die Anzahl der primären Primfunctionen von irgend einem Grade \(\varrho\) mit \(\psi(\varrho)\), so ist
\[\sum\varrho.\psi(\varrho)=p^{\pi},\]
worin sich das Summenzeichen auf alle Divisoren \(\varrho\) der Zahl \(\pi\) bezieht. Vergleicht man diese Formel mit der im \Go{de-E57a-s18}{Art. 18}, wo die allgemeine Auflösung solcher Gleichungen gelehrt ist, so ergiebt sich, dass die Function \(\psi\) hier wie dort für gleiche Argumente stets denselben Werth hat; und es ist nun auch nicht schwer, die Identität der Bedeutung derselben in beiden Untersuchungen nachzuweisen.

Zunächst ziehen wir aus der im \Go{de-E57a-s18}{Art. 18} entwickelten Form für \(m.\psi(m)\) den Schluss, dass es in der That Primfunctionen von jedem Grade \(m\) giebt; denn wäre die rechte Seite \(=0\), so könnte man sie durch ihr letztes Glied \(p^{\frac{m}{abc\ldots}}\) dividiren, woraus folgen würde, dass die Zahl 1 als algebraische Summe einer Reihe von Potenzen einer Primzahl \(p(>1)\) darstellbar wäre, was unmöglich ist, da 1 nicht durch \(p\) theilbar ist; und negativ kann \(m.\psi(m)\) seiner Bedeutung nach nicht sein.

Sei nun \(P\) eine Primfunction vom Grade \(\pi\), und \(A\) eine Function, welche in Bezug auf den Modulus \(P\) zu dem Divisor \(\varrho\) von \(\pi\) passt. Dann sind die Coefficienten sämmtlicher Potenzen von \(y\) in dem Producte
\[(y-A)(y-A^p)(y-A^{p^2})\ldots(y-A^{p^{\varrho-1}})\]
nach dem Modulus \(P\) \emph{Zahlen} congruent. Denn jeder Coefficient ist eine symmetrische Function der \(\varrho\) Functionen \(A\), \(A^p\), \(\ldots A^{p^{\varrho-1}}\) und bleibt daher sich selbst congruent, wenn man \(x\) durch \(x^p\) ersetzt, d. h. er ist eine Wurzel der Congruenz \(y^p\equiv y\Mod{P}\). Mit andern Worten, diese Gruppe von \(\varrho\) Functionen, welche zu dem Divisor \(\varrho\) passen, bildet das vollständige Wurzelsystem einer Congruenz
\[R(y)\equiv 0\Mod{P}\]
vom Grade \(\varrho\), deren Coefficienten von \(x\) unabhängig sind. Umgekehrt lässt sich aber auch leicht zeigen, dass, wenn eine Congruenz, deren Coefficienten von \(x\) unabhängig sind, eine Wurzel \(A\) besitzt, welche zu dem Divisor \(\varrho\) von \(\pi\) passt, sie auch die übrigen \(\varrho-1\) Functionen \(A^p\), \(A^{p^2}\), \(\ldots A^{p^{\varrho-1}}\) zu Wurzeln haben muss (ein Satz, der sich leicht verallgemeinern lässt). Daraus folgt, dass \(R(y)\) nach dem Modul \(p\) nicht in Factoren niedrigern Grades zerlegt \NFolio{E57a}{24}werden kann, oder mit andern Worten, dass \(R(x)\) eine Primfunction vom Grade \(\varrho\) ist. Die identische Congruenz
\[y^{p^{\pi}}-y\equiv\prod(y-F)\Mod{P}\]
führt daher, wenn man die Factoren, welche eine Gruppe zusammengehöriger zu einer und derselben Zahl passender Functionen \(F\) bilden, jedesmal in einen Factor zusammenzieht, zur Zerlegung der Function \(y^{p^{\pi}}-y\) in ihre irreductibeln Factoren in Bezug auf den Modulus \(p\). Auf diese Weise ist der Zusammenhang der Betrachtungen des \Go{de-E57a-s18}{Art. 18} mit der Bestimmung der Anzahl der Primfunctionen vollständig dargelegt.

\Head{\SecMark{E57a-s21}{21}21.}
Sei nun \(M\) eine beliebige Function vom Grade \(\mu\) und zwar
\[M\equiv EA^aB^bC^c\ldots\Mod{p},\]
worin \(E\) eine Einheit, \(A\), \(B\), \(C\) etc. incongruente primäre Primfunctionen resp. von den Graden \(\alpha\), \(\beta\), \(\gamma\) etc. sind. Sei ferner \(\pi\) irgend eine durch sämmtliche Zahlen \(\alpha\), \(\beta\), \(\gamma\) etc. theilbare Zahl und \(P\) eine Primfunction vom Grade \(\pi\). Dann hat nach dem Vorhergehenden jede der Congruenzen
\[A(y)\equiv 0\Mod{P},\quad B(y)\equiv 0\Mod{P},\quad\text{etc.}\]
ebensoviel incongruente Wurzeln, als ihr Grad beträgt, und zwar ist der Grad die Zahl, zu welcher die Wurzeln passen. Daraus folgt, dass man stets eine \emph{identische} Congruenz von der Form
\[M(y)\equiv E\{\prod(y-A')\}^a\{\prod(y-B')\}^b\ldots\Mod{P}\]
aufstellen kann, in welcher
\[\prod(y-A')=(y-A')(y-A'^p)\ldots(y-A'^{p^{\alpha-1}})\]
und \(A'\) eine Function ist, welche zum Divisor \(\alpha\) von \(\pi\) passt.

\Head{\SecMark{E57a-s22}{22}22.}
Man kann endlich auch das Product aller primären Primfunctionen eines bestimmten Grades \(m\) isolirt darstellen, mit Hülfe eines Satzes, welcher dem im \Go{de-E57a-s18}{Art. 18} ohne Beweis angeführten analog ist und durch einen logarithmischen Uebergang leicht aus diesem abgeleitet werden kann. Dazu führt folgender Gedankengang. Sind \(a\), \(b\) zwei ganze positive Zahlen, und ist \(c<b\) der bei der Division von \(a\) durch \(b\) bleibende (nicht negative) Rest, so ist \(x^c-1\) der Rest, welcher bei der algebraischen Division von \(x^a-1\) durch \(x^b-1\) \NFolio{E57a}{25}bleibt; und dies bleibt auch noch richtig, wenn man für \(x\) eine beliebige positive ganze Zahl \(p\) einsetzt. Ist daher \(h\) der grösste gemeinschaftliche Theiler von \(a\), \(b\), so ist algebraisch \(x^h-1\) der grösste gemeinschaftliche Theiler von \(x^a-1\), \(x^b-1\); und ebenso ist im gewöhnlichen Sinne \(p^h-1\) der grösste gemeinschaftliche Theiler von \(p^a-1\), \(p^b-1\). Daraus folgt durch abermalige Anwendung desselben Satzes, dass algebraisch \(x^{p^h-1}-1\) der grösste gemeinschaftliche Theiler von \(x^{p^a-1}-1\), \(x^{p^b-1}-1\), und also auch \(x^{p^h}-x\) der grösste gemeinschaftliche Theiler von \(x^{p^a}-x\), \(x^{p^b}-x\) ist.

Sei nun \(m\) irgend eine positive ganze Zahl, welche durch keine andern Primzahlen als \(a\), \(b\), \(c\ldots\) theilbar ist, so folgt aus den vorhergehenden Principien, dass
\[(x^{p^m}-x):\prod(x^{p^{\frac{m}{a}}}-x)\times\prod(x^{p^{\frac{m}{ab}}}-x):\prod(x^{p^{\frac{m}{abc}}}-x)\times\cdots\]
eine ganze Function ist; hierin bezieht sich das Product-Zeichen \(\prod\) der Reihe nach auf die verschiedenen Combinationen zu 1, 2, 3 u. s. w.; und die mit einander abwechselnden Divisions- und Multiplicationszeichen beziehen sich jedesmal nur auf das zunächst folgende Product.

Nehmen wir nun hierin \(p\) als Primzahl an, so ergiebt sich aus den vorhergehenden Artikeln, dass die nach dem so eben bezeichneten Gesetze gebildete ganze Function in Bezug auf den Modul \(p\) congruent ist dem Producte aus allen incongruenten primären Primfunctionen vom Grade \(m\). Der Grad dieser Function ist, übereinstimmend mit \Go{de-E57a-s18}{Art. 18}, gleich
\[p^m-\sum p^{\frac{m}{a}}+\sum p^{\frac{m}{ab}}-\sum p^{\frac{m}{abc}}+\cdots\]

Die gemeinschaftliche Quelle des im \Go{de-E57a-s18}{Art. 18} angeführten und des analogen so eben benutzten Satzes ist folgende. Sei \(m\) irgend eine ganze Zahl; ferner \(a\), \(b\), \(c\), \(\ldots k\) sämmtliche von einander verschiedene in \(m\) aufgehende Primzahlen; man bilde zwei getrennte Complexe \(D\), \(D'\) von Divisoren der Zahl \(m\) nach folgendem Princip. In den Complex \(D\) nehme man zunächst alle Divisoren der Zahl \(m\) auf; in den Complex \(D'\) alle Divisoren von \(\frac{m}{a}\), alle Divisoren von \(\frac{m}{b}\) u. s. w.; dann wieder in den Complex \(D\) alle Divisoren von \(\frac{m}{ab}\), von \(\frac{m}{ac}\), von \(\frac{m}{bc}\) u. s. w.; dann wieder in den Complex \(D'\) alle Divisoren von \(\frac{m}{abc}\) u. s. w., bis man endlich auch alle Divisoren von \(\frac{m}{abc\ldots k}\) entweder in den Complex \(D\) oder in den Complex \(D'\) aufgenommen hat, je \NFolio{E57a}{26}nachdem die Anzahl der Primzahlen \(a\), \(b\), \(c\), \(\ldots k\) eine gerade oder ungerade ist. Dann ist leicht zu zeigen, dass jeder Divisor der Zahl \(m\) eben so oft in dem einen wie in dem andern Complex vorkommt, mit Ausnahme des Divisors \(m\) selbst, der lediglich und nur ein einziges Mal in dem Complex \(D\) vorkommt. Es bedarf nur eines Blickes, um hieraus die Umkehrungen der Gleichungen
\[\sum f(\delta)=F(m)\text{ oder }\prod f(\delta)=F(m)\]
abzuleiten, in welchen das Summen- oder Product-Zeichen \(\sum\) oder \(\prod\) sich auf sämmtliche Divisoren \(\delta\) einer \emph{beliebigen} Zahl \(m\) bezieht; diese Auflösungen sind in den Formeln
\[f(m)=F(m)-\sum F\left(\frac{m}{a}\right)+\sum F\left(\frac{m}{ab}\right)-\text{etc.}\]
oder
\[f(m)=F(m):\prod F\left(\frac{m}{a}\right)\times\prod F\left(\frac{m}{ab}\right):\ldots\]
enthalten.

Göttingen, im October 1856.

\selectlanguage{german}\frenchspacing
\UnitStart{E57b}{1}{1857b. Kreistheilungs-Gleichungen}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~27--30}
\NFolio{E57b}{27}\ChapTitle{Beweis für die Irreductibilität der Kreistheilungs-Gleichungen.}
\Center{(Von Herrn \Name{Dedekind} in Göttingen.)}
Nachdem \Name{Gauss} zuerst die Irreductibilität der Gleichung \(\frac{x^p-1}{x-1}=0\) für den Fall bewiesen hatte, dass \(p\) eine Primzahl ist, lag es nahe, einen ähnlichen Satz zu vermuthen, welcher sich auf die Theilung des Kreisumfangs in eine beliebige Anzahl \(m\) gleicher Theile bezieht. Dieser Satz wird so lauten:

\emph{„Die Gleichung vom Grade \(\varphi(m)\), welche sämmtliche \(\varphi(m)\) primitive Wurzeln der Gleichung \(x^m=1\) zu Wurzeln hat, ist irreductibel.”}

Dem Beweise von \Name{Gauss} folgte zunächst eine Reihe anderer von \Name{Kronecker}, \Name{Schönemann}, \Name{Eisenstein}, die auf wesentlich verschiedenen Principien beruhen, sich aber sämmtlich auf denselben einfachsten Fall beziehen, in welchem \(m\) eine Primzahl ist. Doch sieht man leicht, dass diese Principien auch noch auf den Fall anwendbar sind, in welchem \(m\) nur durch eine einzige Primzahl theilbar, also eine Potenz dieser Primzahl ist, und namentlich wurden die Beweise von \Name{Kronecker} und \Name{Eisenstein} in diesem Sinne von \Name{Serret} verallgemeinert. Allein diese Principien reichen nicht mehr aus, sobald die Zahl \(m\) durch mehrere Primzahlen theilbar ist, weil dann die in Rede stehende Gleichung in verschiedener Hinsicht einen wesentlich andern Charakter annimmt. Auf diesen Punct hat zuerst \Name{Kronecker} in einer Abhandlung aufmerksam gemacht, welche zugleich den ersten Beweis des obigen und zwar noch verallgemeinerten Theorems enthält. Obgleich nun dieser Satz für die algebraische Auflösung der Gleichung \(x^m=1\) nicht gerade erforderlich ist, da diese bekanntlich immer auf den Fall zurückgeführt werden kann, in welchem \(m\) die Potenz einer einzigen Primzahl ist, so verdient doch vielleicht ein neuer Beweis desselben, der sich durch seine Einfachheit auszeichnet, die Aufmerksamkeit derjenigen Mathematiker, welche sich mit diesem Theile der Algebra beschäftigen.

\Head{\SecMark{E57b-s1}{1}1.}
Der neue Beweis stützt sich auf elementare Sätze über die Congruenzen höherer Grade, und ich werde mich in dieser Beziehung auf den vorstehenden \NFolio{E57b}{28}Aufsatz über die Theorie derselben berufen; ausserdem benutze ich noch den folgenden zuerst von \Name{Schönemann} bewiesenen Satz: Ist
\[f(x)=(x-\alpha)(x-\beta)\ldots(x-\lambda)\]
eine ganze rationale Function mit reellen ganzzahligen Coefficienten, \(p\) eine absolute Primzahl, und
\[f_1(x)=(x-\alpha^p)(x-\beta^p)\ldots(x-\lambda^p);\]
so sind die Coefficienten dieser letztern Function ebenfalls ganze reelle Zahlen und zwar den entsprechenden Coefficienten von \(f(x)\) congruent nach dem Modulus \(p\), in Zeichen
\[f_1(x)\equiv f(x)\Mod{p}.\]
Für den directen Beweis dieses Satzes, welcher eigentlich nur eine sehr specielle algebraische Anwendung der genannten Theorie der höhern Congruenzen ist, mag hier folgende Bemerkung genügen. Sieht man \(\alpha\), \(\beta\), \(\ldots\lambda\) als ganz unbestimmte Grössen an, und bezeichnet mit \(A\) und \(A_1\) irgend zwei einander entsprechende Coefficienten der beiden Functionen \(f(x)\) und \(f_1(x)\), so leuchtet ein, dass man \(A^p=A_1+pA_2\) setzen kann, worin \(A_1\) und \(A_2\) ganze, ganzzahlige und zugleich symmetrische Functionen von \(\alpha\), \(\beta\), \(\ldots\lambda\) und folglich auch (nach dem Fundamentalsatze über die Transformation symmetrischer Functionen) ganze und ganzzahlige Functionen der Coefficienten \(A\) von \(f(x)\) sind. Sind daher diese Coefficienten ganze reelle Zahlen, so erhält man \(A^p\equiv A_1\Mod{p}\), und nach dem \Name{Fermat}'schen Satze also auch \(A\equiv A_1\Mod{p}\), was zu beweisen war.

\Head{\SecMark{E57b-s2}{2}2.}
Es sei nun \(\alpha\) irgend eine primitive Wurzel der Gleichung \(x^m=1\) und \(f(x)\) der durch \(x-\alpha\) theilbare irreductibele Factor \Sic{e032}\(x^m-1\), dessen rationale Coefficienten sämmtlich ganze Zahlen sein müssen, wenn der der höchsten Potenz von \(x\) gleich Eins angenommen wird (Disqu. Arithm. Art. 42). Der zu beweisende Satz ist dann identisch mit dem folgenden: \emph{„Die Gleichung \(f(x)=0\) hat zu Wurzeln sämmtliche \(\varphi(m)\) primitive \(m^{\text{te}}\) Wurzeln der Einheit, und keine andern.”} Der Beweis des letztern Theils dieses Satzes hat keine Schwierigkeit, soll aber doch der Vollständigkeit halber hier nicht übergangen werden. Ist \(\alpha^r\) irgend eine Wurzel der Gleichung \(f(x)=0\) --- und in dieser Form sind ja alle ihre Wurzeln enthalten --- so folgt in bekannter Weise aus der Irreductibilität von \(f(x)\), dass jedes Glied der Reihe \(\alpha^r\), \(\alpha^{r^2}\), \(\alpha^{r^3}\ldots\) eine Wurzel der Gleichung ist, und dass in dieser Reihe früher \NFolio{E57b}{29}oder später einmal ein Glied \(\alpha^{r^n}\) kommen muss, welches \(=\alpha\) ist; daraus folgt aber \(r^n\equiv 1\Mod{m}\), und es ist daher \(r\) relative Primzahl gegen \(m\), und folglich \(\alpha^r\) ebenfalls eine \emph{primitive} \(m^{\text{te}}\) Wurzel der Einheit.

Ungleich schwieriger ist der Nachweis des ersten Theils, dass nämlich umgekehrt jede primitive \(m^{\text{te}}\) Wurzel der Einheit (d. h. jedes \(\alpha^r\), wenn \(r\) relative Primzahl gegen \(m\) ist) der Gleichung \(f(x)=0\) genügt; doch kann man das Problem sogleich auf den einfachsten Fall reduciren, in welchem \(r\) eine absolute Primzahl ist, die natürlich nicht in \(m\) aufgehen darf. Ist nämlich bewiesen, dass \(\alpha^r\), \(\alpha^s\) der Gleichung \(f(x)=0\) genügen, so muss auch \(\alpha^{r.s}\) ihr genügen; denn da der Annahme nach \(\alpha\) der rationalen Gleichung \(f(x^r)=0\) genügt, so muss ihr auch jede andere Wurzel \(\alpha^s\) der irreductibeln Gleichung \(f(x)=0\) genügen. Offenbar braucht also nur noch gezeigt zu werden, dass jedes \(\alpha^p\) der Gleichung \(f(x)=0\) genügt, wenn \(p\) eine absolute Primzahl ist, welche nicht in \(m\) aufgeht.

\Head{\SecMark{E57b-s3}{3}3.}
Um dies zu beweisen, bemerken wir, dass die Wurzeln der irreductibeln Gleichung \(f_1(x)=0\), welcher \(\alpha^p\) genügt, mit den \(p^{\text{ten}}\) Potenzen der Wurzeln der Gleichung \(f(x)=0\) übereinstimmen müssen; denn da \(\alpha^p\) ebensowohl eine rationale Function von \(\alpha\), wie umgekehrt \(\alpha\) von \(\alpha^p\) ist (nämlich \(=(\alpha^p)^{p'}\), wenn \(pp'\equiv 1\Mod{m}\)), so müssen die Grade der beiden Functionen \(f(x)\) und \(f_1(x)\) einander gleich sein. Setzt man daher
\[f(x)=(x-\alpha)(x-\beta)\ldots(x-\lambda),\]
so ist
\[f_1(x)=(x-\alpha^p)(x-\beta^p)\ldots(x-\lambda^p)\]
und folglich nach dem oben bewiesenen Satze von \Name{Schönemann}
\[f_1(x)\equiv f(x)\Mod{p}.\]
Und aus dieser \emph{Congruenz} zwischen den beiden Functionen \(f(x)\) und \(f_1(x)\) folgt auch ihre \emph{Identität}. Denn nehmen wir an, die beiden irreductibeln Functionen \(f(x)\) und \(f_1(x)\) sind nicht identisch, so können sie auch keinen gemeinschaftlichen Factor haben, und folglich ist \(x^m-1\) durch ihr Prodnct\Sic{e033} theilbar, da \(x^m-1\) sowohl durch \(f(x)\) als auch durch \(f_1(x)\) theilbar ist. Es wäre daher \(x^m-1\) einem Producte von Factoren gleich, unter denen mindestens zwei einander nach dem Modulus \(p\) congruent wären. Dann müsste (zufolge \Go{de-E57a-s6}{Art. 6} des vorstehenden Aufsatzes über die höhern Congruenzen) die \NFolio{E57b}{30}Function \(x^m-1\) mit ihrer ersten Derivirten \(mx^{m-1}\) nach dem Modulus \(p\) gemeinschaftliche Divisoren haben; da aber \(m\) nicht durch \(p\) theilbar, und folglich \(mx^{m-1}\) auch nicht \(\equiv 0\Mod{p}\) ist, so hat \(mx^{m-1}\) nach dem Modulus \(p\) nur solche primäre Primfactoren, welche \(\equiv x\) sind; und offenbar hat \(x^m-1\) keinen solchen Primfactor nach dem Modulus \(p\), da sonst für \(x\equiv 0\) auch \(x^m-1\equiv 0\) werden müsste, was ja nicht der Fall ist.

Mithin sind die beiden Functionen \(f(x)\) und \(f_1(x)\) identisch; jedes \(\alpha^p\) und folglich auch jedes \(\alpha^r\) genügt also einer und derselben irreductibeln Gleichung \(f(x)=0\), wenn \(r\) relative Primzahl gegen \(m\) ist. W. Z. B. W.

Göttingen, im October 1856.

\selectlanguage{german}\frenchspacing
\UnitStart{E59}{1}{1859. Mathematische Mittheilungen}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~4 (1859), pp.~346--365}
\NFolio{E59}{346}\ChapTitle{Mathematische Mittheilungen}
\Center{von Dr. Richard Dedekind.}
\Head{\SecMark{E59-h220}{I. Ableitung der allgemeinen Form der Kugelfunctionen}I. Ableitung der allgemeinen Form der Kugelfunctionen.}
\Head{\SecMark{E59-s1}{1}1.}
Dieses Problem ist auf verschiedene Arten von Laplace, Jacobi, Dirichlet behandelt; im Folgenden soll ein mehr elementarer Weg eingeschlagen werden. Wir gehen von nachstehender Definition aus: „Unter einer Kugelfunction \(n^{\text{ter}}\) Ordnung wird jede ganze rationale Function \(Y\) der drei Kugelcoordinaten
\[\cos\Theta,\quad \sin\Theta \cos\varphi,\quad \sin\Theta \sin\varphi.\text{\Sic{e034}}\]
verstanden, welche der partiellen Differentialgleichung
\[n(n+1)\sin\Theta\cdot Y+\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}=0\tag{I}\] \NFolio{E59}{347}Genüge leistet.“ Bekanntlich ist dann sowohl \(v=\varrho^nY\), als auch \(v=\varrho^{-(n+1)}Y\) eine Lösung der Differentialgleichung
\[\sin\Theta\cdot\frac{d}{d\varrho}\left(\varrho^2\frac{dv}{d\varrho}\right)+\frac{d}{d\Theta}\left(\sin\Theta\frac{dv}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2v}{d\varphi^2}=0,\tag{II}\]
oder, als Function der drei rechtwinkligen Parallelcoordinaten \(\xi=\varrho \cos\Theta\), \(\eta=\varrho \sin\Theta \cos\varphi\), \(\zeta=\varrho \sin\Theta \sin\varphi\) angesehen, eine Lösung der Gleichung
\[\frac{d^2v}{d\xi^2}+\frac{d^2v}{d\eta^2}+\frac{d^2v}{d\zeta^2}=0.\tag{III}\]
Wir wollen indessen lediglich die Gleichung (I) unserer Untersuchung zu Grunde legen.

\Head{\SecMark{E59-s2}{2}2.}
Da \(Y\) eine ganze rationale Function von \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), also eine Summe von Gliedern der Form
\[\mathrm{Const}\cdot \cos\Theta^{\alpha}\sin\Theta^{\beta+\gamma}\cos\varphi^{\beta}\sin\varphi^{\gamma}\]
sein soll, worin \(\alpha\), \(\beta\), \(\gamma\) ganze positive Zahlen oder Null sind, eine solche Function aber in Folge der Identität
\[\cos\Theta^2+(\sin\Theta \cos\varphi)^2+(\sin\Theta \sin\varphi)^2=1\]
auf unendlich viele verschiedene Arten umgeformt werden kann, ohne diesen Charakter zu verlieren, so ist es zweckmässig, zunächst eine \Sp{Normalform} festzusetzen, in welche jede solche Function stets, und auch nur auf eine einzige Weise, gebracht werden kann, und welche umgekehrt auch keine andern als solche Functionen enthält.

Zu einer solchen Darstellungsform gelangen wir leicht durch die folgende Bemerkung. Aus den Formeln für die Umwandlung der Producte \(2\sin a\sin b\), \(2\cos a\cos b\), \(2\sin a\cos b\) in eine Summe zweier Cosinus \NFolio{E59}{348}oder Sinus ergiebt sich bekanntlich, dass man stets, je nachdem \(\gamma\) gerade oder ungerade ist,
\[\cos\varphi^{\beta}\sin\varphi^{\gamma}=a\cos(\beta+\gamma)\varphi+a_1\cos(\beta+\gamma-2)\varphi+a_2\cos(\beta+\gamma-4)\varphi+\ldots\]
oder
\[\cos\varphi^{\beta}\sin\varphi^{\gamma}=b\sin(\beta+\gamma)\varphi+b_1\sin(\beta+\gamma-2)\varphi+b_2\sin(\beta+\gamma-4)\varphi+\ldots\]
setzen kann, worin \(a\), \(a_1\), \(a_2\), \(\ldots\) und \(b\), \(b_1\), \(b_2\ldots\) bestimmte Zahlcoefficienten bedeuten. Da nun ferner
\[\sin\Theta^{\beta+\gamma}=(1-\cos\Theta^2)\sin\Theta^{\beta+\gamma-2}=(1-\cos\Theta^2)^2\sin\Theta^{\beta+\gamma-4}=\ldots\]
ist, so leuchtet ein, dass man jedes einzelne Glied einer rationalen ganzen Function von \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), und folglich auch die ganze Function selbst in die Form
\[\sum_{s=0}^{s=k}(y_s\cos s\varphi+z_s\sin s\varphi)\sin\Theta^s\tag{1}\]
bringen kann, wo \(y_s\) und \(z_s\) rationale ganze Functionen von \(\cos\Theta\) sind, und \(k\) den grössten Werth von \(\beta+\gamma\) bedeutet.

Dass eine rationale ganze Function von \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\) nur auf eine einzige Weise in diese Form gebracht werden kann, d. h. dass zwei solche Summen von der vorstehenden Form (1) nur dann identisch sein können, wenn die einzelnen Glieder, also auch die Functionen \(y_s\), \(z_s\) der einen Summe mit den entsprechenden der andern Summe identisch sind, ist bekannt und lässt sich am kürzesten durch Multiplication mit \(\cos s\varphi.d\varphi\), oder mit \(\sin s\varphi.d\varphi\) und Integration zwischen den Grenzen \(0\) und \(2\pi\) beweisen.

Dass endlich umgekehrt jede solche Summe von der Form (1) auch eine ganze rationale Function von \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\) ist, folgt unmittelbar aus dem Moivre'schen Satze
\NFolio{E59}{349}\[\sin\Theta^s\cos s\varphi+i\sin\Theta^s\sin s\varphi=(\sin\Theta \cos\varphi+i\sin\Theta \sin\varphi)^s,\]
worin \(i=\sqrt{-1}\) ist.

Also ist die Form (1) eine solche oben verlangte Normalform.

\Head{\SecMark{E59-s3}{3}3.}
Wir haben jetzt die allgemeinste Form der rationalen ganzen Functionen \(y_s\), \(z_s\) von \(\cos\Theta\) zu suchen, für welche der Ausdruck (1) eine Kugelfunction \(n^{\text{ter}}\) Ordnung wird, d. h. der Differentialgleichung (I) genügt. Bezeichnen wir zur Abkürzung \(\cos\Theta\), so weit diese Grösse in den Functionen \(y_s\), \(z_s\) vorkommt, mit \(x\), so dass also \(dx=-\sin\Theta.d\Theta\), und unterwerfen wir den Ausdruck (1) der Differentialgleichung (I), so erhalten wir (da nach dem Vorhergehenden der Coefficient von \(\cos s\varphi\), so wie der von \(\sin s\varphi\) in der entstehenden Gleichung für sich \(=0\) sein muss) das Resultat, dass die beiden rationalen ganzen Functionen \(y_s\), \(z_s\) von \(x=\cos\Theta\) Lösungen der linearen Differentialgleichung \(2^{\text{ter}}\) Ordnung
\[[n(n+1)-s(s+1)]u-2(s+1)x\frac{du}{dx}+(1-x^2)\frac{d^2u}{dx^2}=0\quad[s]\]
sein müssen. Und umgekehrt leuchtet ein, dass dann der Ausdruck (1) eine Kugelfunction \(n^{\text{ter}}\) Ordnung sein wird.

Diese Differentialgleichung \([s]\) wollen wir nun untersuchen, dabei aber auch die Fälle betrachten, in welchen \(s\) eine \Sp{negative} ganze Zahl ist, während wir \(n\) stets als ganze positive Zahl oder Null voraussetzen. Durch Differentiation der Gleichung \([s]\) erhalten wir
\[[n(n+1)-(s+1)(s+2)]\frac{du}{dx}-2(s+2)x\frac{d^2u}{dx^2}+(1-x^2)\frac{d^3u}{dx^3}=0,\] \NFolio{E59}{350}woraus unmittelbar der Satz folgt: Genügt \(u\) der Gleichung \([s]\), so genügt \(\frac{du}{dx}\) der Gleichung \([s+1]\), und folglich \(\frac{d^ru}{dx^r}\) der Gleichung \([s+r]\), wenn \(r\) eine beliebige ganze positive Zahl bedeutet.

Nun finden wir aber für \(s=-(n+1)\), dass das allgemeine Integral der Gleichung
\[2nx\frac{du}{dx}+(1-x^2)\frac{d^2u}{dx^2}=0\quad[-(n+1)]\]
die Function
\[c\int(x^2-1)^ndx+c_1\]
ist, folglich ist nach dem eben bewiesenen Satze
\[c\frac{d^{n+s}(x^2-1)^n}{dx^{n+s}}=cD^{n+s}(x^2-1)^n\]
eine Lösung der Gleichung \([s]\), und zwar ist diese Lösung eine ganze rationale Function von \(x\). Sie gilt für alle ganzen Zahlwerthe von \(s\) zwischen \(-n\) und \(+n\).

Jetzt soll noch bewiesen werden, dass für alle ganzen Zahlwerthe von \(s\) zwischen \(0\) und \(+n\) jede rationale ganze Auflösung der Gleichung \([s]\) in der eben gefundenen Form enthalten ist. Denn, wenn \(y\) und \(z\) irgend zwei von Null verschiedene Lösungen der Gleichung \([s]\) sind, also
\[\begin{gathered}[n(n+1)-s(s+1)]y-2(s+1)x\frac{dy}{dx}+(1-x^2)\frac{d^2y}{dx^2}=0\\ [n(n+1)-s(s+1)]z-2(s+1)x\frac{dz}{dx}+(1-x^2)\frac{d^2z}{dx^2}=0\end{gathered}\]
ist, so folgt hieraus unmittelbar
\[-2(s+1)x\left\{z\frac{dy}{dx}-y\frac{dz}{dx}\right\}+(1-x^2)\left\{z\frac{d^2y}{dx^2}-y\frac{d^2z}{dx^2}\right\}=0,\]
und da
\NFolio{E59}{351}\[z\frac{d^2y}{dx^2}-y\frac{d^2z}{dx^2}=\frac{d}{dx}\left\{z\frac{dy}{dx}-y\frac{dz}{dx}\right\}\]
ist, so erhält man durch Integration
\[z\frac{dy}{dx}-y\frac{dz}{dx}=\frac{\mathrm{Const}}{(x^2-1)^{s+1}}.\]
Sind nun \(y\) und \(z\) ganze rationale Functionen von \(x\), und ist \(s\) eine der Zahlen \(0\), \(1\), \(2\), \(\ldots n\), so kann diese Gleichung nur bestehen, wenn \(\mathrm{Const}=0\) ist; daraus folgt
\[z\frac{dy}{dx}=y\frac{dz}{dx},\quad z=\mathrm{Const}.y,\]
was zu beweisen war.

Da auf diese Weise die allgemeinste Form der Functionen \(y_s\), \(z_s\) für ein positives \(s\eqqless n\) gefunden ist, so fragt sich nur noch, ob auch für \(s>n\) ganze rationale Lösungen der Gleichung \([s]\) existiren. Nimmt man an, dass \(r\) der Grad einer solchen Lösung sei, so erhält man unmittelbar durch Einsetzen in die Differentialgleichung \([s]\) und Vergleichung der Coefficienten von \(x^r\) die Gleichung
\[n(n+1)-s(s+1)-2(s+1)r-r(r-1)=0\]
oder
\[n(n+1)-(r+s)(r+s+1)=0,\]
woraus
\[r+s=n\text{ oder }=-(n+1)\]
folgt. Ist daher \(s>n\), so würde in beiden Fällen \(r\) negativ ausfallen; also existirt keine solche Lösung.

Auf diese Weise haben wir als die allgemeinste Form einer Kugelfunction \(n^{\text{ter}}\) Ordnung
\[Y=\sum_{s=0}^{s=n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)D^{n+s}(x^2-1)^n\cdot \sin\Theta^s\]
gefunden, in welcher \(\alpha_s\), \(\beta_s\) ganz willkürliche Constanten \NFolio{E59}{352}bedeuten, deren Anzahl \(=2n+1\) ist, und wo \(x=\cos\Theta\) ist.

\Head{\SecMark{E59-s4}{4}4.}
Obgleich im Vorhergehenden die ursprüngliche Aufgabe ihre vollständige Lösung erhalten hat, so wird es doch nicht unangemessen sein, die schönen Sätze von Jacobi und Andern aus derselben Quelle, aus der Differentialgleichung \([s]\) abzuleiten.

Ist \(s\) eine ganze Zahl zwischen \(0\) und \(+n\), so folgt aus dem vorigen Artikel, dass
\[D^{n-s}(x^2-1)^n\]
eine Lösung der Differentialgleichung \([-s]\) ist; diese ganze Function ist offenbar theilbar durch \((x^2-1)^s\); setzen wir daher
\[D^{n-s}(x^2-1)^n=(x^2-1)^sw\]
und suchen wir die ganze Function \(w\) zu bestimmen.

Setzen wir, ganz abgesehen von der dem \(w\) beigelegten speciellen Bedeutung, den Ausdruck \((x^2-1)^sw\) in die Differentialgleichung \([-s]\) ein, so ergiebt sich, dass \(w\) der Gleichung \([s]\) genügen muss, woraus der allgemeine Satz folgt: \Sp{Wenn \(w\) der Differentialgleichung \([s]\) genügt, so genügt \((x^2-1)^sw\) der Differentialgleichung \([-s]\), und umgekehrt.}

Dies auf unsern Fall angewendet (in welchem \(0\eqqless s\eqqless+n\)) giebt das Resultat, dass die ganze Function
\[w=\mathrm{Const}\cdot D^{n+s}(x^2-1)^n\]
sein muss.

Setzt man dies in die vorige Gleichung ein, so erhält man durch Vergleichung der Coefficienten von \(x^{n+s}\) auf beiden Seiten, den Satz von \Name{Jacobi}:
\NFolio{E59}{353}\[D^{n-s}(x^2-1)^n=\frac{\Pi(n-s)}{\Pi(n+s)}(x^2-1)^sD^{n+s}(x^2-1)^n,\]
der zwar nur für \(0\leqq s\leqq n\) bewiesen ist, dessen Richtigkeit aber unmittelbar auf das ganze Intervall \(-n\eqqless s\eqqless+n\) übertragen werden kann.

Durch wiederholte theilweise Integration findet man leicht, dass
\[\begin{aligned}\int_{-1}^{+1}D^m(x^2-1)^mD^n(x^2-1)^ndx&=(-1)^s\int_{-1}^{+1}D^{m-s}(x^2-1)^m.D^{n+s}(x^2-1)^n.dx\\ &=(-1)^m\int_{-1}^{+1}(x^2-1)^mD^{n+m}(x^2-1)^n\cdot dx.\end{aligned}\]
Hieraus folgt unmittelbar
\[\int_{-1}^{+1}D^m(x^2-1)^mD^n(x^2-1)^ndx=0,\]
wenn \(m>n\), und folglich auch, da die linke Seite symmetrisch in Bezug auf \(m\) und \(n\) ist, wenn \(m<n\). Ist aber \(m=n\), so folgt
\[\int_{-1}^{+1}[D^n(x^2-1)^n]^2dx=\Pi(2n)\cdot\int_{-1}^{+1}(1-x^2)^ndx;\]
da nun
\[\int(1-x^2)^ndx=\frac{x(1-x^2)^n}{2n+1}+\frac{2n}{2n+1}\int(1-x^2)^{n-1}dx,\]
so ist
\[\int_{-1}^{+1}(1-x^2)^ndx=\frac{2n}{2n+1}\int_{-1}^{+1}(1-x^2)^{n-1}dx=\frac{2n(2n-2)\ldots4.2}{(2n+1)(2n-1)\ldots5.3}.2,\]
folglich
\[\int_{-1}^{+1}[D^n(x^2-1)^n]^2dx=\frac{2}{2n+1}\cdot[2^n\Pi(n)]^2.\]

Wir bedürfen endlich noch des Werthes von \(D^{n+s}(x^2-1)^n\) für \(x=1\), den wir mit \(h_s\) bezeichnen \NFolio{E59}{354}wollen. Da \(D^{n+s}(x^2-1)^n\) der Differentialgleichung \([s]\) genügt, so ergiebt sich
\[[n(n+1)-s(s+1)]h_s-2(s+1)h_{s+1}=0,\]
also
\[h_s=\frac{2(s+1)}{(n-s)(n+s+1)}h_{s+1}=\frac{\Pi(n+s)}{\Pi(n-s)}\cdot\frac{2^n\Pi(n)}{2^s\Pi(s)},\]
da \(h_n=\Pi(2n)\) ist.

\Head{\SecMark{E59-s5}{5}5.}
Nehmen wir auf einer mit einem Radius \(=1\) beschriebenen Kugelfläche einen bestimmten Punct \(p\) als Pol eines Polarcoordinatensystems, indem wir mit \(\Theta\) die Polardistanz \(p\mu\) irgend eines Punctes \(\mu\) der Kugelfläche, mit \(\varphi\) den Winkel bezeichnen, den der Meridian \(p\mu\) mit einem festen Meridian bildet, so kann jede Function \(f(\Theta,\varphi)\) von \(\Theta\), \(\varphi\) innerhalb der Grenzen \(0<\Theta<\pi\), \(0<\varphi<2\pi\), als Function des Ortes eines Punctes \(\mu\) auf dieser Kugelfläche angesehen werden. Es sei nun \(\sigma\) ein beliebig begrenzter Theil dieser Kugelfläche, \(ds\) ein unendlich kleines Element seiner Begrenzung, \(N\) die in \(ds\) nach innen errichtete sphärische Normale; ferner mögen \(Y\), \(Z\) zwei Functionen von \(\Theta\), \(\varphi\) sein, welche nebst ihren ersten partiellen Derivirten innerhalb des Gebietes \(\sigma\) endlich und stetig sind. Dann findet man
\[\iint\left\{\frac{d}{d\Theta}\left(Z\sin\Theta\frac{dY}{d\Theta}\right)+\frac{d}{d\varphi}\left(Z\cdot\frac{1}{\sin\Theta}\frac{dY}{d\varphi}\right)\right\}d\Theta d\varphi=-\int Z\frac{dY}{dN}.ds,\]
worin das Doppelintegral linker Hand über alle Werthe \(\Theta\), \(\varphi\) auszudehnen ist, denen Puncte innerhalb \(\sigma\) entsprechen, während rechts die Integration sich über die ganze Begrenzung \(s\) von \(\sigma\) erstreckt, und \(\frac{dY}{dN}\) die \NFolio{E59}{355}in der Richtung der nach innen errichteten Normale \(N\) genommene Derivirte von \(Y\) bedeutet. Um sich von der Richtigkeit dieses Satzes zu überzeugen, braucht man nur an jedem der beiden Theile links eine Integration auszuführen.

Andererseits ist aber
\[\begin{gathered}\frac{d}{d\Theta}\left(Z\sin\Theta\frac{dY}{d\Theta}\right)+\frac{d}{d\varphi}\left(Z\frac{1}{\sin\Theta}\frac{dY}{d\varphi}\right)=\\ Z\left\{\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}\right\}+\sin\Theta\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta}\frac{dZ}{d\varphi}\frac{dY}{d\varphi};\end{gathered}\]
ist daher \(Y\) eine Kugelfunction \(n^{\text{ter}}\) Ordnung, also
\[\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}=-n(n+1)\sin\Theta\cdot Y,\]
so erhalten wir folgenden Satz:
\[n(n+1)\int ZYd\sigma-\int\left\{\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta^2}\frac{dZ}{d\varphi}\frac{dY}{d\varphi}\right\}d\sigma=\int Z\frac{dY}{dN}ds.\text{\Sic{e035}}\tag{IV}\]
worin \(d\sigma=\sin\Theta d\Theta d\varphi\) ein unendlich kleines Element von \(\sigma\) bedeutet, und die Integrationen links über \(\sigma\), rechts über die Begrenzung \(s\) von \(\sigma\) auszudehnen sind. Für \(Z=1\) erhalten wir das Resultat
\[n(n+1)\int Yd\sigma=\int\frac{dY}{dN}ds,\tag{V}\]
und diese Gleichung ist nur als eine Transformation der Fundamentalgleichung (I) anzusehen, welche sich umgekehrt wieder aus (V) ableiten lässt, sobald man für \(\sigma\) das von zwei unendlich nahen Parallelkreisen (\(\Theta\) und \(\Theta+d\Theta\)) und zwei unendlich nahen Meridianen (\(\varphi\) und \(\varphi+d\varphi\)) begrenzte Flächenelement \(d\sigma=\sin\Theta d\Theta d\varphi\) wählt. Diese Gleichung (V) spricht aber eine, von dem zufällig gewählten Polarcoordinatensystem \((\Theta,\varphi)\) ganz unabhängige, geometrische Eigenschaft der Ortsfunction \NFolio{E59}{356}\(Y\) aus; nimmt man daher ein beliebiges anderes Polarcoordinatensystem, d. h. einen neuen Pol \(p'\) und einen neuen Anfangsmeridian, und bezeichnet mit \(\omega\) die neue Polardistanz \(p'\mu\), mit \(\psi\) den Winkel, den der Meridian \(p'\mu\) mit dem neuen Anfangsmeridian bildet, so muss \(Y\), als Function der neuen Coordinaten \(\omega\), \(\psi\), der partiellen Differentialgleichung
\[n(n+1)\sin\omega.Y+\frac{d}{d\omega}\left(\sin\omega\cdot\frac{dY}{d\omega}\right)+\frac{1}{\sin\omega}\frac{d^2Y}{d\psi^2}=0\tag{VI}\]
Genüge leisten. Ferner ist aus der Theorie der Transformation orthogonaler Coordinaten bekannt, dass jede der drei Grössen
\[\cos\Theta,\quad \sin\Theta \cos\varphi,\quad \sin\Theta \sin\varphi\]
eine homogene lineare Function der drei Grössen
\[\cos\omega,\quad \sin\omega \cos\psi,\quad \sin\omega \sin\psi\]
ist (und umgekehrt). Also ist \(Y\) auch eine ganze rationale Function dieser drei letzten Grössen. Wir sehen also, dass die ursprünglich aufgestellte Definition einer Kugelfunction ganz unabhängig ist von dem zu Grunde gelegten Coordinatensystem. Bezeichnen wir daher zur Abkürzung \(\cos\omega\) mit \(\lambda\), so findet stets eine Identität von folgender Form Statt:
\[\begin{aligned}Y&=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^s\cdot D^{n+s}(x^2-1)^n\\ &=\sum_{0}^{n}(a_s\cos s\psi+b_s\sin s\psi)\sin\omega^s\cdot D^{n+s}(\lambda^2-1)^n.\end{aligned}\]

\Head{\SecMark{E59-s6}{6}6.}
Wir benutzen die Resultate des vorigen Artikels, um folgende Aufgabe zu lösen: \Sp{Die allgemeinste Form einer Kugelfunction \(n^{\text{ter}}\) Ordnung}
\NFolio{E59}{357}\[P=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^s\cdot D^{n+s}(x^2-1)^n,\]
\Sp{zu finden, welche auf jedem einzelnen eines Systems von Parallelkreisen von gegebener Lage einen constanten Werth hat.}

Die Lage des Systems von Parallelkreisen ist durch die Lage des Pols \(p'\) derselben gegeben; bezeichnen wir die Coordinaten \(\Theta\), \(\varphi\) von \(p'\) mit \(\Theta'\), \(\varphi'\) und nehmen wir \(p'\) zum Pol eines neuen Polarsystems \(\omega\), \(\psi\); so ist
\[\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi')=\lambda.\]
Da nun die Kugelfunction \(P\) lediglich von \(\omega\), nicht aber von \(\psi\) abhängen soll, so ist (nach der Endformel des vorigen Artikels)
\[P=\mathrm{Const}\cdot D^n(\lambda^2-1)^n.\]

Es bleibt also noch die Aufgabe zu lösen, die Coefficienten \(\alpha_s\), \(\beta_s\) in der Identität
\[D^n(\lambda^2-1)^n=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^sD^{n+s}(x^2-1)^n\]
als Functionen von \(\Theta'\), \(\varphi'\) zu bestimmen. Da nun die linke Seite eine ganze rationale Function von
\[\lambda=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi'),\]
also symmetrisch in Bezug auf \(\Theta\), \(\varphi\) und \(\Theta'\), \(\varphi'\), und folglich auch in Bezug auf \(\Theta'\), \(\varphi'\) eine Kugelfunction \(n^{\text{ter}}\) Ordnung ist, so sieht man voraus, dass
\[D^n(\lambda^2-1)^n=\sum_{0}^{n}\gamma_s\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^s.D^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi')\]
sein muss, worin \(\gamma_s\) absolute Zahlencoefficienten bedeuten, welche allein noch zu bestimmen bleiben, und wo \(x'=\cos\Theta'\) gesetzt ist.

\NFolio{E59}{358}\Head{\SecMark{E59-s7}{7}7.}
Statt diese Aufgabe durch die Bemerkung anzugreifen, dass die beiden partiellen Derivirten dieser Kugelfunction nach \(\Theta\), und nach \(\Theta'\) genommen, sich verhalten müssen, wie \(\frac{d\lambda}{d\Theta}\) und \(\frac{d\lambda}{d\Theta'}\), wodurch man ebenfalls zum Ziele kommen würde, schlagen wir einen andern Weg ein, indem wir zunächst mit den uns zu Gebote stehenden Hülfsmitteln den bekannten Satz beweisen, dass, wenn \(Y=f(\Theta,\varphi)\) eine beliebige Kugelfunction \(n^{\text{ter}}\) Ordnung bedeutet,
\[\int YD^n(\lambda^2-1)^n\cdot d\sigma=\frac{4\pi}{2n+1}\cdot2^n\Pi(n)\cdot Y'\]
ist, worin die Integration links über die \Sp{ganze} Kugelfläche auszudehnen, und \(Y'=f(\Theta',\varphi')\) ist.

Zu dem Zwecke denken wir uns \(Y\) als Function von \(\omega\), \(\psi\) in die Form
\[Y=\sum_{0}^{n}(a_s\cos s\psi+b_s\sin s\psi)\sin\omega^s\cdot D^{n+s}(\lambda^2-1)^n\]
entwickelt, und zerlegen die Kugelfläche diesen Coordinaten \(\omega\), \(\psi\) gemäss in unendlich kleine Elemente \(d\sigma=\sin\omega d\omega d\psi\), so erhalten wir
\[\begin{aligned}&\int YD^n(\lambda^2-1)^nd\sigma=\int_{0}^{\pi}D^n(\lambda^2-1)^n\sin\omega d\omega\int_{0}^{2\pi}Yd\psi\\ &=\int_{0}^{\pi}D^n(\lambda^2-1)^n\sin\omega d\omega\cdot2\pi\cdot a_0\cdot D^n(\lambda^2-1)^n\\ &=2\pi a_0\int_{-1}^{+1}[D^n(\lambda^2-1)^n]^2d\lambda=\frac{4\pi}{2n+1}\cdot[2^n\Pi(n)]^2\cdot a_0.\end{aligned}\]
Setzen wir aber in der obigen Form für \(Y\) die Variabele \(\omega=0\), also \(\lambda=1\), so wird \(Y=f(\Theta',\varphi')=Y'\), und folglich (\Go{de-E59-s4}{Art. 4}.)
\NFolio{E59}{359}\[Y'=a_0\cdot[D^n(\lambda^2-1)^n]_{\lambda=1}=a_0h_0=a_0\cdot2^n\Pi(n).\]
Wir erhalten daher
\[\int YD^n(\lambda^2-1)^nd\sigma=\frac{4\pi}{2n+1}\cdot2^n\Pi(n)\cdot Y';\]
was zu beweisen war.

Dieser Satz bildet die Ergänzung zu dem andern Satze, dass, über die \Sp{ganze} Kugelfläche ausgedehnt,
\[\int ZYd\sigma=0\]
ist, wenn \(Z\) und \(Y\) Kugelfunctionen von \Sp{verschiedenen} Ordnungen bedeuten. Dieses folgt unmittelbar aus der Gleichung (IV), wenn man bedenkt, dass in diesem Falle das dort stehende Integral rechts wegfällt, und dass das zweite Integral links symmetrisch in Bezug auf \(Y\) und \(Z\) ist; denn daraus folgt
\[n(n+1)\int ZYd\sigma=\int\left\{\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta^2}\frac{dZ}{d\varphi}\frac{dY}{d\varphi}\right\}d\sigma=m(m+1)\int ZYd\sigma,\]
wenn \(m\) die Ordnung der Kugelfunction \(Z\) ist. Wenn nun \(m\) und \(n\) verschieden sind, so ergiebt sich unmittelbar der zuletzt aufgestellte Satz.

\Head{\SecMark{E59-s8}{8}8.}
Wir können nun leicht die Coefficienten \(\gamma_s\) in der Entwicklung von \(D^n(\lambda^2-1)^n\) in \Go{de-E59-s6}{Art. 6}. bestimmen, nach einem von \Name{Dirichlet} angegebenen Verfahren. Setzen wir nämlich in dem ersten Satz des vorigen Artikels die specielle Function
\[Y=\cos s\varphi\cdot \sin\Theta^s\cdot D^{n+s}(x^2-1)^n,\]
also
\[Y'=\cos s\varphi'\cdot \sin\Theta'^s\cdot D^{n+s}(x'^2-1)^n,\]
ein, so wird, wenn wir die Entwicklung von \(D^n(\lambda^2-1)^n\) substituiren, die Kugelfläche, dem Polarsystem \(\Theta\), \(\varphi\) \NFolio{E59}{360}gemäss, in unendlich kleine Elemente \(d\sigma=\sin\Theta d\Theta d\varphi\) zerlegen, nnd\Sic{e036} die Variabeln \(x=\cos\Theta\) einführen,
\[\int YD^n(\lambda^2-1)^nd\sigma=\gamma_s\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s\varphi'.\frac{2\pi}{2n+1}\cdot\frac{\Pi(n+s)}{\Pi(n-s)}[2^n\Pi(n)]^2\]
für ein von Null verschiedenes \(s\), während für \(s=0\) der doppelte Werth zu nehmen ist. Da nun dies Resultat mit
\[\frac{4\pi}{2n+1}2^n\Pi(n)Y'=\frac{4\pi}{2n+1}.2^n\Pi(n).\cos s\varphi'.\sin\Theta'^sD^{n+s}(x'^2-1)^n\]
identisch sein muss, so folgt, wenn \(s\) von Null verschieden,
\[\gamma_s=2\cdot\frac{1}{2^n\Pi(n)}\cdot\frac{\Pi(n-s)}{\Pi(n+s)}\]
dagegen
\[\gamma_0=\frac{1}{2^n\Pi n}.\]
Folglich ist
\[\begin{gathered}D^n(\lambda^2-1)^n=\\ \frac{2}{2^n\Pi(n)}\sum_{0}^{n}\frac{\Pi(n-s)}{\Pi(n+s)}.\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi'),\end{gathered}\]
worin aber für \(s=0\) das entsprechende Glied auf die Hälfte zu reduciren ist; diesen Uebelstand vermeidet man in der Form
\[\begin{gathered}D^n(\lambda^2-1)^n=\\ \frac{1}{2^n\Pi(n)}\cdot\sum_{-n}^{+n}\frac{\Pi(n-s)}{\Pi(n+s)}\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi'),\end{gathered}\]
die man leicht aus der vorhergehenden ableitet.

\Head{\SecMark{E59-s9}{9}9.}
Zum Schluss wollen wir noch den Zusammenhang der letzten Untersuchung mit gewissen Reihenentwicklungen bemerken.

\NFolio{E59}{361}Bezeichnet \(r\) die Entfernung eines Punctes, dessen rechtwinklige Coordinaten
\[\xi=\varrho \cos\Theta,\quad\eta=\varrho \sin\Theta \cos\varphi,\quad\zeta=\varrho \sin\Theta \sin\varphi\]
sind, von einem festen Puncte, so genügt bekanntlich die Function \(v=\frac{1}{r}\) der partiellen Differentialgleichung (III) und folglich auch der Gleichung (II). Nehmen wir als festen Punct einen Punct der mit dem Radius \(=1\) beschriebenen Kugelfläche, dessen Coordinaten
\[\xi'=\cos\Theta',\quad\eta'=\sin\Theta'\cos\varphi',\quad\zeta'=\sin\Theta'\sin\varphi'\]
sind, so ist
\[r^2=1-2\lambda\varrho+\varrho^2,\]
worin
\[\lambda=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi').\]
Entwickelt man daher \(\frac{1}{r}\) in eine unendliche Reihe:
\[\frac{1}{r}=\frac{1}{\sqrt{1-2\lambda\varrho+\varrho^2}}=\sum_{0}^{\infty}P_n(\lambda)\cdot\varrho^n,\quad\text{ für }\varrho<1\]
worin \(P_n(\lambda)\) eine rationale ganze Function von \(\lambda\) bezeichnet, so ist
\[\frac{1}{r}=\frac{\frac{1}{\varrho}}{\sqrt{1-2\lambda\frac{1}{\varrho}+\left(\frac{1}{\varrho}\right)^2}}=\sum_{0}^{\infty}\frac{P_n(\lambda)}{\varrho^{n+1}}\text{ für }\varrho<1\text{\Sic{e037}}\]
und \(P_n(\lambda)\) ist eine rationale ganze Function von \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), welche der partiellen Differentialgleichung (I) Genüge leistet, folglich eine Kugelfunction \(n^{\text{ter}}\) Ordnung ist. Da sie aber die Variabeln \(\Theta\), \(\varphi\) nur in der Form \(\lambda=\cos\omega\) enthält, so ist (nach \Go{de-E59-s6}{Art. 6}.)
\[P_n(\lambda)=\mathrm{Const}\cdot D^n(\lambda^2-1)^n=k_nD^n(\lambda^2-1)^n,\]
worin nur noch die Constante \(k_n\) zu bestimmen ist; diese ergiebt sich für \(\lambda=1\); denn man erhält
\NFolio{E59}{362}\[P_n(1)=k_n\cdot h_0=2^n\Pi(n)\cdot k_n.\]
Andererseits ist \(P_n(1)\) der Coefficient von \(\varrho^n\) in der Entwicklung
\[\frac{1}{\sqrt{1-2\varrho+\varrho^2}}=\frac{1}{1-\varrho}=\sum_{0}^{\infty}\varrho^n,\]
also
\[\begin{gathered}P_n(1)=1,\quad\text{ folglich }k_n=\frac{1}{2^n\Pi(n)},\quad\text{ und }\\ P_n(\lambda)=\frac{D^n(\lambda^2-1)^n}{2^n\Pi(n)}.\end{gathered}\]
Mit Hülfe dieses Satzes kann man die vorletzte Gleichung des vorigen Artikels auch so schreiben:
\[P_n(\lambda)=2\sum_{0}^{n}\frac{\Pi(n-s)}{\Pi(n+s)}\cdot \sin\Theta^sD^sP_n(x).\sin\Theta'^sD^sP_n(x').\cos s(\varphi-\varphi'),\]
worin nur das \(s=0\) entsprechende Glied auf die Hälfte zu reduciren ist. Ferner nimmt der Satz des \Go{de-E59-s7}{Art. 7}. die Gestalt
\[\int YP_n(\lambda)\cdot d\sigma=\frac{4\pi}{2n+1}\cdot Y'\]
an, in welcher er gewöhnlich geschrieben wird. Als specieller Fall desselben ist bemerkenswerth
\[\int P_n(\lambda)P_n(\mu)\cdot d\sigma=\frac{4\pi}{2n+1}\cdot P_n(\nu),\]
worin
\[\begin{aligned}\lambda&=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi')\\ \mu&=\cos\omega'=\cos\Theta \cos\Theta''+\sin\Theta \sin\Theta''\cos(\varphi-\varphi'')\\ \nu&=\cos\omega''=\cos\Theta'\cos\Theta''+\sin\Theta'\sin\Theta''\cos(\varphi'-\varphi'')\end{aligned}\]
die Cosinus der drei Seiten eines sphärischen Dreiecks sind, dessen drei Ecken die beiden festen Puncte \((\Theta',\varphi')\), \((\Theta'',\varphi'')\) und der bewegliche Punct \((\Theta,\varphi)\) sind.

\Right{[Zürich, Februar 1859.]}
\ShortRule
\NFolio{E59}{363}\Head{\SecMark{E59-h262}{II. Ueber Kreisevolventen}II. Ueber Kreisevolventen.}
Die Betrachtung der successiven Evolventen des Kreises führt zu einer einfachen mechanischen Construction der Glieder der Exponentialreihe, welche, soviel ich weiss, noch nicht bemerkt ist. Beschreibt man mit dem Radius \(r\) einen Kreis \(K_1\) und wählt auf seiner Peripherie einen bestimmten Punct \(m_0\), von welchem aus der (in einem bestimmten Sinne positiv genommene) Drehungswinkel \(\varphi\) gerechnet wird, so ist das Stück der Peripherie von dem Puncte \(m_0\) bis zu dem Puncte \(m_1\), welcher dem Winkel \(\varphi\) entspricht,
\[m_0m_1=r\varphi.\]
Wickelt man dieses Stück ab, vom Punct \(m_0\) aus, so beschreibt \(m_0\) ein Stück \(m_0m_2\) der Kreisevolvente \(K_2\), welches
\[m_0m_2=\frac{r\varphi^2}{1\cdot2}\]
ist. Wickelt man abermals dies Stück ab, so dass die Ablösung des Fadens am Puncte \(m_0\) beginnt, so beschreibt \(m_0\) ein Stück
\[m_0m_3=\frac{r\varphi^3}{1\cdot2\cdot3}\]
der Evolvente \(K_3\) der Curve \(K_2\), und so fort. Der Radius \(r\) und die Curvenstücke \(m_0m_1\), \(m_0m_2\), \(m_0m_3\), \(\ldots\) bilden die successiven Glieder der unendlichen Reihe, in welche \(re^{\varphi}\) entwickelt wird.

Der Beweis lässt sich am einfachsten durch Betrachtung der complexen Grössen und ihrer geometrischen Bedeutung führen, wie folgt.

Wir betrachten die beiden reellen Functionen \(x_n\) und \(y_n\) der reellen Variabeln \(\varphi\), welche durch die Gleichung
\NFolio{E59}{364}\[x_n+y_ni=re^{\varphi i}+\frac{r\varphi}{1}e^{\left(\varphi-\frac{\pi}{2}\right)i}+\ldots+\frac{r\varphi^{n-1}}{1.2.3\ldots(n-1)}e^{\left(\varphi-(n-1)\frac{\pi}{2}\right)i}\]
definirt sind \((i=\sqrt{-1})\), als zusammengehörige rechtwinklige Coordinaten eines Punctes \(m_n\) einer Ebene; der Ort aller dieser Puncte, welche allen reellen Werthen von \(\varphi\) entsprechen, bildet eine Curve \(K_n\); für \(\varphi=0\) erhält man den Punct \(x_n=r\), \(y_n=0\); wir wollen ihn mit \(m_0\) bezeichnen und rechnen von ihm aus den Bogen \(s_n=m_0m_n\) der Curve nach der Seite hin, welche positiven Werthen von \(\varphi\) entspricht,\Sic{e038} Nun ist für \(h\geqq1\):
\[\begin{gathered}d\left(\frac{r\varphi^h}{1.2\ldots h}e^{\left(\varphi-h\frac{\pi}{2}\right)i}\right)=\\ =\frac{r\varphi^{h-1}}{1.2\ldots(h-1)}e^{\left(\varphi-h\frac{\pi}{2}\right)i}d\varphi-\frac{r\varphi^h}{1.2\ldots h}e^{\left(\varphi-(h+1)\frac{\pi}{2}\right)i}d\varphi,\end{gathered}\]
und
\[d(re^{\varphi i})=-re^{\left(\varphi-\frac{\pi}{2}\right)i}d\varphi,\]
woraus sogleich durch paarweise Destruction der Glieder
\[\begin{gathered}dx_n+idy_n=-\frac{r\varphi^{n-1}}{1.2\ldots(n-1)}e^{\left(\varphi-n\frac{\pi}{2}\right)i}d\varphi;\\ ds_n=\frac{r\varphi^{n-1}d\varphi}{1.2\ldots(n-1};\quad s_n=\frac{r\varphi^n}{1.2\ldots n}=m_0m_n\end{gathered}\text{\Sic{e039}}\]
folgt; ausserdem leuchtet ein, dass \(t_n=\varphi-n\frac{\pi}{2}\) die Neigung der Tangente im Puncte \(m_n\) ist, in dem Sinn genommen, nach welchem \(\varphi\) und \(s_n\) \Sp{abnehmen}. Man kann daher die erste Gleichung so schreiben
\[x_n+y_ni=re^{\varphi i}+s_1e^{t_1i}+s_2e^{t_2i}+\ldots+s_{n-1}e^{t_{n-1}i}\] \NFolio{E59}{365}oder
\[x_n+y_ni=x_{n-1}+y_{n-1}i+s_{n-1}e^{t_{n-1}i}\]
wodurch unmittelbar ausgedrückt ist, dass die Curve \(K_n\) die Evolvente der Curve \(K_{n-1}\) ist.

Für \(n=1\) erhält man die Gleichungen
\[x_1=r\cos\varphi,\quad y_1=r\sin\varphi\]
des Kreises \(K_1\); für \(n=2\) die Gleichungen
\[x_2=r\cos\varphi+r\varphi \sin\varphi;\quad y_2=r\sin\varphi-r\varphi \cos\varphi\]
der Kreisevolvente \(K_2\) u. s. f.

Ich bemerke nur noch, dass man die allgemeine Gleichung auch so schreiben kann
\[\begin{aligned}x_n+y_ni&=re^{\varphi i}\left\{1+\frac{-\varphi i}{1}+\frac{(-\varphi i)^2}{1\cdot2}+\ldots+\frac{(-\varphi i)^{n-1}}{1.2\ldots(n-1)}\right\}\\ &=re^{\varphi i}\left[e^{-\varphi i}\right]_n\end{aligned}\]
wo der letzte Factor auf der rechten Seite die Summe der ersten \(n\) Glieder der Entwicklung von \(e^{-\varphi i}\) bedeutet. Mag \(\varphi\) noch so gross sein, so wird für unendlich wachsende Werthe von \(n\) stets \(\lim s_n=0\), \(\lim(x_n+y_ni)=r\), d. h. der Punct \(m_n\) nähert sich unbegrenzt wieder dem Puncte \(m_0\).

\Right{[Zürich, 23. Juni 1859.]}
\selectlanguage{german}\frenchspacing
\UnitStart{E60a}{1}{1860a. Elemente der Wahrscheinlichkeitsrechnung}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~66--75; here after the \emph{Werke}~I, pp.~88--94}
\NFolio{E60a}{88}\ChapTitle{Über die Elemente der Wahrscheinlichkeitsrechnung.}
In den meisten Lehrbüchern findet man die Sätze über die sogenannten zusammengesetzten Wahrscheinlichkeiten in folgender Weise aufgestellt: „Ist \(a\) die Wahrscheinlichkeit eines Ereignisses \(A\), \(b\) die eines zweiten \(B\), so ist \(a+b\) die Wahrscheinlichkeit, daß \(A\) \Sp{oder} \(B\), und \(ab\) die Wahrscheinlichkeit, daß \(A\) \Sp{und} \(B\) eintritt“. Man überzeugt sich aber leicht, daß von diesen beiden Sätzen immer höchstens einer richtig sein kann, und daß auch in unzähligen Fällen beide falsch sind. Dies findet seinen Grund darin, daß die Wahrscheinlichkeit eines zusammengesetzten Ereignisses durchaus nicht allein von den Wahrscheinlichkeiten der einzelnen Ereignisse, sondern außerdem noch von der gegenseitigen Beziehung derselben zueinander abhängt. Die so häufig vorkommende Vernachlässigung dieses Umstandes mag die nachfolgende Darstellung eines so elementaren Gegenstandes entschuldigen, auf welche in einer späteren Mitteilung Bezug genommen wird.

\Head{\SecMark{E60a-s1}{1}1.}
Bei der ursprünglichen Begriffsbestimmung der mathematischen Wahrscheinlichkeit eines Ereignisses \(A\) muß man immer von der Voraussetzung ausgehen, daß sich gewisse Elementarfälle aufzählen lassen, welche die doppelte Bedingung erfüllen, erstens, daß einer, aber auch nur einer von ihnen eintreten muß; zweitens, daß wir keinen Grund haben, das Eintreten eines dieser Fälle eher zu erwarten als das eines anderen. Sind diese beiden Bedingungen erfüllt, und ist \(p\) die Anzahl derjenigen dieser Fälle, in welchen \(A\) eintritt, \(q\) die Anzahl der übrigen, so ist der Bruch \(\frac{p}{p+q}\) das Maß für die Wahrscheinlichkeit, mit welcher wir das Eintreten des Ereignisses \(A\) erwarten. Ist dagegen eine der beiden Bedingungen nicht zu erfüllen, so bleibt eine genaue Schätzung der Wahrscheinlichkeit von \(A\) unmöglich.

Handelt es sich nun um Eintreten oder Nichteintreten von \Sp{zwei} Ereignissen \(A\) und \(B\) (deren Identität nicht ausgeschlossen ist), so \NFolio{E60a}{89}denken wir uns die sämtlichen Elementarfälle in vier Gruppen zerlegt; es sei nämlich die Anzahl aller Elementarfälle, in welchen

1. \(A\) und \(B\) eintritt, gleich \(m\),

2. \(A\) allein eintritt, gleich \(p\),

3. \(B\) allein eintritt, gleich \(q\),

4. weder \(A\) noch \(B\) eintritt, gleich \(n\). Jeder Elementarfall gehört jedenfalls einer, aber auch nur einer dieser vier Gruppen an, so daß \(m+p+q+n\) die Anzahl aller Elementarfälle ist. Zufolge der vorhergehenden Definition ist dann
\[\begin{aligned} a&=\frac{m+p}{m+p+q+n}\text{ die Wahrscheinlichkeit von }A;\\ b&=\frac{m+q}{m+p+q+n}\text{ die Wahrscheinlichkeit von }B.\end{aligned}\]
Man sieht nun, daß die Wahrscheinlichkeit eines von dem Eintreten oder Nichteintreten von \(A\) und \(B\) abhängigen Ereignisses im allgemeinen von den \Sp{drei} Verhältnissen zwischen den vier Zahlen \(m\), \(p\), \(q\), \(n\) abhängt, also durch alleinige Angabe der \Sp{zwei} Zahlen \(a\), \(b\) noch nicht vollständig bestimmt ist. Es muß daher noch eine \Sp{dritte} Zahl, ein Element gegeben sein, welches dazu dient, die Art des Zusammenhanges zwischen den beiden Ereignissen \(A\) und \(B\) zu charakterisieren. Im allgemeinen wird nämlich das Eintreten eines dieser beiden Ereignisse die Wahrscheinlichkeit des andern abändern. Tritt z. B. das Ereignis \(B\) ein, so ist die Wahrscheinlichkeit von \(A\) --- da dann die Fälle der zweiten und vierten Gruppe ausgeschlossen sind --- jetzt
\[\alpha=\frac{m}{m+q};\]
und ähnlich ist die, durch die Gewißheit von \(A\) modifizierte Wahrscheinlichkeit von \(B\)
\[\beta=\frac{m}{m+p}.\]
Ist nun außer \(a\) und \(b\) noch eine der beiden modifizierten Wahrscheinlichkeiten \(\alpha\), \(\beta\) gegeben, so läßt sich die Wahrscheinlichkeit eines jeden aus \(A\) und \(B\) zusammengesetzten Ereignisses bestimmen. Zunächst muß zwischen den vier Zahlen \(a\), \(b\), \(\alpha\), \(\beta\), welche nur von den Verhältnissen zwischen \(m\), \(p\), \(q\), \(n\) abhängen, eine Relation bestehen; eliminiert man \(m\), \(p\), \(q\), \(n\), so erhält man
\[a\beta=b\alpha,\tag{1}\] \NFolio{E60a}{90}und zwar ist der gemeinschaftliche Wert dieser beiden Produkte gleich
\[\frac{m}{m+p+q+n}=\omega;\]
also gleich der Wahrscheinlichkeit, daß \(A\) \Sp{und} \(B\) eintreten. Ferner ist die Wahrscheinlichkeit, daß \(A\) \Sp{allein} eintritt, gleich
\[\frac{p}{m+p+q+n}=a-b\alpha=a(1-\beta)=a-\omega;\tag{2}\]
ebenso ist
\[\frac{q}{m+p+q+n}=b(1-\alpha)=b-a\beta=b-\omega\tag{3}\]
die Wahrscheinlichkeit, daß \(B\) \Sp{allein} eintritt; und
\[\begin{aligned} \frac{n}{m+p+q+n}&=1-a-b+b\alpha\\ &=1-a-b+a\beta=1-a-b+\omega\end{aligned}\tag{4}\]
ist die Wahrscheinlichkeit, daß \Sp{weder} \(A\) \Sp{noch} \(B\) eintritt.

Ferner ist:
\[\frac{m+n}{m+p+q+n}=1-a-b+2\omega\tag{5}\]
die Wahrscheinlichkeit, daß keines der beiden Ereignisse \(A\), \(B\) \Sp{allein} eintritt;
\[\frac{m+p+q}{m+p+q+n}=a+b-b\alpha=a+b-a\beta=a+b-\omega\tag{6}\]
die, daß \Sp{mindestens eins} der beiden Ereignisse eintritt;
\[\frac{p+q+n}{m+p+q+n}=1-b\alpha=1-a\beta=1-\omega\tag{7}\]
die, daß \Sp{höchstens eins} der beiden Ereignisse eintritt;
\[\frac{m+q+n}{m+p+q+n}=1-a+b\alpha=1-a(1-\beta)=1-a+\omega\tag{8}\]
die, daß \(A\) \Sp{nicht allein} eintritt; und endlich ist
\[\frac{m+p+n}{m+p+q+n}=1-b(1-\alpha)=1-b+a\beta=1-b+\omega\tag{9}\]
die Wahrscheinlichkeit, daß \(B\) \Sp{nicht allein} eintritt.

Um die Bedeutung von \(\alpha\), \(\beta\) noch anschaulicher zu machen, mögen hier noch folgende Bemerkungen Platz finden. Man sagt, zwei Ereignisse \(A\) und \(B\) schließen einander aus, wenn das Eintreten \NFolio{E60a}{91}des einen das des andern unmöglich macht; der arithmetische Ausdruck dafür ist
\[\alpha=0,\quad\beta=0,\quad\omega=0\]
(vorausgesetzt, daß \(a\) und \(b\) nicht selbst \(=0\) sind); dann ist die Wahrscheinlichkeit, daß mindestens eins der beiden Ereignisse eintritt, d. h. daß wirklich eins eintritt,
\[=a+b.\]
Man sagt ferner, zwei Ereignisse sind voneinander unabhängig, wenn das Eintreten des einen durchaus keinen Einfluß auf die Wahrscheinlichkeit des andern ausübt, d. h. wenn
\[\alpha=a,\quad\beta=b,\quad\omega=ab\]
ist; in diesem Falle ist die Wahrscheinlichkeit, daß mindestens eins der beiden Ereignisse eintritt,
\[=a+b-ab.\]
Und umgekehrt sieht man, daß der erste der beiden zu Anfang erwähnten Sätze nur dann richtig ist, wenn die beiden Ereignisse einander ausschließen, und der zweite nur dann, wenn sie voneinander unabhängig sind; und nur dann sind beide Sätze zu gleicher Zeit richtig, wenn mindestens eins der beiden Ereignisse unmöglich ist.

Ist ferner \(\alpha=1\), so zieht das Eintreten von \(B\) das von \(A\) als notwendige Folge nach sich, und dann ist \(b=a\beta\eqqless a\). Ist außerdem \(\beta=1\), so ist \(a=b\), und die beiden Ereignisse sind gewissermaßen identisch; aber es ist wohl zu bemerken, daß nicht umgekehrt aus \(a=b\) diese Identität der Ereignisse folgt.

\Head{\SecMark{E60a-s2}{2}2.}
Es hat nun keine Schwierigkeit, diese Sätze auf Kombinationen von mehr als zwei Ereignissen auszudehnen; sind z. B. \(W_1\), \(W_2\), \(\ldots W_n\) Ereignisse, von denen je zwei einander ausschließen, und sind \(w_1\), \(w_2\), \(\ldots w_n\) ihre Wahrscheinlichkeiten, so ist die Summe
\[w_1+w_2+\cdots+w_n\]
die Wahrscheinlichkeit, daß eins dieser Ereignisse eintritt, wovon man sich leicht durch den Schluß von \(n\) auf \((n+1)\) überzeugt.

Man kann sich dieses Satzes häufig bedienen, um die Wahrscheinlichkeit \(a\) eines Ereignisses \(A\) zu bestimmen, ohne auf die Aufzählung der einzelnen gleich möglichen Elementarfälle zurückzugehen. \NFolio{E60a}{92}Gesetzt, man habe verschiedene \Sp{einander ausschließende} Eventualitäten \(B_1\), \(B_2\), \(\ldots B_n\), in welchen das Ereignis \(A\) eintreten kann, in so erschöpfender Weise aufgestellt, daß das Eintreten von \(A\) unter keiner anderen Eventualität möglich ist. Es sei \(b\)\Sic{e040} die Wahrscheinlichkeit, daß die Eventualität \(B_r\) eintritt, und \(\alpha_r\) sei die Wahrscheinlichkeit, daß, wenn \(B_r\) eintritt, auch \(A\) eintritt. Dann ist
\[a=b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n;\]
denn irgend ein Glied \(b_r\alpha_r=w_r\) ist die Wahrscheinlichkeit des Ereignisses \(W_r\), daß gleichzeitig \(B_r\) und \(A\) eintritt, und das Ereignis \(A\) ist identisch mit demjenigen, daß von diesen \(n\) einander ausschließenden Ereignissen \(W_1\ldots W_n\) irgend eins eintritt.

Umgekehrt kann man nun auch, wenn das Ereignis \(A\) wirklich eingetreten ist, die Wahrscheinlichkeit a posteriori bestimmen, daß dies infolge der Eventualität \(B_r\) geschehen ist; denn diese Wahrscheinlichkeit \(\beta_r\) ist nichts anderes, als die durch die Gewißheit von \(A\) modifizierte Wahrscheinlichkeit von \(B_r\), so daß
\[a\beta_r=b_r\alpha_r,\text{ also }\beta_r=\frac{b_r\alpha_r}{b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n},\]
und die hieraus sich ergebende Gleichung
\[\beta_1+\beta_2+\cdots+\beta_n=1\]
ist nur ein Ausdruck für unsere ursprüngliche Annahme, daß das Eintreten von \(A\) nur unter \Sp{einer} der Eventualitäten \(B_1\), \(B_2\), \(\ldots B_n\) und auch unter keiner anderen möglich ist. Von diesem Satze über die Wahrscheinlichkeit a posteriori wird in einer folgenden Mitteilung Gebrauch gemacht werden.
\[\begin{array}{c||c|c|c|c|c}\hline\hline & 1 & 2 & 3 & 4 & x\\ \hline\hline 1 & (10) & (8) & (1) & (1) & \\ \hline 2 & (8) & (9) & (7) & (6) & \\ \hline 3 & (1) & (7) & (1) & (1) & \\ \hline 4 & (1) & (6) & (1) & (2) & \\ \hline y & & & & & \end{array}\]

Ein Beispiel, welches zugleich zu einer weiteren Bemerkung Veranlassung geben wird, mag das Bisherige erläutern. Es seien \NFolio{E60a}{93}16 Urnen in quadratischer Anordnung aufgestellt, so daß sie vier Vertikalreihen (\(x=1,\penalty300  2,\penalty300  3,\penalty300  4\)) und vier Horizontalreihen (\(y=1,\penalty300  2,\penalty300  3,\penalty300  4\)) von je vier Urnen bilden; die einzelnen Urnen können dann durch Angabe der Vertikalreihe \(x\) und der Horizontalreihe \(y\), in denen sie sich finden, voneinander unterschieden werden. In jeder Urne seien zehn Kugeln enthalten, von denen so viele weiß sind, wie die in Klammern gesetzte Zahl angibt (also enthält z. B. die Urne (\(x=1\), \(y=1\)) nur weiße Kugeln, die Urne (\(x=4\), \(y=3\)) enthält eine weiße und neun schwarze Kugeln). Wir nehmen an, daß der Zug ebensowohl aus der einen wie aus jeder anderen Urne geschehen kann; dann ist die Wahrscheinlichkeit, daß eine weiße Kugel gezogen wird
\[a=\sum b_{x,y}\alpha_{x,y}=\frac{1}{16}\sum\alpha_{x,y}=\frac{7}{16},\]
wo \(b_{x,y}\) die Wahrscheinlichkeit \(\frac{1}{16}\) bedeutet, daß der Zug aus der Urne \((x, y)\) geschehen wird, und \(\alpha_{x,y}\) die Wahrscheinlichkeit, daß der Zug, wenn er aus der Urne \((x, y)\) geschieht, eine weiße Kugel geben wird.

Nun sei umgekehrt eine weiße Kugel gezogen, ohne daß man die Urne kennt, aus welcher sie gezogen ist. Dann ist die Wahrscheinlichkeit a posteriori, daß dieser Zug aus der Urne \((x, y)\) geschehen ist,
\[\beta_{x,y}=\frac{b_{x,y}\alpha_{x,y}}{\sum b_{x,y}\alpha_{x,y}}=\frac{\alpha_{x,y}}{\sum\alpha_{x,y}}=\frac{\alpha_{x,y}}{7}.\]
Am wahrscheinlichsten ist es daher, daß der Zug aus der Urne \((1, 1)\) geschehen ist; d. h. also, das \Sp{wahrscheinlichste System} der beiden Unbekannten \(x\), \(y\) ist das System \(x=1\), \(y=1\).

Man findet nun häufig die ganz unrichtige Ansicht, daß der Wert einer unbekannten Größe, der ihr in dem wahrscheinlichsten \Sp{System} von \Sp{mehreren} Unbekannten zukommt, zugleich auch ihr wahrscheinlichster Wert sein müsse. Daß dem nicht so ist, lehrt recht augenfällig das vorliegende Beispiel; denn wir finden für die Wahrscheinlichkeit, daß der Zug aus der ersten, zweiten, dritten, vierten Vertikalreihe geschehen ist, d. h. daß \(x\) den Wert 1, 2, 3, 4 hat, resp. den Wert
\[\frac{2}{7},\quad\frac{3}{7},\quad\frac{1}{7},\quad\frac{1}{7};\] \NFolio{E60a}{94}und dieselben Zahlen drücken auch (infolge der Symmetrie des obigen Schemas) die Wahrscheinlichkeiten aus, daß die Unbekannte \(y\) den Wert 1, 2, 3\Sic{e041} 4 hat. Wir finden also, daß der wahrscheinlichste Wert von \(x\) gleich 2, der von \(y\) gleich 2 ist; und doch haben wir vorher gesehen, daß das wahrscheinlichste Wertsystem der beiden Unbekannten das System \(x=1\), \(y=1\) ist. Die Wichtigkeit dieser Bemerkung wird in einer späteren Mitteilung sich herausstellen.

Ganz ähnlich verhält es sich, wenn die Werte der unbekannten Größen ein Gebiet \Sp{stetig} erfüllen. Ist z. B.
\[\frac{1}{2\pi}(x^2+3y^2)e^{-(x^2+y^2)}dxdy\]
die Wahrscheinlichkeit, daß die Abszisse eines unbekannten Punktes in dem unendlich kleinen Intervall zwischen \(x\) und \(x+dx\), und daß seine Ordinate zugleich zwischen \(y\) und \(y+dy\) liegt, so findet man
\[\frac{1}{4\sqrt{\pi}}(2x^2+3)e^{-x^2}dx\]
als Wahrscheinlichkeit, daß seine Abszisse zwischen \(x\) und \(x+dx\) liegt, und ebenso
\[\frac{1}{4\sqrt{\pi}}(6y^2+1)e^{-y^2}dy\]
als Wahrscheinlichkeit, daß seine Ordinate zwischen \(y\) und \(y+dy\) liegt. Die erste Wahrscheinlichkeit wird ein Maximum für die beiden Systeme
\[x=0,\quad y=\pm 1;\]
die zweite für den Wert
\[x=0;\]
die dritte für die beiden Werte
\[y=\pm\sqrt{\frac{5}{6}}.\]
In diesem Falle stimmt das System der beiden wahrscheinlichsten Werte zwar sehr nahe, aber doch nicht vollständig mit dem wahrscheinlichsten Wertsystem überein.

\selectlanguage{german}\frenchspacing
\UnitStart{E60b}{1}{1860b. Präzision einer Beobachtungsmethode}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~76--83; here after the \emph{Werke}~I, pp.~95--100}
\NFolio{E60b}{95}\ChapTitle{Über die Bestimmung der Präzision einer Beobachtungsmethode nach der Methode der kleinsten Quadrate.}
In seiner ersten Begründung der Methode der kleinsten Quadrate ging \Name{Gauß} (Theoria motus corp. coel.) von der Voraussetzung aus, daß der wahrscheinlichste Wert einer beliebig oft auf dieselbe Weise direkt gemessenen Größe das arithmetische Mittel aus den durch diese Messungen erhaltenen Werten ist, und kam auf diese Weise zu dem Ausdruck
\[\frac{h}{\sqrt{\pi}}e^{-h^2t^2}dt\]
für die Wahrscheinlichkeit, daß ein Beobachtungsfehler seinem Werte nach in dem unendlich kleinen Intervall zwischen \(t\) und \(t+dt\) liegt; in diesem Ausdruck bedeutet \(h\) eine positive Konstante, welche für verschiedene Beobachtungsmethoden im allgemeinen auch verschiedene Werte hat, und zwar leuchtet ein, daß eine Beobachtungsmethode desto zuverlässiger ist, je größer der Wert der ihr zugehörigen Konstante \(h\) ist; denn die Wahrscheinlichkeit
\[\frac{h}{\sqrt{\pi}}\int_{-a}^{+a}e^{-h^2t^2}dt=\frac{1}{\sqrt{\pi}}\int_{-ha}^{+ha}e^{-u^2}du\]
dafür, daß ein Fehler seinem absoluten Werte nach die positive Größe \(a\) nicht überschreitet, ist desto größer, je größer \(h\) ist. Aus diesem Grunde hat \Name{Gauß} die Größe \(h\) die \Sp{Präzision} der Beobachtungsmethode genannt; in einer späteren Abhandlung (Zeitschrift für Astronomie usw. von \Name{Lindenau} und \Name{Bohnenberger}, Bd. I, 1816) hat er ferner gezeigt, wie man den wahrscheinlichsten Wert der Präzision einer Beobachtungsmethode bestimmen kann, wenn eine Reihe \Sp{wirklich gemachter} Beobachtungsfehler bekannt ist. Es wird für das Folgende nützlich sein, hier den von \Name{Gauß} zu diesem Zwecke eingeschlagenen Weg wieder in Erinnerung zu bringen, welcher auf dem Satze über die Wahrscheinlichkeit a posteriori beruht.

\NFolio{E60b}{96}Ist \(h\) die wahre Präzision der Beobachtungsmethode, so ist die Wahrscheinlichkeit, daß bei \(m\) aufeinanderfolgenden Beobachtungen die Fehler
\[t_1,\quad t_2,\quad \ldots,\quad t_m\]
gemacht werden, gleich
\[\alpha=\left(\frac{h}{\sqrt{\pi}}\right)^m e^{-h^2S}dt_1dt_2\ldots dt_m,\]
worin zur Abkürzung
\[S=t_1^2+t_2^2+\cdots+t_m^2\]
gesetzt ist. A priori, d. h. ehe irgend eine Messung vorgenommen ist, haben wir keinen Grund, der Präzision einer uns unbekannten Beobachtungsmethode einen Wert \(h\) eher beizulegen als einen anderen; folglich ist a posteriori, d. h. nachdem wirklich die Beobachtungsfehler \(t_1\), \(t_2\), \(\ldots t_m\) gemacht sind, die Wahrscheinlichkeit der Hypothese, daß \(h\) der wahre Wert der Präzision ist, proportional dem \(\alpha\), also proportional dem Ausdruck
\[h^me^{-h^2S},\]
welcher für
\[\frac{1}{2h^2}=\frac{S}{m},\quad\text{ also }h=\sqrt{\frac{m}{2S}}\]
ein Maximum wird; es ist also dies der wahrscheinlichste Wert der Präzision der Beobachtungsmethode.

In allen wirklichen Fällen liegt aber die Sache ganz anders. Die Objekte der Beobachtungen sind lineare Funktionen
\[v_1,\quad v_2,\quad \ldots\quad v_m\]
von gewissen unbekannten Größen \(x\), \(y\), \(z\ldots\), deren Anzahl \(n\) höchstens gleich der Anzahl \(m\) der Beobachtungen und deren Wertbestimmung gerade der Zweck dieser Beobachtungen ist. Sind nun
\[k_1,\quad k_2,\quad \ldots\quad k_m\]
die durch die Beobachtungen gelieferten Werte von \(v_1\), \(v_2\), \(\ldots v_m\), so bestimmt die aus dem obigen Wahrscheinlichkeitsgesetz eines beliebigen Fehlers \(t\) gefolgerte Methode der kleinsten Quadrate die Werte der Unbekannten \(x\), \(y\), \(z\ldots\) durch die Forderung, daß die Quadratsumme
\[(k_1-v_1)^2+(k_2-v_2)^2+\cdots+(k_m-v_m)^2=\Omega\]
ein Minimum werden soll. Wären nun diese wirklich die wahren Werte der Unbekannten, so wären die entsprechenden Werte der Differenzen
\[k_1-v_1,\quad k_2-v_2,\quad \ldots\quad k_m-v_m\] \NFolio{E60b}{97}auch die wahren Beobachtungsfehler, und man könnte versucht sein, den wahrscheinlichsten Wert der Präzision \(h\) nach der früheren Regel zu bestimmen, indem man statt \(S\) nur das Minimum \(\Omega_0\) der Funktion \(\Omega\) zu substituieren brauchte, so daß also
\[\sqrt{\frac{m}{2\Omega_0}}\]
als wahrscheinlichster Wert von \(h\) anzusehen wäre. Daß diese Formel aber nicht richtig sein kann, bemerkt man am deutlichsten in dem Falle, wo \(n=m\) ist; dann können nämlich die gemachten Beobachtungen sämtlich durch ein und dasselbe Wertsystem \(x\), \(y\), \(z\), \(\ldots\) befriedigt werden, \(\Omega_0\) ist \(=0\), und man würde \(h=\infty\), also das Resultat erhalten, daß die Beobachtungsmethode höchstwahrscheinlich absolut genau ist, während doch erst dann ein Urteil über die Präzision gestattet ist, wenn ein Überschuß von Beobachtungen vorliegt.

In einer späteren Abhandlung (Theoria combinationis etc. art. 39) in welcher das Prinzip des arithmetischen Mittels und damit zugleich das obige Wahrscheinlichkeitsgesetz eines Fehlers \(t\) ganz verlassen ist, hat \Name{Gauß} für eine ähnliche Frage (die nach dem wahrscheinlichsten Werte des sogenannten mittleren Fehlers) die richtige Antwort gegeben, welche, auf die frühere Darstellungsweise übertragen, den Ausdruck
\[\sqrt{\frac{m-n}{2\Omega_0}}\]
als wahrscheinlichsten Wert der Präzision \(h\) liefert, so daß also das Minimum \(\Omega_0\) als eine Summe von nur \((m-n)\) Fehlerquadraten zu behandeln ist. Man sieht, daß diese Formel in dem Falle \(n=m\) unter die ganz unbestimmte Form \(\frac{0}{0}\) tritt, und in der Tat ist in diesem Falle gar kein Schluß auf die Präzision gestattet.

Es erscheint nun wünschenswert, einen Beweis dieses Satzes auch aus dem obigen Wahrscheinlichkeitsgesetz abzuleiten, da dies meines Wissens in befriedigender Weise noch nicht geschehen ist\Fn{So z. B. geht \Name{Wittstein} (Anhang zu der Übersetzung von \Name{Naviers} Differentialrechnung) von dem unrichtigen Satze aus, daß, wenn \(h\) die wahre Präzision ist, der wahrscheinlichste Wert eines Fehlerquadrates \(=\frac{1}{2h^2}\), statt \(0\) ist.}. Dazu führt folgender einfache Weg.

\NFolio{E60b}{98}In der Hypothese \(B\), daß \(h\), \(x\), \(y\), \(z\), \(\ldots\) die wahren Werte der Präzision, der ersten, zweiten, dritten usw. Unbekannten sind, ist die Wahrscheinlichkeit, daß für die Funktionen
\[v_1,\quad v_2,\quad \ldots\quad v_m\]
die Werte
\[k_1,\quad k_2,\quad \ldots\quad k_m\]
durch Beobachtung geliefert, daß also die Beobachtungsfehler
\[k_1-v_1,\quad k_2-v_2,\quad \ldots\quad k_m-v_m\]
gemacht werden, proportional dem Ausdruck
\[h^me^{-h^2\Omega};\]
da nun \Sp{alle} denkbaren Hypothesen \(B\) a priori gleich wahrscheinlich sind, so ist a posteriori, d. h. nachdem wirklich die Werte \(k_1\), \(k_2\), \(\ldots k_m\) beobachtet sind, die Wahrscheinlichkeit der Hypothese \(B\) proportional demselben Ausdruck; dieselbe ist daher
\[=Ch^me^{-h^2\Omega}dhdxdydz\ldots,\]
worin
\[\frac{1}{C}=\int_{0}^{\infty}dh\int_{-\infty}^{+\infty}dx\int_{-\infty}^{+\infty}dy\int_{-\infty}^{+\infty}dz\ldots h^me^{-h^2\Omega}.\]
Fragt man nun nach dem \Sp{wahrscheinlichsten Wertsystem} von \(h\), \(x\), \(y\), \(z\), \(\ldots\), so würde man untersuchen müssen, für welche Werte \(h\), \(x\), \(y\), \(z\), \(\ldots\) der Ausdruck
\[h^me^{-h^2\Omega}\]
ein Maximum wird. Allein wir fragen nach dem wahrscheinlichsten Werte der Präzision allein; wir haben daher zunächst den Ausdruck der Wahrscheinlichkeit herzustellen, daß der Wert der Präzision zwischen \(h\) und \(h+dh\) liegt. Diesen erhält man aus dem Vorhergehenden durch Integration über alle reellen Werte von \(x\), \(y\), \(z\), \(\ldots\) Es ist aber nach bekannten Sätzen
\[\int_{-\infty}^{+\infty}dx\int_{-\infty}^{+\infty}dy\int_{-\infty}^{+\infty}dz\ldots e^{-h^2\Omega}=K\frac{1}{h^n}e^{-h^2\Omega_0},\]
worin \(K\) von \(h\) unabhängig ist; folglich ist das aus den gemachten Beobachtungen resultierende Wahrscheinlichkeitsgesetz für die Präzision von der Form
\[H.h^{m-n}e^{-h^2\Omega_0}dh,\] \NFolio{E60b}{99}worin
\[\frac{1}{H}=\int_{0}^{\infty}h^{m-n}e^{-h^2\Omega_0}dh\]
ist. Vergleicht man diese Form mit der früheren
\[H'h^me^{-h^2S}dh,\quad\text{ wo }\quad\frac{1}{H'}=\int_{0}^{\infty}h^me^{-h^2S}dh,\]
welche sich ergab, wenn \(m\) wahre Beobachtungsfehler vorlagen, deren Quadratsumme \(=S\) war, so findet man in der Tat vollständige Übereinstimmung, wenn man das Minimum \(\Omega_0\) der Summe von \(m\) Fehlerquadraten wie eine Summe von \(m-n\) wirklichen Fehlerquadraten ansieht. Der wahrscheinlichste Wert zu\Sic{e042}der Präzision ist daher wirklich
\[=\sqrt{\frac{m-n}{2\Omega_0}}.\]

Hiermit ist der eigentliche Gegenstand dieser Mitteilung beendigt; zum Schluß mag noch folgende Bemerkung gemacht werden. Wir haben als wahrscheinlichsten Wert \(h\) einen anderen gefunden, als denjenigen, welcher dem \(h\) in dem wahrscheinlichsten \Sp{System} von Werten \(h\), \(x\), \(y\), \(z\), \(\ldots\) zukommt. Man könnte nun befürchten, daß auch die Bestimmung der wahrscheinlichsten Werte von \(x\), \(y\), \(z\), \(\ldots\), wenn sie nach demselben Prinzip ausgeführt, wenn also für jede einzelne Unbekannte besonders der wahrscheinlichste Wert aufgesucht würde, von der durch die Methode der kleinsten Quadrate geforderten Regel abweichen könnte. Allein man überzeugt sich leicht, daß diese Befürchtung ungegründet ist, und daß das System der wahrscheinlichsten Werte von \(x\), \(y\), \(z\), \(\ldots\) übereinstimmt mit dem wahrscheinlichsten Wertsystem dieser Unbekannten.

Das letztere ist offenbar dasjenige, für welches die Quadratsumme \(\Omega\) ein Minimum wird, und darin besteht ja gerade der Hauptsatz der Methode der kleinsten Quadrate; die entsprechenden Werte der \(n\) Unbekannten \(x\), \(y\), \(z\), \(\ldots\) findet man bekanntlich dadurch, daß man, was immer möglich ist, die Funktion \(\Omega\) auf die Form
\[\Omega=Y^2+Z^2+\cdots+X^2+\Omega_0\]
bringt, worin \(Y\) eine lineare Funktion aller \(n\) Unbekannten ist, die dadurch bestimmt wird, daß \(\Omega-Y^2\) unabhängig von \(y\) wird; ähnlich \NFolio{E60b}{100}ist \(Z\) eine lineare Funktion der übrigen \((n-1)\) Unbekannten, und dadurch bestimmt, daß \(\Omega-Y^2-Z^2\) unabhängig von \(y\), \(z\) wird, usf., so daß endlich \(X\) eine lineare Funktion von der \(n^{\text{ten}}\) Unbekannten \(x\) allein ist. Die Werte, welche \(\Omega\) zu einem Minimum machen, sind diejenigen, welche die \(n\) Gleichungen
\[X=0,\quad\ldots\quad Z=0,\quad Y=0\]
befriedigen, und das letzte Glied \(\Omega_0\) in dieser Form stellt offenbar den Minimumwert von \(\Omega\) dar.

Fragt man nun aber nach dem wahrscheinlichsten Wert der Unbekannten \(x\) allein, so hat man zunächst den Ausdruck der Wahrscheinlichkeit abzuleiten, daß der Wert dieser Unbekannten zwischen den Grenzen \(x\) und \(x+dx\) enthalten ist. Diesen erhält man durch Integration des obigen Wertes
\[Ch^me^{-h^2\Omega}dhdxdydz\ldots\]
in bezug auf alle zulässigen Werte der Unbekannten \(h\), \(y\), \(z\), \(\ldots\) Bringt man die Summe \(\Omega\) auf die oben erwähnte Form, so gibt die sukzessive Integration in bezug auf die \((n-1)\) Unbekannten \(y\), \(z\), \(\ldots\) ein Resultat
\[C'h^{m-n+1}e^{-h^2(X^2+\Omega_0)}dhdx,\]
worin \(C'\) unabhängig von \(h\) und \(x\) ist; integriert man endlich noch in bezug auf \(h\), so erhält man für die gesuchte Wahrscheinlichkeit den Ausdruck
\[\frac{cdx}{(X^2+\Omega_0)^{\frac{m-n+2}{2}}},\]
worin
\[\frac{1}{c}=\int_{-\infty}^{+\infty}\frac{dx}{(X^2+\Omega_0)^{\frac{m-n+2}{2}}};\]
und hieraus folgt, daß derjenige Wert von \(x\), für welchen \(X=0\) wird, unter allen der wahrscheinlichste ist. Dieser Wert stimmt daher wirklich mit dem durch die Methode der kleinsten Quadrate erhaltenen überein.

\selectlanguage{german}\frenchspacing
\UnitStart{E60c}{1}{1860c. Maxima und Minima}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~84--88; here after the \emph{Werke}~I, pp.~101--104}
\NFolio{E60c}{101}\ChapTitle{Zur Theorie der Maxima und Minima.}
In den Elementen der Differentialrechnung wird folgender Satz bewiesen:

„Sind innerhalb eines gewissen Wertengebietes der unabhängigen Variabeln \(x\), \(y\), \(z\), \(\ldots\) die partiellen Derivierten erster Ordnung
\[\frac{du}{dx},\quad\frac{du}{dy},\quad\frac{du}{dz},\quad\cdots\]
einer Funktion \(u\) dieser Variabeln überall endlich und stetig, so kann ein Maximum oder Minimum von \(u\) nur da eintreten, wo diese Derivierten sämtlich verschwinden.“

Hat nämlich z. B. \(\frac{du}{dx}\) einen von Null verschiedenen Wert, so erleidet \(u\), wenn man der Variabeln \(x\) zwei beliebig kleine Änderungen von entgegengesetzten Vorzeichen gibt, ebenfalls Änderungen von entgegengesetzten Vorzeichen, so daß der entsprechende Wert von \(u\) weder ein Maximum noch ein Minimum sein kann.

Man bedient sich dieses Satzes, um die Stellen \(x\), \(y\), \(z\), \(\ldots\) aufzusuchen, wo die Funktion ein Maximum oder Minimum wird; aber dies kann auch an solchen Stellen eintreten, wo die partiellen Derivierten unstetig werden, und zwar bietet sich dieser Fall häufig in ganz einfachen Aufgaben dar, wofür das folgende Beispiel einen Beleg geben mag, bei welchem diese Erscheinung bis jetzt unbeachtet geblieben ist.

\Sp{Aufgabe}: Es sind drei Punkte \(m_1\), \(m_2\), \(m_3\) gegeben; es soll ein vierter Punkt \(m\) gefunden werden, für welchen die Summe der absoluten Distanzen \(mm_1\), \(mm_2\), \(mm_3\) so klein wie möglich ausfällt.

\Sp{Auflösung}. Man nehme willkürlich im Raume ein rechtwinkliges Koordinatensystem, nenne \(x\), \(y\), \(z\) die Koordinaten des gesuchten \NFolio{E60c}{102}Punktes \(m\), und \(r_1\), \(r_2\), \(r_3\) die absoluten Werte seiner Distanzen von den drei gegebenen Punkten \(m_1\), \(m_2\), \(m_3\), so daß
\[u=r_1+r_2+r_3\]
die Funktion von \(x\), \(y\), \(z\) ist, deren Minimumwert bestimmt werden soll. Verfährt man nun nach der gewöhnlichen Regel, so hat man
\[\begin{gathered}\frac{dr_1}{dx}+\frac{dr_2}{dx}+\frac{dr_3}{dx}=0,\quad\frac{dr_1}{dy}+\frac{dr_2}{dy}+\frac{dr_3}{dy}=0,\\ \frac{dr_1}{dz}+\frac{dr_2}{dz}+\frac{dr_3}{dz}=0\end{gathered}\]
zu setzen. Da man aber die Achsen mit jeder beliebigen Richtung \(h\) zusammenfallen lassen kann, so lassen sich diese drei Gleichungen in die einzige
\[\cos(p_1h)+\cos(p_2h)+\cos(p_3h)=0\]
zusammenfassen, in welcher \(p_1\), \(p_2\), \(p_3\) die vom Punkte \(m\) nach \(m_1\), \(m_2\), \(m_3\) laufenden Richtungen, und \((p_1h)\), \((p_2h)\), \((p_3h)\) die Winkel bedeuten, welche dieselben mit der \Sp{willkürlichen} Richtung \(h\) einschließen.

Nimmt man \(h\) senkrecht auf \(p_2\) und \(p_3\), so folgt, daß \(h\) auch senkrecht auf \(p_1\) ist, daß also die drei Richtungen \(p_1\), \(p_2\), \(p_3\) und folglich auch die vier Punkte \(m\), \(m_1\), \(m_2\), \(m_3\) in einer Ebene liegen, was sich ohnehin erwarten ließ.

Läßt man ferner \(h\) sukzessive mit \(p_1\), \(p_2\), \(p_3\) zusammenfallen, so erhält man
\[\begin{aligned}1+\cos(p_2p_1)+\cos(p_3p_1)&=0,\\ \cos(p_1p_2)+1+\cos(p_3p_2)&=0,\\ \cos(p_1p_3)+\cos(p_2p_3)+1&=0,\end{aligned}\]
woraus
\[\begin{gathered}\cos(p_2p_3)=\cos(p_3p_1)=\cos(p_1p_2)=-\frac{1}{2}\\ (p_2p_3)=(p_3p_1)=(p_1p_2)=120^{\circ}\end{gathered}\]
folgt.

Man erhält daher die bekannte Antwort, daß der Punkt \(m\) in der Ebene der drei Punkte \(m_1\), \(m_2\), \(m_3\) so zu konstruieren ist, daß je zwei der drei Richtungen \(mm_1\), \(mm_2\), \(mm_3\) einen Winkel von \(120^{\circ}\) miteinander bilden. Diese Konstruktion ist auch stets möglich, und liefert einen vollständig bestimmten Punkt \(m\), \Sp{sobald} keiner der drei Winkel des Dreiecks \(m_1m_2m_3\) größer ist als \(120^{\circ}\).

Ist aber einer der drei Winkel des Dreiecks \(m_1m_2m_3\) größer als \(120^{\circ}\), so wird diese Konstruktion unausführbar; es gibt dann \NFolio{E60c}{103}keinen Punkt \(m\) von der Beschaffenheit, daß je zwei der drei Richtungen \(mm_1\), \(mm_2\), \(mm_3\) einen Winkel von \(120^{\circ}\) bilden; es gibt also keinen Punkt \(m\), für welchen die partiellen Derivierten der Funktion \(u\) gleichzeitig verschwinden. Andererseits leuchtet aber aus dem Begriff der Funktion \(u\), welche stets positiv ist und für unendlich entfernte Punkte unendlich wächst, unmittelbar ein, daß sie irgendwo in endlicher Entfernung doch einen Minimumwert haben muß. Wir müssen daraus schließen, daß dieser Minimumwert an einer solchen Stelle eintritt, wo die partiellen Derivierten von \(u\) \Sp{unstetig} werden. Da nun die Derivierten der absoluten Distanz eines beliebigen Punktes von einem festen Punkte nur in diesem letzteren selbst unstetig werden, und \(u\) eine Summe von drei solchen absoluten Distanzen ist, so werden die Derivierten nur in den drei gegebenen Punkten \(m_1\), \(m_2\), \(m_3\) unstetig; es muß daher der gesuchte Punkt \(m\) mit einem dieser drei Punkte zusammenfallen. Da endlich für den Fall, daß der Dreieckswinkel bei \(m_1\) um unendlich wenig \Sp{kleiner} als \(120^{\circ}\) ist, die frühere Konstruktion den gesuchten Punkt \(m\) unendlich nahe bei \(m_1\) liefert, und auch, wenn dieser Winkel \(=180^{\circ}\) ist, der gesuchte Punkt offenbar mit \(m_1\) zusammenfällt, so wird es daher so gut wie gewiß, daß auch für alle Werte des Winkels zwischen \(120^{\circ}\) und \(180^{\circ}\) die Spitze desselben der gesuchte Punkt ist.

Dies bestätigt sich analytisch, wenn man die unendlich kleine Änderung der Funktion \(u\) untersucht für den Fall, daß der variable Punkt \(m\) sich unendlich wenig von dem Punkte \(m_1\) entfernt. Zieht man nämlich vom Punkte \(m_1\) aus eine beliebige Richtung \(h\), welche mit \(m_1m_2\) und \(m_1m_3\) die Winkel \(\alpha\) und \(\beta\) einschließt, so ist die in dieser Richtung \(h\) genommene Derivierte der Funktion \(u\) gleich
\[1-\cos\alpha-\cos\beta=1-2\cos\frac{\alpha+\beta}{2}\cos\frac{\alpha-\beta}{2};\]
bezeichnet man ferner mit \(\Theta\) den Winkel zwischen den Richtungen \(m_1m_2\) und \(m_1m_3\), von dem wir annehmen, daß er zwischen \(120^{\circ}\) und \(180^{\circ}\) liegt, so folgt aus den bekannten Eigenschaften
\[\alpha+\beta+\Theta\leqq 360^{\circ},\quad\alpha+\beta\eqqgtr\Theta,\]
der drei Winkel zwischen drei Richtungen, daß
\[120^{\circ}\geqq\frac{\alpha+\beta}{2}\geqq 60^{\circ},\] \NFolio{E60c}{104}also
\[-\frac{1}{2}\leqq \cos\frac{\alpha+\beta}{2}\leqq+\frac{1}{2},\]
daß also der absolute Wert von \(2\cos\frac{\alpha+\beta}{2}\cos\frac{\alpha-\beta}{2}\) ein echter Bruch ist. Mithin ist die obige Derivierte stets positiv, und folglich wächst \(u\) von dem Punkte \(m_1\) aus nach allen Richtungen hin, was zu beweisen war.

Da der absolute Wert der Differenz \(\alpha-\beta\leqq\Theta\), also \(\cos\frac{\alpha-\beta}{2}\) positiv ist, so kann die obige Derivierte nur dann den Wert Null haben, wenn
\[\cos\frac{\alpha-\beta}{2}=1;\quad \cos\frac{\alpha+\beta}{2}=+\frac{1}{2}\]
ist, d. h. wenn
\[\alpha=\beta=60^{\circ}\quad\text{ und folglich auch }\quad\Theta=120^{\circ},\]
also \(h\) die Halbierungsrichtung zwischen \(m_1m_2\) und \(m_1m_3\) ist. Aber in diesem Falle überzeugt man sich leicht, daß die zweite in derselben Richtung genommene Derivierte einen \Sp{positiven} Wert hat.

\selectlanguage{german}\frenchspacing
\UnitStart{H61}{1}{1861. Zusatz zu Dirichlet}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~58 (1861), pp.~217--228}
\NFolio{H61}{217}\ChapTitle{Zusatz zu der vorstehenden Abhandlung.}
\Center{(Von Herrn \Name{Dedekind} zu Zürich.)}
Bei dem gegenwärtigen neuen Abdruck der \Name{Dirichlet}schen Abhandlung erschien es mir zweckmäßig, zu den im §. 9 aufgestellten Sätzen die Rechnungen nachzuliefern, welche ich in die Abhandlung selbst nicht aufnehmen zu dürfen glaubte; es ist mir bei dieser erneuerten Beschäftigung mit dem Gegenstande gelungen, einen neuen allgemeinen Satz zu finden, welcher eine eigenthümliche Reciprocität zwischen je zwei zusammengehörigen Bewegungen eines und desselben flüssigen Ellipsoides ausspricht, und als speciellen Fall die Beziehung enthält, welche zwischen der Rotation eines \Name{Jacobi}schen ungleichaxigen Ellipsoides und der von mir aufgefundenen Bewegung desselben Ellipsoides Statt findet.

\Head{\SecMark{H61-s1}{§ 1}§. 1.}
Wir beschäftigen uns zunächst mit der Untersuchung desjenigen Falles, in welchem während der ganzen Dauer der Bewegung die Relationen
\[\left\{\begin{aligned}P'&=mn+m'n'+m''n''=0,\\ Q'&=nl+n'l'+n''l''=0,\\ R'&=lm+l'm'+l''m''=0\end{aligned}\right.\tag{1.}\]
Statt finden, deren geometrische Bedeutung, wie im §. 9 der Abhandlung bemerkt ist, darin besteht, daß die Hauptaxen des Ellipsoides stets von denselben Elementen der flüssigen Masse gebildet werden. Bezeichnet man, wie ich es in §. 4 der Abhandlung gethan habe, die Verbindungen
\[\begin{aligned}&l^2+l'^2+l''^2&&\text{ mit }P,\\ &m^2+m'^2+m''^2&&\text{ mit }Q,\\ &n^2+n'^2+n''^2&&\text{ mit }R,\end{aligned}\]
so ergiebt sich aus der Hypothese (1.) folgendes System von Relationen:
\[\left\{\begin{aligned}l&=P\lambda,&l'&=P\lambda',&l''&=P\lambda'',\\ m&=Q\mu,&m'&=Q\mu',&m''&=Q\mu'',\\ n&=R\nu,&n'&=R\nu',&n''&=R\nu''.\end{aligned}\right.\tag{2.}\] \NFolio{H61}{218}Es leuchtet ein, daß die neun Größen
\[\begin{gathered}\frac{l}{\sqrt{P}},\quad\frac{l'}{\sqrt{P}},\quad\frac{l''}{\sqrt{P}},\\ \frac{m}{\sqrt{Q}},\quad\frac{m'}{\sqrt{Q}},\quad\frac{m''}{\sqrt{Q}},\\ \frac{n}{\sqrt{R}},\quad\frac{n'}{\sqrt{R}},\quad\frac{n''}{\sqrt{R}}\end{gathered}\]
die Coefficienten einer orthogonalen Coordinaten-Transformation bilden, und es ist
\[PQR=1.\]
Setzt man daher
\[\begin{aligned}x'\sqrt{P}&=lx+l'y+l''z,\\ y'\sqrt{Q}&=mx+m'y+m''z,\\ z'\sqrt{R}&=nx+n'y+n''z,\end{aligned}\]
so sind \(x'\), \(y'\), \(z'\) die Coordinaten eines Punktes in Bezug auf ein neues rechtwinkliges Coordinatensystem, dessen Coordinaten in Bezug auf das ursprüngliche \(x\), \(y\), \(z\) sind. Da nun die mit der Zeit veränderlichen Coordinaten \(x\), \(y\), \(z\) eines flüssigen Elementes von den anfänglichen Coordinaten \(a\), \(b\), \(c\) desselben Elementes in folgender Weise abhängen:
\[\begin{aligned}x&=la+mb+nc,\\ y&=l'a+m'b+n'c,\\ z&=l''a+m''b+n''c,\end{aligned}\]
so sind
\[x'=a\sqrt{P},\quad y'=b\sqrt{Q},\quad z'=c\sqrt{R}\]
die Coordinaten desselben Elementes zur Zeit \(t\) in Bezug auf das neue mit der Zeit veränderliche System, und die Gleichung der Oberfläche des Ellipsoides wird
\[\frac{x'^2}{A^2P}+\frac{y'^2}{B^2Q}+\frac{z'^2}{C^2R}=1,\]
woraus die oben angegebene geometrische Bedeutung unserer Hypothese (1.) unmittelbar hervorgeht. Aber es ergiebt sich auch der Werth des Potentiales im Elemente \((x',y',z')\) oder \((a,b,c)\) zur Zeit \(t\):
\[\begin{aligned}V&=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\left(1-\frac{x'^2}{A^2P+s}-\frac{y'^2}{B^2Q+s}-\frac{z'^2}{C^2R+s}\right)\\ &=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\left(1-\frac{Pa^2}{A^2P+s}-\frac{Qb^2}{B^2Q+s}-\frac{Rc^2}{C^2R+s}\right),\end{aligned}\] \NFolio{H61}{219}also
\[\begin{aligned}&L=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{P}{A^2P+s},&&M=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{Q}{B^2Q+s},&&N=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{R}{C^2R+s},\\ &L'=0,&&M'=0,&&N'=0,\end{aligned}\]
worin
\[\Delta=\sqrt{\left(1+\frac{s}{A^2P}\right)\left(1+\frac{s}{B^2Q}\right)\left(1+\frac{s}{C^2R}\right)}\]
ist. Dieselben Werthe ergeben sich auch aus den Formeln des §. 4 der Abhandlung; doch schien es mir zweckmäßig, dieselben für unsern Fall direct abzuleiten.

\Head{\SecMark{H61-s2}{§ 2}§. 2.}
Nach diesen unmittelbaren Folgerungen aus der Hypothese gehen wir zu der Untersuchung über, wann dieselbe mit den Differentialgleichungen (a) im §. 1 der Abhandlung in Uebereinstimmung ist. Durch eine erste Differentiation erhalten wir in Verbindung mit den Integralgleichungen (I.) (in §. 5 der Abh.) folgende Gleichungen:
\[\left\{\begin{aligned}m\frac{dn}{dt}+m'\frac{dn'}{dt}+m''\frac{dn''}{dt}&=\frac{1}{2}\mathfrak{A};&n\frac{dm}{dt}+n'\frac{dm'}{dt}+n''\frac{dm''}{dt}&=-\frac{1}{2}\mathfrak{A};\\ n\frac{dl}{dt}+n'\frac{dl'}{dt}+n''\frac{dl''}{dt}&=\frac{1}{2}\mathfrak{B};&l\frac{dn}{dt}+l'\frac{dn'}{dt}+l''\frac{dn''}{dt}&=-\frac{1}{2}\mathfrak{B};\\ l\frac{dm}{dt}+l'\frac{dm'}{dt}+l''\frac{dm''}{dt}&=\frac{1}{2}\mathfrak{C};&m\frac{dl}{dt}+m'\frac{dl'}{dt}+m''\frac{dl''}{dt}&=-\frac{1}{2}\mathfrak{C};\end{aligned}\right.\tag{3.}\]
also für den Anfangszustand der Bewegung die Relationen
\[\left(\frac{dn'}{dt}\right)_0=-\left(\frac{dm''}{dt}\right)_0=\frac{1}{2}\mathfrak{A};\quad\left(\frac{dl''}{dt}\right)_0=-\left(\frac{dn}{dt}\right)_0=\frac{1}{2}\mathfrak{B};\quad\left(\frac{dm}{dt}\right)_0=-\left(\frac{dl'}{dt}\right)=\frac{1}{2}\mathfrak{C}.\text{\Sic{e043}}\]
Da ferner
\[L'=M'=N'=0\]
ist, so ergiebt die folgende Differentiation
\[\left\{\begin{aligned}\frac{dm}{dt}\frac{dn}{dt}+\frac{dm'}{dt}\frac{dn'}{dt}+\frac{dm''}{dt}\frac{dn''}{dt}&=0,\\ \frac{dn}{dt}\frac{dl}{dt}+\frac{dn'}{dt}\frac{dl'}{dt}+\frac{dn''}{dt}\frac{dl''}{dt}&=0,\\ \frac{dl}{dt}\frac{dm}{dt}+\frac{dl'}{dt}\frac{dm'}{dt}+\frac{dl''}{dt}\frac{dm''}{dt}&=0.\end{aligned}\right.\tag{4.}\]
Hieraus folgen für den Anfangszustand der Bewegung die Relationen
\[\mathfrak{B}\mathfrak{C}=2\mathfrak{A}\left\{\left(\frac{dm'}{dt}\right)_0-\left(\frac{dn''}{dt}\right)_0\right\};\quad\mathfrak{C}\mathfrak{A}=2\mathfrak{B}\left\{\left(\frac{dn''}{dt}\right)_0-\left(\frac{dl}{dt}\right)_0\right\};\quad\mathfrak{A}\mathfrak{B}=2\mathfrak{C}\left\{\left(\frac{dl}{dt}\right)_0-\left(\frac{dm'}{dt}\right)_0\right\},\] \NFolio{H61}{220}also auch
\[\mathfrak{B}^2\mathfrak{C}^2+\mathfrak{C}^2\mathfrak{A}^2+\mathfrak{A}^2\mathfrak{B}^2=0,\]
d. h.
\[\mathfrak{B}\mathfrak{C}=0,\quad\mathfrak{C}\mathfrak{A}=0,\quad\mathfrak{A}\mathfrak{B}=0.\]
Es ist daher entweder
\[\mathfrak{A}=0,\quad\mathfrak{B}=0,\quad\mathfrak{C}=0,\]
oder z. B.
\[\mathfrak{A}=0,\quad\mathfrak{B}=0,\quad\left(\frac{dl}{dt}\right)_0=\left(\frac{dm'}{dt}\right)_0.\]
In beiden Fällen entnimmt man aus den Gleichungen (3.)
\[\begin{aligned}l\frac{dn}{dt}+l'\frac{dn'}{dt}+l''\frac{dn''}{dt}&=0,\\ m\frac{dn}{dt}+m'\frac{dn'}{dt}+m''\frac{dn''}{dt}&=0,\end{aligned}\]
so daß, mit Rücksicht auf die Gleichungen (2.)
\[dn:dn':dn''=\nu:\nu':\nu''=n:n':n''\]
ist, woraus folgt, daß die Verhältnisse \(\frac{n}{n''}\), \(\frac{n'}{n''}\) constant und folglich
\[n=0,\quad n'=0\tag{5.}\]
ist. Hieraus ergiebt sich sogleich in Verbindung mit \(P'=0\), \(Q'=0\), daß auch
\[m''=0,\quad l''=0\tag{6.}\]
sein muß. Die Forderungen der Hypothese (1.) und die daraus abgeleiteten Folgerungen (3.) und (4.) reduciren sich daher auf die Gleichungen
\[R'=lm+l'm'=0;\quad l\frac{dm}{dt}+l'\frac{dm'}{dt}=\frac{1}{2}\mathfrak{C};\quad\frac{dl}{dt}\frac{dm}{dt}+\frac{dl'}{dt}\frac{dm'}{dt}=0.\]
Man setze deshalb
\[l'=hl,\quad m=-hm',\]
worin \(h\) eine neue Function bezeichnet, deren Anfangswerth \(=0\) ist; durch Einführung dieser beiden Ausdrücke für \(l'\), \(m\) in die zuletzt aufgestellten Gleichungen erhält man
\[-lm'\frac{dh}{dt}=\frac{1}{2}\mathfrak{C};\quad\left(l\frac{dm'}{dt}-m'\frac{dl}{dt}\right)\frac{dh}{dt}=0.\]
Es ist daher entweder
\[\begin{gathered}\frac{dh}{dt}=0,\quad h=0,\quad l'=0,\quad m=0,\quad\mathfrak{C}=0,\\ x=la,\quad y=m'b,\quad z=n''c\end{gathered}\] \NFolio{H61}{221}oder, wenn \(\mathfrak{C}\) von Null verschieden,
\[\begin{gathered}l\frac{dm'}{dt}=m'\frac{dl}{dt},\quad m'=l,\quad l'=-m,\\ x=la+mb,\quad y=-ma+lb,\quad z=n''c.\end{gathered}\]
Der erste dieser beiden Fälle stimmt mit dem zu Anfang des §. 9 der Abhandlung angeführten überein; bezeichnet man die Axen \(Al\), \(Bm'\), \(Cn''\) mit \(\alpha\), \(\beta\), \(\gamma\), so hat man zur Bestimmung derselben und der Function \(\sigma\) die Gleichungen
\[\begin{aligned}&\alpha\frac{d^2\alpha}{dt^2}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\alpha^2}{\alpha^2+s};\quad\beta\frac{d^2\beta}{dt^2}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\beta^2}{\beta^2+s};\\ &\gamma\frac{d^2\gamma}{dt}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\gamma^2}{\gamma^2+s};\quad\alpha\beta\gamma=\text{Const.}\end{aligned}\text{\Sic{e044}}\]
worin
\[\Delta=\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}\]
ist.

Im zweiten Fall reduciren sich die Gleichungen (a) (§. 1 der Abh.) auf die folgenden fünf:
\[\begin{aligned}l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}&=\frac{2\sigma}{A^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{A^2+n''s},\\ m\frac{d^2m}{dt^2}+l\frac{d^2l}{dt^2}&=\frac{2\sigma}{B^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{B^2+n''s},\\ n''\frac{d^2n''}{dt^2}&=\frac{2\sigma}{C^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''^2}{C^2n''^2+s},\\ l\frac{d^2m}{dt^2}-m\frac{d^2l}{dt^2}&=0,\\ (l^2+m^2)n''&=1,\end{aligned}\]
worin
\[\Delta=\sqrt{\left(1+\frac{n''s}{A^2}\right)\left(1+\frac{n''s}{B^2}\right)\left(1+\frac{s}{C^2n''^2}\right)}.\]
Wenn nun \(A=B\) ist, so sind die beiden ersten dieser Gleichungen unter einander identisch, und man erhält den in §§. 6--8 der Abhandlung untersuchten Fall. Ist dagegen \(B\) von \(A\) verschieden, so ergiebt die genauere Untersuchung, wie sie sogleich angedeutet werden soll, daß diesen fünf zur Bestimmung der vier Functionen \(l\), \(m\), \(n''\), \(\sigma\) dienenden Gleichungen nur durch ein constantes
\[n''=1\] \NFolio{H61}{222}Genüge geschieht. Es folgt dann
\[\begin{aligned}&\sigma=\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)}=\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{1+\frac{s}{C^2}},\\ &l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}=-\frac{2\varepsilon\pi}{A^2B^2}\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{s}{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)}=-k^2;\\ &l\frac{d^2m}{dt^2}-m\frac{d^2l}{dt^2}=0;\quad l^2+m^2=1,\end{aligned}\]
worin
\[\Delta=\sqrt{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)\left(1+\frac{s}{C^2}\right)}.\]
Damit die drei letzten Gleichungen mit einander harmoniren, ist erforderlich, daß
\[\begin{gathered}\frac{d^2l}{dt^2}=-k^2l,\quad\frac{d^2m}{dt^2}=-k^2m,\\ l=\cos kt+\left(\frac{dl}{dt}\right)_0\frac{\sin kt}{k},\quad m=\left(\frac{dm}{dt}\right)_0\frac{\sin kt}{k}\end{gathered}\]
ist; aus \(l^2+m^2=1\), folgt endlich
\[\begin{gathered}\left(\frac{dl}{dt}\right)_0=0,\quad\left(\frac{dm}{dt}\right)_0=k,\\ l=\cos kt,\quad m=\sin kt,\end{gathered}\]
worin \(k\) zweideutig ist. Dies ist der Satz von \Name{Jacobi}.

Daß wirklich in diesem Falle \(n''\) constant sein muß, ergiebt sich auf folgendem Wege, dessen nähere Ausführung hier aber zu viel Raum einnehmen würde. Die beiden ersten der fünf Gleichungen geben \(\sigma\) und \(l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}\) ausgedrückt durch \(n''\); verbindet man hiermit die beiden letzten Gleichungen und verfährt wie in §. 6 der Abhandlung, so kann man \(l\) und \(m\) vollständig eliminiren, und man erhält folgende Differentialgleichung zweiter Ordnung
\[\frac{1}{2n''^2}\frac{d^2n''}{dt^2}-\frac{3}{4n''^3}\left(\frac{dn''}{dt}\right)^2+\omega_0^2n''=2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''s}{(A^2+n''s)(B^2+n''s)},\]
welche nun noch mit der dritten jener fünf Gleichungen
\[n''\frac{d^2n''}{dt^2}=\frac{2\varepsilon\pi}{C^2}\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{A^2}{A^2+n''s}\cdot\frac{B^2}{B^2+n''s}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''^2}{C^2n''^2+s}\]
harmoniren muß. Allein aus der Combination dieser beiden Gleichungen leitet man eine von \(\frac{dn''}{dt}\), \(\frac{d^2n''}{dt^2}\) befreite Gleichung ab, von welcher man nachweisen \NFolio{H61}{223}kann, daß sie für kein noch so kleines an \(n''=1\) angrenzendes Intervall von Werthen eine Identität in Bezug auf \(n''\) sein kann, wie auch die Integrationsconstanten und die Axen \(A\), \(B\), \(C\) beschaffen sein mögen. Woraus folgt, daß \(n''\) constant sein muß.

\Head{\SecMark{H61-s3}{§ 3}§. 3.}
Statt nun die zweite Hypothese, welche darin besteht, daß während der ganzen Dauer der Bewegung die Relationen
\[\begin{aligned}T&=\frac{\lambda'\lambda''}{A^2}+\frac{\mu'\mu''}{B^2}+\frac{\nu'\nu''}{C^2}=0,\\ T'&=\frac{\lambda''\lambda}{A^2}+\frac{\mu''\mu}{B^2}+\frac{\nu''\nu}{C^2}=0,\\ T''&=\frac{\lambda\lambda'}{A^2}+\frac{\mu\mu'}{B^2}+\frac{\nu\nu'}{C^2}=0\end{aligned}\]
Statt finden, in ähnlicher Weise zu behandeln, wie die soeben untersuchte, ziehe ich es vor, einen allgemeinen Satz zu beweisen, vermöge dessen diese Discussion sogleich auf die vorhergehende zurückgeführt werden kann. Freilich ist die Umformung der Differentialgleichungen (a) (§. 1 der Abh.), welche zu diesem Resultat führt, etwas umständlich, allein es ist mir bis jetzt nicht geglückt, dasselbe auf einem kürzeren Wege zu erreichen.

Durch die zu Anfang des §. 2 der Abhandlung angedeutete Auflösung der neun Differentialgleichungen erhält man z. B.
\[\left\{\begin{aligned}\frac{d^2l}{dt^2}&=\frac{2\sigma}{A^2}\lambda-2\varepsilon(L\lambda+N'\mu+M'\nu),\\ \frac{d^2m}{dt^2}&=\frac{2\sigma}{B^2}\mu-2\varepsilon(N'\lambda+M\mu+L'\nu),\\ \frac{d^2n}{dt^2}&=\frac{2\sigma}{C^2}\nu-2\varepsilon(M'\lambda+L'\mu+N\nu),\end{aligned}\right.\tag{7.}\]
und hieraus ergeben sich die sechs andern zweiten Derivirten durch gleichzeitige Accentuation der Buchstaben \(l\), \(m\), \(n\), \(\lambda\), \(\mu\), \(\nu\). Setzen wir ferner zur Abkürzung
\[\begin{aligned}&K=\pi\int_{0}^{\infty}\frac{ds}{\Delta^3}+\left(\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}\right)\pi\int_{0}^{\infty}\frac{sds}{\Delta^3},\\ &K'=\pi\int_{0}^{\infty}\frac{sds}{\Delta^3};\quad K''=\pi\int_{0}^{\infty}\frac{s^2ds}{\Delta^3},\end{aligned}\]
so ist zufolge §. 4 der Abhandlung:
\NFolio{H61}{224}\[\begin{aligned}L&=\frac{K}{A^2}-\frac{QR-P'^2}{A^4}K'+\frac{P}{A^2B^2C^2}K'',\\ M&=\frac{K}{B^2}-\frac{RP-Q'^2}{B^4}K'+\frac{Q}{A^2B^2C^2}K'',\\ N&=\frac{K}{C^2}-\frac{PQ-R'^2}{C^4}K'+\frac{R}{A^2B^2C^2}K'',\\ L'&=-\frac{Q'R'-P'P}{B^2C^2}K'+\frac{P'}{A^2B^2C^2}K'',\\ M'&=-\frac{R'P'-Q'Q}{C^2A^2}K'+\frac{Q'}{A^2B^2C^2}K'',\\ N'&=-\frac{P'Q'-R'R}{A^2B^2}K'+\frac{R'}{A^2B^2C^2}K''.\end{aligned}\]
Hieraus findet man
\[\begin{aligned}L\lambda+N'\mu+M'\nu&=\frac{K}{A^2}\lambda-\frac{K'}{A^2}(S\lambda+T''\lambda'+T'\lambda'')+\frac{K''}{A^2}\frac{l}{B^2C^2},\\ N'\lambda+M\mu+L'\nu&=\frac{K}{B^2}\mu-\frac{K'}{B^2}(S\mu+T''\mu'+T'\mu'')+\frac{K''}{B^2}\frac{m}{C^2A^2},\\ M'\lambda+L'\mu+N\nu&=\frac{K}{C^2}\nu-\frac{K'}{C^2}(S\nu+T''\nu'+T'\nu'')+\frac{K''}{C^2}\frac{n}{A^2B^2}.\end{aligned}\]
Multiplicirt man daher die Gleichungen (7.) der Reihe nach einmal mit \(A^2l\), \(B^2m\), \(C^2n\); dann mit \(A^2l'\), \(B^2m'\), \(C^2n'\); endlich mit \(A^2l''\), \(B^2m''\), \(C^2n''\) und addirt jedesmal, so erhält man die folgenden Gleichungen:
\[\left\{\begin{aligned}A^2l\frac{d^2l}{dt^2}+B^2m\frac{d^2m}{dt^2}+C^2n\frac{d^2n}{dt^2}&=2\sigma-2\varepsilon\{K-SK'+(S'S''-T^2)K''\},\\ A^2l'\frac{d^2l}{dt^2}+B^2m'\frac{d^2m}{dt^2}+C^2n'\frac{d^2n}{dt^2}&=-2\varepsilon\{-T''K'+(TT'-T''S'')K''\},\\ A^2l''\frac{d^2l}{dt^2}+B^2m''\frac{d^2m}{dt^2}+C^2n''\frac{d^2n}{dt^2}&=-2\varepsilon\{-T'K'+(T''T-T'S')K''\}.\end{aligned}\right.\tag{8.}\]
Es wird nicht nöthig sein, die sechs anderen Gleichungen, welche man durch Accentuation (die jedoch nicht auf \(K\), \(K'\), \(K''\) auszudehnen ist) aus diesen erhält, ebenfalls hieher zu setzen; doch bemerke ich, daß aus den drei Paaren dieser Gleichungen, auf deren rechter Seite \(\sigma\) fehlt, sogleich die drei Integralgleichungen (II.) (§. 5 der Abh.) folgen, welche von dem Princip der Flächen herrühren. Die Gleichungen (8.) führen nun zum Beweise eines neuen Satzes über das \Name{Dirichlet}sche Problem. Zu dem Zweck führe ich folgende neun Functionen der Zeit ein:
\NFolio{H61}{225}\[\begin{aligned}l_1&=l;&m_1&=\frac{A}{B}l';&n_1&=\frac{A}{C}l'';\\ l_1'&=\frac{B}{A}m;&m_1'&=m';&n_1'&=\frac{B}{C}m'';\\ l_1''&=\frac{C}{A}n;&m_1''&=\frac{C}{B}n';&n_1''&=n'';\end{aligned}\]
und übertrage jede früher zur Abkürzung eingeführte Bezeichnung durch Anhängung des Index \(1\) auf die Verbindungen, welche in derselben Weise von diesen neuen Functionen abhängen, so daß z. B.
\[P_1=l_1^2+l_1'^2+l_1''^2\]
ist. Dann ergiebt sich
\[\begin{aligned}P_1&=B^2C^2(S'S''-T^2);&P_1'&=A^2BC(T'T''-TS),\\ Q_1&=C^2A^2(S''S-T'^2);&Q_1'&=B^2CA(T''T-T'S');\\ R_1&=A^2B^2(SS'-T''^2);&R_1'&=C^2AB(TT'-T''S'');\end{aligned}\]
ferner
\[\begin{aligned}Q_1R_1-P_1'^2&=A^2S;&Q_1'R_1'-P_1'P_1&=BCT;\\ R_1P_1-Q_1'^2&=B^2S';&R_1'P_1'-Q_1'Q_1&=CAT';\\ P_1Q_1-R_1'^2&=C^2S'';&P_1'Q_1'-R_1'R_1&=ABT''.\end{aligned}\]
Da ferner umgekehrt
\[\begin{aligned}l&=l_1;&m&=\frac{A}{B}l_1';&n&=\frac{A}{C}l_1'';\\ l'&=\frac{B}{A}m_1;&m'&=m_1';&n'&=\frac{B}{C}m_1'';\\ l''&=\frac{C}{A}n_1;&m''&=\frac{C}{B}n_1';&n''&=n_1''\end{aligned}\]
ist, so folgt unmittelbar, daß auch
\[\begin{aligned}&P=B^2C^2(S_1'S_1''-T_1^2);\quad P'=A^2BC(T_1'T_1''-T_1S_1);\\ &\text{etc.}\end{aligned}\]
und
\[\begin{aligned}&QR-P'^2=A^2S_1;\quad Q'R'-P'P=BCT_1;\\ &\text{etc.}\end{aligned}\]
ist. Nun war früher
\[\frac{P}{B^2C^2}+\frac{Q}{C^2A^2}+\frac{R}{A^2B^2}=S'S''-T^2+S''S-T'^2+SS'-T''^2;\]
zufolge der vorstehenden Relationen ist dieser Ausdruck aber auch gleich dem folgenden:
\NFolio{H61}{226}\[S_1'S_1''-T_1^2+S_1''S_1-T_1'^2+S_1S_1'-T_1''^2=\frac{P_1}{B^2C^2}+\frac{Q_1}{C^2A^2}+\frac{R_1}{A^2B^2},\]
und ebenso ergiebt sich
\[\begin{aligned}\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}&=S+S'+S''=\\ \frac{Q_1R_1-P_1'^2}{A^2}+\frac{R_1P_1-Q_1'^2}{B^2}+\frac{P_1Q_1-R_1'^2}{C^2}&=S_1+S_1'+S_1'',\end{aligned}\]
folglich
\[\begin{gathered}\Delta_1=\Delta,\\ K_1=K,\quad K_1'=K',\quad K_1''=K''\end{gathered}\]
und daher
\[\begin{aligned}L_1&=\frac{K_1}{A^2}-\frac{Q_1R_1-P_1'^2}{A^4}K_1'+\frac{P_1}{A^2B^2C^2}K_1''\\ &=\frac{K}{A^2}-\frac{S}{A^2}K'+\frac{S'S''-T^2}{A^2}K''\\ &\text{etc.}\\ L_1'&=-\frac{Q_1'R_1'-P_1'P_1}{B^2C^2}K_1'+\frac{P_1'}{A^2B^2C^2}K_1''\\ &=-\frac{T}{BC}K'+\frac{T'T''-TS}{BC}K''\\ &\text{etc.}\end{aligned}\]
Hieraus folgt nun endlich, daß die Gleichungen (8.) sich folgendermaßen schreiben lassen:
\[\begin{aligned}l_1\frac{d^2l_1}{dt^2}+l_1'\frac{d^2l_1'}{dt^2}+l_1''\frac{d^2l_1''}{dt^2}&=\frac{2\sigma}{A^2}-2\varepsilon L_1,\\ m_1\frac{d^2l_1}{dt^2}+m_1'\frac{d^2l_1'}{dt^2}+m_1''\frac{d^2l_1''}{dt^2}&=-2\varepsilon N_1',\\ n_1\frac{d^2l_1}{dt^2}+n_1'\frac{d^2l_1'}{dt^2}+n_1''\frac{d^2l_1''}{dt^2}&=-2\varepsilon M_1'.\\ \text{etc.}&\end{aligned}\]
Da nun außerdem
\[\sum\pm l_1m_1'n_1''=\sum\pm lm'n''=1,\]
so ergiebt sich durch Vergleichung mit den Gleichungen (a) (§. 1 der Abh.) folgendes Theorem:

\emph{Einer jeden durch die Gleichungen}
\[\begin{aligned}x&=la+mb+nc,\\ y&=l'a+m'b+n'c,\\ z&=l''a+m''b+n''c\end{aligned}\]
\emph{ausgedrückten Bewegung eines flüssigen Ellipsoides, dessen anfängliche Oberfläche die Gleichung}
\NFolio{H61}{227}\[\frac{a^2}{A^2}+\frac{b^2}{B^2}+\frac{c^2}{C^2}=1\]
\emph{hat, entspricht durch Abänderung des anfänglichen Bewegungszustandes eine zweite durch die Gleichungen}
\[\begin{aligned}x_1&=la+\frac{A}{B}l'b+\frac{A}{C}l''c,\\ y_1&=\frac{B}{A}ma+m'b+\frac{B}{C}m''c,\\ z_1&=\frac{C}{A}na+\frac{C}{B}n'b+n''c\end{aligned}\]
\emph{ausgedrückte Bewegung desselben Ellipsoides.}

Ueber diesen Satz mögen hier nur folgende allgemeine Bemerkungen noch Platz finden. Die zweite Bewegung unterscheidet sich von der ersten dadurch, daß an die Stelle von
\[\left(\frac{dm}{dt}\right)_0,\quad\left(\frac{dn}{dt}\right)_0,\quad\left(\frac{dl'}{dt}\right)_0,\quad\left(\frac{dn'}{dt}\right)_0,\quad\left(\frac{dl''}{dt}\right)_0,\quad\left(\frac{dm''}{dt}\right)_0\]
die Größen
\[\frac{A}{B}\left(\frac{dl'}{dt}\right)_0,\quad\frac{A}{C}\left(\frac{dl''}{dt}\right)_0,\quad\frac{B}{A}\left(\frac{dm}{dt}\right)_0,\quad\frac{B}{C}\left(\frac{dm''}{dt}\right)_0,\quad\frac{C}{A}\left(\frac{dn}{dt}\right)_0,\quad\frac{C}{B}\left(\frac{dn'}{dt}\right)_0\]
treten. Die beiden anfänglich coincidirenden Ellipsoide sind auch zu jeder späteren Zeit einander congruent, da \(\Delta_1=\Delta\) ist. Je zwei anfänglich zusammenfallende Theilchen erleiden in beiden Bewegungen zu derselben Zeit auch denselben Druck, da für beide Bewegungen \(\sigma\) dieselbe Bedeutung hat; dies läßt sich auch leicht durch die im §. 4 der Abhandlung zur Bestimmung von \(\sigma\) gegebene Formel verificiren, da die Größen
\[\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}\quad\text{ und }\quad\sum\frac{dl}{dt}\frac{d\lambda}{dt}\]
beim Uebergange von der einen Bewegung zur anderen ungeändert bleiben.

Es verdient ferner bemerkt zu werden, daß in Folge der Willkürlichkeit der Vorzeichen der Axen \(A\), \(B\), \(C\) jedesmal vier solche correspondirende Bewegungen existiren, welche unter einander in derselben Beziehung stehen, wie die vier durch die Coefficientensysteme
\[\begin{gathered}\begin{array}{rrr}l,&m,&n,\\ l',&m',&n',\\ l'',&m'',&n'',\end{array}\quad\begin{array}{rrr}l,&-m,&-n,\\ -l',&m',&n',\\ -l'',&m'',&n'',\end{array}\\ \begin{array}{rrr}l,&-m,&n,\\ -l',&m',&-n',\\ l'',&-m'',&n'',\end{array}\quad\begin{array}{rrr}l,&m,&-n,\\ l',&m',&-n',\\ -l'',&-m'',&n''\end{array}\end{gathered}\] \NFolio{H61}{228}charakterisirten Bewegungen, welche durch Vertauschung der positiven Coordinatenrichtungen mit den negativen aus einander entspringen.

Endlich leuchtet ein, daß bei dem Uebergange von der einen zu der anderen Bewegung die Integralgleichungen (I.) und (II.) sich mit einander vertauschen, während das aus dem Princip der lebendigen Kraft herrührende Integral (III.) ungeändert bleibt (§. 5 der Abh.).

Wenn ferner für den Anfangszustand der Bewegung die Relationen
\[B\left(\frac{dm}{dt}\right)_0=A\left(\frac{dl'}{dt}\right)_0,\quad C\left(\frac{dn}{dt}\right)_0=A\left(\frac{dl''}{dt}\right)_0,\quad B\left(\frac{dm''}{dt}\right)_0=C\left(\frac{dn'}{dt}\right)_0\]
gelten, so ist auch für die ganze Dauer der Bewegung
\[Bm=Al',\quad Cn=Al'',\quad Bm''=Cn'\]
und die beiden Bewegungen sind identisch. In diesem Fall reduciren sich die neun Differentialgleichungen (a.) auf nur sechs wesentlich verschiedene, und die Bewegung hängt nur noch von fünf willkürlichen Constanten ab.

\Head{\SecMark{H61-s4}{§ 4}§. 4.}
Ist nun während der ganzen Dauer der Bewegung \(T=0\), \(T'=0\), \(T''=0\), so ist in der correspondirenden Bewegung beständig
\[P_1'=0,\quad Q_1'=0,\quad R_1'=0\]
und umgekehrt. Die Gleichungen der letzteren haben daher zufolge unserer ersten Untersuchung entweder die Form
\[x_1=l_1a,\quad y_1=m_1'b,\quad z_1=n_1''c\]
oder
\[x_1=l_1a+m_1b,\quad y_1=-m_1a+l_1b,\quad z_1=n_1''c;\quad B=A,\]
in welchen beiden Fällen die ursprüngliche Bewegung dieselben Gleichungen hat; oder endlich die correspondirende Bewegung besteht in der gleichförmigen Rotation
\[x_1=a\cos kt+b\sin kt,\quad y_1=-a\sin kt+b\cos kt,\quad z_1=c\]
eines \Name{Jacobi}schen ungleichaxigen Ellipsoides. Dann ist die ursprüngliche Bewegung durch die Gleichungen
\[x=a\cos kt-b\frac{A}{B}\sin kt,\quad y=a\frac{B}{A}\sin kt+b\cos kt,\quad z=c\]
ausgedrückt, und hierin besteht der am Schluß der \Name{Dirichlet}schen Abhandlung von mir mitgetheilte Satz.

Zürich, den \(6^{\text{ten}}\) August 1860.

\selectlanguage{german}\frenchspacing
\UnitStart{B73}{1}{1873. Bachmanns Kreistheilung}{1}
\Source{\emph{Zeitschrift für Mathematik und Physik}~18 (1873), Literaturzeitung, pp.~14--24}
\NFolio{B73}{14}\ChapTitle{\textbf{Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie.} Akademische Vorlesungen von Dr. \Name{Paul Bachmann}, a.-o. Professor an der Universität Breslau. Leipzig, B. G. Teubner. 1872.}
Der Aufforderung des Herrn Hofrath \Name{Schlömilch}, das vorliegende Werk in der „Zeitschrift für Mathematik und Physik“ näher zu besprechen, komme ich um so lieber nach, als ich das Erscheinen desselben mit aufrichtiger Freude begrüsst habe. Denn ein grosses und höchst interessantes Gebiet wird hier zum ersten Male in zweckmässiger Abgrenzung und lichtvoller Darstellung dem lernenden mathematischen Publikum leicht zugänglich gemacht, und zwar unter Voraussetzung von nur sehr mässigen Vorkenntnissen aus der Algebra und Zahlentheorie.

Die Lehre von der Kreistheilung, d. h. die Theorie der Gleichungen von der Form \(x^m = 1\), wo \(m\) eine gegebene positive ganze Zahl bedeutet, ist, obwohl eine Menge interessanter Eigenschaften der Einheitswurzeln \(x\) \NFolio{B73}{15}schon früher bekannt waren, doch erst durch \Name{Gauss} auf ihre eigentlichen Principien zurückgeführt und dadurch der Ausgangspunkt für eine ganz neue Wissenschaft von unermesslicher Ausdehnung geworden. Die siebente Section der 1801 erschienenen „\emph{Disquisitiones Arithmeticae}“, welche den Titel „\emph{De aequationibus circuli sectiones definientibus}“ führt, enthält eine rein algebraische Methode, die obige Gleichung, deren Auflösung mittels der trigonometrischen Functionen längst bekannt war, auf andere Gleichungen von niedrigerem und zwar von möglichst niedrigem Grade zu reduciren. Hierbei tritt zum ersten Male der Begriff der Irreductibilität auf (Art. 341), welcher entscheidend für die ganze Richtung der späteren Algebra geworden ist; obgleich \Name{Gauss} nur einen geringen Gebrauch von demselben macht (Art. 346), so zweifle ich doch nicht daran, dass dieses Grundprincip ihn auch bei der Entdeckung des Einzelnen geleitet und dass er nur der Kürze halber die synthetische Darstellung vorgezogen hat; namentlich lassen hierauf die gewichtigen Worte schliessen (Art. 365): „\emph{omnique rigore demonstrare possumus, has aequationes elevatas nullo modo nec evitari nec ad inferiores reduci posse, etsi limites hujus operis hanc demonstrationem hic tradere non patiantur, quod tamen monendum esse duximus, ne quis adhuc alias sectiones praeter eas quas theoria nostra suggerit, e. g. in 7, 11, 13, 19 etc. partes, ad constructiones geometricas perducere speret, tempusque inutiliter terat}“. Die Wahrheit der in denselben enthaltenen Behauptung ist nach dem gegenwärtigen Stande der Algebra, namentlich seit der Fortbildung und Verallgemeinerung der \Name{Gauss}'schen Gedanken durch \Name{Abel} und \Name{Galois} leicht zu beweisen. In der That ist aus dem von \Name{Gauss} gelegten Keime eine Wissenschaft entstanden, welche man, um in einem Nichtkenner wenigstens eine dunkle Vorstellung von ihrem Charakter zu erwecken, vielleicht als die Wissenschaft von der algebraischen Verwandtschaft der Zahlen oder, wenn man sich eines von mir gewählten Ausdruckes bedienen will, als die Wissenschaft von der Verwandtschaft der Körper bezeichnen könnte. Es zeigt sich nämlich, dass die eigenthümliche Beschaffenheit einer Gleichung, die Möglichkeit, ihre Auflösung auf die von anderen Gleichungen zurückzuführen, erst dann deutlich erkannt werden kann, wenn man ausser ihren Wurzeln noch unendlich viele andere Zahlen betrachtet, welche aus einer oder mehreren von ihnen rational ableitbar sind und deren Inbegriff eben Das bildet, was ich einen Körper nenne, nämlich ein System von Zahlen, die sich durch die vier einfachsten, rationalen arithmetischen Operationen immer wieder reproduciren. Eigenschaften einer Gleichung werden bei dieser Auffassung zu Eigenschaften des entsprechenden Körpers, Beziehungen zwischen Gleichungen stellen sich dar als Verwandtschaft zwischen den Körpern; namentlich entsteht bei gegenseitiger Durchdringung zweier Körper \(A\), \(B\) immer wieder ein Körper, ihr kleinstes gemeinschaftliches Multiplum oder kürzer ihr Product \(AB\), dessen Natur wesentlich von der Verwandtschaft der beiden Körper abhängt.

\NFolio{B73}{16}Neben dieser Entwickelung der eigentlichen Algebra, welche der Theorie der Kreistheilung den ersten Impuls verdankt, und Hand in Hand mit ihr hat die Zahlentheorie einen grossartigen Aufschwung genommen. Die algebraischen Untersuchungen von \Name{Gauss} im Gebiete der Kreistheilung bedurften schon einiger, wenn auch sehr elementarer Hilfssätze aus der Zahlentheorie; bald aber zeigte es sich, dass umgekehrt die Kreistheilung zu einer unerschöpflichen Quelle wurde, aus welcher immer neuer und bedeutender Gewinn für die Zahlentheorie ausströmte. Man kann sagen, dass fast alle späteren Fortschritte, welche die Zahlentheorie unter den Händen von \Name{Gauss}, \Name{Jacobi}, \Name{Dirichlet}, \Name{Eisenstein}, \Name{Kummer}, \Name{Kronecker} gemacht hat, entweder der Kreistheilung geradezu ihre Entstehung verdanken oder, was in einigen Fällen noch merkwürdiger war, in einen vorher ungeahnten Zusammenhang mit der Kreistheilung traten. Zu diesen letzteren Fortschritten gehören die Untersuchungen von \Name{Gauss} und \Name{Dirichlet} über die Classenzahl der quadratischen Formen, zu den ersteren die Erweiterung des Begriffes der ganzen Zahl durch \Name{Gauss}, deren Verallgemeinerung später zu der Schöpfung der idealen Zahlen durch \Name{Kummer} geführt hat.

Es ist nun zu verwundern, dass trotz der so eben kurz geschilderten Rolle, welche die Kreistheilung in der Geschichte der neueren Mathematik spielt, und trotz der grossen Berühmtheit, deren sie sich vor anderen, mindestens ebenso tiefsinnigen Schöpfungen von \Name{Gauss} zu erfreuen hat --- man denke nur an das Siebenzehneck ---, es ist zu verwundern, dass trotzdem kein Lehrbuch erschienen ist, in welchem die Kreistheilung mit voller Berücksichtigung des theils von \Name{Gauss}, theils von seinen Nachfolgern durchforschten Details als ein abgerundetes Ganzes dargestellt ist. Es ist daher ein höchst dankenswerthes Unternehmen des Verfassers, durch das vorliegende Werk diese empfindliche Lücke in unserer mathematischen Literatur auszufüllen, und ich freue mich, hinzufügen zu können, wofür allerdings schon sein Name hinreichende Bürgschaft leistet, dass er dieses Unternehmen in vortrefflicher Weise ausgeführt hat. Für Jeden, der ein tieferes Studium der Algebra und ihrer Beziehungen zur Zahlentheorie beabsichtigt, wird dieses Werk den besten Führer abgeben, weil es ihn ohne Voraussetzung grosser Vorkenntnisse in die Mitte eines überaus reichen und bisher nicht leicht zugänglichen Stoffes einführt, in welchem man durchaus orientirt sein muss, wenn man zu höheren Untersuchungen fortschreiten will.

Ich erlaube mir nun, im Folgenden eine Reihe von Bemerkungen mitzutheilen, zu welchen mich einzelne Stellen oder auch ganze Abschnitte des Werkes veranlasst haben. Wenn ich dabei einzelne Punkte hervorhebe, bei welchen ich eine andere Anordnung oder Darstellung als die vom Verfasser befolgte erwähne oder empfehle, so geschieht dies keineswegs, um Tadel auszusprechen; Jeder, der sich gründlich mit einem bestimmten \NFolio{B73}{17}Gegenstande beschäftigt hat --- und seit 18 Jahren habe ich mich diesem Theile der Mathematik mit besonderer Vorliebe zugewandt ---, bildet sich gewisse, ihm eigenthümliche Gesichtspunkte aus, die er für besonders werthvoll hält, während sie einem Andern weniger wichtig erscheinen, und ich gebe zu, dass hierbei Vieles reine Geschmackssache ist. Aber ich benutze doch gern diese Gelegenheit, aus meiner langjährigen Beschäftigung mit diesem Gegenstande einige Mittheilungen über meine Ansichten und auch einige Abschweifungen auf verwandte Gegenstände zu machen, in der Hoffnung, dass sie einigen Lesern willkommen sein werden. Ich lasse sie hier ohne innere Verbindung so folgen, wie sie beim Durchlesen des Werkes entstanden sind, indem ich nur auf die betreffende Stelle verweise.

\Sp{Vorlesung 3, Nr. 2 und 3, Seite 13.} Der Nachweis der Existenz primitiver Einheitswurzeln würde, wie ich glaube, durch eine kleine Umstellung an Klarheit und Präcision gewinnen. Da nämlich \(\psi(d)\) definirt wird als die Anzahl der \(n^{\text{ten}}\) Einheitswurzeln, welche zum Exponenten \(d\) gehören, so erscheint, ehe nicht das Gegentheil bewiesen ist, \(\psi(d)\) als abhängig nicht blos von \(d\), sondern möglicherweise auch von \(n\), und die Anwendbarkeit des in der vorhergehenden Vorlesung bewiesenen Summensatzes zur Bestimmung von \(\psi(d)\) bleibt Zweifeln unterworfen, welche erst nachträglich durch die Bemerkungen in Nr. 3 gehoben werden. Am einfachsten gestaltet sich wohl die Untersuchung, wenn der Begriff der primitiven Einheitswurzeln vorangestellt und \(\psi(n)\) als die Anzahl der primitiven \(n^{\text{ten}}\) Einheitswurzeln definirt wird.

\Sp{Vorlesung 4, Seite 20.} In dieser Vorlesung werden die ersten Begriffe aus der sogenannten Theorie der höheren Congruenzen mitgetheilt. Eine etwas weiter gehende Darstellung, welche auch die wichtigsten Sätze über Primfunctionen enthielte, würde bei manchen späteren Gelegenheiten sich als sehr nützlich erweisen, namentlich für die 5., 17. und 18. Vorlesung; aber sie würde freilich auch viel mehr Raum erfordern. Der Beweis des Satzes von \Name{Schönemann} (S. 26) lässt sich unter Voraussetzung des \Name{Fermat}'schen Satzes durch die Theorie der Transformation der symmetrischen Functionen abkürzen, welche vom Verfasser doch an manchen Stellen (z. B. in Vorlesung 5, Nr. 4) als bekannt vorausgesetzt wird.

\Sp{Vorlesung 5, Nr. 6 und 7.} Die Mittheilung eines speciellen Falles des allgemeinen Irreductibilitätssatzes von \Name{Kronecker} veranlasst mich, den eigentlichen Nerv seines Beweises (sowie auch desjenigen von \Name{Arndt}) hier hervorzuheben; dies kann mit verhältnissmässiger Kürze geschehen, wenn man einige allgemeine Begriffe über ganze algebraische Zahlen und einige Sätze aus der Theorie der Ideale als bekannt voraussetzt, welche ich theils in der zweiten Auflage von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie bewiesen, theils in den Göttinger „Gelehrten Anzeigen“ (20. September 1871) ohne Beweis mitgetheilt habe. Bedeutet \(\mu\) eine primitive \(m^{\text{te}}\) \NFolio{B73}{18}Einheitswurzel, so kommt Alles auf den zahlentheoretischen Gehalt der Zahl \((1 - \mu)\) an. Ist \(m = 1\), so ist \(1 - \mu = 0\); ist aber \(m\) durch eine einzige Primzahl \(p\) theilbar, also eine Potenz derselben, so ist, wie unmittelbar einleuchtet:
\[p = \varepsilon (1 - \mu)^{\varphi(m)},\]
wo \(\varepsilon\) eine Einheit und \(\varphi(m)\) die bekannte Function der Zahlentheorie bedeutet; ist endlich \(m\) durch zwei oder mehrere verschiedene Primzahlen \(p\), \(q \ldots\) theilbar, so muss die Zahl \((1 - \mu)\), weil sie in allen Zahlen von der Form \((1 - \mu^n)\) aufgeht, wo \(n\) jede ganze positive Zahl bedeutet, zufolge des vorhergehenden Falles auch in \(p\), in \(q \ldots\) aufgehen und folglich eine Einheit sein, was auch unmittelbar aus der Gleichung geschlossen werden kann, welche alle primitiven \(m^{\text{ten}}\) Einheitswurzeln zu Wurzeln hat. Nun sei \(a\) eine Potenz einer Primzahl \(p\), und \(m = ab\), wo \(b\) durch \(p\) nicht theilbar ist; man erhält dann bekanntlich alle primitiven \(m^{\text{ten}}\) Einheitswurzeln und jede nur einmal, wenn man jede primitive Wurzel der Gleichung \(x^a = 1\) mit jeder primitiven Wurzel der Gleichung \(x^b = 1\) multiplicirt. Ist nun \(\alpha\) eine bestimmte der ersteren, \(\beta\) eine bestimmte der letzteren, so lautet der noch etwas verschärfte Satz von \Name{Kronecker} folgendermassen:

„Ist die Grundzahl oder Discriminante \(\Delta(\Omega)\) eines Körpers \(\Omega\) nicht theilbar durch die Primzahl \(p\), so hat die in \(\Omega\) irreductible Gleichung \(f(x) = 0\), welcher \(x = \alpha\beta\) genügt, auch alle \(\varphi(a)\) Producte \(\alpha'\beta\) zu Wurzeln, welche den sämmtlichen \(\varphi(a)\) primitiven Wurzeln \(\alpha'\) der Gleichung \(x^a = 1\) entsprechen.“

Der Beweis beruht auf folgenden Momenten. Alle Wurzeln \(\mu\) der Gleichung \(f(x) = \prod(x - \mu) = 0\) sind jedenfalls von der Form \(\mu = \alpha'\beta'\), wo \(\alpha'\), \(\beta'\) primitive Einheitswurzeln resp. vom Grade \(a\), \(b\) bedeuten. So oft nun \(\beta'\) mit \(\beta\) identisch ist, wird \((\beta - \mu) = \beta(1 - \alpha')\), also materiell, d. h. abgesehen von einem Einheitsfactor, \(= (1 - \alpha)\); ist dagegen \(\beta'\) von \(\beta\) verschieden, so wird \((\beta - \mu) = \beta(1 - \alpha'\beta'')\), wo \(\beta''\) eine von \(1\) verschiedene Wurzel der Gleichung \(x^b = 1\) bedeutet, also ist zufolge der vorausgeschickten Bemerkungen \((\beta - \mu)\) eine Einheit. Mithin ist
\[f(\beta) = \prod(\beta - \mu) = \varepsilon'(1 - \alpha)^n,\]
wo \(\varepsilon'\) eine Einheit und \(n\) die Anzahl der Wurzeln \(\mu = \alpha'\beta'\) bedeutet, in welchen \(\beta' = \beta\) ist; es wird daher \(f(\beta)\) stets und nur dann durch
\[p = \varepsilon(1 - \alpha)^{\varphi(a)}\]
theilbar sein, wenn \(n = \varphi(a)\) ist, d. h. wenn wirklich alle \(\varphi(a)\) Producte \(\alpha'\beta\) Wurzeln derselben in \(\Omega\) irreductiblen Gleichung \(f(x) = 0\) sind. Diese Theilbarkeit der Zahl \(f(\beta)\) durch \(p\) lässt sich aber aus der Voraussetzung, dass die Grundzahl \(\Delta(\Omega)\) des Körpers \(\Omega\) nicht durch \(p\) theilbar ist, folgendermassen beweisen. Zunächst ist diese Voraussetzung identisch mit derjenigen, dass \(p\) durch kein Quadrat eines Primideals des Körpers \(\Omega\) theilbar ist, und diese ist wiederum äquivalent mit der Annahme, dass unendlich viele solche Potenzen
\NFolio{B73}{19}\[s = p^f, p^{2f}, p^{3f} \ldots\]
der Primzahl \(p\) existiren, für welche jede ganze Zahl \(w\)\Sic{e045} des Körpers \(\Omega\) der Congruenz
\[\omega^s \equiv \omega, \Mod{p}\]
genügt. Da nun die Coefficienten der Function \(f(x)\) solche ganze Zahlen \(\omega\) sind, so folgt
\[f(\beta)^s \equiv f(\beta^s), \Mod{p};\]
wählt man ferner, was immer möglich ist, die Potenz \(s\) der Primzahl \(p\) so, dass \(s \equiv 1 \Mod{b}\), also \(\beta^s = \beta\), und zugleich \(s \geqq \varphi(a)\) wird, und bedenkt, dass \(f(\beta)\) den Factor \((1 - \alpha)\) wenigstens einmal enthält, also \(f(\beta)^s\) durch \(p\) theilbar ist, so ergiebt sich, dass auch \(f(\beta) \equiv 0, \Mod{p}\) ist, wie zu beweisen war.

Durch wiederholte Anwendung dieses Resultates ergiebt sich offenbar der folgende Satz, welcher nur noch wenig allgemeiner als der von \Name{Kronecker} ist:

„Ist \(m\) relative Primzahl zu der Grundzahl \(\Delta(\Omega)\) des Körpers \(\Omega\), so ist die Gleichung, deren Wurzeln die sämmtlichen primitiven \(m^{\text{ten}}\) Einheitswurzeln sind, irreductibel in \(\Omega\).“

\Sp{Vorlesung 6, Seite 43.} In dieser Vorlesung beginnt die eigentliche Theorie der Kreistheilung, deren Wesen in der Zurückführung der Gleichung
\[X = \frac{x^p - 1}{x - 1} = 0,\]
wo \(p\) eine Primzahl bedeutet, auf Gleichungen niedrigeren Grades besteht. Ich erlaube mir hier einige allgemeine Bemerkungen über die Vertheilung des Stoffes und über die Methode der Untersuchung zu machen.

Die Darstellung von \Name{Gauss} zerfällt in zwei wesentlich verschiedene Theile, deren erster (Art. 342--358) die successive Zerlegung des Systems aller \((p - 1)\) Wurzeln \(r^k\) der obigen Gleichung in sogenannte Perioden und die Aufstellung der ihnen entsprechenden Gleichungen enthält, während der zweite Theil die Zurückführung derselben auf reine Gleichungen, d. h. ihre Auflösung durch Wurzelzeichen behandelt. Diese scharfe Sonderung halte ich für äusserst zweckmässig. Der erste Theil hat es nur mit den durch \(r\) rational darstellbaren Zahlen zu thun, welche einen Körper \(R\) vom Grade \((p - 1)\) bilden, und er ist, wenn dies auch in der Darstellung von \Name{Gauss} nicht hervortritt, wesentlich unabhängig von der Existenz primitiver Congruenzwurzeln. Der zweite Theil dagegen bedarf der Betrachtung der letzteren und ausserdem der Einführung eines Hilfskörpers \(S\) vom Grade \(\varphi(p - 1)\), welcher aus den Wurzeln der Gleichung \(x^{p-1} = 1\) gebildet ist; der eigentliche Gegenstand der Untersuchung ist das Product \(RS\) aus beiden Körpern \(R\) und \(S\), welches zugleich der aus den Wurzeln der Gleichung \(x^{p(p-1)} = 1\) gebildete Körper vom Grade \((p - 1)\varphi(p - 1)\) ist. Dieser wesentliche Unterschied zwischen den beiden genannten Theilen würde es \NFolio{B73}{20}mir vortheilhafter erscheinen lassen, wenn der Verfasser den Hauptinhalt der Vorlesungen von 9, 15, 16, 17, 18 gleich auf die siebente hätte folgen lassen.

Was ferner die Methode der Entwickelung anbetrifft, so ist nicht zu leugnen, dass in der synthetischen Darstellung von \Name{Gauss} das Streben nach Kürze den Sieg über die Forderung davongetragen hat, Alles aus einem einheitlichen algebraischen Gedanken abzuleiten. Bei meinem ersten gründlichen Studium der Kreistheilung in den Pfingstferien 1855 hatte ich, obgleich ich das Einzelne wohl verstand, doch lange zu kämpfen, bis ich in der Irreductibilität das Princip erkannte, an welches ich nur einfache, naturgemässe Fragen zu richten brauchte, um zu allen Einzelnheiten mit Nothwendigkeit getrieben zu werden. Nachdem diese Gedanken durch eine eingehende Beschäftigung mit den algebraischen Untersuchungen von \Name{Abel} und namentlich von \Name{Galois} vervollständigt und durch die im Anfang December desselben Jahres gelungene Auffindung der allgemeinsten Beziehungen zwischen irgend zwei irreductiblen Gleichungen zu einem gewissen Abschluss gekommen waren, habe ich später in meinen beiden Wintervorlesungen über Kreistheilung und höhere Algebra 1856--1858 die damals gewonnene Methode befolgt, und ich glaube noch heute, dass sie auch für den Lernenden zweckmässig ist. Statt, wie es der Verfasser mit \Name{Gauss} thut, unmittelbar von den Perioden auszugehen, stelle man die Frage nach der Anzahl der verschiedenen conjugirten Werthe, welche eine in \(R\) enthaltene, d. h. durch \(r\) rational darstellbare Zahl \(\alpha = F(r)\) besitzt, und welche entstehen, wenn \(r\) durch alle \((p - 1)\) Wurzeln \(r^k\) der irreductiblen Gleichung \(X = 0\) ersetzt wird. Bezeichnet man mit \(h\) alle diejenigen \(f\) incongruenten Zahlen \(\Mod{p}\), für welche \(F(r^h) = F(r)\) ist, so folgt aus der Irreductibilität sofort, dass diese Zahlen \(h\) sich durch Multiplication reproduciren, und hieraus weiter, dass sie die sämmtlichen Wurzeln der Congruenz \(h^f \equiv 1 \Mod{\beta}\)\Sic{e046} bilden, dass \(f\) ein Divisor von \((p - 1) = ef\), und dass \(e\) die Anzahl der wirklich verschiedenen Werthe \(F(r^k)\) ist, deren jeder sich \(f\)mal wiederholt; die sämmtlichen \((p - 1)\) Exponenten \(k\) zerfallen nämlich in \(e\) Complexe von je \(f\) Exponenten \(hn\), denen jedesmal der eine Werth \(F(r^n)\) entspricht. Fragt man nach der wirklichen Existenz solcher \(e\)-werthigen Zahlen \(\alpha = F(r)\), so ergiebt sich aus der Bedingung \(F(r) = F(r^h)\), dass die rationalen Coefficienten oder Coordinaten \(a\) in der Darstellungsform \(\alpha = F(r) = \sum ar^k\), auf welche jede in \(R\) enthaltene Zahl stets und wegen der Irreductibilität auch nur auf eine Weise gebracht werden kann, gruppenweise zu je \(f\) einander gleich sein müssen, dass nämlich
\[\alpha = a\eta + a_1 \eta_1 + \ldots + a_{e-1} \eta_{e-1}\]
sein muss, wo jede der \(e\) Grössen \(\eta\), \(\eta_1 \ldots \eta_{e-1}\) eine sogenannte Periode, d. h. eine Summe von \(f\) Gliedern \(r^{hn}\) bedeutet. Soll eine solche Zahl \(\alpha\) wirklich \(e\)-werthig sein, so brauchen nur fernere gruppenweise Gleichheiten zwischen den \(e\) rationalen Zahlen \(a\), \(a_1 \ldots a_{e-1}\) ausgeschlossen zu werden; \NFolio{B73}{21}mithin sind die Perioden selbst solche \(e\)-werthige und zwar conjugirte Zahlen. Es ergiebt sich dann sofort, dass jede \(e\)-werthige Zahl \(\alpha\) die Wurzel einer irreduciblen Gleichung \(e^{\text{ten}}\) Grades ist und dass jede Zahl \(\beta = f(r)\), welche den Bedingungen \(f(r) = f(r^h)\) genügt, auch ohne \(e\)-werthig zu sein, durch \(\alpha\) rational darstellbar ist, dass also alle solche Zahlen \(\beta\) einen Körper \(R_e\) vom Grade \(e\) bilden, welcher durch \(e\) vollständig bestimmt ist. Das allgemeinste Resultat, in welchem der ganze erste Theil der Kreistheilung enthalten und welches auf dieselbe Weise leicht abzuleiten ist, besteht in Folgendem. Ist \(a\)\Sic{e047} eine \(e\)-werthige, \(a'\)\Sic{e048} eine \(e'\)-werthige Zahl, und \(e''\) der grösste gemeinschaftliche Theiler von \(e\) und \(e' = d'e''\), so genügt \(\alpha'\) einer in \(R_e\) irreductiblen Gleichung vom Grade \(d'\). Dasselbe kann auch so ausgesprochen werden: Das Product der Körper \(R_e\) und \(R_{e'}\) ist der Körper \(R_{e'''}\), wo \(e'''\) das kleinste gemeinschaftliche Vielfache von \(e\), \(e'\) bedeutet; und \(R_{e''}\) ist ihr grösster gemeinschaftlicher Divisor. Es bildet nur einen speciellen Fall des oben erwähnten allgemeinen Gesetzes, welches wenigstens theilweise durch die Gleichung
\[(BC, A) = (C, AB)(B, A)\]
ausgedrückt werden kann, wo \(A\), \(B\), \(C\) irgend drei Körper sind, und das Symbol \((B, A)\) die Anzahl der in \(B\) enthaltenen Zahlen bedeutet, welche in Bezug auf \(A\) unabhängig sind.

In dem zweiten Theile der Kreistheilung wird die Frage aufgeworfen, ob die im ersten Theile betrachteten irreductiblen Gleichungen durch Wurzelzeichen lösbar, d. h. auf reine Gleichungen zurückführbar sind. Dieselbe drängt mit Nothwendigkeit zur Einführung des Körpers \(S\), und nachdem die Irreductibilität der Gleichung \(X = 0\) in Bezug auf \(S\) erkannt ist, leuchtet sofort ein, dass die Sätze des ersten Theiles auf das neue Gebiet unmittelbar übertragen werden können. Fragt man nun nach solchen Zahlen, welche reinen Gleichungen genügen, so wird man auf dieselbe Weise zu allen Resolventen und der Benutzung der primitiven Congruenzwurzeln getrieben, wie im ersten Theile zu den Perioden, und alles Detail ergiebt sich mit grösster Leichtigkeit.

Der im Vorstehenden beschriebene Weg ist vom Verfasser nur theilweise befolgt; aber ich glaube, dass die Klarlegung der algebraischen Principien an dem klassischen und zugleich einfachsten Beispiele der Kreistheilung eine sehr nützliche Vorbereitung für das tiefere Studium der Algebra bildet.

\Sp{Vorlesung 9, Nr. 4.} Die Methode von \Name{Kronecker} zur Bestimmung des Vorzeichens \(\varepsilon = \pm 1\) in der Gleichung
\[\varepsilon \prod (x^{2h-1} - x^{p-2h+1}) = \sum \left(\frac{k}{p}\right) x^k + (x^p - 1) f(x)\]
lässt sich abkürzen, wenn man durch \((x - 1)^{\frac{p-1}{2}}\) dividirt und dann \(x = 1\) setzt.

\NFolio{B73}{22}\Sp{Vorlesung 14.} Nachdem die Reciprocitätssätze für cubische und biquadratische Reste in den Theorien der complexen Zahlen bewiesen sind, ist es von Interesse, zu der Theorie der rationalen Zahlen zurückzukehren. Obgleich dieser Gegenstand seiner Natur nach nicht in das vorliegende Werk gehört, so erlaube ich mir doch, hier aus einer grösseren Arbeit über beliebige cubische Körper, an deren Vollendung und Veröffentlichung ich für jetzt durch Amtsgeschäfte gehindert werde, Folgendes mitzutheilen. Bedeutet \(k\) eine ganze rationale Zahl, deren Cubikwurzel irrational ist, so entspringt aus der Gleichung \(x^3 = k\) ein reiner cubischer Körper, dessen Grundzahl die Form \(D = -3g^2\) hat, wo \(g\) eine aus \(k\) leicht abzuleitende ganze Zahl ist. Fragt man nun nach allen in \(k\) nicht aufgehenden Primzahlen \(p\) von der Form \(3n + 1\), von welchen die gegebene Zahl \(k\) cubischer Rest ist, so gelangt man mit Hilfe des Reciprocitätssatzes zu folgendem interessanten Resultat, welches im Wesentlichen schon \Name{Gauss} bekannt gewesen ist\Sic{e049}: die sämmtlichen nicht äquivalenten, ursprünglichen positiven quadratischen Formen \(ax^2 + bxy + cy^2\), in welchen \(b^2 - 4ac = D\), zerfallen in drei Abtheilungen von gleich vielen Individuen, deren erste eine Gruppe bildet, durch deren Formen alle und nur solche Primzahlen \(p\) dargestellt werden, von welchen \(k\) cubischer Rest ist. Mit Hilfe desselben wird die Bestimmung der Anzahl der Idealclassen des cubischen Körpers auf einen bekannten Theil der Theorie der Thetafunctionen zurückgeführt.

\Sp{Vorlesung 17 und 18.} Bei der Begründung der Theorie der idealen Zahlen in der Kreistheilung folgt der Verfasser dem von Kummer eingeschlagenen Wege. Der Versuch, einige Zweifel an der Strenge der ersten, später vervollständigten Darstellung von \Name{Kummer} zu überwinden, führte mich zuerst im Winter 1855/56 auf die Theorie der höheren Congruenzen, insbesondere auf die Zerlegung der Function \((x^m - 1)\) in Primfunctionen in Bezug auf beliebige Primzahlmoduln. Diese Sätze, welche übrigens, wenn ich nicht irre, zuerst von \Name{Schönemann} veröffentlicht sind und welche sich auch in dem Nachlasse von \Name{Gauss} vorgefunden haben, gestatten, wie mir scheint, eine einfachere Begründung von \Name{Kummer}'s genialer Theorie. Behält \(X\) die frühere Bedeutung und ist \(q\) eine von \(p\) verschiedene Primzahl, welche \(\Mod{p}\) zum Divisor \(f\) von \((p - 1) = ef\) gehört, so ist
\[X \equiv Q_0 Q_1 \ldots Q_{e-1}, \Mod{q},\]
wo die \(e\) Functionen \(q\)\Sic{e050} Primfunctionen vom Grade \(f\) bedeuten. Bezeichnet man mit \(h\) wieder die sämmtlichen \(f\) in Bezug auf \(p\) incongruenten Zahlen \(1\), \(q\), \(q^2 \ldots q^{f-1}\), welche die Wurzeln der Congruenz \(h^f \equiv 1 \Mod{p}\) bilden, und sind \(Q\), \(Q'\) irgend zwei der \(e\) Primfunctionen, so hat die Congruenz
\[Q(y) \equiv 0, \Modd{q, Q'}\]
jedesmal \(f\) incongruente Wurzeln \(y \equiv x^{hn}\). Setzt man nun die \(e\) Functionen
\[Q \equiv x^f - ux^{f-1} + \ldots, \Mod{q},\] \NFolio{B73}{23}so ergiebt sich hieraus beiläufig
\[\prod (x - \eta) = F(x) \equiv \prod (x - u), \Mod{q},\]
wo \(F(x)\) die Function vom Grade \(e\) bedeutet, welche für die \(e\) Perioden \(\eta\) von \(f\) Gliedern verschwindet; doch ist dies keineswegs erforderlich für die weitere Begründung. Die \(e\) Zahlen, welche der Verfasser mit \(\psi\) bezeichnet, können nämlich dem Erfolge nach vollständig ersetzt werden durch die \(e\) Zahlen, welche aus dem Producte
\[Q_0(r) Q_1(r) \ldots Q_{e-1}(r) = qf(r)\]
durch Weglassung je eines der \(e\) Factoren \(Q(r)\) hervorgehen. Die Beweisführung, namentlich bei den Sätzen über die Potenzen der idealen Primzahlen, wird vereinfacht, wenn man, was stets möglich ist, die \(e\) Functionen \(Q\) so wählt, dass \(f(r)\) relative Primzahl zu \(q\), d. h. dass \(f(x)\) relative Primfunction zu \(X, \Mod{q}\) wird; statt dessen kann man aber auch die Zerlegung der Function \(X\) in \(e\) Factoren in Bezug auf beliebig hohe Potenzen von \(q\) benutzen. Hierbei bemerke ich, dass die vom Verfasser (auf S. 262) gegebene Definition der Potenzen der idealen Primzahlen einen kleinen, leicht zu beseitigenden Zweifel übrig lässt, insofern nicht bewiesen wird, dass eine Zahl, welche einen Primfactor \(m\)mal enthält, ihn gewiss auch \((m - 1)\)mal enthalten muss; so lange dies nämlich nicht geschehen ist, beibt\Sic{e051} es z. B. denkbar, dass eine Zahl einen Primfactor genau sechsmal und zugleich auch genau achtmal enthält.

Eine ähnliche zweifelhafte Stelle findet sich auch in der allgemeinen Theorie der Ideale, welche ich in der zweiten Auflage von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie vorgetragen habe; die Behauptung, dass der Begriff der Potenzen eines Primideals von der zufälligen Definition des letzteren ganz unabhängig ist (§ 163, 4), ist nicht gehörig begründet, aber sie kann leicht durch die unmittelbar darauf folgenden Sätze bewiesen werden. Die ganze Darstellung lässt sich durch einige Umstellungen bedeutend vereinfachen, und eine noch grössere Vereinfachung wird vermuthlich Solchen gelingen, die unbefangen mit frischen Kräften an den Stoff herantreten. Immerhin glaube ich durch diese Theorie, deren Herstellung mich eine mehrjährige unbeschreibliche Anstrengung gekostet hat, etwas Nützliches erreicht zu haben. Ich bin zwar weit davon entfernt, ihren Werth mit demjenigen des ersten schöpferischen Gedankens von \Name{Kummer} vergleichen zu wollen; aber abgesehen von der ästhetischen Befriedigung, welche die Erkenntniss gewährt, dass dieselben einfachen Gesetze, nach welchen in der rationalen Zahlentheorie die Zahlen aus Primzahlen zusammengesetzt werden, in der Theorie der Ideale jedes Körpers wiederkehren, hat die Gewissheit der allgemeinen Theorie den grossen praktischen Vortheil zur Folge, dass man nicht in jedem speciellen Falle immer wieder die ersten Grundlagen aufzusuchen braucht und dass die Auffindung der speciellen Gesetze ganz ausserordentlich erleichtert wird. Wie gross dieser \NFolio{B73}{24}Nutzen ist, erkennt man recht deutlich in dem vorliegenden Falle der Kreistheilung; die Natur aller hier auftretenden Ideale ergiebt sich nämlich --- wovon man sich leicht überzeugen wird --- mit wenigen Federstrichen aus der einzigen Bemerkung, dass die \(p\) Zahlen \(1\), \(r\), \(r^2 \ldots r^{p-1}\) in Bezug auf jedes in \(p\) nicht aufgehende Primideal gewiss incongruent sind, weil ihre Differenzen sämmtlich in der Zahl \(p\) aufgehen.

Ich schliesse meine schon zu ausführlichen Bemerkungen über das vorliegende Werk, indem ich dasselbe nochmals Allen, welche eine gründliche und vielseitige Kenntniss der Kreistheilung und ihrer Beziehungen zur Zahlentheorie erwerben wollen, auf das Wärmste zum Studium anempfehle und dem geehrten Verfasser meinen Dank für die Veröffentlichung dieser seiner Vorlesungen ausspreche.

\Sp{Braunschweig}, 1. Februar 1873.

\Right{\Name{R. Dedekind}.}
\selectlanguage{german}\frenchspacing
\UnitStart{R76}{1}{1876. Riemanns gesammelte Werke}{1}
\Source{\emph{Göttingische gelehrte Anzeigen} 1876, pp.~961--965; here after the \emph{Werke}~III (1932), pp.~421--423}
\NFolio{R76}{421}\ChapTitle{Anzeige der ersten Auflage von \Name{Riemanns} gesammelten Werken.}
Wenn ich infolge einer an mich gerichteten Aufforderung mir erlaube, das Erscheinen dieses Werkes in diesen Blättern anzuzeigen, so geschieht dies nicht in der Absicht, auf den \Sp{Inhalt} desselben näher einzugehen; denn eine solche Anzeige ist schon in vollkommenerer Weise, als es mir gelingen könnte, von dem eigentlichen Herausgeber, meinem hochverehrten Freunde Heinrich Weber in Königsberg, verfaßt und wird demnächst an einem anderen Orte (Repertorium von L. Königsberger und G. Zeuner) veröffentlicht werden. Der Zweck der folgenden Zeilen besteht vielmehr nur darin, einige Mitteilungen über die \Sp{Entstehung} der Herausgabe zu machen, die für die Leser der G. G. A. vielleicht von einigem Interesse sein möchten.

Bald nach dem Tode Riemanns erhielt ich von Frau Prof. Riemann den ehrenvollen Auftrag, den wissenschaftlichen Nachlaß einer Durchsicht zu unterziehen und das zur Publikation Geeignete herauszugeben. Drei Abhandlungen, nämlich die über die trigonometrischen Reihen, über die Hypothesen der Geometrie, und den Beitrag zur Elektrodynamik, fand ich in der saubersten Handschrift fertig vor, und ich beeilte mich dieselben zu veröffentlichen. Das Übrige befand sich mit wenigen Ausnahmen in einem gänzlich ungeordneten Zustande, welcher aus den vielfachen Reisen Riemanns leicht erklärlich war, und es kam vor allen Dingen darauf an, die außerordentliche Menge von einzelnen Blättern, die sich seit Riemanns Studienzeit angesammelt hatten, ihrem Inhalte nach zu prüfen, Zusammengehöriges zu erkennen und zu ordnen. Von der Beschaffenheit dieser vorbereitenden Tätigkeit kann nur der sich eine deutliche Vorstellung machen, der einen Blick in diese Papiere getan hat. Der Mehrzahl nach enthalten sie \NFolio{R76}{422}in vielfachen Wiederholungen die Entwürfe zu den von Riemann selbst publizierten Abhandlungen und Vorbereitungen zu seinen Vorlesungen; außerdem finden sich Exzerpte aus den verschiedensten Werken, Abschriften von solchen Stellen, welche Riemanns Interesse vorzugsweise erregt hatten, ferner Entwürfe zu Briefen; viele Blätter sind mit Formeln ohne jeden erklärenden Text bedeckt, und alle diese Dinge finden sich bisweilen auf einem und demselben Foliobogen vereinigt, der teils von oben nach unten, teils in der entgegengesetzten Richtung beschrieben ist. Unter diesen Umständen waren meine Bemühungen, die Papiere zu ordnen, nur von einem mangelhaften Erfolge begleitet, und obwohl ich Riemanns Werke immer wieder eifrig durchgearbeitet hatte, so konnte ich mir doch nicht verhehlen, daß ich für die Entzifferung des Inhalts mancher Papiere nicht die volle erforderliche Detailkenntnis besaß, da meine eigenen Studien im ganzen einem anderen Gebiete der Mathematik zugewandt waren. Ich begnügte mich daher zunächst, das mir Verständliche in Reinschriften zusammenzustellen, und wollte dazu übergehen, einiges davon, namentlich die Pariser Preisschrift nebst einem Kommentar über die Beziehungen derselben zu der Abhandlung über die Hypothesen der Geometrie, zu veröffentlichen, als ich durch die notwendigen Vorarbeiten für eine zweite Auflage von Dirichlets Zahlentheorie für mehrere Jahre in meinem Vorhaben gestört wurde. Bald nachdem ich mich demselben wieder zugewandt hatte, entstand in Göttingen der neue Gedanke, Riemanns Werke vollständig gesammelt herauszugeben; Clebsch, der Nachfolger Riemanns, hatte, wahrscheinlich durch Wilhelm Weber angeregt, diesen Gedanken mit seiner ganzen Lebhaftigkeit im Frühjahr 1872 erfaßt, und gern ging ich, als er mich Pfingsten besuchte, auf seinen Plan ein, dieser Herausgabe auch den Nachlaß einzuverleiben. Clebsch übernahm auf meinen Wunsch die Hauptleitung des Unternehmens und erhielt alle Papiere nach Göttingen zugeschickt, um sie einer nochmaligen Durchsicht und Prüfung zu unterziehen, die ich aus den obigen Gründen für dringend notwendig hielt; ich selbst konnte mich, da mir bald darauf ein sorgenvolles und meine Kräfte ganz absorbierendes Nebenamt für drei Jahre übertragen wurde, nur noch in geringem Grade an der beabsichtigten Herausgabe beteiligen. Dieselbe versprach rasch vonstatten zu gehen, und der Druck sollte bald begonnen werden, als durch das plötzliche, höchst beklagenswerte Hinscheiden von Clebsch im November \NFolio{R76}{423}1872 das Unternehmen gänzlich ins Stocken geriet. Nachdem ich eine Zeitlang gar keine Kunde von dem Fortgange desselben erhalten hatte, versuchte ich, einen ausgezeichneten Mathematiker und Freund von Clebsch zu bewegen, an dessen Stelle zu treten; leider war derselbe durch die triftigsten Gründe verhindert, meine Bitte zu erfüllen. So blieb die Sache abermals liegen, da ich selbst infolge meiner Geschäfte außerstande war, die Herausgabe in Angriff zu nehmen. Unter Zustimmung der Frau Prof. Riemann entschloß ich mich endlich im November 1874, Herrn Prof. H. Weber in Zürich, der durch seine Arbeiten sich als einen der tiefsten Kenner der Riemannschen Schöpfungen bewährt hatte, zu bitten, das große Werk ganz allein in seine Hände zu nehmen, und je geringer meine Hoffnung gewesen war, meine Bitte erfüllt zu sehen, um so größer war meine Freude, als derselbe trotz schwerer Bedenken sich bedingungslos bereit erklärte, seine Kräfte ganz diesem Unternehmen zu widmen. Von diesem Augenblicke ab nahm die Angelegenheit den erfreulichsten und raschesten Fortgang. Es handelte sich neben der sorgfältigen Revision der schon publizierten Abhandlungen um eine nochmalige, genaue Prüfung des gesamten Nachlasses; diese mühsame Arbeit ergab außer anderen Erfolgen, deren Aufzählung hier zu weit führen würde, das höchst glückliche Resultat, daß mehrere Bestandteile des Nachlasses, deren Bedeutung mir entgangen oder deren Wert nicht vollständig von mir gewürdigt war, in die Herausgabe aufgenommen oder doch für dieselbe verwertet werden konnten. Es ist daher lediglich das Verdienst des Herrn Prof. Weber, daß das Werk so bald und in solcher Vollständigkeit dem mathematischen Publikum hat übergeben werden können. Meine eigene Mitwirkung hat sich dabei, abgesehen von einigen Kleinigkeiten, nur noch auf die Teilnahme an der Revision der Druckbogen erstreckt.

\Sp{Braunschweig}.

\selectlanguage{german}\frenchspacing
\UnitStart{K85}{1}{1885. Complexe Größen}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1885, pp.~141--159}
\NFolio{K85}{141}\ChapTitle{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Größen.}
\Center{Von \Name{R. Dedekind}, ausw. Mitgl.}
Der unter der gleichen Ueberschrift in No. 10 des Jahrgangs 1884 dieser Nachrichten veröffentlichte Brief des Herrn \Name{Weierstrass} an Herrn \Name{Schwarz} behandelt einen Gegenstand, mit welchem ich mich ebenfalls vorübergehend beschäftigt habe. Die Untersuchung derjenigen Zahlgebiete, die ich Körper nenne, gab mir hierzu die unmittelbare Veranlassung, weil die analytische Behandlung, welche \NFolio{K85}{142}die Theorie der endlichen Körper verlangt, sich fast wörtlich auf die Theorie der aus \(n\) Haupteinheiten gebildeten übercomplexen Größen anwenden läßt; man braucht nur den Körper der rationalen Zahlen, auf welchen bei jener Untersuchung die Coordinaten beschränkt waren, zu ersetzen durch den Körper aller reellen oder lieber durch den Körper aller complexen Zahlen, unter welchem Namen ich im Folgenden immer die gewöhnlichen, jetzt allgemein eingeführten complexen Zahlen verstehe. Die betreffenden analytischen Untersuchungen sind im § 159 der zweiten, im Jahre 1871 erschienenen Auflage der \Name{Dirichlet}'schen Vorlesungen über Zahlentheorie veröffentlicht; in die dritte Auflage sind sie nicht wieder aufgenommen, weil sie für die Theorie der algebraischen Zahlen entbehrlich sind, und weil ich diese Theorie mit den geringsten Hülfsmitteln zu begründen wünschte. Bei der genannten Uebertragung ergab sich nun, daß wahrhaft neue Zahlindividuen auf diesem Wege nicht zu gewinnen sind; in der That, jedes System von \(n\) Haupteinheiten \(e_1\), \(e_2 \ldots e_n\) kann immer aufgefaßt werden als ein System von \(n\) gewöhnlichen complexen Zahlen oder vielmehr als Collectiv-Repräsentant von \(n\) solchen Systemen; derartige mehrwerthige Größen-Systeme sind aber in unserer höheren Algebra längst eingebürgert. Mit diesem Resultate begnügte ich mich, weil ich in ihm die Bedeutung und die volle Bestätigung der bekannten Bemerkung von \Name{Gauss} gefunden zu haben glaubte. Da nun diese Auffassung der Haupteinheiten in dem Briefe des Herrn \Name{Weierstrass}\Fn{S. 410--411. Der daselbst ausgesprochenen, auf die Meinung von \Name{Gauss} bezüglichen Vermuthung kann ich mich nicht anschließen.} zwar gestreift, aber doch nicht so, wie sie es mir zu verdienen scheint, als der eigentliche Kern der ganzen Frage deutlich hervorgehoben ist, da ferner z. B. die Erscheinung, daß ein Product von zwei nicht verschwindenden übercomplexen Größen verschwinden kann, bei dieser Auffassung wohl ihre natürlichste Erklärung findet, so erlaube ich mir, im Folgenden eine Darstellung derselben mitzutheilen, wobei sich zugleich eine kleine Vereinfachung der von Herrn \Name{Weierstrass} aufgestellten Zulässigkeits-Bedingungen ergeben wird.

Ich mache zunächst darauf aufmerksam, daß alle Beziehungen zwischen den übercomplexen Größen, soweit es sich nicht bloß um Addition und Subtraction handelt, vollständig bestimmt werden durch die von Herrn \Name{Weierstrass} mit \(\varepsilon_{t,r,s}\), von mir im Folgenden mit \(\eta_{t,rs}\) bezeichneten Coefficienten, welche in der Gleichung (5) seiner Abhandlung als Coordinaten des Productes
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs}\] \NFolio{K85}{143}auftreten. (Ich bezeichne in der Folge mit \(\iota\), \(\iota'\), \(\iota'' \ldots\) stets Summationsbuchstaben, welche die \(n\) Werthe \(1, 2 \ldots n\) durchlaufen sollen, und ein einfaches Summenzeichen \(\sum\) bezieht sich immer auf alle, hinter demselben auftretenden \(\iota\), \(\iota'\), \(\iota'' \ldots\), während \(r\), \(s \ldots\) constante Indices aus derselben Reihe bedeuten). Da das System der Haupteinheiten von vornherein als irreductibel vorausgesetzt wird, oder mit anderen Worten, da jede übercomplexe Zahl
\[x = \sum e_{\iota} \xi_{\iota}\]
nur ein einziges, völlig bestimmtes System von \(n\) Coordinaten \(\xi_{\iota}\) besitzt, so ergiebt sich, wie Herr \Name{Weierstrass} erwähnt, aus den Forderungen
\[e_r e_s = e_s e_r, \quad (e_r e_s) e_t = (e_r e_t) e_s\]
eine Anzahl von Bedingungen, denen die Zahlen \(\eta_{t,rs}\) genügen müssen. Dieselben lauten offenbar folgendermaßen
\[\eta_{t,rs} = \eta_{t,sr} \tag{1}\]
\[\sum \eta_{u,t\iota} \eta_{\iota,rs} = \sum \eta_{u,s\iota} \eta_{\iota,rt}, \tag{2}\]
wo \(r\), \(s\), \(t\), \(u\) irgend welche Indices aus der Reihe \(1, 2 \ldots n\) bedeuten. Diese Bedingungen, zu welchen Herr \Name{Weierstrass} im Verlaufe seiner Untersuchung noch einige, später zu erwähnende hinzufügt, stimmen, wie es in der Natur der Sache liegt, vollständig mit denjenigen überein, welche in der Theorie der endlichen Körper bei der Forderung auftreten, daß die Zahlen sich durch Multiplication reproduciren sollen.

Ich will nun im ersten Theile meiner Darstellung einen Weg angeben, auf welchem man nach Belieben unendlich viele solche Systeme von Zahlen \(\eta_{t,rs}\) erzeugen kann, und im zweiten Theile beweisen, daß umgekehrt auf diese Weise auch alle solche Systeme erzeugt werden. Hierbei bemerke ich, daß von jetzt ab ausschließlich von den bis jetzt allgemein eingeführten complexen Zahlen die Rede sein wird.

Es sei ein System \(E\) von \(n^2\) Zahlen \(e_r^{(s)}\) nach Belieben angenommen, welche nur der einzigen Bedingung unterworfen sind, daß ihre Determinante
\[e = \sum\pm e_1' e_2'' \ldots e_n^{(n)} \tag{3}\]
von Null verschieden ist. Ich betrachte nun ein System von \(n\) Größen
\[e_1, e_2 \ldots e_n \tag{4}\]
welches insofern als mehrwerthig anzusehen ist, als es fähig sein soll, \NFolio{K85}{144}durch \(n\) verschiedene Substitutionen in die \(n\) bestimmten Special-Systeme
\[e_1^{(s)}, e_2^{(s)} \ldots e_n^{(s)} \tag{5}\]
überzugehen, welche den \(n\) verschiedenen Werthen des Index \(s\) entsprechen; diese Substitutionen sind natürlich so zu verstehen, daß gleichzeitig jede der \(n\) Größen \(e_r\) den mit gleichem Index \(r\) behafteten Werth \(e_r^{(s)}\) annimmt. Andere Specialisirungen der Größen \(e_r\) sollen gänzlich ausgeschlossen sein. Wir stellen uns die Aufgabe, alle rationalen Beziehungen zwischen diesen mehrwerthigen Größen \(e_r\) und den völlig bestimmten, einwerthigen Zahlen aufzufinden, nämlich alle solche Beziehungen, welche für jedes einzelne der \(n\) Special-Systeme (5) gültig sind; nur von diesen Beziehungen wird im Folgenden gesprochen werden.

Zu diesem Zweck betrachten wir das Gebiet \(G\) aller mit bestimmten Zahlcoefficienten behafteten ganzen rationalen Functionen der \(n\) Größen \(e_r\). Jede solche Function \(x\) wird durch die Substitution (5) einen entsprechenden Werth annehmen, den wir mit \(x^{(s)}\) bezeichnen wollen. Sind diese \(n\) Werthe \(x'\), \(x'' \ldots x^{(n)}\) bekannt oder auch willkürlich angenommen, so läßt sich die mehrwerthige Größe \(x\) immer und nur auf eine einzige Weise als homogene lineare Function der Größen \(e_r\), also in der Form
\[x = \sum e_{\iota} \xi_{\iota} \tag{6}\]
darstellen, wo die \(n\) Zahlen \(\xi_{\iota}\) einwerthig bestimmt sind; sie sollen die Coordinaten der Größe \(x\) in Bezug auf die Basis (4) heißen. In der That, die vorstehende Gleichung soll nach dem Obigen nichts Anderes bedeuten, als daß die, den \(n\) verschiedenen Indices \(s\) entsprechenden \(n\) Gleichungen
\[x^{(s)} = \sum e_{\iota}^{(s)} \xi_{\iota} \tag{7}\]
bestehen; da nun die Determinante (3) von Null verschieden ist, so ergeben sich hieraus durch Umkehrung für die \(n\) Coordinaten Ausdrücke von der Form
\[\xi_r = \sum f_r^{(\iota)} x^{(\iota)}; \tag{8}\]
das System \(F\) der hier auftretenden \(n^2\) Zahlen \(f_r^{(s)}\) ist das Complement des gegebenen Systems \(E\). Wir setzen im Folgenden stets
\[(r, s) = 1 \text{ oder } = 0, \tag{9}\]
je nachdem die Indices \(r\), \(s\) gleich oder ungleich sind; dann bestehen zwischen den beiden complementären Systemen \(E\), \(F\) bekanntlich die Relationen
\NFolio{K85}{145}\[\sum e_r^{(\iota)} f_s^{(\iota)} = \sum e_{\iota}^{(r)} f_{\iota}^{(s)} = (r, s). \tag{10}\]

In der eben bewiesenen völligen Bestimmtheit der zu einer Größe \(x\) gehörenden Coordinaten \(\xi_r\) liegt auch die Irreductibilität der Basis (4), insofern die Gleichung
\[\sum e_{\iota} \xi_{\iota} = 0\]
durch \(n\) bestimmte Zahlen \(\xi_{\iota}\) nicht anders befriedigt werden kann, als wenn diese sämmtlich verschwinden. Jedes einzelne Special-System (5), für sich allein betrachtet, besitzt natürlich, sobald \(n > 1\) ist, diese Irreductibilität niemals\Fn{Der Fall \(e = 0\), und allgemeiner die Untersuchung solcher mehrwerthiger Systeme \(e_1\), \(e_2 \ldots e_n\), für welche die Anzahl der erlaubten Substitutionen (5) kleiner oder größer als \(n\) ist, läßt sich leicht auf den hier behandelten Fall zurückführen.}.

Nach dem Vorhergehenden ist es nun auch erlaubt, die \(n\) Zahlen \(f_r'\), \(f_r'' \ldots f_r^{(n)}\) als die Specialwerthe einer demselben Gebiet \(G\) angehörenden Größe \(f_r\) anzusehen, und man erhält so eine zu der Basis (4) complementäre, ebenfalls \(n\)-werthige Basis
\[f_1, f_2 \cdots f_n. \tag{11}\]

Bezeichnen wir ferner mit dem Symbol \(S(x)\) die aus allen Specialwerthen von \(x\) gebildete Summe
\[S(x) = \sum x^{(\iota)}, \tag{12}\]
so kann die Beziehung (10) zwischen den beiden Basen auch durch
\[S(e_r f_s) = (r, s) \tag{13}\]
dargestellt werden, und da die Coordinaten \(\xi_r\) der Größe \(x\) zufolge (8) die Form
\[\xi_r = S(x f_r) \tag{14}\]
besitzen, so ist allgemein
\[x = \sum e_{\iota} S(x f_{\iota}). \tag{15}\]

Man erhält endlich, wenn man nach den Specialwerthen \(x^{(s)}\) ordnet und die \(n\) Größen
\[c_r = \sum e_{\iota} f_{\iota}^{(r)} \tag{16}\]
einführt, die folgende Darstellung
\[x = \sum c_{\iota} x^{(\iota)}. \tag{17}\]

Die demselben Gebiete \(G\) angehörenden \(n\) Größen \(c_r\) bilden gewissermaßen eine Normal-Basis desselben und sind durch
\NFolio{K85}{146}\[c_r^{(s)} = (r, s) \tag{18}\]
definirt. Die einzelnen \(n\) Bestandtheile \(c_s x^{(s)}\), welche den einzelnen Substitutionen entsprechen, kann man mit Herrn \Name{Weierstrass} die Componenten der Größe \(x\) nennen. Versteht man ferner unter einem Theiler der Null jede Größe \(x\), von deren Specialwerthen \(x^{(s)}\) mindestens einer verschwindet, so sind, falls \(n > 1\) ist, die Größen \(c_r\) solche Theiler der Null.

Da nach dem Obigen alle Größen \(x\) des Gebietes \(G\), d. h. alle ganzen rationalen Functionen der \(n\) Größen \(e_r\) sich als homogene lineare Functionen derselben darstellen lassen, so kann man jedes Product
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs} \tag{19}\]
setzen, wo die Coordinaten \(\eta_{t,rs}\) nothwendig den sämmtlichen Bedingungen (1) und (2) genügen müssen, welche aus den Gleichungen \(e_r e_s = e_s e_r\) und \((e_r e_s) e_t = (e_r e_t) e_s\) entspringen. In der That ergibt sich aus dem obigen allgemeinen Ausdruck (14) für die Coordinaten einer Größe \(x\), daß
\[\eta_{t,rs} = S(e_r e_s f_t) \tag{20}\]
ist, und aus dieser Darstellung der Zahlen \(\eta_{t,rs}\) durch das gegebene System \(E\) der Zahlen \(e_r^{(s)}\) folgt sofort, daß alle jene Bedingungen identisch erfüllt sind, weil die Summe
\[\begin{aligned} &\sum \eta_{u,t\iota} \eta_{\iota,rs} = \sum e_t^{(\iota')} e_{\iota}^{(\iota')} f_u^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} f_{\iota}^{(\iota'')} \\ &= \sum e_t^{(\iota')} f_u^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} (\iota', \iota'') = \sum e_r^{(\iota')} e_s^{(\iota')} e_t^{(\iota')} f_u^{(\iota')} \\ &= S(e_r e_s e_t f_u), \end{aligned} \tag{21}\]
also symmetrisch in Bezug auf die drei Indices \(r\), \(s\), \(t\) ist.

Am einfachsten gestaltet sich natürlich die Multiplication, wenn man alle Größen \(x\) des Gebietes \(G\) in der Form (17) durch die Normalbasis darstellt. Die Größen \(c_r\) haben nämlich, wie aus ihrer Definition (16) oder auch unmittelbar aus (18) hervorgeht, die Eigenschaften
\[c_r c_s = (r, s) c_r, \tag{22}\]
und hieraus folgt, wenn \(y\) ebenfalls eine beliebige Größe des Gebietes \(G\) bedeutet,
\[xy = \sum c_{\iota} x^{(\iota)} y^{(\iota)}, \tag{23}\]
was ohnehin wegen
\[(xy)^{(s)} = x^{(s)} y^{(s)} \tag{24}\] \NFolio{K85}{147}selbstverständlich ist. Ebenso leuchtet ein, daß, falls \(n > 1\), ein Product \(xy\) von zwei von Null verschiedenen Größen \(x\), \(y\) sehr wohl verschwinden kann; in der That bedeutet die Gleichung \(xy = 0\) nichts Anderes, als das gleichzeitige Bestehen der den \(n\) Substitutionen entsprechenden Gleichungen \(x^{(s)} y^{(s)} = 0\), und diesen kann immer so genügt werden, daß einige Specialwerthe von jeder der Größen \(x\), \(y\) verschwinden, aber mindestens einer derselben von Null verschieden ist. Ist \(x\) eine gegebene Größe, so ist die Mannichfaltigkeit der Wurzeln \(y\) der Gleichung \(xy = 0\) hiernach sofort zu überblicken. Auf die Folgerungen, welche sich hieraus für die Division der Größen des Gebietes \(G\) und hinsichtlich der Mannichfaltigkeit der Wurzeln von Gleichungen höheren Grades ergeben, will ich hier nicht mehr eingehen, weil sie von Herrn \Name{Weierstrass} ausführlich besprochen sind.~---

Ich gehe nun im zweiten Theile zu meiner Hauptaufgabe über, welche darin besteht, zu zeigen, daß umgekehrt jedes gegebene System von Zahlen \(\eta_{t,rs}\), welches die Bedingungen (1) und (2) und eine sogleich aufzustellende Zusatz-Bedingung erfüllt, immer auf die im Vorhergehenden beschriebene Weise (20) aus einem und nur einem System \(E\) von \(n^2\) Zahlen \(e_r^{(s)}\) mit nicht verschwindender Determinante \(e\) entspringt. Die erwähnte Zusatz-Bedingung besteht darin, daß, wenn man zur Abkürzung
\[\sigma_r = \sum \eta_{\iota,r\iota} \tag{25}\]
und
\[\tau_{rs} = \tau_{sr} = \sum \sigma_{\iota} \eta_{\iota,rs} \tag{26}\]
setzt, die Determinante
\[\Delta = \sum\pm \tau_{11} \tau_{22} \ldots \tau_{nn} \tag{27}\]
einen von Null verschiedenen Werth besitzt; es wird sich später, ohne daß ich besonders darauf zurückzukommen brauche, von selbst ergeben, daß diese einzige Bedingung vollständig aequivalent mit den drei Forderungen ist, auf welche Herr \Name{Weierstrass} durch seine Untersuchung über die Zulässigkeit der übercomplexen Größen geführt wird (S. 403). Ihre Bedeutung für unsere Aufgabe ist leicht zu erkennen; ist nämlich das System der Zahlen \(\eta_{t,rs}\) in der oben angegebenen Weise (20) wirklich aus einem System \(E\) entsprungen, so ist
\[\sigma_r = \sum S(e_r e_{\iota} f_{\iota}) = \sum e_r^{(\iota')} e_{\iota}^{(\iota')} f_{\iota}^{(\iota')} = S(e_r) \tag{28}\]
und
\NFolio{K85}{148}\[\tau_{rs} = \sum S(e_{\iota}) S(e_r e_s f_{\iota}) = \sum e_{\iota}^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} f_{\iota}^{(\iota'')} = S(e_r e_s) \tag{29}\]
und folglich
\[\Delta = e^2, \tag{30}\]
woraus die Nothwendigkeit unserer Bedingung unmittelbar einleuchtet. Des leichteren Verständnisses wegen empfehle ich dem Leser, auch im Folgenden immer die Bedeutung anzumerken, welche die einzuführenden Größen besitzen würden, falls die Abstammung der Zahlen \(\eta_{t,rs}\) aus einem System \(E\) schon bewiesen wäre.

Die Bedingungen (1) und (2) lassen sich am einfachsten und mit dem besten Erfolge zusammenfassen, wenn man \(n\) unabhängige Variabele \(\xi_1\), \(\xi_2 \ldots \xi_n\) und \(n\) homogene ganze Functionen zweiten Grades \(\eta_1\), \(\eta_2 \ldots \eta_n\) durch die Definition
\[2\eta_t = \sum \eta_{t,\iota\iota'} \xi_{\iota} \xi_{\iota'} \tag{31}\]
einführt. Die Bedingungen (1) sind dann durch
\[\eta_{t,rs} = \frac{\partial^2 \eta_t}{\partial \xi_r \partial \xi_s} \tag{32}\]
ausgedrückt. Setzt man ferner
\[\eta_{r,s} = \frac{\partial \eta_r}{\partial \xi_s} = \sum \eta_{r,s\iota} \xi_{\iota}, \tag{33}\]
so ist
\[2\eta_r = \sum \eta_{r,\iota} \xi_{\iota} \tag{34}\]
und, wenn \(d\) das Zeichen für eine Variation (d. h. eine totale Differentiation) bedeutet,
\[d\eta_r = \sum \eta_{r,\iota} d\xi_{\iota} = \sum \xi_{\iota} d\eta_{r,\iota}. \tag{35}\]

Die Bedingungen (2) werden ferner, wenn \(d'\) ebenfalls eine willkürliche Variation ist, zusammengefaßt in
\[\sum d\eta_{r,\iota} d'\eta_{\iota,s} = \sum d'\eta_{r,\iota} d\eta_{\iota,s}. \tag{36}\]

Alles Folgende beruht auf diesen Bedingungen und der freiesten Ausnutzung des Begriffes einer Variation. Man kann diesen Bedingungen noch verschiedene andere Formen geben, in denen sie ebenfalls zur Anwendung kommen werden. Multiplicirt man mit \(\xi_s\) und summirt nach \(s\), so folgt nach (35)
\[\sum d\eta_{r,\iota} d'\eta_{\iota} = \sum d'\eta_{r,\iota} d\eta_{\iota}. \tag{37}\]
Setzt man ferner \(d'\xi_{\iota} = \xi_{\iota}\), so folgt aus (36)
\[\sum \eta_{\iota,s} d\eta_{r,\iota} = \sum \eta_{r,\iota} d\eta_{\iota,s}. \tag{38}\]

Wir führen noch folgende Functionen ein, die lineare
\NFolio{K85}{149}\[\sigma = \sum \eta_{\iota,\iota} = \sum \sigma_{\iota} \xi_{\iota}, \tag{39}\]
die quadratische
\[2\tau = 2 \sum \sigma_{\iota} \eta_{\iota} = \sum \tau_{\iota\iota'} \xi_{\iota} \xi_{\iota'}, \tag{40}\]
die linearen
\[\tau_r = \frac{\partial \tau}{\partial \xi_r} = \sum \sigma_{\iota} \eta_{\iota,r} = \sum \tau_{r\iota} \xi_{\iota} \tag{41}\]
und beginnen nun unsere Untersuchung.

Da die aus den Zahlen \(\tau_{rs}\) gebildete Determinante (27) nach unserer Annahme nicht verschwindet, so kann man eine specielle Variation \(\delta\) vollständig definiren durch die für alle \(n\) Indices \(r\) geltende Forderung
\[\delta\tau_r = \sigma_r, \tag{42}\]
und zwar sind die hieraus folgenden Werthe der Differentiale \(\delta\xi_1\), \(\delta\xi_2 \ldots \delta\xi_n\) bestimmte constante Zahlen. Multiplicirt man nun (36) mit \(\sigma_r\) und summirt nach \(r\), so folgt mit Rücksicht auf (41)
\[\sum d\tau_{\iota} d'\eta_{\iota,s} = \sum d'\tau_{\iota} d\eta_{\iota,s}, \tag{43}\]
und wenn man hierin \(d' = \delta\) setzt und (42) beachtet,
\[\sum d\tau_{\iota} \delta\eta_{\iota,s} = \sum \sigma_{\iota} d\eta_{\iota,s} = d\tau_s;\]
da nun, weil \(\Delta\) nicht verschwindet, die \(n\) Differentiale \(d\tau_1\), \(d\tau_2 \ldots d\tau_n\) gänzlich unabhängig von einander sind, so folgt hieraus offenbar
\[\delta\eta_{r,s} = (r, s), \quad \delta\eta_r = \xi_r, \quad \delta\tau = \sigma. \tag{44}\]

Hieraus ergiebt sich die wichtige Folgerung, daß die Functional-Determinante
\[\varphi = \frac{d(\eta_1 \ldots \eta_n)}{d(\xi_1 \ldots \xi_n)} = \sum\pm \eta_{1,1} \eta_{2,2} \ldots \eta_{n,n} \tag{45}\]
nicht identisch verschwinden kann; legt man nämlich jeder Variabelen \(\xi_r\) den entsprechenden Werth \(\delta\xi_r\) bei, so geht \(\eta_{r,s}\) in \(\delta\eta_{r,s} = (r, s)\) über, und folglich nimmt die homogene ganze Function \(n\)ten Grades \(\varphi\) den Werth
\[\frac{\delta^n \varphi}{\Pi(n)} = 1 \tag{46}\]
an (diese Determinante \(\varphi\) geht in die von Herrn \Name{Weierstrass} auf S. 397 mit \(\varepsilon\) bezeichnete Größe über, wenn die \(\xi_r = \beta_r\) gesetzt werden).

Hieraus folgt wieder, daß nicht bloß für jede positive, sondern auch für jede negative ganze Zahl \(p\) eine entsprechende Variation \(\delta_p\) \NFolio{K85}{150}vollständig definirt werden kann durch die für alle \(n\) Indices \(r\) geltende Recursion
\[\delta_{p+1} \xi_r = \delta_p \eta_r, \tag{47}\]
mit der Anfangsbedingung \(\delta_0 = \delta\). Die merkwürdigen Eigenschaften der hierdurch definirten Functionen \(\delta_p \xi_r\) (welche von Herrn \Name{Weierstrass} mit \(\xi_r^{(p)}\) bezeichnet sind) ergeben sich leicht aus unseren Grundbedingungen (37); setzt man \(d' = \delta_p\), so erhält man zufolge (47)
\[\sum \delta_p \eta_{r,\iota} d\eta_{\iota} = \sum d\eta_{r,\iota} \delta_{p+1} \xi_{\iota} = \sum \delta_{p+1} \eta_{r,\iota} d\xi_{\iota}\]
und hieraus, wegen der Willkürlichkeit von \(d\),
\[\delta_{p+1} \eta_{r,s} = \sum \eta_{\iota,s} \delta_p \eta_{r,\iota} = \sum \eta_{r,\iota} \delta_p \eta_{\iota,s}. \tag{48}\]
Setzt man hierin \(p = -1\), so folgt nach (44), daß
\[\sum \eta_{\iota,s} \delta_{-1} \eta_{r,\iota} = \sum \eta_{r,\iota} \delta_{-1} \eta_{\iota,s} = (r, s), \tag{49}\]
mithin das Product
\[\varphi \delta_{-1} \eta_{r,s} \tag{50}\]
der Coefficient des Elementes \(\eta_{s,r}\) in der Determinante \(\varphi\) ist.

Allgemeiner folgt aus (48) leicht durch den Schluß von \(q\) auf \(q + 1\), daß für je zwei ganze Zahlen \(p\), \(q\) der Satz
\[\delta_{p+q} \eta_{r,s} = \sum \delta_p \eta_{r,\iota} \delta_q \eta_{\iota,s} \tag{51}\]
gilt, woraus man beiläufig schließt, daß
\[\begin{vmatrix} \delta_p \eta_{1,1} & \ldots & \delta_p \eta_{1,n} \\ \hdotsfor{3} \\ \delta_p \eta_{n,1} & \ldots & \delta_p \eta_{n,n} \end{vmatrix} = \varphi^p \tag{52}\]
ist, was aber auch schon aus (48) folgt.

Multiplicirt man (51) mit \(\xi_s\) und summirt nach \(s\), so folgt nach (35)
\[\delta_{p+q} \eta_r = \sum \delta_p \eta_{r,\iota} \delta_q \eta_{\iota}, \tag{53}\]
also zufolge (47) auch
\[\delta_{p+q} \xi_r = \sum \delta_p \eta_{r,\iota} \delta_q \xi_{\iota}. \tag{54}\]

Ebenso findet man aus (47) und (48) durch den Schluß von \(p\) auf \(p \pm 1\) die Allgemeingültigkeit des für \(p = 0\) evidenten Satzes
\[d\delta_p \xi_r = p \sum \delta_{p-1} \eta_{r,\iota} d\xi_{\iota} = p \sum d\eta_{r,\iota} \delta_{p-1} \xi_{\iota} \tag{55}\]
und hieraus die Functional-Determinante
\[\frac{d(\delta_p \xi_1 \ldots \delta_p \xi_n)}{d(\xi_1 \ldots \xi_n)} = p^n \varphi^{p-1}. \tag{56}\] \NFolio{K85}{151}Setzt man \(d = \delta_q\), so folgt aus (55), (54)
\[\delta_q \delta_p \xi_r = p \delta_{p+q-1} \xi_r, \tag{57}\]
also auch
\[\delta_q \delta_p \lambda = p \delta_{p+q-1} \lambda, \tag{58}\]
wenn \(\lambda\) eine willkürliche homogene lineare Function bedeutet. Setzt man \(q = 0\), so folgt
\[\delta \delta_p \lambda = p \delta_{p-1} \lambda \tag{59}\]
und durch Wiederholung der Variation \(\delta\)
\[\delta^m \delta_p \lambda = p(p - 1) \ldots (p - m + 1) \delta_{p-m} \lambda, \tag{60}\]
speciell
\[\delta^m \delta_{-1} \lambda = (-1)^m \Pi(m) \delta_{-1-m} \lambda. \tag{61}\]

Ich wende mich jetzt zur näheren Betrachtung der Determinante \(\varphi\). Zufolge der oben gefundenen Bedeutung des Productes (50) ist nach einem bekannten Satze
\[d\varphi = \varphi \sum \delta_{-1} \eta_{\iota,\iota'} d\eta_{\iota',\iota} = \varphi \sum \delta_{-1} \eta_{\iota,\iota'} \eta_{\iota',\iota\iota''} d\xi_{\iota''};\]
aus den Grundbedingungen (36) folgt aber
\[\sum \delta_{-1} \eta_{r,\iota'} \eta_{\iota',rs} = \sum \eta_{r,r\iota'} \delta_{-1} \eta_{\iota',s},\]
und hierdurch vereinfacht sich mit Rücksicht auf (39), (41) das vorstehende Differential in folgender Weise
\[d\varphi = \varphi \sum \eta_{\iota,\iota\iota'} \delta_{-1} \eta_{\iota',\iota''} d\xi_{\iota''} = \varphi \sum \sigma_{\iota'} \delta_{-1} \eta_{\iota',\iota''} d\xi_{\iota''} = \varphi \sum \delta_{-1} \tau_{\iota''} d\xi_{\iota''}\]
oder also
\[d\varphi = \varphi \sum \delta_{-1} \tau_{\iota} d\xi_{\iota} = \varphi \sum d\tau_{\iota} \delta_{-1} \xi_{\iota}, \tag{62}\]
oder, wenn die \(n\) Differentiale \(d\xi_r\) constant sind, noch kürzer
\[d\varphi = \varphi \delta_{-1} d\tau, \tag{63}\]
wo nun \(d\tau\) jede beliebige homogene lineare Function bedeutet, weil \(\Delta\) von Null verschieden ist. Hieraus geht hervor, daß die \(n\) Functionen \(\delta_{-1} \xi_r\) sich durch die Derivirten von \(\log \varphi\) ausdrücken lassen, und umgekehrt diese durch jene. Ferner ergiebt sich, wenn man zur Abkürzung
\[\varphi_{\mu} = \frac{(-1)^{\mu}}{\Pi(\mu)} \delta^{\mu} \varphi \tag{64}\]
setzt, durch wiederholte Anwendung der Operation \(\delta\), unter Berücksichtigung von (61), der Satz
\[d\varphi_m = \sum_{\mu=0}^{\mu=m} \varphi_{\mu} \delta_{\mu-m-1} d\tau. \tag{65}\] \NFolio{K85}{152}Bedenkt man, daß zufolge (46)
\[\varphi_n = (-1)^n, \tag{66}\]
und daß alle folgenden \(\varphi_{n+1}\), \(\varphi_{n+2} \ldots\) verschwinden, so ergiebt sich
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} d\tau = 0, \text{ wenn } m \geqq n,\]
und da \(d\tau\), wie schon bemerkt, jede der \(n\) Variabelen \(\xi_r\) bedeuten kann, so ergiebt sich, wenn \(\psi\) eine willkürliche Function ist, immer
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} \psi = 0, \text{ wenn } m \geqq n;\]
nimmt man hierin, wenn \(p\) eine willkürliche ganze Zahl ist,
\[\psi = \delta_{p+m+2} \xi_r,\]
so folgt mit Rücksicht auf (57)
\[(p + m + 2) \sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \xi_r = 0, \text{ wenn } m \geqq n;\]
da nun für jede gegebene ganze Zahl \(p\) eine ganze Zahl \(m \geqq n\) stets so gewählt werden kann, daß \((p + m + 2)\) nicht verschwindet, so folgt, daß immer
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \xi_r = 0, \tag{67}\]
also auch immer die Recursion
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \psi = 0 \tag{68}\]
gilt, wo \(\psi\) eine willkürliche Function.

Nehmen wir jetzt in (65) an, es sei \(m < n\), so folgt mit Rücksicht auf (68)
\[d\varphi_m = -\sum_{\mu=m+1}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} d\tau\]
oder auch
\[d\varphi_m = -\sum_{\mu=0}^{\mu=n-m-1} \varphi_{\mu+m+1} \delta_{\mu} d\tau.\]
Setzt man hierin \(d = \delta\), und bedenkt, daß \(\delta\tau = \sigma\) und \(\delta\varphi_m = -(m + 1) \varphi_{m+1}\) ist, so erhält man, wenn man noch \(m\) durch \(m - 1\) ersetzt,
\[m\varphi_m = \sum_{\mu=0}^{\mu=n-m} \varphi_{\mu+m} \delta_{\mu} \sigma. \tag{69}\] \NFolio{K85}{153}Dieser Satz gilt für die Zahlen \(m = 1, 2 \ldots n\) und offenbar auch für \(m = 0\) zufolge (68); seine Bedeutung wird sich sogleich ergeben.

Wir führen jetzt eine Charakteristik \(\varepsilon\) ein, welche folgenden Sinn hat. Ist \(\psi\) eine beliebige Function der \(n\) Variabelen \(\xi_r\), so soll \(\varepsilon(\psi)\) diejenige Function von den \(\xi_r\) und von einer neuen Variabelen \(\xi\) bedeuten, welche aus \(\psi\) dadurch hervorgeht, daß jede Variabele \(\xi_r\) durch die entsprechende Größe \((\xi_r - \xi\delta\xi_r)\) ersetzt wird. Da die \(\delta\xi_r\) constant sind, so ist nach dem \Name{Taylor}'schen Satze, wenigstens für ganze Functionen \(\psi\),
\[\varepsilon(\psi) = \psi - \xi \frac{\delta\psi}{1} + \xi^2 \frac{\delta^2\psi}{1.2} - \xi^3 \frac{\delta^3\psi}{1.2.3} + \ldots \tag{70}\]
und allgemein, wenn die Differentiale \(d\xi_r\) constant sind,
\[d\varepsilon(\psi) = \varepsilon(d\psi) - \varepsilon(\delta\psi) d\xi. \tag{71}\]

Da \(\varphi\) eine ganze Function \(n\)ten Grades ist, so ist mit Rücksicht auf (64)
\[\varepsilon(\varphi) = \varphi + \varphi_1 \xi + \varphi_2 \xi^2 + \ldots + \varphi_n \xi^n; \tag{72}\]
da ferner \(\varphi\) die Determinante der linearen Functionen \(\eta_{r,s}\), und zufolge (44)
\[\varepsilon(\eta_{r,s}) = \eta_{r,s} - (r, s)\xi \tag{73}\]
ist, so ergiebt sich auch
\[\varepsilon(\varphi) = \begin{vmatrix} \eta_{1,1} - (1, 1)\xi & \ldots & \eta_{1,n} - (1, n)\xi \\ \hdotsfor{3} \\ \eta_{n,1} - (n, 1)\xi & \ldots & \eta_{n,n} - (n, n)\xi \end{vmatrix} \tag{74}\]
Wir denken uns nun \(\varepsilon(\varphi)\) als ganze Function \(n\)ten Grades der Variabeln \(\xi\) in \(n\) Factoren ersten Grades zerlegt und setzen demgemäß, weil \(\varphi_n = (-1)^n\) ist,
\[\varepsilon(\varphi) = \prod (x - \xi), \tag{75}\]
wo das Productzeichen sich auf die \(n\) Wurzeln
\[x = x', x'' \ldots x^{(n)} \tag{76}\]
bezieht, welche Functionen von den \(n\) Variabelen \(\xi_r\) sind und nach dem Fundamentalsatze von \Name{Gauss} im Körper der complexen Zahlen stets existiren. Dann ergiebt sich durch Vergleich von (68), (69), (72) mit den \Name{Newton}'schen Formeln der Algebra, daß für jede ganze Zahl \(p\)
\[\delta_p \sigma = \delta_{p-1} \tau = S(x^p) \tag{77}\]
ist, wo die Summation \(S\) sich auf alle \(n\) Werthe von \(x\) bezieht. Bezeichnet \NFolio{K85}{154}man ferner mit \(D\) die Discriminante von \(\varepsilon(\varphi)\), d. h. das Quadrat des Productes aus allen Differenzen der \(n\) Größen \(x\), so ist nach einem ebenfalls bekannten Satze
\[D = \begin{vmatrix} \delta\sigma, & \delta_1\sigma & \ldots & \delta_{n-1}\sigma \\ \delta_1\sigma, & \delta_2\sigma & \ldots & \delta_n\sigma \\ \hdotsfor{4} \\ \delta_{n-1}\sigma, & \delta_n\sigma & \ldots & \delta_{2n-2}\sigma \end{vmatrix}, \tag{78}\]
welcher Ausdruck sich noch umformen läßt. Multiplicirt man die Determinante
\[\varrho = \begin{vmatrix} \delta\xi_1 & \ldots & \delta\xi_n \\ \delta_1\xi_1 & \ldots & \delta_1\xi_n \\ \hdotsfor{3} \\ \delta_{n-1}\xi_1 & \ldots & \delta_{n-1}\xi_n \end{vmatrix} \tag{79}\]
mit der aus den Zahlen \(\tau_{rs}\) gebildeten Determinante \(\Delta\), und bedenkt, daß
\[\sum \tau_{r\iota} \delta_p \xi_{\iota} = \delta_p \tau_r\]
ist, so erhält man das Product
\[\Delta\varrho = \begin{vmatrix} \delta\tau_1 & \ldots & \delta\tau_n \\ \delta_1\tau_1 & \ldots & \delta_1\tau_n \\ \hdotsfor{3} \\ \delta_{n-1}\tau_1 & \ldots & \delta_{n-1}\tau_n \end{vmatrix};\]
multiplicirt man abermals mit \(\varrho\), und bedenkt, daß mit Rücksicht auf (41) und (54)
\[\sum \delta_p \xi_{\iota} \delta_q \tau_{\iota} = \sum \delta_p \xi_{\iota} \sigma_{\iota'} \delta_q \eta_{\iota',\iota} = \sum \sigma_{\iota'} \delta_{p+q} \xi_{\iota'} = \delta_{p+q} \sigma\]
ist, so ergiebt sich offenbar der Satz
\[D = \Delta\varrho^2. \tag{80}\]
Auf ähnliche Weise findet man leicht aus (74)
\[\varrho\varepsilon(\varphi) = \begin{vmatrix} 1, & \delta\xi_1 & \ldots & \delta\xi_n \\ \xi, & \delta_1\xi_1 & \ldots & \delta_1\xi_n \\ \hdotsfor{4} \\ \xi^n, & \delta_n\xi_1 & \ldots & \delta_n\xi_n \end{vmatrix}. \tag{81}\]

Aus unserer Annahme, daß die Determinante \(\Delta\) von Null verschieden ist, läßt sich nun --- worauf ich unten zurückkommen werde --- in aller Strenge beweisen, daß die Determinante \(\varrho\) und folglich auch die Discriminante \(D\) nicht identisch verschwindet. Man kann daher den \(n\) Variabelen \(\xi_r\) solche bestimmte Zahlwerthe \NFolio{K85}{155}beilegen, daß die \(n\) Wurzeln \(x\) sämmtlich von einander verschieden ausfallen. Nachdem dies geschehen, definiren wir für jede dieser \(n\) Wurzeln \(x\) ein entsprechendes System von \(n\) Zahlen \(e_1\), \(e_2 \ldots e_n\) durch diejenigen \(n\) Gleichungen
\[x^p = \sum e_{\iota} \delta_p \xi_{\iota}, \tag{82}\]
welche den \(n\) Werthen \(p = 0, 1, 2 \ldots (n - 1)\) entsprechen; die \(n\) Größen \(e_r\) sind hierdurch in ihrer Abhängigkeit von der Wurzel \(x\) vollständig bestimmt, weil die Determinante \(\varrho\) einen von Null verschiedenen Werth hat. Es ergiebt sich zunächst, daß die Gleichung (82) nun für jede positive ganze Zahl \(p\) besteht (auch für jede negative, wenn \(\varphi\) von Null verschieden ist); in der That, da \(\varepsilon(\varphi)\) für \(\xi = x\) verschwindet, so genügt \(x^p\) zufolge (72) derselben Recursion
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} x^{\mu+p} = 0,\]
welche zufolge (67) für die Größen \(\delta_p \xi_r\) gilt; nimmt man daher an, unser Satz (82) sei für \(n\) auf einander folgende Werthe
\[p = m, m + 1 \ldots m + n - 1\]
bewiesen, so ergiebt sich aus dieser Uebereinstimmung, und weil \(\varphi_n\) von Null verschieden ist, daß er auch für \(p = m + n\) gilt, wodurch er offenbar allgemein bewiesen ist.

Hierauf führen wir für je zwei Indices \(r\), \(s\) aus der Reihe \(1, 2 \ldots n\) eine entsprechende, ebenfalls von der Wahl der Wurzel \(x\) abhängende Zahl
\[e_{rs} = e_{sr} = \sum e_{\iota} \eta_{\iota,rs} \tag{83}\]
ein; multiplicirt man mit \(\delta_p \xi_r \delta_q \xi_s\) und summirt über alle Werthe \(r\), \(s\), so folgt mit Rücksicht auf (54) und (82)
\[\begin{aligned} \sum e_{\iota\iota'} \delta_p \xi_{\iota} \delta_q \xi_{\iota'} &= \sum e_{\iota} \eta_{\iota,\iota'\iota''} \delta_p \xi_{\iota'} \delta_q \xi_{\iota''} = \sum e_{\iota} \delta_p \xi_{\iota'} \delta_q \eta_{\iota,\iota'} \\ &= \sum e_{\iota} \delta_{p+q} \xi_{\iota} = x^{p+q} = x^p x^q = \sum e_{\iota} \delta_p \xi_{\iota} e_{\iota'} \delta_q \xi_{\iota'}, \end{aligned}\]
also
\[\sum (e_{\iota\iota'} - e_{\iota} e_{\iota'}) \delta_p \xi_{\iota} \delta_q \xi_{\iota'} = 0;\]
setzt man hierin für \(p\) und \(q\) alle Werthe aus der Reihe
\[0, 1, 2 \ldots (n - 1),\]
und bedenkt, daß die Determinante \(\varrho\) von Null verschieden ist, so folgt leicht, daß immer \(e_{rs} = e_r e_s\), also zufolge (83)
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs} \tag{84}\] \NFolio{K85}{156}ist, wodurch wir zu der Gleichung (19) unseres ersten Theiles zurückgekehrt sind.

Substituirt man endlich für \(x\) alle \(n\) verschiedenen Wurzeln und bezeichnet mit \(e_r^{(s)}\) denjenigen Werth von \(e_r\), welcher durch die Wurzel \(x = x^{(s)}\) erzeugt wird, so erhält man, wenn man die Determinante der \(n^2\) Zahlen (82) bildet, die den Werthen
\[p = 0, 1, 2 \ldots (n - 1)\]
entsprechen, das Resultat
\[\sqrt{D} = \varrho \sum\pm e_1' e_2'' \ldots e_n^{(n)} = \varrho e\]
und hieraus mit Rücksicht auf (80)
\[\Delta = e^2; \tag{85}\]
das auf diese Weise aus dem System der Zahlen \(\eta_{t,rs}\) berechnete System \(E\) der Zahlen \(e_r^{(s)}\) besitzt daher eine von Null verschiedene Determinante \(e\).

Da die Gleichungen (84) für jede der \(n\) Substitutionen \(x = x^{(s)}\) gelten, so ist hiermit aus den gegebenen Zahlen \(\eta_{t,rs}\) ein \(n\)-werthiges System von \(n\) Größen \(e_1\), \(e_2 \ldots e_n\) construirt, aus welchem umgekehrt auf die im ersten Theile angegebene Art unser jetzt gegebenes System von Zahlen \(\eta_{t,rs}\) erzeugt wird. Hiermit ist der Beweis geliefert, daß jedes System von \(n\) Haupteinheiten, wie es in der Untersuchung des Herrn \Name{Weierstrass} auftritt, stets aufgefaßt werden darf als ein \(n\)-werthiges System von \(n\) gewöhnlichen Zahlen, in der Weise, daß jede rationale Gleichung zwischen den \(n\) Haupteinheiten dann und nur dann wahr ist, wenn sie für jedes der von uns hergeleiteten Special-Systeme \(e_1^{(s)}\), \(e_2^{(s)} \ldots e_n^{(s)}\) gilt. Will man daher überhaupt noch von solchen übercomplexen Größen als von neuen Zahlen sprechen, (was ich für unzweckmäßig halte, weil in unserer höheren Algebra beständig mehrwerthige Größensysteme genau in der hier beschriebenen Weise auftreten), so kann dies doch nur in einem ganz anderen und zwar unendlich viel schwächeren Sinne geschehen, als bei der gewaltigen Bereicherung des Körpers der reellen Zahlen durch die Hinzufügung der imaginären Zahlen, oder auch bei der Einführung der \Name{Hamilton}'schen Quaternionen, die, wenn ihr Nutzen auch auf ein sehr kleines Feld beschränkt zu sein scheint, doch auf den Character der Neuheit gegenüber den anderen Zahlen unbedingten Anspruch erheben dürfen.

Es ist nun auch leicht zu zeigen, daß das gefundene System \(E\) der Zahlen \(e_r^{(s)}\) --- abgesehen von der Freiheit, die den einzelnen Substitutionen entsprechenden oberen Indices nach Belieben mit einander \NFolio{K85}{157}zu vertauschen --- ein einziges, vollständig bestimmtes, d. h. immer dasselbe ist, wie auch die numerischen Werthe der Variabeln \(\xi_r\), denen ein von Null verschiedener Werth \(\varrho\) entspricht, sonst gewählt sein mögen. Denn wenn wir, nachdem wir ein bestimmtes solches System gefunden und uns dadurch auf die im ersten Theile unserer Untersuchung angenommene Grundlage gestellt haben, den Größen \(\xi_r\) ihre volle Variabilität wiedergeben und, ohne Rücksicht auf die bisherige Bedeutung von \(x\), diese Größe jetzt, wie im ersten Theile (6), als \(n\)-werthige lineare Function
\[x = \sum e_{\iota} \xi_{\iota} \tag{86}\]
definiren, so folgt aus (19) oder (84)
\[xe_r = \sum e_{\iota'} \eta_{\iota',r\iota} \xi_{\iota} = \sum e_{\iota} \eta_{\iota,r}, \tag{87}\]
und wenn \(\xi\) eine willkürliche einwerthige Größe bedeutet,
\[(x - \xi) e_r = \sum e_{\iota} (\eta_{\iota,r} - (\iota, r)\xi); \tag{88}\]
wendet man hierauf alle \(n\) Substitutionen an, setzt für \(r\) alle \(n\) Indices und bildet die Determinante, so erhält man nach Division durch die von Null verschiedene Determinante \(e\) und mit Rücksicht auf (74) das Resultat
\[\prod (x - \xi) = \varepsilon(\varphi); \tag{89}\]
da nun die Function \(\varepsilon(\varphi)\) schon durch das System der Zahlen \(\eta_{t,rs}\) vollständig bestimmt ist, so gilt dasselbe von der Gesammtheit der der\Sic{e052}\(n\) linearen Functionen \(x\) in (86), also auch von dem System \(E\) ihrer Coefficienten \(e_r^{(s)}\). Zugleich ergiebt sich hierbei das Resultat, in welchem rückwärts alles Uebrige enthalten ist, daß \(\varepsilon(\varphi)\) und also auch
\[\varphi = \prod x \tag{90}\]
ein Product von \(n\) linearen Factoren ist.~---

Bei dem vorstehenden Beweise der Existenz des erzeugenden Systems \(E\) und der Zerlegbarkeit der Function \(\varphi\) in lineare Factoren habe ich denjenigen Weg gewählt, welcher die meisten Berührungspuncte mit den Entwickelungen des Herrn \Name{Weierstrass} darbietet. Hierbei habe ich die besondere Voraussetzung machen müssen, daß die in (79) definirte Determinante \(\varrho\) nicht identisch verschwindet; in Wahrheit ist dies, wie ich schon oben bemerkt habe, eine nothwendige Folge unserer Grundannahme, daß die Determinante \(\Delta\) einen von Null verschiedenen Werth besitzt, aber es hat mir trotz mancher zeitraubenden Versuche nicht gelingen wollen, diesen nicht unwichtigen \NFolio{K85}{158}Satz kurz und zwar lediglich mit denjenigen Hülfsmitteln zu beweisen, welche in der obigen Darstellung vor seiner Benutzung, also bis (81), entwickelt sind. Da die analoge Frage für die Function \(\varphi\) oben in (46) auf die leichteste Weise erledigt ist, nämlich durch die wirkliche Angabe eines aus den Zahlen \(\eta_{t,rs}\) rational abgeleiteten Werthsystems \(\xi_r = \delta\xi_r\), für welches \(\varphi\) nicht verschwindet, so befremdet mich diese Schwierigkeit, und ich würde mich sehr freuen, wenn es einem anderen Mathematiker gelänge, sie zu überwinden.

Daß wirklich \(\varrho\) nicht identisch verschwindet, wenn \(\Delta\) von Null verschieden ist, kann man nun --- freilich post festum --- auf einem ganz anderen Wege beweisen, nämlich so, daß man vorher die Zerlegbarkeit der Function \(\varphi\) in lineare Factoren darthut. Der Kürze halber will ich mich aber hier darauf beschränken, nur die Hauptpuncte dieses Beweises anzugeben (vergl. den oben citirten § 159 der zweiten Auflage von \Name{Dirichlet}'s Zahlentheorie). Unter der im Folgenden immer geltenden Annahme constanter Differentiale \(d\xi_r\), \(d'\xi_r\) findet man aus (62) durch abermalige Differentiation unter Berücksichtigung von (55) und der aus (36) oder (43) leicht abzuleitenden Gleichung
\[\sum d\tau_{\iota} d'\eta_{\iota} = \sum \tau_{\iota} dd'\eta_{\iota}\]
das Resultat
\[dd' \log \varphi = -\delta_{-2} \sum \tau_{\iota} dd'\eta_{\iota}; \tag{91}\]
definirt man die von \(d\) und \(d'\) abhängige Variation \(d''\) durch die ebenfalls constanten Differentiale
\[d''\xi_r = dd'\eta_r, \tag{92}\]
so nimmt dasselbe die einfachere Form
\[dd' \log \varphi = -\delta_{-2} d''\tau \tag{93}\]
an, woraus leicht der Satz
\[dd' \log \varphi = d''\delta \log \varphi \tag{94}\]
folgt, welcher die Grundlage des Beweises bildet (beiläufig bemerkt, folgt hieraus schon, daß aus der Function \(\varphi\) und der Variation \(\delta\) sich das ganze System der Zahlen \(\eta_{t,rs}\) rückwärts ableiten läßt). Man zeigt zunächst leicht, daß jeder ganze rationale Factor \(\psi\) der Function \(\varphi\) dieselbe Eigenschaft
\[dd' \log \psi = d''\delta \log \psi \tag{95}\]
besitzt. Da ferner
\NFolio{K85}{159}\[\delta \left( \frac{\psi^2 d''\delta \log \psi}{\delta\psi} \right) = \psi \delta \left( \frac{d''\delta\psi}{\delta\psi} \right) \tag{96}\]
ist, so ergiebt sich, daß die ganze Function
\[\delta\psi^2 d^2\psi - 2\delta\psi d\psi \delta d\psi + d\psi^2 \delta^2\psi \tag{97}\]
durch \(\psi\) theilbar ist, und hieraus läßt sich, wenn man für \(\psi\) ein Product von lauter von einander verschiedenen irreductibelen oder Primfunctionen nimmt, auf verschiedene Art beweisen, daß \(\varepsilon(\psi)\) und also auch \(\psi\) ein Product von lauter linearen Factoren ist. Dasselbe gilt daher auch von \(\varepsilon(\varphi)\) und \(\varphi\). Ist endlich
\[x = \sum e_{\iota} \xi_{\iota} \tag{98}\]
irgend einer dieser linearen Factoren von \(\varphi\), so kann man ihn immer so wählen, daß \(\delta x = 1\) wird, und dann giebt der auch für ihn gültige obige Satz
\[dd' \log x = d''\delta \log x \tag{99}\]
unmittelbar das Resultat \(dxd'x = d''x\), d. h.
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs}, \tag{100}\]
womit das erstrebte Ziel erreicht ist. Daß aber die Function \(\varrho\) nicht identisch verschwindet, daß also die \(n\) linearen Functionen \(x\) von einander verschieden sind, ergiebt sich jetzt sofort daraus, daß, wie aus (77) oder auch auf andere Weise leicht folgt, \(2\tau = S(x^2)\) ist, und daß die Discriminante \(\Delta\) dieser Function einen von Null verschiedenen Werth hat.~---

Zum Schluß noch folgende Bemerkung. Ich habe der Untersuchung von vornherein den Körper der complexen Zahlen zu Grunde gelegt, weil hierdurch die Darstellung sehr erleichtert wird. Will man, wie es in der Abhandlung des Herrn \Name{Weierstrass} geschieht, nur reelle Zahlen \(\eta_{t,rs}\) und \(\xi_r\) zulassen, so hat dies auf das mehrwerthige System \(e_1\), \(e_2 \ldots e_n\) lediglich den Einfluß, daß, wenn ein Specialsystem (5) imaginäre Zahlen enthält, immer ein zweites Specialsystem vorhanden ist, welches aus den mit ihnen conjugirten imaginären Zahlen besteht.

Braunschweig, 13. Februar 1885.

\selectlanguage{german}\frenchspacing
\UnitStart{K87}{1}{1887. Erläuterungen}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1887, pp.~1--7}
\NFolio{K87}{1}\ChapTitle{Erläuterungen zur Theorie der sogen. allgemeinen complexen Größen.}
\Center{Von \Name{R. Dedekind}, ausw. Mitgl.}
Seit dem Erscheinen der auf diese Theorie bezüglichen Abhandlung des Herrn Weierstraß (im Jahrgange 1884 dieser Nachrichten, S. 395) und der meinigen (1885, S. 141) habe ich bei mündlichen und brieflichen Unterhaltungen öfter die Erfahrung gemacht, daß die in beiden Schriften niedergelegten Auffassungen nicht mit hinreichender Deutlichkeit von einander unterschieden werden. Da vielleicht meine Darstellung hieran die Schuld trägt, so erlaube ich mir noch einmal auf denselben Gegenstand zurückzukommen. Es handelt sich um die Auslegung des bekannten Ausspruches von Gauß:

\NFolio{K87}{2}»Der Verf. hat sich vorbehalten, den Gegenstand, welcher in der vorliegenden Abhandlung eigentlich nur gelegentlich berührt ist, künftig vollständiger zu bearbeiten, wo dann auch die Frage, warum die Relationen zwischen Dingen, die eine Mannigfaltigkeit von mehr als zwei Dimensionen darbieten, nicht noch andere in der allgemeinen Arithmetik zulässige Arten von Größen liefern können, ihre Beantwortung finden wird.« (Gauß Werke, Bd. II. S. 178).

Herr Weierstraß faßt (S. 410--411 l. c.) seine Ansicht in folgende Worte:

»Wenn ich nun mit dem Ergebniß der vorstehenden Untersuchung die im Anfange angeführte \Name{Gauß}ische Bemerkung, daß complexe Größen mit mehr als zwei Haupteinheiten in der allgemeinen Arithmetik unzulässig seien, zusammenhalte, so scheint es mir, daß \Name{Gauß} diese Unzulässigkeit als dadurch begründet angesehen habe, daß das Product zweier Größen, sobald \(n > 2\), verschwinden kann, ohne daß einer seiner Factoren den Werth Null hat. Denn hätte er diesen Umstand nicht als ein unübersteigliches Hinderniß für die Einführung der allgemeinen complexen Größen in die Arithmetik betrachtet, so würde es ihm schwerlich entgangen sein, daß sich eine Arithmetik dieser Größen begründen läßt, in welcher alle Sätze entweder mit denen der Arithmetik der gewöhnlichen complexen Größen identisch sind oder doch in der letzteren ihr Analogon finden. Er würde dann auch ohne Zweifel seinen Ausspruch dahin modificirt haben, daß die Einführung der allgemeinen complexen Größen in die Arithmetik zwar nicht unstatthaft, wohl aber \Sp{überflüssig} sei. In der That geht aus dem oben (Seite 407) ausgesprochenen Satze hervor, \Sp{daß die Arithmetik der allgemeinen complexen Größen zu keinem Resultate führen kann, das nicht aus Ergebnissen der Theorie der complexen Größen mit einer oder mit zwei Haupteinheiten ohne Weiteres ableitbar wäre}.«

Von dieser Auffassung weicht die meinige (vgl. S. 142, 147, 156 l. c.) erheblich, nämlich in dem Hauptpuncte ab, daß ich den Größen, welche im Vorstehenden allgemeine complexe Größen genannt werden, den Charakter der Neuheit gänzlich versage; es handelt sich in unserem Jahrhundert nicht mehr um ihre Zulassung, sie sind vielmehr schon lange und mit großem Erfolge in die allgemeine Arithmetik zugelassen; sie bilden, wie gesagt, keine neue oder --- um buchstäblich genau mit Gauß zu reden --- keine \Sp{andere Art} von Größen, sondern sie sind geradezu identisch mit den überall in der Algebra eingebürgerten \Sp{mehrwerthigen} gewöhnlichen Zahlen; es ist unmöglich, jene von diesen zu unterscheiden, \NFolio{K87}{3}und die letzteren bieten bei folgerichtiger Ausbildung ihres Begriffes auch schon die erwähnte Erscheinung dar, daß ein Product aus nicht verschwindenden Factoren sehr wohl verschwinden kann. In allem Diesen glaube ich die Bedeutung und die volle Bestätigung des Ausspruches von Gauß zu erkennen.

Da ich den in meiner Schrift gegebenen allgemeinen Beweisen, auf welche ich diese meine Auffassung gründe, und welche, wie ich gern hinzufüge, dem Wesen nach auch in den analytischen Entwickelungen des Herrn Weierstraß enthalten sind, Nichts hinzuzufügen habe, so begnüge ich mich, die beiden verschiedenen Auffassungen durch einige Beispiele zu erläutern, weil diese oft eine weit größere überzeugende Kraft besitzen, als eine allgemeine Theorie.

Jedes Beispiel für unsere Untersuchung ist dann ein vollkommen bestimmtes, sobald die Producte von je zwei der Haupteinheiten linear durch die letzteren dargestellt sind. Ich wähle zunächst ein System von drei Haupteinheiten \(e_1\), \(e_2\), \(e_3\) mit folgenden Grundformeln
\[\begin{array}{rrrr} e_1^2 = & -2e_1 & - e_2 & - 2e_3 \\ e_2^2 = & -2e_1 & - 2e_2 & - e_3 \\ e_3^2 = & -e_1 & - 2e_2 & - 2e_3 \\ e_2 e_3 = & e_1 & + e_2 & \\ e_3 e_1 = & & e_2 & + e_3 \\ e_1 e_2 = & e_1 & & + e_3. \end{array}\]
Dieselben erfüllen, wie man sich leicht überzeugt, alle die Bedingungen, welche sich aus dem sogen. associativen Gesetz der Multiplication ergeben. Behält man ferner die von mir (l. c. S. 147) gewählten Bezeichnungen bei, so findet man
\[\begin{gathered} \sigma_1 = \sigma_2 = \sigma_3 = -1 \\ \tau_{11} = \tau_{22} = \tau_{33} = 5 \\ \tau_{23} = \tau_{31} = \tau_{12} = -2 \\ \Delta = 49, \end{gathered}\]
und weil die Determinante \(\Delta\) nicht verschwindet, so sind auch die von Herrn Weierstraß aufgestellten Zulässigkeits-Bedingungen erfüllt; mithin würden die Größen \(e_1\), \(e_2\), \(e_3\) wirklich die Haupteinheiten eines zulässigen Systems complexer Größen von der Form
\[\xi_1 e_1 + \xi_2 e_2 + \xi_3 e_3\]
bilden, wo die Coordinaten \(\xi_1\), \(\xi_2\), \(\xi_3\) alle reellen Werthe durchlaufen. Allein ich kann nicht glauben, daß Gauß hierin eine neue (andere) Art von Größen erblickt haben würde. In der That, es ist unmöglich, \NFolio{K87}{4}irgend eine Eigenschaft, eine Thatsache anzugeben, durch welche diese Größen \(e_1\), \(e_2\), \(e_3\) sich von den dreiwerthigen Kreistheilungs-Perioden
\[e_1 = r + r^{-1}, \quad e_2 = r^2 + r^{-2}, \quad e_3 = r^3 + r^{-3}\]
unterscheiden, wo \(r\) unbestimmt jede Wurzel der Gleichung
\[r^6 + r^5 + r^4 + r^3 + r^2 + r + 1 = 0\]
bedeutet.

Genau so verhält es sich, wie ich gezeigt habe, in \Sp{jedem} anderen Beispiele. Ich führe noch die beiden folgenden an:
\[\begin{gathered} e_1^2 = e_1 + e_2 + e_3, \quad e_2^2 = e_3, \quad e_3^2 = e_3, \\ e_2 e_3 = e_2, \quad e_3 e_1 = e_2 + e_3, \quad e_1 e_2 = e_2 + e_3 \end{gathered}\]
und
\[\begin{gathered} e_1^2 = e_1 + e_2 + e_3, \quad e_2^2 = e_3, \quad e_3^2 = -e_3, \\ e_2 e_3 = -e_2, \quad e_3 e_1 = -e_2 + e_3, \quad e_1 e_2 = e_2 + e_3. \end{gathered}\]
Alle Bedingungen der Weierstraß'schen Theorie sind erfüllt, aber ich kann die Haupteinheiten \(e_1\), \(e_2\), \(e_3\) nicht für eine neue Art von Größen ansehen, weil sie schlechterdings nicht zu unterscheiden sind von den gewöhnlichen mehrwerthigen Größen
\[e_1 = 1 + r, \quad e_2 = r, \quad e_3 = r^2,\]
wo \(r\) jede Wurzel der cubischen Gleichung
\[r^3 - r = 0\]
im ersten Fall, im zweiten der Gleichung
\[r^3 + r = 0\]
bedeutet.

Um die Erscheinung des Verschwindens von Producten aus nicht verschwindenden Factoren im Reiche der gewöhnlichen, aber mehrwerthigen Zahlen zu erläutern, schicke ich folgende Bemerkung voraus. Ist \(r\) eine \(n\)-werthige\Fn{Wenn man lieber will, so mag man \(r\) eine \Sp{veränderliche} Größe nennen, deren \Sp{Gebiet} auf \(n\) bestimmte, von einander verschiedene Werthe \(r'\), \(r'' \ldots r^{(n)}\) beschränkt ist.} Zahl, d. h. bedeutet \(r\) unterschiedslos jeden der \(n\) von einander verschiedenen bestimmten Zahlwerthe
\[r', r'' \ldots r^{(n)},\]
so wird folgerichtig, wenn \(\varphi(t)\), \(\psi(t)\) ganze Functionen einer Veränderlichen \(t\) mit bestimmten (d. h. einwerthigen) Coefficienten sind, die Behauptung
\[\varphi(r) = \psi(r)\] \NFolio{K87}{5}stets und nur dann für wahr gelten, wenn die \(n\) Bedingungen
\[\varphi(r') = \psi(r'), \quad \varphi(r'') = \psi(r'') \ldots \varphi(r^{(n)}) = \psi(r^{(n)})\]
\Sp{sämmtlich} erfüllt sind, d. h. wenn die ganze Function \(\varphi(t) - \psi(t)\) durch die ganze Function
\[f(t) = (t - r')(t - r'') \ldots (t - r^{(n)})\]
theilbar ist.

Ist daher z. B. \(r\) eine zweiwerthige Größe, welche unterschiedslos jeden der beiden Werthe \(\pm 1\) bedeutet, so verschwindet weder die Größe \(r + 1\) noch \(r - 1\), aber ihr Product \(r^2 - 1\) verschwindet.

Man sage nicht, dies sei nur künstlich herbeigezogen, um den bisher in die allgemeine Arithmetik eingeführten Größen eine Eigenschaft zuzusprechen, die eigentlich nur einer ganz neuen Art von Größen beigelegt werden dürfte. Dem ist keineswegs so. Daß diese Eigenschaft der gewöhnlichen mehrwerthigen Größen selten oder vielleicht niemals ausdrücklich erwähnt ist, findet seinen Grund darin, daß sie bei den meisten Beispielen wegen der besonderen Beschaffenheit derselben gar nicht zum Vorschein kommt, während sie bei allgemein gehaltenen Untersuchungen selbstverständlich ist und gerade deshalb kaum Erwähnung verdient. In der That, eins der bekanntesten Beispiele mehrwerthiger Zahlen wird von der Theorie derjenigen Zahlengebiete geliefert, die ich endliche Körper genannt habe; hier liegt die Sache so, daß \(r\) jede Wurzel einer sogen. irreducibelen Gleichung \(f(r) = 0\) bedeutet, deren Coefficienten rationale Zahlen sind, und außerdem werden auch nur rationale Coefficienten in den aus \(r\) gebildeten Größen \(\varphi(r)\) geduldet; es ist lediglich eine Folge dieser besonderen Beschränkungen, daß ein Product aus zwei nicht verschwindenden Factoren \(\varphi(r)\) ebenfalls niemals verschwinden kann. Der bekannteste specielle Fall ist wohl der der Kreistheilung, welchen Gauß in der siebenten Section der Disquisitiones Arithmeticae behandelt hat; im Art. 339 wird, wenn \(n\) eine Primzahl bedeutet, unter \(r\) jede Wurzel der Gleichung \(R = 0\) verstanden, wo
\[R = r^{n-1} + r^{n-2} + \text{etc.} + r + 1,\]
und im Art. 341 wird bewiesen, daß diese Gleichung irreducibel ist; so lange \(r\) diese Bedeutung einer \((n - 1)\)-werthigen Größe behält, gilt der Satz, daß ein Product aus zwei nicht verschwindenden, rational gebildeten Factoren \(\varphi(r)\) ebenfalls nicht verschwindet, und bei Umformungen von Zahlen \(\varphi(r)\) in \(\psi(r)\) dürfen alle und nur solche Glieder weggelassen werden, die den Factor \(R\) enthalten. Aber aus nahe liegenden Gründen führt Gauß, was bemerkt zu werden verdient, \NFolio{K87}{6}die meisten (doch nicht alle) solchen Umformungen so aus, daß sie auch noch für \(r = 1\) gültig bleiben, wodurch der Grad der Mehrwerthigkeit erhöht wird; in allen diesen Fällen ist daher weder der Factor \(R\) noch der Factor \(r - 1\) als verschwindend anzusehen, wohl aber ihr Product \(r^n - 1\). Dies wird freilich nirgends ausdrücklich erwähnt, aber thatsächlich verhält es sich so.

Auch die Geometrie kann leicht Veranlassung zur Betrachtung mehrwerthiger Größen geben, bei welchen dieselbe Erscheinung auftritt. Sind z. B. drei Puncte \(M'\), \(M''\), \(M'''\) durch ihre Cartesischen Coordinaten gegeben,
\[\begin{array}{lcrrr} M' & \text{durch} & 1, & 0, & 0 \\ M'' & \text{»} & 2, & 1, & 1 \\ M''' & \text{»} & 0, & -1, & 1 \end{array}\]
und handelt es sich darum, alle algebraischen Flächen zu bestimmen, welche durch alle drei Puncte gehen, so läuft dies darauf hinaus, alle die rationalen Gleichungen zwischen drei Größen \(e_1\), \(e_2\), \(e_3\) aufzustellen, welche durch jedes der drei obigen Systeme von je drei Coordinaten befriedigt werden. Diese Größen \(e_1\), \(e_2\), \(e_3\) bilden daher ein solches mehrwerthiges System, wie ich es im ersten Theile meiner Abhandlung (S. 143--147) betrachtet habe, und zwar sind die Grundformeln für die Multiplication diejenigen, welche sich oben im zweiten meiner drei Beispiele finden. Die einzige für \(e_1\), \(e_2\), \(e_3\) geltende lineare Gleichung
\[e_1 - e_2 = 1\]
entspricht der durch die drei Puncte \(M'\), \(M''\), \(M'''\) gelegten Ebene; von den drei linearen Größen
\[e_1 - e_2 - e_3, \quad e_2 + e_3, \quad e_2 - e_3,\]
welche den durch den Nullpunct und je zwei der Puncte \(M'\), \(M''\), \(M'''\) gelegten Ebenen entsprechen und nach Herrn Weierstraß zweckmäßig \Sp{Theiler der Null} genannt werden können, verschwindet keine, wohl aber verschwinden die Producte aus je zwei verschiedenen von ihnen, was sich geometrisch von selbst versteht.

Nachdem ich versucht habe, meine Deutung des Ausspruches von Gauß durch die vorstehenden Beispiele zu erläutern, glaube ich zu Gunsten derselben noch Folgendes anführen zu dürfen. Die Grundlage für die Untersuchungen des Herrn Weierstraß (und ebenso der meinigen) über die Zulässigkeit allgemeiner complexer Zahlen, welche linear aus \(n\) Haupteinheiten gebildet sind, besteht in der Forderung, daß die (von der Ordnung der Factoren unabhängigen) Producte aus je zwei Haupteinheiten sich wieder linear durch die \NFolio{K87}{7}Haupteinheiten darstellen lassen, und es darf wohl als sicher angenommen werden, daß Gauß von derselben Grundlage ausgegangen ist. Vergleicht man nun hiermit den Art. 345 der Disquisitiones Arithmeticae, in welchem Gauß den für die Kreistheilung äußerst wichtitigen\Sic{e053} Satz aufstellt, daß die Producte aus je zwei sogen. Perioden sich linear durch die Perioden darstellen lassen, so springt die Aehnlichkeit jener arithmetischen Untersuchung über allgemeine complexe Größen mit dieser, freilich sehr speciellen algebraischen Untersuchung über mehrwerthige Größen der Kreistheilung so in die Augen, daß ich glauben möchte, Gauß müßte dieselbe sofort bemerkt haben und dadurch auf den Gedanken gekommen sein, daß jene hypothetischen complexen Größen auch nichts \Sp{Anderes} sind als gewöhnliche, aber mehrwerthige Größen. Doch sind dies natürlich nur Wahrscheinlichkeitsgründe, welche die Streitfrage nicht entscheiden können, und darüber wird man vermuthlich auch nicht mehr hinauskommen, weil jeder weitere Anhalt zu fehlen scheint.

\selectlanguage{german}\frenchspacing
\UnitStart{N34}{1}{1912. Zellers Beweis}{1}
\Source{\emph{Festschrift Heinrich Weber zu seinem siebzigsten Geburtstag} (Leipzig and Berlin: Teubner, 1912), pp.~23--36; here after the \emph{Werke}~II (1931), pp.~340--352}
\NFolio{N31}{340}\ChapTitle{Über den \Name{Zeller}schen Beweis des quadratischen Reziprozitätssatzes.}
Das Lemma, auf welches \Name{Gauß} seinen dritten und fünften Beweis des Reziprozitätssatzes gegründet hat, ist später der Ausgangspunkt für viele andere Beweise desselben Satzes geworden\Fn{Eine sehr eingehende Darstellung dieser Beweise findet man bei P. \Name{Bachmann} (Niedere Zahlentheorie, erster Teil, 1902, Seite 212--286).}. Unter allen diesen Beweisen scheint mir der einfachste der zu sein, welchen \Name{Chr. Zeller}\Fn{Damals Pfarrer und Bezirks-Schulinspektor zu Weiler bei Schorndorf (Württemberg), später Seminarrektor in Markgröningen, wo er im Jahre 1899 als Oberschulrat verstorben ist.} mir in einem Briefe vom 8. Juli 1872 mitgeteilt hat; dieser Brief schließt mit den durchaus zutreffenden Worten: „Man braucht also jene Hilfsgrößen nicht, welche bisher bei dem Beweise unseres Satzes verwendet worden sind und denselben umständlich gemacht haben.“ In der Tat vermeidet \Name{Zeller} gänzlich die in dem dritten Beweise von \Name{Gauß} eingeführten größten Ganzen \([x]\) und gelangt zum Ziele, indem er zwei neue Betrachtungen mit dem Lemma von \Name{Gauß} verbindet. Einige Monate später hat \Name{Zeller} (in dem Sitzungsberichte der Berliner Akademie vom 16. Dezember 1872) einen sehr ähnlichen Beweis veröffentlichen lassen, in welchem an Stelle der zweiten Betrachtung eine dritte tritt, wodurch aber die Einfachheit nach meiner Ansicht ein wenig gelitten hat. Mag nun diese Abänderung noch so geringfügig scheinen, so glaube ich doch \Name{Zellers} Verdienst in ein helleres Licht zu rücken, wenn ich den wesentlichen Inhalt des genannten Briefes in freier Umarbeitung und geänderter Bezeichnung jetzt bekannt mache.

\ShortRule
Hierzu ist es freilich nötig, die bekannten Tatsachen, auf denen das Lemma von \Name{Gauß} beruht, kurz in Erinnerung zu bringen, und \NFolio{N31}{341}zwar in der Form, daß unter dem \Sp{Reste} einer ganzen Zahl in bezug auf einen \Sp{ungeraden} Modulus \(p>1\) immer ihr \Sp{absolut kleinster}, also zwischen den Grenzen \(\pm\frac{p}{2}\) gelegener Rest verstanden werden soll. Läßt man nun, wenn \(q\) \Sp{relative Primzahl} zu \(p\) ist, den Faktor \(h\) alle ganzen Zahlen
\[1, 2, \cdots, \frac{p-1}{2}\]
des Intervalles \(0<h<\frac{p}{2}\) durchlaufen, und bildet man die Reste \(a\) und die Quotienten \(y\) für die Produkte
\[hq=a+yp\equiv a\Mod{p}, \tag{1}\]
so sind diese Reste \(a\) alle von Null und auch voneinander verschieden, weil zwei verschiedene Faktoren \(h\) immer zwei inkongruente Produkte \(hq\) erzeugen; da ferner auch die Summe von zwei Produkten \(hq\) niemals durch \(p\) teilbar ist, so sind sogar die \Sp{absoluten} Werte aller Reste \(a\) verschieden und stimmen folglich in ihrem Komplex mit den Faktoren \(h\) völlig überein; jeder Faktor \(h\) ist auch der absolute Wert von einem und nur einem Reste \(a\). Bedeutet daher \(P\) das Produkt aller Faktoren \(h\), und \(m\) die Anzahl derjenigen Reste \(a\), welche \Sp{negativ} sind, so ist \(P(-1)^m\) das Produkt aller Reste \(a\), und durch Multiplikation aller Kongruenzen (1) ergibt sich
\[Pq^{\frac{p-1}{2}}\equiv P(-1)^m\Mod{p}.\]

Wird jetzt angenommen, daß die ungerade Zahl \(p\) eine \Sp{Primzahl} ist, so ist das Produkt \(P\) nicht teilbar durch \(p\), mithin
\[q^{\frac{p-1}{2}}\equiv (-1)^m\Mod{p}.\]
Das nach \Name{Euler} benannte Kriterium besteht bekanntlich darin, daß die Potenz linker Hand \(\equiv +1\) oder \(\equiv -1\Mod{p}\) ist, je nachdem \(q\) quadratischer Rest oder Nichtrest von \(p\) ist, und wenn man diese positive oder negative Einheit nach \Name{Legendre} durch das Symbol \(\left(\frac{q}{p}\right)\) bezeichnet, so kann das Resultat der vorhergehenden Betrachtung durch die Gleichung
\[\left(\frac{q}{p}\right)=(-1)^m\] \NFolio{N31}{342}ausgedrückt werden\Fn{E. \Name{Schering} hat bemerkt, daß dieselbe auch für das von \Name{Jacobi} verallgemeinerte Symbol von \Name{Legendre} gilt (Monatsbericht der Berliner Akademie vom 22. Juni 1876).}. Hierin besteht das obenerwähnte Lemma von \Name{Gauß}.

Ist \(q\) ebenfalls eine ungerade positive \Sp{Primzahl}, so wird der zu beweisende \Sp{Reziprozitätssatz} bekanntlich durch die Gleichung
\[\left(\frac{p}{q}\right)\left(\frac{q}{p}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}\]
ausgedrückt, welche jetzt mit Hilfe des Lemma von \Name{Gauß} eine einfachere Gestalt annimmt. Durchläuft nämlich der Faktor \(k\) alle ganzen Zahlen
\[1, 2, \cdots, \frac{q-1}{2}\]
des Intervalls \(0<k<\frac{q}{2}\), und bildet man wie in (1) die Reste \(b\) und die Quotienten \(x\) für die Produkte
\[kp=b+xq\equiv b\Mod{q}, \tag{2}\]
so sind die absoluten Werte der Reste \(b\) wieder alle verschieden, und ebenso wird
\[\left(\frac{p}{q}\right)=(-1)^n,\]
wo \(n\) die Anzahl derjenigen Reste \(b\) bedeutet, die \Sp{negativ} sind; hierdurch verwandelt sich der zu beweisende Satz offenbar in die Kongruenz
\[m+n\equiv\frac{p-1}{2}\frac{q-1}{2}\Mod{2}, \tag{3}\]
welche auch so ausgesprochen werden kann: Die Summe \(m+n\) ist stets und nur dann \Sp{ungerade}, wenn \(p\equiv q\equiv -1\Mod{4}\) ist.

\ShortRule
Nachdem diese Umformung des Reziprozitätssatzes, welche die Grundlage für den dritten und fünften Beweis von \Name{Gauß} bildet, in Erinnerung gebracht ist, will ich jetzt die beiden Hauptpunkte hervorheben, auf denen \Name{Zellers} Beweis beruht. Hierbei setze ich lediglich voraus, es seien \(p\), \(q\) \Sp{relative}\Fn{Der folgende Beweis gilt daher zufolge der vorhergehenden Anmerkung auch für den verallgemeinerten Reziprozitätssatz.} Primzahlen, beide ungerade, positiv \NFolio{N31}{343}und \(>1\); auch soll (wie in der Berliner Darstellung) \(p\) die \Sp{kleinere} dieser beiden Zahlen bedeuten.

Die \Sp{erste} Bemerkung \Name{Zellers} geht aus einer Vergleichung der beiden Reihen (1) und (2) hervor und besteht darin, daß alle Gleichungen (1) aus ebenso vielen Gleichungen (2) nur durch Umsetzung ihrer Glieder entspringen. Ist z. B. \(p=11\), \(q=27\), so erhält man die Reihe (2) und daraus die Reihe (1) in der folgenden Tabelle:
\[\begin{array}{r|l} 1\cdot p=+11+0\cdot q & \\ 2\cdot p=-\phantom{0}5+1\cdot q & 1\cdot q=+5+2\cdot p \\ 3\cdot p=+\phantom{0}6+1\cdot q & \\ 4\cdot p=-10+2\cdot q & \\ 5\cdot p=+\phantom{0}1+2\cdot q & 2\cdot q=-1+5\cdot p \\ 6\cdot p=+12+2\cdot q & \\ 7\cdot p=-\phantom{0}4+3\cdot q & 3\cdot q=+4+7\cdot p \\ 8\cdot p=+\phantom{0}7+3\cdot q & \\ 9\cdot p=-\phantom{0}9+4\cdot q & \\ 10\cdot p=+\phantom{0}2+4\cdot q & 4\cdot q=-2+10\cdot p \\ 11\cdot p=+13+4\cdot q & \\ 12\cdot p=-\phantom{0}3+5\cdot q & 5\cdot q=+3+12\cdot p \\ 13\cdot p=+\phantom{0}8+5\cdot q & \end{array}\]

Um diese Beziehung zwischen den beiden Reihen allgemein zu beweisen, setze man jede Gleichung (1) in die Form
\[yp=-a+hq;\]
aus der Definition der Zahlen \(a\), \(h\) und aus unserer Annahme \(p<q\) folgt
\[-\frac{p}{2}<-a<+\frac{p}{2}, \quad p<hq<\frac{p}{2}q,\]
hieraus durch Addition und Division durch \(p\)
\[+\frac{1}{2}<y<\frac{q+1}{2},\]
mithin auch \(0<y<\frac{q}{2}\). Also ist jeder in der Reihe (1) auftretende Quotient \(y\) auch einer der Faktoren \(k\) in der Reihe (2), und da jede Zahl \(-a\) zwischen den Grenzen \(\pm\frac{p}{2}\), also gewiß auch zwischen \(\pm\frac{q}{2}\) liegt, so ist \(-a\) der diesem Faktor \(k=y\) entsprechende Rest \(b\) des Produktes \(kp\) in (2), und der Quotient \(x=h\), w. z. b. w.

\NFolio{N31}{344}Mit diesen Resten \(b=-a\), deren Anzahl \(=\frac{p-1}{2}\) ist, sind aber alle zwischen den Grenzen \(\pm\frac{p}{2}\) liegenden Reste \(b\) in (2) erschöpft, weil, wie oben bemerkt, die absoluten Werte aller Reste \(b\) voneinander verschieden sind. Die Anzahl \(m\) der \Sp{negativen} Reste \(a\) in (1) ist daher zugleich die Anzahl derjenigen \Sp{positiven} Reste \(b\) in (2), welche \(<\frac{p}{2}\) sind; fügt man zu diesen \(m\) positiven Resten \(b\) noch alle \(n\) negativen Reste \(b\) hinzu, so ist \Sp{die Summe \(m+n\) die Anzahl aller Reste \(b\) in (2), welche in dem Intervalle}
\[-\frac{q}{2}<b<+\frac{p}{2} \tag{4}\]
\Sp{liegen}.

In dem obigen Beispiel \(p=11\), \(q=27\), wo \(m=2\), \(n=5\), liegen im Intervalle (4) die sieben Reste \(b=-10\), \(-9\), \(-5\), \(-4\), \(-3\), \(+1\), \(+2\); die übrigen sechs Reste sind \(b=6\), \(7\), \(8\), \(11\), \(12\), \(13\).

Nachdem hiermit die Bedeutung der Summe \(m+n\) für die Reihe (2) festgestellt ist, beantwortet \Name{Zeller} die Hauptfrage nach ihrer Parität, ob sie gerade oder ungerade ist, durch eine \Sp{zweite} Betrachtung, deren einfacher Grundgedanke in Folgendem besteht. Wenn es in einem endlichen System von Elementen \(b\) ein Gesetz gibt, das jedem \(b\) ein bestimmtes Element \(b'\) desselben Systems zuordnet, und zwar so symmetrisch, daß umgekehrt \((b')'=b\) wird, so hat die Anzahl aller \(b\) offenbar dieselbe Parität wie die Anzahl der Fälle, in denen \(b'=b\) ist. Für unsere Untersuchung, wo es sich um die Reste \(b\) in der Reihe (2) handelt, gewinnt \Name{Zeller} eine solche Verteilung in symmetrische Paare \(b\), \(b'\) auf folgende Weise.

Durchläuft der Faktor \(k\) alle seine Werte, und setzt man
\[k+k'=\frac{q+1}{2}, \tag{5}\]
so durchläuft \(k'\) offenbar dieselben Werte in umgekehrter Folge, und jedem solchen Faktorenpaar \(k\), \(k'\) entspricht ein Restepaar
\[b\equiv kp, \quad b'\equiv k'p\Mod{q}.\]
Da jeder Rest \(b\) durch einen und nur einen Faktor \(k\) erzeugt wird, so ist durch \(b\) vermöge (5) auch der Faktor \(k'\), mithin auch der zugehörige Rest \(b'\) vollständig bestimmt, und aus der Symmetrie der Gleichung (5) in bezug auf \(k\), \(k'\) folgt, daß umgekehrt \((b')'=b\) ist. \NFolio{N31}{345}Durch Addition der beiden vorstehenden Kongruenzen mit Rücksicht auf (5) folgt die Kongruenz
\[b+b'\equiv\frac{q+1}{2}p\Mod{q},\]
welche die gegenseitige Abhängigkeit der beiden, ein symmetrisches Paar bildenden Reste \(b\), \(b'\) vollständig ausdrückt. Dies läßt sich aber noch genauer verfolgen. Zufolge der Definition der Reste \(b\), \(b'\) liegt einerseits ihre Summe \(b+b'\) gewiß zwischen den Grenzen \(\pm q\); andererseits ist das ihr kongruente Produkt
\[\frac{q+1}{2}p=\frac{p-q}{2}+\frac{p+1}{2}q=\frac{p+q}{2}+\frac{p-1}{2}q, \tag{6}\]
mithin
\[b+b'\equiv\frac{p-q}{2}\equiv\frac{p+q}{2}\Mod{q},\]
und da zufolge unserer Annahme \(p<q\) die beiden Zahlen \(\frac{p\mp q}{2}\) ebenfalls zwischen den Grenzen \(\pm q\) liegen, so ist
\[\begin{aligned} \text{entweder } b+b'&=\frac{p-q}{2} \\ \text{oder } b+b'&=\frac{p+q}{2}. \end{aligned}\]
Im \Sp{ersten} Fall sind \Sp{beide} Reste \(b\), \(b'\) algebraisch \(<\frac{p}{2}\); wäre nämlich einer derselben, z. B. \(b'>\frac{p}{2}\), so wäre der andere \(b<-\frac{q}{2}\), was der Definition von \(b\) widerspricht. Im \Sp{zweiten} Fall sind \Sp{beide} Reste \(>\frac{p}{2}\); wäre nämlich z. B. \(b'<\frac{p}{2}\), so wäre \(b>\frac{q}{2}\), was abermals unmöglich ist. Mithin sondern sich die beiden Fälle in folgender Weise scharf voneinander:
\[\text{I.}\quad b+b'=\frac{p-q}{2}, \quad -\frac{q}{2}<b, b'<+\frac{p}{2}, \tag{7}\]
\[\text{II.}\quad b+b'=\frac{p+q}{2}, \quad +\frac{p}{2}<b, b'<+\frac{q}{2}, \tag{8}\]
und zugleich leuchtet ein, daß \(b'\) in jedem dieser beiden Intervalle dieselben Werte wie \(b\), aber in umgekehrter Größenfolge durchläuft.

\NFolio{N31}{346}Wir betrachten jetzt nur noch das erste Intervall (7), welches identisch mit dem obigen in (4) ist und folglich genau \(m+n\) Reste \(b\) enthält. Diese Summe \(m+n\) wird daher immer \Sp{gerade} sein, wenn jedes symmetrische Restpaar in (7) aus \Sp{zwei ungleichen} Resten \(b\), \(b'\) besteht. Da ferner der Fall \(b=b'\) immer und nur dann eintrifft, wenn zugleich \(k=k'\) ist, so geschieht dies in (7) gewiß und nur in dem einzigen Fall, wenn gleichzeitig
\[b=b'=\frac{p-q}{4}, \quad k=k'=\frac{q+1}{4},\]
also
\[p\equiv q\equiv -1\Mod{4} \tag{9}\]
ist, und da alle anderen, etwa in (7) enthaltenen Restpaare aus zwei ungleichen Resten \(b\), \(b'\) bestehen, so ist die Summe \(m+n\) in diesem und nur in diesem Falle (9) \Sp{ungerade}.

Hiermit ist die Kongruenz (3), also auch der \Sp{Reziprozitätssatz} wirklich \Sp{bewiesen}.

Zur Erläuterung bemerke ich noch folgendes. Ist \(q\equiv 1\Mod{4}\), so folgt aus (5), daß der Fall \(k=k'\) niemals eintreten kann; es wird daher jedes Restpaar sowohl in (7) wie in (8) aus zwei ungleichen Resten \(b\), \(b'\) bestehen, und folglich ist sowohl die Anzahl \(m+n\) der Reste \(b\) in (7), wie die Anzahl \(\frac{q-1}{2}-m-n\) der Reste \(b\) in (8) \Sp{gerade}. Ist dagegen \(q\equiv -1\Mod{4}\), so tritt der Fall \(k=k'\), also auch \(b=b'\), gewiß einmal ein, nämlich in (7) oder (8), je nachdem \(p\equiv -1\) oder \(\equiv +1\Mod{4}\) ist.

In dem obigen Beispiel \(p=11\), \(q=27\), wo \(m=2\), \(n=5\), ordnen sich die sieben Reste des Intervalles (7) in die vier Paare
\[(b, b')=(-10, +2), (-9, +1), (-5, -3), (-4, -4)\]
mit der Summe \(b+b'=-8\), und die sechs Reste des Intervalles (8) zerfallen in die drei Paare
\[(b, b')=(6, 13), (7, 12), (8, 11)\]
mit der Summe \(b+b'=+19\). Da dieses Beispiel den Bedingungen (9) genügt, so entspricht dem Faktor \(k=k'=7\) das im Intervall (7) liegende, aus zwei gleichen Resten bestehende Paar \(b=b'=-4\).

\ShortRule
Im vorstehenden habe ich \Name{Zellers} scharfsinnigen Beweis (auf Grund des Briefes vom 8. Juli 1872) etwas ausführlicher dargestellt, weil er mit geringstem Aufwande von Rechnung eine sehr deutliche \NFolio{N31}{347}Einsicht in den Bau und den Zusammenhang der beiden Reihen (1), (2) gibt und deshalb besonders geeignet zum Vortrage vor Anfängern erscheint. Um ihn mit der sehr kurz gefaßten Berliner Darstellung (vom 16. Dezember 1872) bequem zu vergleichen, ändere ich die in der letzteren gewählte Bezeichnung so ab, daß sie mit unserer obigen übereinstimmt, und außerdem will ich zur Abkürzung die Anzahl der Reste \(b\) innerhalb des Intervalles
\[-\frac{q}{2}<b<-\frac{p}{2} \tag{10}\]
mit \(t\) bezeichnen. Durch eine Betrachtung, die nahezu mit dem ersten Teile des obigen Beweises übereinstimmt, ergibt sich zunächst die Zerlegung
\[m+n=\frac{p-1}{2}+t, \tag{11}\]
und handelt sich es\Sic{e054} daher jetzt noch um die Frage, wann die Anzahl \(t\) gerade oder ungerade ist. Dazu dient wieder eine Verteilung der Reste \(b\) in symmetrische Paare, die aber von der obigen, durch (5) bestimmten wesentlich abweicht und deshalb hier näher behandelt werden soll. Schließt man in (2) den größten Faktor \(k=\frac{q-1}{2}\) aus, dem zufolge (6) nach Subtraktion von \(p\) der positive Rest \(b=\frac{q-p}{2}\) entspricht, und setzt man
\[k+k''=\frac{q-1}{2}, \tag{12}\]
so durchläuft \(k''\) dieselben \(\frac{q-3}{2}\) Faktoren wie \(k\), und jedes Paar von Resten \(b\equiv kp\), \(b''\equiv k''p\Mod{q}\) liefert eine zwischen den Grenzen \(\pm q\) liegende Summe
\[b+b''\equiv\frac{q-1}{2}p\equiv -\frac{p+q}{2}\equiv\frac{q-p}{2}\Mod{q}.\]
Verfährt man ähnlich wie oben, so erhält man wieder zwei scharf getrennte Intervalle
\[\begin{aligned} &\text{III.}\quad b+b''=-\frac{p+q}{2}; \quad -\frac{q}{2}<b, b''<-\frac{p}{2} \\ &\text{IV.}\quad b+b''=+\frac{q-p}{2}; \quad -\frac{p}{2}<b, b''<+\frac{q}{2}, \end{aligned}\] \NFolio{N31}{348}in denen \(b''\) immer dieselben Werte wie \(b\) durchläuft. Da das Intervall III mit dem in (10) identisch ist und folglich \(t\) Reste \(b\) enthält (weil der einzige ausgeschlossene Rest \(b=\frac{q-p}{2}\) außerhalb dieses Intervalles liegt), so ergibt sich durch deren Verteilung in symmetrische Paare \(b\), \(b''\), daß diese Anzahl \(t\) stets und nur dann \Sp{ungerade} ist, wenn der Fall
\[k=k''=\frac{q-1}{4}, \quad b=b''=-\frac{p+q}{4}\]
eintritt, was immer und nur dann geschieht, wenn \(q\equiv 1\), \(p\equiv -1\Mod{4}\) ist. Durch Kombination dieses Resultates mit der obigen Zerlegung (11) gelangt schließlich die Berliner Darstellung, indem sie die einzelnen Fälle der Reste von \(p\), \(q\Mod{4}\) durchgeht, ebenfalls zu dem Endergebnis, daß die Summe \(m+n\) dann und nur dann ungerade ist, wenn \(p\equiv q\equiv -1\Mod{4}\) ist, w. z. b. w.

Aus mehreren Gründen verdient wohl der frühere Beweis den Vorzug vor diesem zweiten. Da der Charakter der Summe \(m+n\Mod{2}\) das einzige Ziel der Untersuchung bildet, so erscheint ihre Zerlegung (11) in zwei Bestandteile von vornherein als ein Umweg, der sich am Schluß nochmals fühlbar macht; außerdem ist die hier benutzte, durch (12) bestimmte Verteilung der Reste \(b\) in symmetrische Paare weniger einfach als die frühere, schon weil sie den Ausschluß eines Faktors \(k\) und des entsprechenden Restes \(b\) erfordert.

\ShortRule
Als \Name{Zeller} mir seinen Beweis mitteilte, kannte er den dritten Beweis von \Name{Gauß} nur in der schon vereinfachten Darstellung, wie sie sich in §§ 43, 44 der Vorlesungen über Zahlentheorie von \Name{Dirichlet} (zweite Auflage 1871) findet. In meiner Antwort (vom 13. Juli 1872) drückte ich ihm meine Freude über seinen Beweis aus, der so geradenwegs auf das Ziel zusteuert, und fügte eine kurze Darstellung des fünften Beweises von \Name{Gauß} hinzu, der ihm augenscheinlich noch unbekannt war. Dies hat \Name{Zeller} veranlaßt, mir noch einmal zu schreiben (am 7. Oktober 1872); auch in diesem Briefe findet sich noch keine Spur von der eben besprochenen zweiten Symmetrie der Reihe (2), die den Nerv des Beweises in der Berliner Darstellung bildet; er enthält aber noch zwölf Formeln, die von gewissen Summen der Reste \(a\), \(b\) und der Quotienten \(x\), \(y\) in den Reihen (1), (2) handeln und damals, wie ich glaube, noch unbekannt waren. Diese \NFolio{N31}{349}Formeln, deren Beweise \Name{Zeller} zum Teil andeutet, sind eigentlich nur Kombinationen von sechs verschiedenen Relationen, die ich jetzt im Anschluß an den ersten Beweis von \Name{Zeller} noch ableiten will. Hierbei bezeichne ich die Reste \(a\), \(b\) bzw. mit \(a_1\), \(b_1\) oder mit \(a_2\), \(b_2\), je nachdem sie negativ oder positiv sind, und die Summen der Zahlen
\[h, a, a_1, a_2, y; k, b, b_1, b_2, x\]
bzw. mit
\[H, A, A_1, A_2, Y; K, B, B_1, B_2, X.\]

Da die absoluten Werte \(-a_1\), \(a_2\) aller Reste \(a\) mit den Faktoren \(h\), ebenso die absoluten Werte \(-b_1\), \(b_2\) aller Reste \(b\) mit den Faktoren \(k\) übereinstimmen, so erhält man zunächst
\[-A_1+A_2=H=\frac{1}{2}\frac{p+1}{2}\frac{p-1}{2}, \tag{13}\]
\[-B_1+B_2=K=\frac{1}{2}\frac{q+1}{2}\frac{q-1}{2}. \tag{14}\]

Zwei neue Gleichungen folgen aus der Betrachtung der beiden Intervalle (7), (8). Während die \(m+n\) Reste \(b\) in (7) aus den \(n\) negativen Resten \(b_1\) und den \(m\) positiven Zahlen \(-a_1\) bestehen, so verbleiben nach Entfernung der letzteren aus den Resten \(b_2\) die \(\frac{q-1}{2}-m-n\) Reste \(b\) in (8), und da \(b'\) in jedem der beiden Intervalle dieselben Werte wie \(b\) durchläuft, so folgt durch Summation
\[2(B_1-A_1)=\frac{p-q}{2}(m+n), \tag{15}\]
\[2(B_2+A_1)=\frac{p+q}{2}\left(\frac{q-1}{2}-m-n\right). \tag{16}\]
Durch Auflösung dieser vier Gleichungen ergibt sich
\[-4A_1=p(m+n)-\frac{p-1}{2}\frac{q-1}{2}, \tag{17}\]
\[-4B_1=q(m+n)-\frac{p-1}{2}\frac{q-1}{2}, \tag{18}\]
\[+4A_2=\frac{2p+q+1}{2}\frac{p-1}{2}-p(m+n), \tag{19}\]
\[+4B_2=\frac{2q+p+1}{2}\frac{q-1}{2}-q(m+n). \tag{20}\] \NFolio{N31}{350}woraus auch noch
\[2A=2(A_1+A_2)=\frac{p+q}{2}\frac{p-1}{2}-p(m+n), \tag{21}\]
\[2B=2(B_1+B_2)=\frac{p+q}{2}\frac{q-1}{2}-q(m+n) \tag{22}\]
folgt.

Es leuchtet ein, daß aus jeder dieser Formeln auch die Kongruenz (3), also der Reziprozitätssatz folgt; außerdem will ich bemerken, daß diese Kongruenz durch die schärfere
\[m+n\equiv -\frac{p-1}{2}\frac{q-1}{2}\Mod{4} \tag{23}\]
ersetzt werden kann, die man leicht erhält, wenn man z. B. die Gleichung (17) mit \(p\) multipliziert und bedenkt, daß \(p^2\equiv 1\), also \(p(p-1)\equiv -(p-1)\Mod{8}\) ist.

Besonders hervorzuheben ist aber, daß alle diese Formeln, obwohl sie auf der ausdrücklichen Annahme \(p<q\) beruhen, augenscheinlich auch für die entgegengesetzte Annahme \(p>q\) gelten, weil die Ausdrücke für \(B_1\), \(B_2\) und \(B\) aus denen für \(A_1\), \(A_2\) und \(A\) durch gleichzeitige Vertauschung von \(p\) mit \(q\) (und von \(m\) mit \(n\)) hervorgehen.

Um endlich die Summen \(X\), \(Y\) der Quotienten \(x\), \(y\) ebenfalls durch \(p\), \(q\), \(m\), \(n\) auszudrücken, kann man verschiedene Wege einschlagen. Da die Ausdrücke für \(H\), \(A\), \(K\), \(B\) schon bekannt sind, so liegt es nahe, hierzu die beiden Gleichungen
\[Hq=A+Yp, \quad Kp=B+Xq \tag{24}\]
zu benutzen, die aus (1), (2) durch Summation entstehen, und zufolge der eben hervorgehobenen Bemerkung genügt es, nur eine der beiden Summen, z. B. \(X\) zu berechnen, weil hieraus die andere \(Y\) durch Vertauschung von \(p\) mit \(q\) hervorgehen muß. Aus (14) und (22) folgt nun
\[\begin{aligned} 2(Kp-B)&=\frac{q+1}{2}p\frac{q-1}{2}-\frac{p+q}{2}\frac{q-1}{2}+q(m+n) \\ &=\left(\frac{p-1}{2}\frac{q-1}{2}+m+n\right)q, \end{aligned}\]
und da die in der Klammer rechts enthaltene Summe bei Vertauschung von \(p\) mit \(q\) \Sp{ungeändert} bleibt, so folgt aus (24) die Doppelgleichung
\[2X=2Y=\frac{p-1}{2}\frac{q-1}{2}+m+n, \tag{25}\] \NFolio{N31}{351}worin abermals der Reziprozitätssatz enthalten ist. Zugleich ergibt sich aus der Kongruenz (23), daß die Summe \(X=Y\) stets \Sp{gerade} ist.

Ein anderer Weg, die Summe \(X\) zu bestimmen, ergibt sich aus der durch (5) bestimmten Verteilung der Reste \(b\) in symmetrische Paare. Bezeichnet man mit \(x\), \(x'\) die den Faktoren \(k\), \(k'\) entsprechenden Quotienten, so ist
\[kp=b+xq, \quad k'p=b'+x'q,\]
also
\[(b+b')+(x+x')q=\frac{q+1}{2}p,\]
und aus (6), (7), (8) folgt
\[\begin{aligned} x+x'&=\frac{p+1}{2} \text{ im Intervalle (7)}, \\ x+x'&=\frac{p-1}{2} \text{ im Intervalle (8)}. \end{aligned}\]

Da nun \(x'\) sowohl in (7) wie in (8) dieselben Werte wie \(x\) durchläuft, deren Anzahl bzw. \(m+n\) und \(\frac{q-1}{2}-m-n\) ist, so erhält man im ganzen
\[2X=\frac{p+1}{2}(m+n)+\frac{p-1}{2}\left(\frac{q-1}{2}-m-n\right),\]
was mit (25) übereinstimmt.

Hiermit ist das Wesentliche der Formeln erschöpft, die \Name{Zeller} mir in seinem zweiten Briefe (vom 7. Oktober 1872) mitgeteilt hat, wo er auch beiläufig bemerkt, daß die Größen \(X\), \(X-n\), \(X-m\) bzw. mit den auf ganz andere Weise definierten Anzahlen \(\alpha\), \(\beta\), \(\gamma\) im \Sp{fünften} Beweise von \Name{Gauß} übereinstimmen (wo die Zeichen \(m\), \(M\), \(n\), \(N\) durch die ihnen hier entsprechenden \(p\), \(q\), \(m\), \(n\) zu ersetzen sind); doch wird der Zusammenhang zwischen den beiden verschiedenen Definitionen nicht untersucht.

Die Gleichheit der beiden Quotientensummen \(X\), \(Y\) ist hier auf einem Wege erkannt, der alle früheren Resultate voraussetzt. Diese Gleichheit besteht, wie ich noch bemerken will, selbst dann, wenn die beiden ungeraden Zahlen \(p\), \(q\) irgendeinen gemeinsamen Teiler haben; der kürzeste Weg, sie zu beweisen, scheint der folgende zu sein, wobei es auch gleichgültig bleibt, welche der Zahlen \(p\), \(q\) die \NFolio{N31}{352}kleinere ist. Läßt man die Faktoren \(h\), \(k\) alle ihre Werte durchlaufen, so kann die Anzahl \(\alpha\) der Fälle, in denen die Produktsumme
\[hq+kp>\frac{pq}{2}\]
wird, auf zwei verschiedene Arten bestimmt werden. Wählt man zuerst einen bestimmten Faktor \(k\) und setzt \(kp=b+xq\) wie in (2), so findet man leicht, daß dieser Quotient \(x\) zugleich die Anzahl aller derjenigen Faktoren \(h\) ist, welche für diesen Wert \(k\) der vorstehenden Forderung genügen, und hieraus folgt offenbar \(\alpha=X\). Wählt man aber zuerst einen bestimmten Faktor \(h\) und setzt \(hq=a+yp\) wie in (1), so erhält man auf dieselbe Weise die Antwort \(\alpha=Y\); mithin ist \(X=Y\), w. z. b. w.

\selectlanguage{german}\frenchspacing
\UnitStart{N35}{1}{XXXV. Sätze über Räume}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~353--355}
\NFolio{N31}{353}\ChapTitle{Allgemeine Sätze über Räume.}
\Head{\SecMark{N35-s1}{§ 1}§ 1.}
Ein System von Punkten \(p\), \(p'\cdots\) bildet einen Körper, wenn für jeden Punkt \(p\) desselben sich eine Länge \(\delta\) von der Beschaffenheit angeben läßt, daß alle Punkte, deren Abstand von \(p\) kleiner als \(\delta\) ist, ebenfalls dem System \(P\) angehören. Die Punkte \(p\), \(p'\cdots\) liegen innerhalb \(P\).

\Head{\SecMark{N35-s2}{§ 2}§ 2.}
Ist \(P'\) ein Körper, dessen sämtliche Punkte auch Punkte des Körpers \(P\) sind, so heißt \(P'\) ein \Sp{Teil} von \(P\).

\Head{\SecMark{N35-s3}{§ 3}§ 3.}
\Sp{Satz}. Alle Punkte, deren Abstand von einem festen Punkte \(p\) kleiner als eine gegebene Länge \(\delta\) ist, bilden einen Körper (der Kugel heißt; \(p\) heißt der Mittelpunkt, \(\delta\) der Durchmesser\Sic{e055} desselben).

\Sp{Beweis}. Ist \(pp'<\delta\), so wähle man \(\delta'<\delta-pp'\); so sind alle Punkte \(p''\), für welche \(p'p''<\delta'\) ist, auch solche Punkte \(p''\), für welche \(pp''<\delta\) ist (weil \(pp''\leqq pp'+p'p''\)).

\NFolio{N31}{354}\Head{\SecMark{N35-s4}{§ 4}§ 4.}
Ist \(P\) ein Körper und \(m\) ein Punkt, um welchen sich eine Kugel beschreiben läßt, deren sämtliche Punkte nicht innerhalb \(P\) liegen, so sagt man, der Punkt \(m\) liege \Sp{außerhalb} \(P\).

\Head{\SecMark{N35-s5}{§ 5}§ 5.}
\Sp{Satz}. Ist \(P\) ein Körper, und existiert wenigstens ein Punkt \(m\) außerhalb \(P\), so gibt es auch unendlich viele solche Punkte außerhalb \(P\), und dieselben bilden einen Körper.

\Sp{Beweis}. Da \(m\) außerhalb \(P\) liegt, so gibt es eine um \(m\) beschriebene Kugel \(K\), deren sämtliche Punkte \(m'\) nicht innerhalb \(P\) liegen. Alle diese Punkte \(m'\) liegen außerhalb \(P\); denn ist \(\delta\) der Halbmesser von \(K\), und also \(mm'<\delta\), so beschreibe man um \(m'\) mit einem Halbmesser \(\delta'<\delta-mm'\) eine Kugel \(K'\), so bildet \(K'\) einen Teil von \(K\); also liegt \(m'\) (nach \Go{de-N35-s4}{§ 4}) außerhalb \(P\). Daß das System \(M\) aller außerhalb \(P\) liegenden Punkte \(m\) einen Körper bildet, folgt auf dieselbe Weise.

\Head{\SecMark{N35-s6}{§ 6}§ 6.}
Ist \(P\) ein Körper und \(\pi\) ein Punkt, welcher weder innerhalb \(P\) noch außerhalb \(P\) liegt, so heißt \(\pi\) ein Grenzpunkt von \(P\).

\Head{\SecMark{N35-s7}{§ 7}§ 7.}
Ist \(P\) ein Körper und \(\Pi\) das System aller Grenzpunkte \(\pi\) von \(P\) (wenn überhaupt solche vorhanden), so heißt \(\Pi\) die \Sp{Begrenzung} von \(P\).

\Head{\SecMark{N35-s8}{§ 8}§ 8.}
\Sp{Satz}. Liegen sämtliche Punkte eines Körpers \(P'\) nicht innerhalb eines Körpers \(P\), so liegen sie auch sämtlich außerhalb \(P\).

\Sp{Beweis}. Es sei \(m'\) ein beliebiger Punkt von \(P'\); so läßt sich um \(m'\) eine Kugel beschreiben, deren sämtliche Punkte innerhalb \(P'\), also nicht innerhalb \(P\) liegen. Nach \Go{de-N35-s4}{§ 4} liegt \(m'\) außerhalb \(P\).

\Head{\SecMark{N35-s9}{§ 9}§ 9.}
\Sp{Satz}. Ein System \(\Pi'\) von Punkten \(\pi\), welche sämtlich Grenzpunkte eines Körpers \(P\) sind, kann keinen Körper bilden.

\NFolio{N31}{355}\Sp{Beweis}. Die Punkte \(\pi\) von \(\Pi'\) liegen (nach \Go{de-N35-s6}{§ 6}) sämtlich nicht innerhalb von \(P\). Wäre \(\Pi'\) ein Körper, so lägen alle Punkte \(\pi\) von \(\Pi'\) (nach \Go{de-N35-s8}{§ 8}) außerhalb \(P\). Weil aber die Punkte \(\pi\) von \(\Pi'\) sämtlich Grenzpunkte von \(P\) sind, ist dies (nach \Go{de-N35-s6}{§ 6}) unmöglich.

\selectlanguage{german}\frenchspacing
\UnitStart{N36}{1}{XXXVI. Stetige Gebiete}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~356--369}
\NFolio{N31}{356}\ChapTitle{Beweis und Anwendungen eines allgemeinen Satzes über mehrfach ausgedehnte stetige Gebiete.}
In meiner Schrift „\Sp{Stetigkeit und irrationale Zahlen}“ (§ 5, IV), welche im Jahre 1872 erschienen und kürzlich unverändert wieder abgedruckt ist, habe ich den Beweis desjenigen \Sp{Prinzips} veröffentlicht, welches ich schon seit dem Herbst 1858 als eine sichere und zugleich einfache Grundlage für die Infinitesimal-Analysis und für die Untersuchung aller stetigen Gebiete erkannt und auf die wichtigsten dahingehörigen Fragen immer mit dem gewünschten Erfolg angewandt hatte. Das \Sp{Prinzip} ist auszusprechen: Zerfallen alle reellen Zahlen in zwei Klassen von der Art, daß jede Zahl der ersten Klasse algebraisch kleiner ist als jede Zahl der zweiten Klasse, so gibt es entweder in der ersten Klasse eine größte, oder in der zweiten Klasse eine kleinste Zahl.

Daß außer mir noch andere Mathematiker, insbesondere \Name{Weierstraß} und G. \Name{Cantor}, sich mit solchen Fragen beschäftigten, habe ich zuerst durch die Veröffentlichung einer Abhandlung von \Name{Heine} (Die Elemente der Funktionenlehre, Crelles Journal, Bd. 74) im Jahre 1872 erfahren. Seitdem ist bekanntlich dieser Gegenstand in mehreren verdienstlichen Werken ausführlich und auf sehr verschiedene Art behandelt, doch scheint es mir, als ob die in denselben vorgetragenen Beweise nicht immer den kürzesten Weg einschlagen; insbesondere halte ich die oft benutzte Halbierungsmethode der Intervalle, die meines Wissens von \Name{Bolzano} herrührt\Fn{Sie findet sich wohl zuerst in einer kleinen Schrift aus dem Jahre 1817, deren Titel ich nicht mehr genau anzugeben weiß, in welcher \Name{Bolzano} den Satz zu beweisen versucht, daß eine stetige reelle Funktion einer reellen Variabelen in einem Intervall, in welchem sie sowohl positive wie negative Werte besitzt, auch den Wert Null annehmen muß. Diese Schrift ist wegen der vortrefflich geschriebenen Einleitung sehr lesenswert, aber an einer entscheidenden Stelle (in § 7) verfällt der Verfasser in vollständige Verwirrung, und der Beweis mißlingt gänzlich, der ohne vorgängige Feststellung der Stetigkeit des reellen Zahlgebietes auch gar nicht gelingen kann. \NPar Nach einer Mitteilung (1892, 12. 19.) von Herrn Prof. H. A. \Name{Schwarz} (Villenkolonie Grunewald bei Berlin, Hubertusallee 13), der mir auch früher dies Werk von \Name{Bolzano} eine zeitlang geliehen hatte, ist der Titel desselben folgender: \NPar Beweis des Lehrsatzes, dass zwischen je zwey Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege; von \Name{Bernard Bolzano}. --- Für die Abhandlungen der Königl. Gesellschaft der Wissenschaften. --- Prag 1817. --- \NPar Vgl. Brief von H. A. \Name{Schwarz} (1888, 4. 21.) an mich, und meine \Sp{Antwort} (1888, 4. 25.) mit Kritik von \Name{Bolzano} und einigen Beweisen. --- \NPar Ferner: Brief von H. \Name{Weber} (1892, 11. 18.) mit Beweis der Existenz einer Wurzel jeder algebraischen Gleichung; zu vergleichen auch mit meinem Beweise in meinem \Sp{Briefe} (1878, 6. 23.) an R. \Name{Lipschitz}. ---}, für einen zu weitläufigen \NFolio{N31}{357}Umweg, auf welchem das erstrebte Ziel nicht früh genug zum Bewußtsein kommt. Nun ist es oft nur Sache der Gewöhnung und des Geschmackes, ob man dem einen oder dem anderen Beweis den Vorzug zuerkennen will, und deshalb erlaube ich mir, als Beispiel meiner Beweismethode im folgenden einen allgemeinen Satz zu behandeln, welcher zahlreiche Anwendungen auf bekannte Fälle gestattet.

\Head{\SecMark{N36-s1}{§ 1}§ 1.}
Ich bespreche zunächst eine Erscheinung, die bei Systemen von beliebigen Elementen eintreten kann, und benutze hierbei einige Begriffe und Kunstausdrücke in demselben Sinne wie in meiner Schrift „\Sp{Was sind und was sollen die Zahlen?}“ (Braunschweig, 1888); doch wird es zum Verständnis wohl genügen, wenn ich an folgendes erinnere. Ein System \(S\) ist bestimmt, wenn alle Elemente bestimmt sind, aus denen es besteht. Ein System \(T\) heißt Teil von \(S\), wenn jedes Element von \(T\) auch Element von \(S\) ist, und zwar heißt \(T\) ein echter Teil von \(S\), wenn \(T\) von \(S\) verschieden ist. Ein System \(T\) heißt Gemeinteil der Systeme \(A\), \(B\), \(C\cdots\), wenn \(T\) Teil von jedem dieser Systeme ist, und unter ihrer Gemeinheit wird das System aller derjenigen Elemente verstanden, welche zugleich Elemente von jedem dieser Systeme sind; wenn es gar kein solches, allen Systemen \(A\), \(B\), \(C\cdots\) gemeinsames Element gibt, so besitzen sie auch keinen Gemeinteil und keine Gemeinheit. Dagegen gibt es in allen Fällen ein, aus \(A\), \(B\), \(C\cdots\) zusammengesetztes System \(M\), welches dadurch vollständig bestimmt ist, daß jedes und nur jedes solche Ding als \NFolio{N31}{358}Element von \(M\) gilt, welches Element von mindestens einem der Systeme \(A\), \(B\), \(C\cdots\) ist. Statt der etwas schwerfälligen Bezeichnung, welche ich aus gewissen Gründen in der oben erwähnten Schrift gebraucht habe, will ich hier nach \Name{Schröder} dieses System \(M\) mit \(A+B+C+\cdots\) bezeichnen und die Summe der Systeme \(A\), \(B\), \(C\cdots\) nennen. Jedes der letzteren ist ein Teil dieser Summe.

Hierauf gehe ich zur Erörterung eines, wie ich glaube, neuen Begriffs über, der für unsere Untersuchung von besonderer Wichtigkeit ist. Unter einem \Sp{Teilschnitt} \(\varphi\) eines Systems \(S\) verstehe ich eine Einteilung aller seiner Teile in zwei Arten, nämlich in \Sp{reine} und \Sp{unreine} Teile, welche den folgenden drei Bedingungen genügt.

1. Jeder Teil von \(S\) ist entweder rein oder unrein, aber niemals beides zugleich.

2. Jeder Teil eines reinen Teils ist rein.

3. Die Summe von je zwei reinen Teilen ist rein.

Offenbar lassen sich die beiden letzten Bedingungen auch in die folgende zusammenziehen:

4. Die Summe von zwei Teilen ist dann und nur dann rein, wenn beide Teile rein sind. Oder mit anderen Worten: die Summe von zwei Teilen ist dann und nur dann unrein, wenn mindestens einer der beiden Teile unrein ist.

Diese letzte Fassung erinnert an den Satz über das Verschwinden eines arithmetischen Produktes und führt zu der folgenden Charakterisierung des Teilschnittes \(\varphi\), von der ich bisweilen Gebrauch machen werde. Belegt man jeden Teil \(A\) des Systems \(S\) mit einer Zahl \(\varphi(A)\), welche \(=1\) oder \(=0\) sein soll, je nachdem \(A\) rein oder unrein ist, so ist
\[\varphi(A+B)=\varphi(A)\varphi(B), \tag{5.}\]
wo \(A\), \(B\) beliebige Teile von \(S\) bedeuten. Und umgekehrt, wenn jedem Teile \(A\) eines Systems \(S\) eine \Sp{Zahl} \(\varphi(A)\) in der Weise entspricht, daß das vorstehende Gesetz 5. erfüllt wird, so ist hierdurch ein Teilschnitt \(\varphi\) von \(S\) bestimmt; denn aus \(A+A=A\) ergibt sich zunächst, daß \(\varphi(A)=1\) oder \(=0\) sein muß, und wenn man \(A\) rein oder unrein nennt, je nachdem das Erstere oder das Letztere der Fall ist, so sind die obigen drei Bedingungen eines Teilschnittes wirklich erfüllt.

Ich füge noch die folgenden Bemerkungen hinzu. Jeder bestimmte Teil \(T\) eines Systems \(S\) \Sp{erzeugt} einen Teilschnitt von \(S\), \NFolio{N31}{359}welcher dadurch bestimmt ist, daß jeder beliebige Teil \(A\) von \(S\) als rein oder unrein gilt, je nachdem \(A\) Teil von \(T\) ist oder nicht: \(T\) selbst ist folglich ein reiner Teil. Auf den ersten Blick könnte es auch scheinen, als müßte jeder Teilschnitt \(\varphi\) von \(S\) auf solche Weise durch einen bestimmten Teil \(T\) von \(S\) erzeugt werden; da nämlich jedes Element von \(S\) auch ein Teil von \(S\) und folglich entweder rein oder unrein ist, so liegt es nahe, den Inbegriff \(T\) aller reinen Elemente zu betrachten und nach 3. zu glauben, der Teilschnitt \(\varphi\) werde durch \(T\) erzeugt. Allein dieser Schluß ist nur dann sicher, wenn \(T\) ein \Sp{endliches} System ist, d. h. aus einer endlichen Anzahl von Elementen besteht; in der Tat kann aus der Eigenschaft 3. durch vollständige Induktion (durch den Schluß von \(n\) auf \(n+1\)) nur gefolgert werden, daß die Summe von lauter reinen Teilen \(A\), \(B\), \(C\cdots\) gewiß rein ist, wenn ihre Anzahl endlich ist, während eine Summe von unendlich vielen reinen Teilen sehr wohl unrein sein kann. Um sich hiervon zu überzeugen, genügt es, das folgende Beispiel zu betrachten: ist \(S\) ein unendliches System, und nennt man jeden Teil \(A\) von \(S\) rein oder unrein, je nachdem \(A\) endlich oder unendlich ist, so sind die obigen drei Bedingungen eines Teilschnittes offenbar erfüllt; aber obgleich alle Elemente von \(S\) rein sind, so ist ihre Gesamtheit \(S\) doch unrein. Hieraus geht hervor, daß ein Teilschnitt durch die Einteilung aller \Sp{Elemente} in reine und unreine noch keineswegs bestimmt ist. Man könnte sich nun vielleicht veranlaßt fühlen, den Begriff eines Teilschnittes so abzuändern, daß die Bedingung 3. für \Sp{jede} Summe von lauter reinen Teilen gelten soll; allein hierdurch würde die Tragweite des Begriffs wesentlichen Schaden erleiden.

Eine zweite Bemerkung besteht in folgendem. Während die Fassung des in der Einleitung ausgesprochenen Prinzips der Stetigkeit schon die Voraussetzung enthält, daß jede der beiden dortigen Klassen mindestens eine Zahl enthält, also wirklich existiert --- weil sonst von einer Vergleichung der Zahlen der einen Klasse mit denen der anderen gar keine Rede sein könnte ---, so sollen hier bei dem Begriff des Teilschnittes auch die beiden Fälle zugelassen werden, daß alle Teile rein, oder daß alle Teile unrein sind. Man kann dann allgemein behaupten, daß, wenn \(T\) ein Teil von \(S\) ist, in jedem Teilschnitt \(\varphi\) des Systems \(S\) ein Teilschnitt \(\psi\) des Systems \(T\) \Sp{enthalten} ist, welcher dadurch vollständig bestimmt wird, daß jeder Teil \(A\) \NFolio{N31}{360}von \(T\) für rein oder unrein gelten soll, je nachdem er durch den Teilschnitt \(\varphi\) für rein oder unrein erklärt ist; dies kann mit Benutzung der oben erwähnten Charakterisierung durch die Zahlen \(1\) und \(0\) auch so ausgesprochen werden, daß allgemein \(\psi(A)=\varphi(A)\) sein soll. Für unsere Zwecke ist aber besonders wichtig, daß umgekehrt, wenn \(T\) ein echter Teil von \(S\) ist, jeder Teilschnitt \(\psi\) des Systems \(T\) zu einem Teilschnitt \(\varphi\) des Systems \(S\) in der Weise \Sp{erweitert} werden kann, daß \(\psi\) in \(\varphi\) enthalten ist; eine solche Erweiterung kann auf verschiedene, häufig auf unendlich viele Arten geschehen\Fn{Die allgemeinere Frage, wann und wie sich gegebene Teilschnitte von Systemen \(A\), \(B\), \(C\cdots\) zu einem einzigen Teilschnitte ihrer Summe \(A+B+C+\cdots\) zusammensetzen lassen, ist leicht zu beantworten.}, doch soll hier, wenn schlechthin von der \Sp{Erweiterung} \(\varphi\) des Teilschnittes \(\psi\) die Rede ist, immer nur die folgende Art gemeint sein: jeder Teil \(A\) von \(S\) soll dann und nur dann für unrein gelten, wenn es einen Gemeinteil von \(A\) und \(T\) gibt, welcher durch den Teilschnitt \(\psi\) für unrein erklärt ist. Daß diese auf \(\psi\) gegründete Einteilung \(\varphi\) aller Teile von \(S\) wirklich einen Teilschnitt von \(S\) bildet, ergibt sich leicht; denn von den drei obigen Bedingungen sind die beiden ersten offenbar erfüllt, und wenn weder in \(A\) noch in \(B\) ein unreiner Teil von \(T\) enthalten ist, so gilt dasselbe auch von der Summe \(A+B\), weil jeder Teil der letzteren entweder Teil von \(A\), oder Teil von \(B\), oder von der Form \(A_1+B_1\) ist, wo \(A_1\) Teil von \(A\), und \(B_1\) Teil von \(B\) ist; mithin ist auch die dritte Bedingung erfüllt, also \(\varphi\) ein Teilschnitt von \(S\), und offenbar ist \(\psi\) in \(\varphi\) enthalten.

Eine dritte und letzte Bemerkung bezieht sich auf eine Verbindung des Teilschnittes \(\varphi\) eines Systems \(S\) mit irgendeiner \Sp{Abbildung} desselben Systems. Das Wesen einer solchen Abbildung besteht bekanntlich darin, daß jedem bestimmten Element \(\mathfrak{a}\) des Systems \(S\) ein \Sp{Bild}, d. h. ein bestimmtes Element entspricht, welches wir mit \(\mathfrak{a}'\) bezeichnen wollen; ist \(A\) irgend ein Teil von \(S\), so soll der Kürze halber unter dem Bilde von \(A\) dasjenige System \(A'\) verstanden werden, dessen Elemente die Bilder aller Elemente von \(A\) sind. Vermöge einer solchen Abbildung entspringt nun aus einem Teilschnitt \(\varphi\) des Systems \(S\) eine bestimmte Einteilung \(\varphi'\) aller Teile \(P\) des Systems \(S'\) in reine und unreine Teile, wenn nämlich festgesetzt wird, daß \(P\) stets und nur dann für unrein gelten soll, wenn es einen unreinen Teil \(U\) von \(S\) gibt, dessen Bild \(U'\) Teil von \(P\) \NFolio{N31}{361}ist; daß diese Einteilung \(\varphi'\) wieder einen Teilschnitt des Systems \(S'\) bildet, ergibt sich auf ähnliche Weise, wie in der vorhergehenden Bemerkung, und wir dürfen es daher dem Leser überlassen, diesen Nachweis zu führen.

\Head{\SecMark{N36-s2}{§ 2}§ 2.}
Um diesen Begriff des Teilschnittes auf Systeme von Zahlen --- und zwar immer nur von \Sp{reellen} Zahlen --- anzuwenden, schicke ich folgende Erklärungen voraus. Ist \(c\) eine Zahl, so soll das Zeichen \([c]\) das System aller derjenigen Zahlen bedeuten, welche im algebraischen Sinne \(\leqq c\) sind. Bedeutet ferner \(h\) eine positive Zahl (nicht Null), so bezeichne ich mit \((c)_h\) das System aller derjenigen Zahlen \(x\), welche den Bedingungen \(c-h\leqq x\leqq c+h\) genügen, und ich nenne jedes solche System eine \Sp{Hülle} von \(c\), \(h\) ihren Halbmesser, \(c\) ihren Mittelpunkt. Zufolge der Erklärung einer \Sp{Summe} von \Sp{Systemen} (\Go{de-N36-s1}{§ 1}) ist dann
\[[c+h]=[c-h]+(c)_h,\]
wo selbstverständlich das Zeichen \(c+h\) die arithmetische Summe der Zahlen \(c\) und \(h\), nicht nur das aus den beiden Elementen \(c\) und \(h\) bestehende System bedeutet. Ist \(T\) irgendein System von Zahlen, so soll die Zahl \(c\) eine \Sp{Beizahl} von \(T\) heißen, wenn in jeder Hülle von \(c\) mindestens eine Zahl des Systems \(T\) enthalten ist; offenbar ist jede Zahl des Systems \(T\) auch eine Beizahl von \(T\), und wenn zugleich das Umgekehrte gilt, so soll \(T\) ein \Sp{selbständiges System} heißen\Fn{Diese Begriffe einer Beizahl und eines selbständigen Systems sind wohl zu unterscheiden von dem, was G. \Name{Cantor} einen Grenzpunkt eines Systems und eine perfekte Mannigfaltigkeit nennt.}. Man erkennt leicht, daß das System \(T_0\) aller Beizahlen von \(T\) stets selbständig ist; denn wenn \(c_0\) eine Beizahl von \(T_0\) bedeutet, so ist in jeder Hülle \((c_0)_h\) mindestens eine Zahl des Systems \(T_0\), also eine Beizahl \(c\) des Systems \(T\) enthalten, und da in der Hülle \((c)_h\), also auch in jeder Hülle \((c_0)_{2h}\) mindestens eine Zahl des Systems \(T\) enthalten ist, so ist \(c_0\) selbst eine Beizahl von \(T\), also in \(T_0\) enthalten, w. z. b. w. Nennen wir ferner \(T\) ein \Sp{begrenztes} System, wenn es eine Zahl gibt, welche absolut größer ist, als jede Zahl in \(T\), so besteht folgender Satz:

\Sp{Werden alle Teile eines begrenzten Zahlensystems \(T\) durch einen Teilschnitt \(\psi\) in reine und unreine Teile eingeteilt, \NFolio{N31}{362}und ist \(T\) selbst unrein, so gibt es eine kleinste Zahl \(c\) von der Art, daß in jeder Hülle von \(c\) ein unreiner Teil von \(T\) enthalten ist}.

Der Beweis gewinnt die einfachste Ausdrucksweise, wenn man nach der in \Go{de-N36-s1}{§ 1} gegebenen Vorschrift den Teilschnitt \(\psi\) zu einem Teilschnitt \(\varphi\) des Systems \(S\) aller Zahlen \Sp{erweitert}, wodurch die Behauptung des Satzes sich offenbar in die folgende verwandelt: es gibt eine kleinste Zahl \(c\), deren Hüllen sämtlich unrein sind. Um dieselbe zu beweisen, teile man alle Zahlen \(x\) in zwei Klassen \(A\), \(B\) ein, indem man \(x\) in \(A\) oder in \(B\) aufnimmt, je nachdem das System \([x]\) rein oder unrein ist. Da \(T\) begrenzt ist, so gibt es eine positive Zahl \(e\), welche absolut größer ist als jede Zahl in \(T\); dann gehört \(-e\) der Klasse \(A\) an, weil das System \([-e]\) gar keine Zahl mit \(T\) gemein hat und folglich rein ist; aber \(+e\) gehört zu \(B\), weil das unreine System \(T\) ein Teil von \([e]\), also auch letzteres System unrein ist. Mithin existieren beide Klassen \(A\), \(B\). Jede Zahl \(a\) der Klasse \(A\) ist algebraisch kleiner als jede Zahl \(b\) in \(B\), weil, wenn \(a\geqq b\) wäre, das reine System \([a]\) einen unreinen Teil \([b]\) besäße, was dem Begriff des Teilschnittes widerspricht. Nach dem in der Einleitung ausgesprochenen Prinzip der Stetigkeit gibt es daher eine Zahl \(c\), welche entweder die größte in \(A\) oder die kleinste in \(B\) ist, so daß, wenn \(h\) irgendeine positive Zahl bedeutet, \(c-h\) in \(A\), \(c+h\) in \(B\) enthalten ist; da nun das unreine System \([c+h]\) die Summe des reinen Systems \([c-h]\) und der Hülle \((c)_h\) ist, so folgt aus dem Begriff des Teilschnittes, daß die letztere stets unrein ist. Wenn endlich \(a<c\) ist, so kann man eine positive Zahl \(h\) so wählen, daß \(a+h\) auch der Klasse \(A\) angehört, woraus folgt, daß die Hülle \((a)_h\) als Teil des reinen Systems \([a+h]\) ebenfalls rein ist. Mithin ist \(c\) die kleinste Zahl, deren sämtliche Hüllen unrein sind, w. z. b. w.

Die Zahl \(c\) ist offenbar eine Beizahl des Systems \(T\); ist daher letzteres selbständig, so ist \(c\) selbst in \(T\) enthalten.

Der bewiesene Satz umfaßt sehr viele, vielleicht alle diejenigen Existenz-Sätze, welche in der Theorie der Funktionen von \Sp{einer} reellen Veränderlichen behandelt zu werden pflegen. Es wird aber nicht nötig sein, dies hier auszuführen, weil wir später (\Go{de-N36-s4}{§ 4}) dieselben Sätze für Funktionen von mehreren Veränderlichen beweisen werden.

\NFolio{N31}{363}\Head{\SecMark{N36-s3}{§ 3}§ 3.}
Ein ganz ähnlicher Satz gilt nun auch für den \(n\)-fach ausgedehnten stetigen Zahlenraum \(S\). Unter einem Elemente oder einem Punkte \(\mathfrak{a}\) dieses Raumes verstehe ich, wie üblich, jede bestimmte \Sp{Folge} von \(n\) reellen Zahlen \(a_1\), \(a_2\cdots a_{n-1}\), \(a_n\), und diese sollen die Koordinaten von \(\mathfrak{a}\) heißen. Ist \(h\) irgendeine positive Zahl (nicht Null), so soll mit \((\mathfrak{a})_h\) das System aller der Punkte bezeichnet werden, deren Koordinaten \(x_1\), \(x_2\cdots x_n\) den Bedingungen
\[a_1-h\leqq x_1\leqq a_1+h, \quad a_2-h\leqq x_2\leqq a_2+h, \quad \cdots, \quad a_n-h\leqq x_n\leqq a_n+h\]
genügen, und ich nenne jedes solche System \((\mathfrak{a})_h\) eine \Sp{Hülle} von \(\mathfrak{a}\), \(h\) ihren Halbmesser, \(\mathfrak{a}\) ihren Mittelpunkt. Ist \(T\) irgendein System von Punkten, also ein Teil von \(S\), so soll der Punkt \(\mathfrak{c}\) ein \Sp{Beipunkt} von \(T\) heißen, wenn in jeder Hülle von \(\mathfrak{c}\) mindestens ein Punkt von \(T\) enthalten ist; offenbar ist jeder Punkt des Systems \(T\) auch ein Beipunkt von \(T\), und wenn zugleich das Umgekehrte gilt, so soll \(T\) ein \Sp{selbständiges} System heißen; man überzeugt sich leicht (wie in \Go{de-N36-s2}{§ 2}), daß das System \(T_0\) aller Beipunkte von \(T\) stets selbständig ist. Das System \(T\) heißt \Sp{begrenzt}, wenn es eine Zahl gibt, welche absolut größer ist als jede Koordinate jedes in \(T\) enthaltenen Punktes.

Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei verschiedene Punkte, deren \(r\)te Koordinaten bzw. mit \(a_r\), \(b_r\) bezeichnet werden, so will ich \(\mathfrak{a}\) den \Sp{tieferen}, \(\mathfrak{b}\) den \Sp{höheren} nennen, wenn in der Folge der Differenzen
\[b_1-a_1, \quad b_2-a_2, \quad \cdots, \quad b_n-a_n\]
die erste, welche nicht verschwindet, einen positiven Wert hat, und dies soll kurz durch die Symbole \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{b}>\mathfrak{a}\) bezeichnet werden\Fn{Bei dieser Unterscheidung ist von wesentlicher Bedeutung die Reihenfolge der Koordinaten, die natürlich durch jede andere ersetzt werden kann.}. Von je zwei verschiedenen Punkten ist immer einer der tiefere, der andere der höhere, und der Gebrauch des Komparativs rechtfertigt sich dadurch, daß aus \(\mathfrak{a}<\mathfrak{b}\) und \(\mathfrak{b}<\mathfrak{c}\) stets \(\mathfrak{a}<\mathfrak{c}\) folgt. Zugleich leuchtet ein, was es heißen soll, wenn ein Punkt der \Sp{tiefste} oder der \Sp{höchste} Punkt eines Systems genannt wird.

Alle diese Namen und Bezeichnungen entsprechen, wenn \(n=1\) ist, denjenigen, welche in \Go{de-N36-s2}{§ 2} gebraucht sind; ist aber \(n>1\), so tritt noch folgendes hinzu. Unterdrückt man die letzte Koordinate \(a_n\) des Punktes \(\mathfrak{a}\), so bildet die Folge der übrigen \(a_1\), \(a_2\cdots a_{n-1}\) einen \NFolio{N31}{364}Punkt \(\mathfrak{a}'\) des \((n-1)\)fachen Zahlenraumes; dieser Punkt \(\mathfrak{a}'\) soll das \Sp{Bild} oder die \Sp{Projektion} des Punktes \(\mathfrak{a}\) heißen, und wenn \(T\) irgend ein Teil von \(S\) ist, so soll unter seiner Projektion \(T'\) dasjenige System verstanden werden, dessen Elemente die Projektionen aller in \(T\) enthaltenen Punkte sind, und welches folglich ein Teil des ganzen \((n-1)\)fachen Zahlenraumes \(S'\) ist. Die Projektion der Hülle \((\mathfrak{a})_h\) ist die Hülle \((\mathfrak{a}')_h\) der Projektion \(\mathfrak{a}'\). Jeder Punkt \(\mathfrak{a}\) des Raumes \(S\) ist vollständig bestimmt durch Angabe seiner Projektion \(\mathfrak{a}'\) und seiner letzten Koordinate \(a_n\) und kann daher durch das Symbol \((\mathfrak{a}', a_n)\) bezeichnet werden; allgemeiner, wenn \(P\) irgendein Teil von \(S'\), und \(Q\) irgendein Teil des einfachen Zahlenraumes ist, so soll mit \((P, Q)\) das System \Sp{aller} derjenigen Punkte \(\mathfrak{a}\) in \(S\) bezeichnet werden, deren Projektion \(\mathfrak{a}'\) in \(P\), und deren letzte Koordinate \(a_n\) in \(Q\) enthalten ist. Die Einführung der Projektionen soll dazu dienen, um mit Hilfe der vollständigen Induktion den folgenden allgemeinen Satz zu beweisen:

I. \Sp{Ist \(T\) ein begrenztes System von Punkten im \(n\)-fachen Zahlenraum \(S\), und werden alle Teile von \(T\) durch einen Teilschnitt \(\psi\) in reine und unreine Teile eingeteilt, so gibt es, wenn \(T\) selbst unrein ist, einen tiefsten Punkt \(\mathfrak{c}\) von der Art, daß in jeder Hülle von \(\mathfrak{c}\) ein unreiner Teil von \(T\) enthalten ist}.

Auch hier erleichtern wir uns den Beweis, indem wir den Teilschnitt \(\psi\) des Systems \(T\) nach der in \Go{de-N36-s1}{§ 1} gegebenen Vorschrift zu einem Teilschnitt \(\varphi\) des ganzen \(n\)-fachen Zahlenraumes \(S\) \Sp{erweitern}, wodurch unser Satz sich offenbar in den folgenden verwandelt:

Ist \(T\) ein begrenzter Teil von \(S\), und werden alle Teile von \(S\) durch einen Teilschnitt \(\varphi\) in reine und unreine Teile so eingeteilt, daß \(T\) für unrein, und daß jeder Teil, welcher mit \(T\) keinen Punkt gemein hat, für rein gilt, so gibt es einen tiefsten Punkt \(\mathfrak{c}\), dessen Hüllen sämtlich unrein sind.

Dies ist für den Fall \(n=1\) schon in \Go{de-N36-s2}{§ 2} bewiesen, und wir brauchen daher nur zu zeigen, daß aus der Wahrheit dieses Satzes für den \((n-1)\)fachen Raum \(S'\) auch seine Wahrheit für den \(n\)-fachen Raum \(S\) folgt. Zu diesem Zwecke leiten wir nach der am Schlusse von \Go{de-N36-s1}{§ 1} gegebenen Vorschrift aus dem Teilschnitt \(\varphi\) einen Teilschnitt \(\varphi'\) des Raumes \(S'\) ab, indem wir irgendeinen Teil \(P\) des letzteren dann und nur dann für unrein erklären, wenn es einen \NFolio{N31}{365}unreinen Teil \(U\) von \(S\) gibt, dessen Projektion \(U'\) Teil von \(P\) ist. Die Projektion \(T'\) des begrenzten und unreinen Teiles \(T\) von \(S\) ist offenbar ein begrenzter und unreiner Teil von \(S'\), und jeder Teil \(P\) von \(S'\), der mit \(T'\) keinen Punkt gemein hat, ist gewiß rein; denn jeder unreine Teil \(U\) von \(S\) hat mindestens einen Punkt \(\mathfrak{a}\) mit \(T\) gemein und seine Projektion \(U'\) kann daher, weil sie mindestens einen Punkt \(\mathfrak{a}'\) mit \(T'\) gemein hat, nicht Teil von \(P\) sein. Nehmen wir daher an, der oben ausgesprochene Satz gelte für den \((n-1)\)fachen Raum \(S'\), so gibt es in demselben einen \Sp{tiefsten} Punkt \(\mathfrak{c}'\), dessen Hüllen sämtlich unrein sind, und folglich gibt es, wenn \(k\) irgend eine positive Zahl bedeutet, immer einen unreinen Teil \(U\) von \(S\), dessen Projektion \(U'\) Teil der Hülle \((\mathfrak{c}')_k\) ist. Bedeutet nun \(Q\) den ganzen einfachen Zahlenraum, so ist \(U\) jedenfalls ein Teil des Systems \(((\mathfrak{c}')_k, Q)\), und folglich ist auch letzteres ein unreiner Teil des Raumes \(S\). Da ferner \(T\) begrenzt ist, so gibt es eine positive Zahl \(e\), welche absolut größer ist, als jede Koordinate jedes Punktes in \(T\); bezeichnet man daher mit \(E\) das System aller derjenigen Zahlen, welche algebraisch größer als \(e\) sind, so hat das System \(((\mathfrak{c}')_k, E)\) keinen Punkt mit \(T\) gemein und ist folglich rein, und da das unreine System
\[((\mathfrak{c}')_k, Q)=((\mathfrak{c}')_k, E)+((\mathfrak{c}')_k, [e])\]
ist, so ist auch das zweite System rechter Hand unrein. Zugleich leuchtet ein, daß das System \(((\mathfrak{c}')_k, [-e])\) rein ist, weil es keinen Punkt mit \(T\) gemein hat. Hierauf teilen wir alle reellen Zahlen \(x\) in zwei Klassen \(A\), \(B\) ein; die Zahl \(x\) soll zur zweiten Klasse \(B\) gehören, wenn \Sp{jeder} positiven Zahl \(k\) ein unreines System \(((\mathfrak{c}')_k, [x])\) entspricht; im entgegengesetzten Falle soll \(x\) zur ersten Klasse \(A\) gehören. Offenbar ist \(-e\) in \(A\), aber \(+e\) in \(B\) enthalten, also existieren beide Klassen. Jede Zahl \(a\) der Klasse \(A\) ist algebraisch kleiner als jede Zahl \(b\) der Klasse \(B\), weil, wenn \(a\geqq b\) wäre, es ein reines System \(((\mathfrak{c}')_k, [a])\) gäbe, welches einen unreinen Teil \(((\mathfrak{c}')_k, [b])\) besäße, was dem Begriff eines Teilschnittes \(\varphi\) widerspricht. Nach dem in der Einleitung ausgesprochenen Stetigkeitsprinzip gibt es daher eine Zahl \(c\), welche entweder die größte in \(A\) oder die kleinste in \(B\) ist, und wir wollen zeigen, daß der hierdurch bestimmte Punkt \(\mathfrak{c}=(\mathfrak{c}', c)\) die in dem obigen Satze behauptete Eigenschaft besitzt. Bedeutet \(h\) irgendeine positive Zahl, so gehört \(c-h\) zur Klasse \(A\), \NFolio{N31}{366}und folglich gibt es eine positive Zahl \(k\), welche ein reines System \(((\mathfrak{c}')_k, [c-h])\) erzeugt, und wenn \(l\) die kleinste der beiden Zahlen \(h\), \(k\) bedeutet, so ist das System \(((\mathfrak{c}')_l, [c-h])\) als ein Teil des vorigen ebenfalls rein. Da andererseits \(c+h\) zur Klasse \(B\) gehört, so ist das System \(((\mathfrak{c}')_l, [c+h])\) unrein, und da es die Summe des vorigen und des Systems \(((\mathfrak{c}')_l, (c)_h)\) ist, so ist letzteres ebenfalls unrein; dieses ist aber, weil \(l\leqq h\) ist, ein Teil des Systems \(((\mathfrak{c}')_h, (c)_h)=(\mathfrak{c})_h\), und folglich ist \Sp{jede} Hülle des Punktes \(\mathfrak{c}\) \Sp{unrein}. Wir haben noch zu zeigen, daß \(\mathfrak{c}\) der \Sp{tiefste} solche Punkt ist, daß also jeder tiefere Punkt \(\mathfrak{a}\) mindestens eine reine Hülle besitzt. Aus \(\mathfrak{a}<\mathfrak{c}\) folgt gewiß \(\mathfrak{a}'\leqq\mathfrak{c}'\); ist nun zunächst \(\mathfrak{a}'<\mathfrak{c}'\), so gibt es zufolge der Definition des Punktes \(\mathfrak{c}'\) und des Teilschnittes \(\varphi'\) mindestens eine reine Hülle \((\mathfrak{a}')_h\), und da dieselbe die Projektion der Hülle \((\mathfrak{a})_h\) ist, so muß auch letztere rein sein. Ist aber \(\mathfrak{a}'=\mathfrak{c}'\), so ist die letzte Koordinate \(a\) des Punktes \(\mathfrak{a}\) algebraisch kleiner als \(c\); man kann daher eine positive Zahl \(l\) so wählen, daß auch \(a+l\) zur Klasse \(A\) gehört; dann gibt es eine positive Zahl \(k\), welche ein reines System \(((\mathfrak{c}')_k, [a+l])\) erzeugt; bedeutet nun \(h\) die kleinste der beiden Zahlen \(k\), \(l\), so ist die Hülle \((\mathfrak{a})_h\) als Teil dieses reinen Systems ebenfalls rein, w. z. b. w.

Nachdem der Satz hiermit allgemein bewiesen ist, mag noch bemerkt werden, daß der Punkt \(\mathfrak{c}\) ein Beipunkt des Systems \(T\) und folglich, falls letzteres selbständig ist, selbst in \(T\) enthalten ist.

\Head{\SecMark{N36-s4}{§ 4}§ 4.}
Bei den nun folgenden Anwendungen beschränke ich mich auf einige sehr bekannte Sätze; ihr Beweis kommt immer auf eine zweckmäßige, den Bedingungen 1 bis 4 genügende Definition der reinen und unreinen Systeme zurück.

II. \Sp{Ist \(U\) ein bestimmter Teil von \(T\), so gibt es einen tiefsten Punkt von der Beschaffenheit, daß jede seiner Hüllen mindestens einen Punkt von \(U\) enthält}.

Dies geht unmittelbar aus dem obigen Satze I (\Go{de-N36-s3}{§ 3}) hervor, wenn man jeden Teil von \(T\) unrein oder rein nennt, je nachdem er mindestens einen oder keinen Punkt von \(U\) enthält; denn diese Definition genügt offenbar den Bedingungen 1 bis 4 (\Go{de-N36-s1}{§ 1}).

\NFolio{N31}{367}Die folgenden Sätze beziehen sich auf irgendeine eindeutige reelle Funktion der beiden Variabelen \(x\), \(y\); jedem Punkte \(\mathfrak{p}=(x, y)\) von \(T\) entspricht eine bestimmte reelle \Sp{Zahl} \(\mathfrak{p}'\), die ich das \Sp{Bild} des Punktes \(\mathfrak{p}\) nenne, und wenn \(U\) irgendein Teil von \(T\) ist, so soll \(U'\) das Bild von \(U\), d. h. den Inbegriff der Bilder \(\mathfrak{p}'\) aller in \(U\) enthaltenen Punkte \(\mathfrak{p}\) bedeuten.

III. \Sp{Es gibt einen tiefsten Punkt \((a, b)\) von folgender Beschaffenheit: ist \(c\) irgendeine Zahl des Systems \(T'\), so gibt es in jeder Hülle von \((a, b)\) mindestens einen Punkt \(\mathfrak{p}\), dessen Bild \(\mathfrak{p}'\leqq c\) ist}.

Dies geht unmittelbar aus dem Satze I hervor, wenn man jeden Teil \(U\) von \(T\) rein oder unrein nennt, je nachdem es in \(T'\) mindestens eine oder keine Zahl gibt, die kleiner als jede Zahl in \(U'\) ist; denn diese Definition genügt den Bedingungen 1 bis 4.

IV. \Sp{Ist \(c\) ein Beiwert (\Go{de-N36-s2}{§ 2}) des Systems \(T'\), so gibt es einen tiefsten Punkt \((a, b)\) von folgender Beschaffenheit: ist \(H\) irgendeine Hülle von \((a, b)\), so ist \(c\) auch Beiwert des Systems \(H'\)}.

Dies geht unmittelbar aus dem Satze I hervor, wenn man jeden Teil \(U\) von \(T\) unrein oder rein nennt, je nachdem \(c\) Beiwert von \(U'\) ist oder nicht; denn diese Definition genügt den Bedingungen 1 bis 4.

Die Abbildung (Funktion) heißt \Sp{stetig} im Punkte \(\mathfrak{p}\), wenn, wie klein auch die positive Größe \(k\) gegeben sein mag, man immer eine Hülle \(H\) von \(\mathfrak{p}\) so wählen kann, daß alle Zahlen in \(H'\) um weniger als \(k\) von \(\mathfrak{p}'\), also um weniger als \(2k\) voneinander verschieden sind. Die Funktion heißt stetig in \(T\), wenn sie in jedem Punkte von \(T\) stetig ist. Dann ergeben sich aus den Sätzen III und IV die folgenden Sätze:

V. \Sp{Eine in \(T\) stetige Funktion besitzt einen kleinsten Wert, und es gibt einen tiefsten Punkt, in welchem die Funktion diesen Minimumwert annimmt}.

Denn wenn es in \(T'\) eine Zahl \(c\) gäbe, welche kleiner als \((a, b)'\) ist, wo \((a, b)\) den in III bestimmten Punkt bedeutet, so könnte man eine Hülle \(H\) von \((a, b)\) so wählen, daß alle Zahlen in \(H'\) größer als \(c\) wären, was im Widerspruch mit der dort bewiesenen Eigenschaft des Punktes \((a, b)\) steht; mithin ist \((a, b)'\) die kleinste Zahl in \(T'\). Und es kann auch keinen tieferen Punkt \((\alpha, \beta)\) geben, in \NFolio{N31}{368}welchem derselbe Minimumwert \((\alpha, \beta)'=(a, b)'\) auftritt, weil ein solcher Punkt \((\alpha, \beta)\) gewiß dieselbe, in III angegebene Beschaffenheit besitzt, wie \((a, b)\).

VI. \Sp{Ist die Abbildung (Funktion) stetig in \(T\), so ist jeder Beiwert \(c\) von \(T'\) auch eine Zahl in \(T'\), und es gibt einen tiefsten Punkt \((a, b)\), in welchem die Funktion diesen Wert \(c=(a, b)'\) annimmt}.

Denn wenn \((a, b)\) den in IV bestimmten Punkt bedeutet, so kann \((a, b)'\) nicht von \(c\) verschieden sein, weil man sonst eine Hülle \(H\) von \((a, b)\) so wählen könnte, daß alle Zahlen in \(H'\) um mehr als eine bestimmte positive Größe von \(c\) verschieden wären, also \(c\) kein Beiwert von \(H'\) wäre, was in Widerspruch mit IV steht; mithin ist \((a, b)'=c\). Und es kann auch keinen tieferen Punkt \((\alpha, \beta)\) geben, dessen Bild \((\alpha, \beta)'=c\) ist.

VII. \Sp{Besitzt eine in \(T\) stetige Funktion sowohl positive als auch negative Werte, so gibt es auch einen tiefsten Punkt, in welchem sie verschwindet}.

Dies versteht sich von selbst, wenn die Funktion im Nullpunkte \((0,0)\) verschwindet. Ist aber \((0,0)'\) positiv (auf welchen Fall wir uns beschränken dürfen), so soll ein Teil \(U\) von \(T\) rein heißen, wenn \(U'\) aus lauter positiven Zahlen besteht; im entgegengesetzten Falle heiße \(U\) unrein. Da diese Definition den Bedingungen 1. bis 4. genügt, so gibt es (nach Satz I) einen tiefsten Punkt \((a, b)\) von der Beschaffenheit, daß jede seiner Hüllen \(H\) unrein ist.

Ich behaupte, daß \((a, b)'=0\) ist. Denn jedenfalls kann \((a, b)'\) nicht positiv sein, weil es sonst zufolge der Stetigkeit auch reine Hüllen \(H\) gäbe. Nehmen wir ferner an, \((a, b)'\) sei negativ, so kann man zufolge der Stetigkeit eine Hülle \(H\) so wählen, daß \(H'\) aus lauter negativen Zahlen besteht; da aber \((a, b)\) nicht der Nullpunkt ist, so gibt es in \(H\) gewiß einen Punkt \((\alpha, \beta)\), der tiefer ist als \((a, b)\), und da \((\alpha, \beta)'\) negativ ist, so wäre auch jede Hülle von \((\alpha, \beta)\) unrein, während doch \((a, b)\) der tiefste Punkt ist, der diese Eigenschaft besitzt. Mithin ist \((a, b)'=0\), und es kann auch keinen tieferen Punkt als \((a, b)\) geben, in welchem die Funktion verschwindet, weil wieder jede Hülle eines solchen Punktes unrein ist, w. z. b. w.

\NFolio{N31}{369}Ich schließe mit folgendem, für den Begriff des Doppelintegrals wichtigen Satze:

VIII. \Sp{Ist \(z\) eine in \(T\) stetige Funktion, und \(k\) eine positive Größe, so kann man eine für alle Punkte \(\mathfrak{p}\) gemeinsame positive Größe \(h\) so wählen, daß \(z\) in jeder Hülle \((\mathfrak{p}, h)\) sich um weniger als \(k\) ändert}.

Um dies zu beweisen, bemerke ich zunächst folgendes. Ist \(\mathfrak{p}\) ein bestimmter Punkt in \(T\), so gibt es zufolge der Stetigkeit der Funktion \(z\) eine Hülle \((\mathfrak{p}, 2h)\), in welcher \(z\) sich um weniger als \(k\) ändert; betrachtet man nun alle Punkte \(\mathfrak{q}\) der Hülle \((\mathfrak{p}, h)\), so ist jede Hülle \((\mathfrak{q}, h)\), deren Halbmesser \(=h\), ein Teil von \((\mathfrak{p}, 2h)\), und folglich ändert sich \(z\) auch in jeder solchen Hülle \((\mathfrak{q}, h)\) um weniger als \(k\); das Punktsystem \(U=(\mathfrak{p}, h)\) hat daher die Eigenschaft, welche unser Satz dem ganzen \(T\) zuschreibt: man kann alle Punkte des Systems \(U\) in Hüllen vom gemeinsamen Halbmesser \(h\) so einschließen, daß \(z\) in jeder einzelnen solchen Hülle sich um weniger als \(k\) ändert. Nehmen wir nun an, unser Satz sei unrichtig, so nennen wir, wenn dies auch unpassend klingen mag, einen Teil von \(T\) rein oder unrein, je nachdem er die eben ausgesprochene Eigenschaft besitzt oder nicht besitzt. Diese Einteilung genügt offenbar den Bedingungen eines Teilschnittes, auch der letzten; denn wenn \(h_1\), \(h_2\) genügend kleine (geeignete) Halbmesser für die reinen Systeme \(U_1\), \(U_2\) sind, so ist die kleinste der beiden Zahlen \(h_1\), \(h_2\) ein genügend kleiner Halbmesser für das aus \(U_1\) und \(U_2\) zusammengesetzte System. Nach dem Satz I müßte es daher mindestens einen Punkt \(\mathfrak{p}\) geben, dessen Hüllen sämtlich unrein sind, während doch oben gezeigt ist, daß jeder Punkt \(\mathfrak{p}\) eine reine Hülle besitzt. Mithin muß auch \(T\) rein sein, w. z. b. w.

\selectlanguage{german}\frenchspacing
\UnitStart{N37}{1}{XXXVII. System aller Abbildungen}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~371--372}
\NFolio{N31}{371}\ChapTitle{Stetiges System aller Abbildungen der natürlichen Zahlenreihe \(N\) in sich selbst.}
1. Abbildung \(\alpha\) von \(N\) in sich selbst. Ist \(n\) eine natürliche Zahl, so sei \(n\alpha\) das durch \(\alpha\) erzeugte Bild von \(n\); \(n\alpha\) ist eine natürliche Zahl.

2. Sind \(\alpha\), \(\beta\) Abbildungen von \(N\) in sich selbst und \Sp{verschieden} voneinander, so gibt es mindestens eine natürliche Zahl \(n\), für welche die Differenz \(n\alpha-n\beta\) von Null verschieden ist, und unter \Sp{diesen} Zahlen \(n\) gibt es eine \Sp{kleinste} \(r\). Dann ist
\[x\alpha=x\beta, \quad \text{ falls } \quad x<r,\]
und \(r\alpha-r\beta\) ist entweder positiv oder negativ. Im \Sp{ersten} Falle
\[r\alpha>r\beta\]
heiße \(\alpha\) \Sp{größer als} \(\beta\), \(\beta\) kleiner als \(\alpha\), in Zeichen
\[\alpha>\beta \quad \text{ und } \quad \beta<\alpha.\]

Im \Sp{zweiten} Falle ist \(r\beta>r\alpha\), mithin \(\beta>\alpha\), \(\alpha<\beta\). \Sp{Also}: von zwei verschiedenen Abbildungen \(\alpha\), \(\beta\) ist immer eine und nur eine größer als die andere.

3. \Sp{Satz}: Sind \(\alpha\), \(\beta\), \(\gamma\) drei verschiedene Abbildungen von \(N\) in sich selbst, und ist \(\alpha>\beta\), \(\beta>\gamma\), so ist auch \(\alpha>\gamma\).

\Sp{Beweis}: Zufolge der beiden Annahmen \(\alpha>\beta\), \(\beta>\gamma\) gibt es zwei natürliche Zahlen \(r\), \(s\) von folgender Beschaffenheit:
\[\begin{aligned} r\alpha&>r\beta, \quad x\alpha=x\beta \quad \text{ für } \quad x<r, \\ s\beta&>s\gamma, \quad y\beta=y\gamma \quad \text{ für } \quad y<s. \end{aligned}\]

Nun sind zwei Fälle denkbar: entweder ist \(r\leqq s\), oder es ist \(r>s\). Im \Sp{ersten} Falle ist \(r\alpha>r\beta\) und, je nachdem \(r<s\) oder \(r=s\) ist, \(r\beta=r\gamma\) oder \(r\beta>r\gamma\), also gewiß \(r\alpha>r\gamma\), und da \NFolio{N31}{372}jede Zahl \(x\), welche \(<r\), auch \(<s\) ist, so ist \(x\alpha=x\beta\) und \(x\beta=x\gamma\), also auch \(x\alpha=x\gamma\), mithin
\[r\alpha>r\gamma \quad \text{ und } \quad x\alpha=x\gamma \quad \text{ für } \quad x<r, \quad \text{ also } \quad \alpha>\gamma,\]
w. z. b. w.

Im \Sp{zweiten} Falle \(r>s\) ist \(s\alpha=s\beta\) und \(s\beta>s\gamma\), also auch \(s\alpha>s\gamma\), und da jede Zahl \(y\), welche \(<s\), auch \(<r\) ist, so folgt \(y\alpha=y\beta\), und \(y\beta=y\gamma\), also \(y\alpha=y\gamma\), mithin
\[s\alpha>s\gamma \quad \text{ und } \quad y\alpha=y\gamma \quad \text{ für } \quad y<s, \quad \text{ also } \quad \alpha>\gamma,\]
w. z. b. w.

%% file: english.tex
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{E52}{1}{1852. Eulerian Integrals}{1}
\Source{Dissertation, Göttingen 1852; here after the \emph{Gesammelte mathematische Werke}~I (1930), pp.~1--26}
\NFolio{E52}{1}\ChapTitle{On the Elements of the Theory of Eulerian Integrals.}
It is well known that carrying out inverse operations in analysis usually presents much greater difficulties than carrying out direct ones. Yet this very circumstance, unfortunate as it may seem, has always had the most favorable effect on the development of mathematics. Not only is there always a peculiar attraction for the mathematician in overcoming these difficulties when they can be overcome, but it is precisely the cases in which the concepts and means already introduced did not suffice that have always opened up entirely new fields for mathematics to develop in. Thus, for example, the operations of subtraction, division, and extracting roots lead to the concepts of negative, fractional, and imaginary numbers, each of which has so enormously enlarged the domain of mathematics. Much the same is true in higher analysis of the concept of a function on which it rests. At first this concept is based only on the operations taught in elementary mathematics (the functions corresponding to them might well be called elementary functions) and on combinations of those operations. Differential calculus, the most powerful lever for developing the theory of functions, presents no difficulty in practice: that is, differentiating functions formed from the operations of elementary mathematics leads back to functions of the same kind. The inverse kind of calculation, by contrast, which taken as a whole makes up integral calculus, has managed to do the same in only a comparatively small number of cases. In most cases it has not yet been possible, or may be altogether impossible, to express the integrals \NFolio{E52}{2}of given functions with the help of functions of the same kind. Yet this very circumstance has considerably enlarged the concept of a function: we have given such inexpressible integrals new names and notations and so brought them into the company of the functions we already had. In developing the theory of such functions defined by integrals, the cases of greatest importance are those in which they can be reduced to the functions that alone were previously in use. This brings out their behavior more clearly and often gives us ways of making them easier to calculate. The main purpose of the following paper is to bring together these cases for the Eulerian integrals, with particular attention to the method to be used.

\Head{\SecMark{E52-s1}{1}1.}
First we need to recall briefly the fundamental properties of the Eulerian integrals. These functions are defined by the equations
\[B(a,b)=\int_{0}^{1}x^{a-1}(1-x)^{b-1}dx;\quad \Gamma(\mu)=\int_{0}^{\infty}x^{\mu-1}e^{-x}dx.\tag{1}\]
The integrals on the right are called Eulerian integrals of the first and second kinds; the former are easily reduced to the latter. For if, in the double integral
\[\int_{0}^{\infty}\int_{0}^{\infty}e^{-(x+y)}x^{a-1}y^{b-1}dydx=\Gamma(a)\Gamma(b),\]
we introduce two new variables \(r\) and \(w\) in place of \(x\) and \(y\) by setting \(x+y=r\) and \(x=rw\), so that \(dydx=rdrdw\), we get
\[\int_{0}^{\infty}e^{-r}r^{a+b-1}dr\int_{0}^{1}w^{a-1}(1-w)^{b-1}dw=\Gamma(a)\Gamma(b),\]
and hence, by the definitions of \(B\) and \(\Gamma\),
\[B(a,b)=\frac{\Gamma(a)\Gamma(b)}{\Gamma(a+b)}.\tag{2}\]
This also shows that the function \(B(b,a)=B(a,b)\) is symmetric in \(a\) and \(b\), as we can also see directly from the integral \(B\) by putting \((1-x)\) in place of \(x\).

\NFolio{E52}{3}If in the integral \(\Gamma\) we put \(rx\) in place of \(x\) and take \(r\) to be a positive constant, we get
\[\int_{0}^{\infty}x^{\mu-1}e^{-rx}dx=\frac{\Gamma(\mu)}{r^{\mu}},\tag{3}\]
and by taking \(n\) partial derivatives with respect to \(r\) we get the important relation
\[\Gamma(\mu+n)=(\mu+n-1)(\mu+n-2)\ldots(\mu+1)\mu\Gamma(\mu).\tag{4}\]
It is clear that we need only calculate \(\Gamma(\mu)\) for every \(\mu\) in an interval of length one to find \(\Gamma(\mu)\) for any other \(\mu\) with the help of this equation.

\Head{\SecMark{E52-s2}{2}2.}
The formulas we have just worked out have important consequences for the theory of Eulerian integrals, especially for the cases in which they can be expressed without the help of new functions. Since the integrals of the first kind can be reduced to those of the second, we begin by examining the latter. Now it is well known that definite integrals can be found whenever the indefinite integrals can be expressed in general (cf. \Go{en-E52-s6}{art. 6}). But integral calculus teaches us that for the integral
\[\int x^{\mu-1}e^{-x}dx\]
this is possible only when \(\mu\) is a positive integer \(n\), so we can conclude in advance that \(\Gamma(n)\) will then also be expressible. Now equation (4) gives us a reduction formula that shows how one gamma function can be expressed in terms of another when their arguments differ by an integer. So if we make the simplest choice, \(\mu=1\), indefinite integration gives us
\[\Gamma(1)=\int_{0}^{\infty}e^{-x}dx=1\text{ and hence }\Gamma(n)=(n-1)(n-2)\ldots 2.1.\tag{5}\]
But this is also the only case in which it is clear a priori that \(\Gamma(\mu)\) can be expressed.

\NFolio{E52}{4}We can take a similar course with the Eulerian integrals of the first kind, beginning by asking whether the indefinite integral
\[\int x^{a-1}(1-x)^{b-1}dx\]
can be expressed. As we know, it belongs to the class of integrals of what are called binomial differentials, which have the general form
\[\int x^{m}(a+bx^{n})^{p}dx.\]
Now it is well known that the binomial differential can always be made rational and hence integrable if either \(\frac{m+1}{n}\) or \(\frac{m+1}{n}+p\) is an integer, and \(m\), \(n\), and \(p\) are rational. So for the indefinite integral above to be expressible, either \(a\) [or else \(b\), since after all \(B(a,b)=B(b,a)\)] or \(a+b\) must be an integer. But the first case also follows immediately from formulas (2) and (4). For if \(a\) is an integer \(m\), these formulas give
\[B(m,b)=\frac{\Gamma(m)\Gamma(b)}{\Gamma(m+b)}=\frac{\Gamma(m)}{(m-1+b)(m-2+b)\ldots(1+b)b},\]
and hence, with the help of formula (5),
\[B(m,b)=\frac{(m-1)(m-2)\ldots 2.1}{(m-1+b)(m-2+b)\ldots(1+b)b}.\tag{6}\]
Similarly, if \(n\) denotes a positive integer, we get
\[\begin{aligned}B(a,n)&=\frac{(n-1)(n-2)\ldots 2.1}{(n-1+a)(n-2+a)\ldots(1+a)a},\\ B(m,n)&=\frac{(m-1)\ldots 2.1.(n-1)\ldots 2.1}{(m+n-1)(m+n-2)\ldots 2.1}.\end{aligned}\]
The second case, by contrast, in which \(a+b\) is an integer without \(a\) and \(b\) both being integers, gives us, independently of the Eulerian integrals of the second kind, a new class of integrals that we can say a priori are expressible. But they can all be reduced to a single integral as follows. If \(a+b\) is a positive integer (positive because it may be taken as known that the Eulerian integrals are always infinite for negative arguments), \NFolio{E52}{5}we can always set \(a=m+r\), \(b=n-r\), where \(m\) and \(n\) are positive integers and \(r\) is a positive proper fraction. Using the reduction formula (4), we readily find
\[\begin{aligned}&B(m+r,n-r)=\frac{\Gamma(m+r)\Gamma(n-r)}{\Gamma(m+n)}\\ &=\frac{(m-1+r)(m-2+r)\ldots r\Gamma(r).(n-1-r)(n-2-r)\ldots(1-r)\Gamma(1-r)}{(m+n-1)(m+n-2)\ldots 3.2.1},\end{aligned}\]
or, since equations (2) and (5) give \(\Gamma(r)\Gamma(1-r)=B(r,1-r)\),
\[B(m+r,n-r)=\frac{(m-1+r)\ldots r.(n-1-r)\ldots(1-r)}{(m+n-1)(m+n-2)\ldots 2.1}B(r,1-r).\tag{7}\]
The integral \(B(r,1-r)\), to which we have thus reduced the integrals
\[B(m+r,n-r),\]
is one of the most interesting in integral calculus and is of the greatest importance in particular for the theory of the Eulerian integrals of both kinds, as the last equation already shows. Yet for all the simplicity of the form in which its value can be expressed, the methods that give us that value are complicated and differ widely from one another. The following articles will therefore be concerned with this integral.

\Head{\SecMark{E52-s3}{3}3.}
For consistency of notation, I will write \(b\) instead of \(r\) and denote \(B(b,1-b)=\Gamma(b)\Gamma(1-b)\) by \(B\) for short, so that \(B\) is treated as a function of the single variable \(b\). Thus \(b\) and \(B\) are related by the following equation:
\[\left\{\begin{aligned}B&=\int_{0}^{1}\left(\frac{x}{1-x}\right)^{b}\frac{dx}{x}=\int_{0}^{1}\left(\frac{x}{1-x}\right)^{1-b}\frac{dx}{x}\\ &=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}=\int_{0}^{\infty}\frac{x^{-b}dx}{x+1}.\end{aligned}\right.\tag{8}\]
We get the last two forms by writing \(x\) for \(\frac{x}{1-x}\) in the first two. The preceding article already restricted \(b\) to the interval between \(0\) and \(1\), because otherwise the integral \(B\), as an Eulerian integral, would have a negative argument and hence \NFolio{E52}{6}an infinite value. In this article, however, I mean to prove the necessity of this restriction with full rigor, independently of the theory of Eulerian integrals. For greater generality I will take as my starting point not the integral \(B\) itself but the more general integral
\[\int_{0}^{\infty}\frac{1+x+xx+\cdots+x^{m-1}}{1+x+xx+\cdots+x^{n-1}}x^{b-1}dx=\int_{0}^{\infty}\frac{1-x^{m}}{1-x^{n}}x^{b-1}dx,\]
which becomes the integral \(B\) for \(m=1\), \(n=2\). The form on the right does not even require \(m\) and \(n\) to be integers. I will therefore go straight to the integral
\[\varphi(b)=\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx,\tag{9}\]
where \(b\), \(\mu\), and \(\nu\) are to denote arbitrary real constants.

First, it is easy to see that we may always take \(\mu\) and \(\nu\) to be positive without restricting the generality of the integral, since we can write \(x^{\mu}(x^{-\mu}-1)\) and \(x^{\nu}(x^{-\nu}-1)\) in place of \(1-x^{\mu}\) and \(1-x^{\nu}\). If we then split \(\varphi(b)\) into two integrals of the same function, the first with limits \(0\), \(1\) and the second with limits \(1\), \(\infty\), and put \(\frac{1}{x}\) in place of \(x\) in the second integral, the latter also has limits \(0\), \(1\), and we can combine the two into
\[\varphi(b)=\int_{0}^{1}\frac{1-x^{\mu}}{1-x^{\nu}}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}.\tag{10}\]
Now by assumption \(\mu\) and \(\nu\) are positive, so within the limits of integration for \(x\), that is, when \(x\) is a positive proper fraction, the quotient \(\frac{1-x^{\mu}}{1-x^{\nu}}\) is always a positive finite number; for even at \(x=1\) the quotient takes a finite value, namely \(\frac{\mu}{\nu}\). If we denote its greatest and least values by \(M\) and \(N\), these too are finite positive numbers, and throughout the interval of integration \NFolio{E52}{7}we have \(M>\frac{1-x^{\mu}}{1-x^{\nu}}>N\), and hence, by a well-known theorem in the theory of definite integrals,
\[M\int_{0}^{1}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}>\varphi(b)>N\int_{0}^{1}(x^{b}+x^{\nu-\mu-b})\frac{dx}{x}.\]
Now the integral that occurs on either side of \(\varphi(b)\), with the factors \(M\) and \(N\), takes the values \(\frac{\nu-\mu}{b(\nu-\mu-b)}\), \(\pm\infty\), or \(-\infty\), according as \(b\) and \(\nu-\mu-b\) are both positive, or one of them is \(0\), or one is negative. It follows that only in the first case does \(\varphi(b)\) have a finite value, and a positive one at that; in every other case its value is infinite. So both \(b\) and \(\nu-\mu-b\) must be positive, which we can express by the condition \(\nu-\mu>b>0\); this also shows that \(\nu>\mu\) is necessary. If \(b=0\) or \(b=\nu-\mu\), \(\varphi(b)\) is not only infinite but also discontinuous, since \(\varphi(b)\) jumps from \(+\infty\) to \(-\infty\).

We can draw another interesting consequence from equation (10). If we put \(\nu-\mu-b\) in place of \(b\), we get directly
\[\varphi(\nu-\mu-b)=\varphi(b),\tag{11}\]
and if we then set \(b=\frac{\nu-\mu}{2}+b'\), differentiate with respect to \(b'\), and set \(b'=0\), we find \(\varphi'\left(\frac{\nu-\mu}{2}\right)=0\), where \(\varphi'(b)=\frac{d\varphi(b)}{db}\). To decide whether the value \(b=\frac{\nu-\mu}{2}\) corresponds to a maximum or minimum of \(\varphi(b)\), we have to form the second derivative \(\varphi''(b)\). This is represented by the integral
\[\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx(lx)^{2},\]
where \(lx\) denotes the natural logarithm of \(x\), and is therefore positive throughout the interval for \(b\). So \NFolio{E52}{8}\(\varphi\left(\frac{\nu-\mu}{2}\right)\) is a minimum of \(\varphi(b)\), and its only one. This minimum is therefore
\[\varphi\left(\frac{\nu}{2}-\frac{\mu}{2}\right)=\int_{0}^{\infty}\frac{x^{\frac{\mu}{2}}-x^{-\frac{\mu}{2}}}{x^{\frac{\nu}{2}}-x^{-\frac{\nu}{2}}}\frac{dx}{x}=2\int_{0}^{\infty}\frac{x^{\mu}-x^{-\mu}}{x^{\nu}-x^{-\nu}}\frac{dx}{x}.\tag{12}\]
If we apply what we have found to our case, in which we are to set \(\mu=1\), \(\nu=2\), we see that the integral \(B\) has a finite, positive value only if \(b\) is a positive proper fraction, that \(B=\varphi(b)=\varphi(1-b)\), and that it reaches a minimum
\[\varphi(\frac{1}{2})=2\int_{0}^{\infty}\frac{x-\frac{1}{x}}{xx-\frac{1}{xx}}\frac{dx}{x}=2\int_{0}^{\infty}\frac{dx}{xx+1}=\pi\tag{13}\]
at \(b=\frac{1}{2}\).

\Head{\SecMark{E52-s4}{4}4.}
I will now give the principal proofs that have so far been put forward for the value of the integral \(B\). It will be enough, however, to sketch how they proceed and to go into detail only where a more rigorous justification seems necessary.

Since \Go{en-E52-s2}{art. 2} already shows that the value of the integral \(B(m+r,n-r)\), of which \(B\) is only a special case, must follow from indefinite integration if \(r\) is a proper rational fraction, it is most natural to begin with this method. Take, then, \(b=\frac{m}{n}\), where \(m\) and \(n\) are positive integers and \(m<n\). The first thing to do with the integral
\[B=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}=\int_{0}^{\infty}\frac{x^{\frac{m}{n}-1}dx}{x+1}=n\int_{0}^{\infty}\frac{x^{m-1}dx}{x^{n}+1}\tag{14}\]
\NFolio{E52}{9}is to carry out the indefinite integration, which, as we know, requires decomposing the integrand into partial fractions. If we set \(\vartheta=e^{\frac{\pi}{n}i}\) for short, where \(i=\sqrt{-1}\), we have
\[x^{n}+1=(x-\vartheta)(x-\vartheta^{3})\ldots(x-\vartheta^{2k-1})\ldots(x-\vartheta^{2n-1});\]
if we then decompose into partial fractions with linear denominators and integrate each term, we find
\[n\int\frac{x^{m-1}dx}{x^{n}+1}=-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l(\vartheta^{2k-1}-x).\tag{15}\]

The sum on the right can also be written
\[-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l\left(\frac{\vartheta^{2k-1}}{x}-1\right)-lx\cdot\sum_{k=1}^{k=n}\vartheta^{m(2k-1)},\]
where \(\sum\vartheta^{m(2k-1)}=\vartheta^{m}\sum(\vartheta^{2m})^{k-1}=\vartheta^{m}\frac{\vartheta^{2mn}-1}{\vartheta^{2m}-1}=0\), so that we also have
\[n\int\frac{x^{m-1}dx}{x^{n}+1}=-\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l\left(\frac{\vartheta^{2k-1}}{x}-1\right).\tag{16}\]
It is important here that the sums in (15) and (16) are exactly equal, not just equal up to a constant. So if we set \(x=\infty\) in (16) and \(x=0\) in (15), the difference gives the definite integral \(B\), namely
\[\left\{\begin{aligned}&B=\sum_{k=1}^{k=n}\vartheta^{m(2k-1)}l(\vartheta^{2k-1})\\ &=\frac{\pi i}{n}\sum_{k=1}^{k=n}(2k-1)\vartheta^{m(2k-1)}=\frac{\pi}{\sin b\pi},\end{aligned}\right.\tag{17}\]
which gives us the value of \(B\) for rational \(b\). By rewriting (15) as (16), I believe I have shown in the shortest way that the sum in (15) vanishes for \(x=\infty\); as for rigor, this approach seems at least as good as those followed in most textbooks on integral calculus.

\NFolio{E52}{10}\Head{\SecMark{E52-s5}{5}5.}
A second proof is the following, which, as far as I know, is due to Schlömilch. Starting from the equation
\[B=\int_{0}^{1}\frac{x^{b-1}+x^{-b}}{x+1}dx,\]
which follows from formula (10) in \Go{en-E52-s3}{art. 3} on putting \(\mu=1\), \(\nu=2\), we expand \(\frac{1}{x+1}\) in powers of \(x\), keeping the remainder, and carry out the integrations. This gives for \(B\) the \(n\)-term series
\[\frac{1}{b}+\frac{2b}{1-bb}-\frac{2b}{4-bb}+\frac{2b}{9-bb}-\cdots+(-1)^{n}\frac{2b}{(n-1)^{2}-bb}\tag{18}\]
together with the remainder
\[\frac{(-1)^{n-1}}{n-b}+(-1)^{n}\int_{0}^{1}\frac{(x^{b-1}+x^{-b})x^{n}}{x+1}dx.\]
Reasoning much as we did in \Go{en-E52-s3}{art. 3} about the finiteness of \(\varphi(b)\), we can show that this remainder goes to zero as \(n\) increases without bound, so that \(B\) is equal to the series (18) continued indefinitely. Now if we put \(u=b\pi\) in the formula
\[\operatorname{cosec} u=\frac{1}{u}+\frac{2u}{\pi\pi-uu}-\frac{2u}{4\pi\pi-uu}+\text{ etc.},\]
which we take as known, we find at once the same value for \(B\) as in the preceding article.

\Head{\SecMark{E52-s6}{6}6.}
A third proof (due to Cauchy) rests on a theorem about what is called reversing the order of integration in double integrals. The considerations involved are very delicate, and there is often still some confusion about them, so I hope I may be allowed to go a little further back here to put this investigation on a firm footing. For that we need to go back to the foundations of the theory of definite integrals.

The definite integral is usually defined as the difference of two values of the indefinite integral that correspond to two particular \NFolio{E52}{11}values of the variable of integration; the latter are called the limits of the integral. Simple as this definition may seem, it falls far short of meeting the more rigorous demands that must always be made when we are laying the foundation for a whole theory. The chief reason for rejecting it is that it does not rest directly on the function actually given, but assumes another function as an intermediary, namely the indefinite integral. This is a drawback in more than one way. First, the existence of the definite integral is not evident until that of the indefinite integral has been established. But even supposing this can be done in general, there remains the question whether, under this definition, the definite integral really deserves to be called definite, that is, whether it depends only on the given function and the limits. It has already been shown more than once that this is by no means the case, and there are known cases in which this definition leads to ambiguities that cannot be resolved at all by this approach alone. I now hope to show that the definite integral as understood under this definition is \Sp{in every case} every bit as indefinite as the so-called indefinite integral.

The definition above already gives rise to doubts when the known methods do not allow us to express the indefinite integral; it does so to a far greater degree when there are several, indeed infinitely many, functions whose differential is the given function. It can, of course, be proved rigorously that these functions can differ only by what are called constants, and this is just what the definition above rests on: it tacitly assumes that the constant difference between such functions really stays the same for all values of the variable. But that is just what is by no means necessary. We can instead imagine this constant taking different values on different finite intervals of the variable \(x\), while on each one the derivative of \(f(x)+C\) will still be the same function \(f'(x)\), provided that \(C\) does not change its value continuously with \(x\), since then \(C\) would no longer be a constant. This is particularly clear geometrically if we take \(f(x)\) to be the ordinate of a curve: we can shift any pieces of this curve parallel to the axis of ordinates \NFolio{E52}{12}without changing \(f'(x)\). In other words, the first derivative of a function tells us nothing whatever about its continuity. Such discontinuities can also be represented analytically, notably with the help of Fourier integrals, but more simply still by quite elementary means.

Given the ambiguity in the sign of every square root, it is essential always to use a fixed symbol to denote just one of the roots. Thus it has been agreed that \(\sqrt{x}\) is always to mean the positive square root of \(x\). The need for this is especially clear when a radical is replaced by another expression, such as the binomial series, which in any case always represents only \Sp{one} root. With this understood, it is easy to form an expression that does not vary continuously with \(x\) and is therefore a constant, yet takes different values on different intervals. One such expression is \(C\frac{x-c}{\sqrt{(x-c)^{2}}}\), which is equal to \(+C\) or \(-C\) according as \(x\) is taken greater or less than \(c\). Differentiation of course gives
\[\frac{d\left(C\frac{x-c}{\sqrt{(x-c)^{2}}}\right)}{dx}=C\frac{\sqrt{(x-c)^{2}}-(x-c)\frac{x-c}{\sqrt{(x-c)^{2}}}}{(x-c)^{2}}=0,\]
and hence also
\[\frac{d}{dx}\left(f(x)+C\frac{x-c}{\sqrt{(x-c)^{2}}}\right)=\frac{df(x)}{dx}=f'(x).\]
So if we were to apply the above definition of the definite integral, the indefinite integral
\[\int f'(x)dx=f(x)+C\frac{x-c}{\sqrt{(x-c)^{2}}}\]
would have to give us the definite integral
\[\int_{a}^{b}f'(x)dx=f(b)-f(a)+C\frac{b-c}{\sqrt{(b-c)^{2}}}-C\frac{a-c}{\sqrt{(a-c)^{2}}}.\]
Taking \(a<c<b\) here, we find that the last two terms add up to \(2C\), so that the definite integral still contains an entirely arbitrary constant.

\NFolio{E52}{13}That, I think, shows why this definition of the definite integral will not do, and we turn now to another that starts directly from the given quantities. Under this definition the definite integral is the sum of all the infinitely small values of the given differential as we let the variable \(x\) run continuously through all the values between the given limits of the integral. At least this definition admits no ambiguities other than those that already lie in the nature of the given function. It can also be shown that it always agrees with the first definition provided only that the indefinite integral is chosen so that it has no discontinuity within the interval of integration. For the sum that makes up the integral under the second definition is then exactly the sum of all the infinitely small increments of the indefinite integral \(f(x)\) as \(x\) runs continuously through the interval from \(a\) to \(b\). But if \(f(x)\) is discontinuous at some place \(c\) between \(a\) and \(b\), we can imagine substituting a continuous function \(f_1(x)\) whose differential is also \(f'(x)dx\). Then the definite integral is \(=f_1(b)-f_1(a)\), and this difference differs from \(f(b)-f(a)\) only by the amount of the jump that \(f(x)\) makes at \(x=c\). Thus we have
\[\int_{a}^{b}f'(x)dx=f(b)-f(a)+\lim(f(c-\delta)-f(c+\varepsilon)),\]
where \(\delta\) and \(\varepsilon\) are infinitely small quantities with the same sign as \((b-a)\); and in place of this equation we can also write
\[\int_{a}^{b}f'(x)dx=\lim\left(\int_{a}^{c-\delta}f'(x)dx+\int_{c+\varepsilon}^{b}f'(x)dx\right).\]

\Head{\SecMark{E52-s7}{7}7.}
The considerations we have just gone through are especially important for definite integrals that contain another variable, that is, for integrals of the form
\[\int_{a}^{b}f(x,\xi)dx,\]
\NFolio{E52}{14}where \(\xi\) denotes a variable independent of \(x\). It can happen that the indefinite integral, although generally continuous for all values of \(x\), loses that property when we give \(\xi\) a particular value. This has to be borne in mind especially when we treat the definite integral as a function of \(\xi\) and integrate it a second time with respect to \(\xi\), between limits that include the particular value of \(\xi\) at which the indefinite integral with respect to \(x\) becomes discontinuous. If \(\alpha\), \(\beta\) are these limits and \(c\) and \(\gamma\) are the values of \(x\) and \(\xi\) for which the integral with respect to \(x\) becomes discontinuous, then by the preceding article we must set
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{b}f(x,\xi)dx=\lim\int_{\alpha}^{\beta}d\xi\int_{a}^{c-\varepsilon}f(x,\xi)dx+\int_{\alpha}^{\beta}d\xi\int_{c+\varepsilon}^{b}f(x,\xi)dx,\tag{19}\]
for the integration with respect to \(x\) must first be carried out in a way that remains valid for all values of \(\xi\) that come into the second integration. I have given this formula to counter a mistaken interpretation of a theorem about reversing the order of integration in double integrals. In a double integral of this kind we can interchange the order, setting
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{b}f(x,\xi)dx=\int_{a}^{b}dx\int_{\alpha}^{\beta}f(x,\xi)d\xi,\tag{20}\]
if \(f(x,\xi)\) remains finite and continuous for all values of \(x\) and \(\xi\) within the limits of integration. But if \(f(x,\xi)\) is discontinuous for \(x=c\), \(\xi=\gamma\), we can still set
\[\int_{\alpha}^{\beta}d\xi\int_{a}^{c-\varepsilon}f(x,\xi)dx+\int_{\alpha}^{\beta}d\xi\int_{c+\varepsilon}^{b}f(x,\xi)dx=\int_{a}^{c-\varepsilon}dx\int_{\alpha}^{\beta}f(x,\xi)d\xi+\int_{c+\varepsilon}^{b}dx\int_{\alpha}^{\beta}f(x,\xi)d\xi.\]
If we denote the indefinite integrals with respect to \(x\) and \(\xi\) by \(F(x,\xi)\) and \(\varphi(x,\xi)\), respectively, and assume that they are continuous between the limits of the individual integrals, the last equation becomes
\[\begin{aligned}&\int_{\alpha}^{\beta}[F(b,\xi)-F(a,\xi)]d\xi-\int_{\alpha}^{\beta}[F(c+\varepsilon,\xi)-F(c-\varepsilon,\xi)]d\xi\\ &=\int_{a}^{c-\varepsilon}[\varphi(x,\beta)-\varphi(x,\alpha)]dx+\int_{c+\varepsilon}^{b}[\varphi(x,\beta)-\varphi(x,\alpha)]dx;\end{aligned}\]
\NFolio{E52}{15}and if we now let \(\varepsilon\) go to zero, we get
\[\left\{\begin{gathered}\int_{\alpha}^{\beta}[F(b,\xi)-F(a,\xi)]d\xi-\lim\int_{\alpha}^{\beta}[F(c+\varepsilon,\xi)-F(c-\varepsilon,\xi)]d\xi\\ =\int_{a}^{b}[\varphi(x,\beta)-\varphi(x,\alpha)]dx.\end{gathered}\right.\tag{21}\]
This formula is usually understood to mean that the second term on the left gives the difference between the two double integrals in (20). But what was said at the start of this article makes it clear that this is not right: only the two terms on the left taken together represent the double integral on the left in (20). This does not, however, affect the correctness of equation (21), and it is on just this equation that Cauchy's proof rests. For if we take
\[f(x,\xi)=if'(x+\xi i),\]
where \(i=\sqrt{-1}\) and \(f'(z)=\frac{df(z)}{dz}\), we get
\[F(x,\xi)=if(x+\xi i)\text{ and }\varphi(x,\xi)=f(x+\xi i),\]
and equation (21) becomes
\[\left\{\begin{gathered}i\int_{\alpha}^{\beta}[f(b+\xi i)-f(a+\xi i)]d\xi\\ -i\lim\int_{\alpha}^{\beta}[f(c+\varepsilon+\xi i)-f(c-\varepsilon+\xi i)]d\xi\\ =\int_{a}^{b}[f(x+\beta i)-f(x+\alpha i)]dx.\end{gathered}\right.\tag{22}\]
If we introduce a new variable \(\eta\) in the second term on the left by the equation \(\xi=\gamma+\varepsilon\eta\), where by assumption \(\alpha<\gamma<\beta\), and set
\[f(z)=\frac{F(z)}{z-c-\gamma i},\tag{23}\]
it is easy to find
\[i\lim\int_{\alpha}^{\beta}[f(c+\varepsilon+\xi i)-f(c-\varepsilon+\xi i)]d\xi=2\pi iF(c+\gamma i).\tag{24}\]

\NFolio{E52}{16}\Head{\SecMark{E52-s8}{8}8.}
Cauchy deduced the value of the integral \(B\) from the formulas just developed, but in a way that at certain points seems badly in need of more rigorous justification. It goes as follows. If the function \(f(z)\) is such that \(f(\pm\infty+\xi i)=0\) for every value of \(\xi\) and \(f(x+\infty i)=0\) for every value of \(x\), then from equations (22), (23), and (24), on setting \(\alpha=0\), \(\beta=\infty\), \(a=-\infty\), \(b=\infty\), we find
\[\int_{-\infty}^{+\infty}f(x)dx=2\pi iF(c+\gamma i),\tag{25}\]
where \(\gamma\) must now be positive by the condition \(\alpha<\gamma<\beta\). If we now set \(f(z)=\frac{(-zi)^{\mu-1}}{zz+1}\), where \(\mu\) is a number between \(0\) and \(2\) (no reason is given), then the conditions \(f(\pm\infty+\xi i)=0\) and \(f(x+\infty i)=0\) are satisfied. The values of \(x\) and \(\xi\) that make \(f(x+\xi i)\) infinite are \(c=0\), \(\gamma=1\). We therefore have
\[F(z)=(z-i)\frac{(-zi)^{\mu-1}}{zz+1};\quad F(c+\gamma i)=F(i)=\frac{1}{2i},\]
and hence
\[\int_{-\infty}^{+\infty}\frac{(-xi)^{\mu-1}}{xx+1}dx=\pi.\tag{26}\]
If we split this integral into two others with limits \(0\), \(\infty\) and \(-\infty\), \(0\), and put \((-x)\) in place of \(x\) in the second, we find
\[\int_{0}^{\infty}\frac{x^{\mu-1}dx}{xx+1}=\frac{\pi}{(+i)^{\mu-1}+(-i)^{\mu-1}}=\frac{\pi}{2\cos(\mu-1)\frac{\pi}{2}}=\frac{\pi}{2\sin\mu\frac{\pi}{2}}.\]
Here we need only put \(x\) in place of \(xx\) and set \(\mu=2b\) (where \(b\) lies between \(0\) and \(1\) if \(0<\mu<2\)) to recover equation (17).

What seems not quite rigorous to me here, in particular, is the derivation of equation (25). Though the conditions \(f(\pm\infty+\xi i)=0\), \(f(x+\infty i)=0\) are satisfied for every \(\mu\) between \(0\) and \(2\) (in fact, all that is needed for this is \NFolio{E52}{17}\(\mu<3\), so that \(\mu\) may be negative as well), the vanishing of the integrand does not, as is well known, always entail the vanishing of the integral, especially when one of the limits is infinite. I will therefore try in the following account to settle these doubts and at the same time to prove that \(\mu\) must lie between the limits \(0\) and \(2\).

If in equation (22) we set \(\alpha=0\), \(b=\beta=-a=k\), then, using equation (24), we get
\[\begin{gathered}i\int_{0}^{k}[f(k+\xi i)-f(-k+\xi i)]d\xi-2\pi iF(c+\gamma i)\\ =\int_{-k}^{+k}f(x+ki)dx-\int_{-k}^{+k}f(x)dx,\end{gathered}\]
and if we put \(\xi=k\eta\) in the first integral and \(x=ky\) in the second, we get
\[\begin{gathered}i\int_{0}^{1}[f(k(1+\eta i))-f(-k(1-\eta i))]kd\eta-2\pi iF(c+\gamma i)\\ =\int_{-1}^{+1}f(k(y+i))kdy-\int_{-k}^{+k}f(x)dx.\end{gathered}\]
Now if the integrands vanish as \(k\) increases without bound, and do so for every value of the variables, then the integrals themselves become zero. In our case we have
\[kf(k(1+\eta i))=(-i)^{\mu-1}\frac{k^{\mu}(1+\eta i)^{\mu-1}}{kk(1+\eta i)^{2}+1},\]
and similar expressions for the other functions. For these expressions to vanish as \(k\) increases without bound, it is necessary that \(\mu<2\), which still does not rule out negative values of \(\mu\). In any case, under this assumption we get equation (25). But it is clear from the course of the proof in the preceding article that if there are several pairs of values like \(c\) and \(\gamma\) for which \(f(x,\xi)\) becomes infinite, we have to take the sum of the corresponding expressions in equation (25) (with just the qualification that if \(\gamma=\alpha\), we must put \(\pi iF(c+\gamma i)\) in place of \(2\pi iF(c+\gamma i)\) in equation (24)). Now in our case \(f(x,\xi)=if'(x+\xi i)\), and our choice of \(f(z)\) above gives
\[f'(z)=(-i)^{\mu-1}\frac{(\mu-3)z^{\mu}+(\mu-1)z^{\mu-2}}{(zz+1)^{2}}.\]
\NFolio{E52}{18}We have to find the complex values of \(z\) that make this function infinite. We get the first of these from the equation \(zz+1=0\), which gives the two pairs \((c=0,\gamma=1)\) and \((c=0,\gamma=-1)\). The first has already been dealt with above; the second must be excluded because this \(\gamma\) does not satisfy the condition \(\alpha<\gamma<\beta\). But if, as we have just seen, \(\mu<2\) is necessary, then \((c=0,\gamma=0)\) is another such pair, so we would still have to make the correction \(\pi iF(0)\), where \(F(z)=(z-c-\gamma i)f(z)\), and therefore in this case
\[F(z)=(-i)^{\mu-1}\frac{z^{\mu}}{zz+1}.\]
Now at \(z=0\), \(F(z)\) is either infinite or zero, according as \(\mu\) is negative or positive. If the value of the integral in (25) is to be finite, we must therefore take the latter case, and then there is no longer a correction to add in (26), since \(F(0)=0\). This argument therefore restricts the validity of equation (26), from which the value of the integral \(B\) follows immediately, to the condition \(0<\mu<2\) or \(0<b<1\).

\Head{\SecMark{E52-s9}{9}9.}
Finally, a proof substantially different from those given so far is also contained in the paper “Disquisitiones generales circa seriem infinitam etc. Auctore C. F. Gauss.”\Qm{1}\Qt{1}{“General Investigations on the Infinite Series \(1+\ldots\), by C. F. Gauss.” The series is the hypergeometric one.} The whole plan of that paper makes it impossible to present the proof here, however: the foundations on which it rests yield a complete theory of the Eulerian integrals at a stroke, but for that very reason they are too substantial to develop here for this one purpose alone.

To these proofs I will now add one that, as far as I know, is new. It needs little preparation and stays throughout within integral calculus, though the method itself is hardly new: it comes down to reducing the problem to integrating a second-order differential equation. In the equation
\[BB=\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}\int_{0}^{\infty}\frac{y^{b-1}dy}{y+1}=\int_{0}^{\infty}\frac{dx}{x+1}\int_{0}^{\infty}\frac{(xy)^{b-1}}{y+1}dy\]
\NFolio{E52}{19}put \(y=\frac{z}{x}\), \(dy=\frac{dz}{x}\), then reverse the order of integration and carry out the integration with respect to \(x\). It is easy to find
\[BB=\int_{0}^{\infty}\frac{z^{b-1}lz}{z-1}dz=\frac{d}{db}\int_{0}^{\infty}\frac{z^{b-1}dz}{z-1}.\tag{27}\]
Indefinite integration with respect to \(b\) therefore gives
\[\int BBdb=\int_{0}^{\infty}\frac{z^{b-1}dz}{z-1},\]
where the integral on the right differs from the integral \(B\) only in the form of the denominator. It is easy to see in advance that we will get the integral \(B\) back if we treat the integral we have just found in the same way. In fact, we find
\[B\int BBdb=\int_{0}^{\infty}\frac{dz}{z-1}\int_{0}^{\infty}\frac{(zy)^{b-1}}{y+1}dy,\]
and if we put \(y=\frac{x}{z}\), \(dy=\frac{dx}{z}\), then, following \Go{en-E52-s6}{arts. 6} and 7, split the integral with respect to \(z\) into two integrals with limits \(0\), \(1-\delta\) and \(1+\varepsilon\), \(\infty\), reverse the order of integration, and carry out the integration with respect to \(z\), we get
\[B\int BBdb=\int_{0}^{\infty}\frac{x^{b-1}lx}{x+1}dx+\lim\int_{0}^{\infty}\frac{x^{b-1}dx}{x+1}l\left(\frac{\delta}{\varepsilon}\right).\]
Now \(\lim l\left(\frac{\delta}{\varepsilon}\right)\) is admittedly undetermined, but in any event it does not depend on \(x\) or \(b\), and we may call it \(k\). The last equation then gives
\[B\int BBdb=\frac{dB}{db}+kB,\]
or, if we bear in mind that the integral on the left already contains an arbitrary constant,
\[B\int BBdb=\frac{dB}{db},\tag{28}\]
\NFolio{E52}{20}from which, by dividing by \(B\) and differentiating with respect to \(b\), we get the second-order differential equation
\[BB=\frac{1}{B}\frac{ddB}{db^{2}}-\frac{1}{BB}\left(\frac{dB}{db}\right)^{2}.\]
It has the peculiarity that the independent variable \(b\) does not occur, so, as is well known, it can be reduced to a first-order differential equation by introducing the first derivative as a new variable. Denoting it by \(B'\), we have
\[\frac{dB}{db}=B',\quad \frac{ddB}{db^{2}}=\frac{dB'}{db}=\frac{B'dB'}{dB},\]
and when we make these transformations in the differential equation above, it becomes
\[BB=\frac{B'dB'}{BdB}-\frac{B'B'}{BB}\]
or
\[d(BB)=\frac{BBd(B'B')-B'B'd(BB)}{(BB)^{2}}=d\frac{B'B'}{BB},\]
whose integral is
\[BB=cc+\frac{B'B'}{BB}=cc+\frac{1}{BB}\left(\frac{dB}{db}\right)^{2}.\]
To determine the constant we now need to know two properties of the integral. We take these from \Go{en-E52-s3}{art. 3}, where it was shown that \(B\) reaches a minimum \(=\pi\) at \(b=\frac{1}{2}\). Since at the same time \(\frac{dB}{db}=0\), we find at once that \(cc=\pi\pi\). We then get
\[\pm db=\frac{dB}{B\sqrt{(BB-\pi\pi)}}=\frac{1}{\pi}\frac{-d\frac{\pi}{B}}{\sqrt{\left(1-\frac{\pi\pi}{BB}\right)}},\]
and hence by integration
\[\pm(b+c)=\frac{1}{\pi}\operatorname{arc\,cos}\frac{\pi}{B},\quad B=\frac{\pi}{\cos(b+c)\pi}.\]
Since \(B\) takes the value \(\pi\) at \(b=\frac{1}{2}\), we must have
\[\cos(\frac{1}{2}+c)\pi=-\sin c\pi=1,\quad \cos c\pi=0.\]
\NFolio{E52}{21}It follows that
\[\cos(b+c)\pi=\cos b\pi \cos c\pi-\sin b\pi \sin c\pi=\sin b\pi,\]
which gives us \(B=\frac{\pi}{\sin b\pi}\) once again.

\Head{\SecMark{E52-s10}{10}10.}
Since the proof given in the preceding article still falls short of full rigor, especially in the part played by the integral \(\int_{0}^{\infty}\frac{x^{b-1}dx}{x-1}\), it seems not out of place to follow it here with a modification that avoids indefinite integration with respect to \(b\) altogether. Since equation (28) can also be written
\[\int BBdb=\frac{dlB}{db},\]
we might expect that working out the expression on the right would also lead to the answer. Since \(B=\Gamma(b)\Gamma(1-b)\), we need only find an integral for \(\frac{dl\Gamma(\mu)}{d\mu}\), which, as we know, can be done as follows. From the definition of \(\Gamma(\mu)\) we have
\[\frac{d\Gamma(\mu)}{d\mu}=\int_{0}^{\infty}x^{\mu-1}e^{-x}dxlx.\]
For \(lx\) we substitute the integral
\[lx=\int_{0}^{\infty}\frac{e^{-z}-e^{-zx}}{z}dz,\]
which follows from the integral \(\int_{0}^{1}y^{x-1}dy=\frac{1}{x}\) by integrating with respect to \(x\) between the limits \(1\) and \(x\) and substituting \(e^{-z}\) for \(y\). By reversing the order of integration and using equation (3) we then find very easily that
\[\frac{dl\Gamma(\mu)}{d\mu}=\int_{0}^{\infty}\frac{dz}{z}\left(e^{-z}-\frac{1}{(z+1)^{\mu}}\right).\]
\NFolio{E52}{22}If we put \(b\) and \((1-b)\) in place of \(\mu\) here, we get
\[\frac{dlB}{db}=\int_{0}^{\infty}\frac{dz}{z}\left(\frac{1}{(z+1)^{1-b}}-\frac{1}{(z+1)^{b}}\right),\]
and if we set \(z=x-1\) or \(z=\frac{1}{x}-1\) here,
\[\frac{dlB}{db}=\int_{1}^{\infty}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x}=\int_{0}^{1}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x},\]
so that we also have
\[2\frac{dlB}{db}=\int_{0}^{\infty}\frac{x^{b}-x^{1-b}}{x-1}\frac{dx}{x}.\]
On comparing this with equation (27) we see at once that
\[2\frac{dlB}{db}=\int_{1-b}^{b}BBdb=2\int_{\frac{1}{2}}^{b}BBdb,\tag{29}\]
since by \Go{en-E52-s3}{art. 3}, \(B\) takes the same values for \(b=\frac{1}{2}+b'\) and \(b=\frac{1}{2}-b'\). Differentiating this equation with respect to \(b\) gives us again the differential equation treated in the preceding article.

\Head{\SecMark{E52-s11}{11}11.}
Now that the proofs we have given have put the correctness of the equation
\[B(r,1-r)=\int_{0}^{\infty}\frac{x^{r-1}dx}{x+1}=\frac{\pi}{\sin r\pi},\]
where \(r\) denotes a positive proper fraction, beyond doubt, it follows immediately from \Go{en-E52-s2}{art. 2} that the Eulerian integrals of the first kind whose two arguments have a positive integer as their sum can indeed be expressed. We find
\[\left\{\begin{gathered}B(m+r,n-r)\\ =\frac{(m+r-1)\cdots(1+r)r\cdot(n-1-r)\cdots(2-r)(1-r)}{(m+n-1)(m+n-2)\cdots 2\cdot 1}\frac{\pi}{\sin r\pi}.\end{gathered}\right.\tag{30}\]
\NFolio{E52}{23}We can also reason back from this to an important result about the Eulerian integrals of the second kind. For if we set \(m=0\), \(n=1\), \(r=\frac{1}{2}\), we find
\[\Gamma\left(\frac{1}{2}\right)=\int_{0}^{\infty}e^{-x}\frac{dx}{\sqrt{x}}=2\int_{0}^{\infty}e^{-xx}dx=\sqrt{\pi},\tag{31}\]
and hence, by equation (4),
\[\Gamma\left(n+\frac{1}{2}\right)=(2n-1)(2n-3)\ldots 5.3.1\frac{\sqrt{\pi}}{2^{n}}.\tag{32}\]

\Head{\SecMark{E52-s12}{12}12.}
Now that \Go{en-E52-s2}{arts. 2} and 11 have brought together the cases in which the Eulerian integrals of both kinds can be expressed without the help of new functions, I will end by returning once more to the integral \(B\) to work out a few more of its relations to other integrals. Among the different forms in which it occurs, the following two,
\[\int_{-\infty}^{+\infty}\frac{e^{(2b-1)z}+e^{-(2b-1)z}}{e^{z}+e^{-z}}dz\text{ and }2\int_{0}^{\frac{\pi}{2}}(\operatorname{tg}\varphi)^{2b-1}d\varphi=2\int_{0}^{\frac{\pi}{2}}(\operatorname{tg}\varphi)^{1-2b}d\varphi,\]
are quite interesting; more important, though, are the generalizations we get by introducing new constants. One of these is the integral
\[\int_{0}^{\infty}\frac{x^{b-1}dx}{x+c}=\frac{\pi c^{b-1}}{\sin b\pi},\tag{33}\]
in which \(c\) must be positive. It can be shown afterward, however, that \(c\) may also be imaginary. For if we multiply the numerator and denominator of the function \(\frac{x^{b-1}}{x\pm i}\) by \((x\mp i)\), the corresponding integral splits into two others that can be reduced to the integral \(B\) by the substitution \(xx=y\), and so we find that equation (33) holds for imaginary \(c\). By differentiating and integrating with respect to \(c\) we can then derive a number of other integrals.

\NFolio{E52}{24}If \(c_1\), \(c_2\), \ldots, \(c_n\) are distinct positive or imaginary constants, and if \(0<b<n\) and
\[f(x)=(x+c_1)(x+c_2)\ldots(x+c_n),\quad f'(x)=\frac{df(x)}{dx},\]
then we also find
\[\int_{0}^{\infty}\frac{x^{b-1}dx}{f(x)}=\frac{\pi}{\sin b\pi}\sum_{k=1}^{k=n}\frac{c_k^{b-1}}{f'(-c_k)}\tag{34}\]
by decomposing \(\frac{x^{\beta}}{f(x)}\) into partial fractions, where \(\beta\) denotes the greatest integer not exceeding \(b\).

Another advantage of the proof given in \Go{en-E52-s10}{art. 10} is that it directly shows how to find a related class of integrals. For it follows at once from equations (27) and (29) that
\[\int_{0}^{\infty}\frac{x^{b}-x^{\frac{1}{2}}}{1-x}\frac{dx}{x}=\pi \cot b\pi,\]
and hence also that
\[\int_{0}^{\infty}\frac{x^{a}-x^{b}}{1-x}\frac{dx}{x}=\pi(\cot a\pi-\cot b\pi).\tag{35}\]
This also gives us the integral denoted by \(\varphi(b)\) in \Go{en-E52-s3}{art. 3},
\[\begin{gathered}\int_{0}^{\infty}\frac{1-x^{\mu}}{1-x^{\nu}}x^{b-1}dx=\frac{1}{\nu}\int_{0}^{\infty}\frac{x^{\frac{b}{\nu}}-x^{\frac{\mu+b}{\nu}}}{1-x}\frac{dx}{x}\\ =\frac{\pi}{\nu}\frac{\sin\frac{\mu\pi}{\nu}}{\sin\frac{b\pi}{\nu}\sin\frac{(\mu+b)\pi}{\nu}}=\frac{2\pi}{\nu}\frac{\sin\frac{\mu\pi}{\nu}}{\cos\frac{\mu\pi}{\nu}-\cos\frac{(\mu+2b)\pi}{\nu}},\end{gathered}\]
and its minimum
\[\int_{0}^{\infty}\frac{x^{\frac{\mu}{2}}-x^{-\frac{\mu}{2}}}{x^{\frac{\nu}{2}}-x^{-\frac{\nu}{2}}}\frac{dx}{x}=\frac{2\pi}{\nu}\operatorname{tg}\frac{\mu\pi}{2\nu}.\]

\NFolio{E52}{25}Most of the integrals that belong here can be found at the beginning of the fourth section of the “Sammlung von Integraltafeln” (Berlin 1849), which Minding edited at the request of the Prussian ministry. This may be the place to point out and correct a few errors in it. By decomposing \(\frac{1}{(x-1)(x+c)}\) into partial fractions and using the formulas of this article, we readily find
\[\int_{0}^{\infty}\frac{x^{a}-1}{(x-1)(x+c)}dx=\frac{\pi}{c+1}\left(\frac{c^{a}-\cos a\pi}{\sin a\pi}-\frac{lc}{\pi}\right).\]
This equation holds for positive and negative proper fractions \(a\), as we can easily see by writing \(\frac{1}{x}\) and \(\frac{1}{c}\) in place of \(x\) and \(c\). If we differentiate with respect to \(a\) and then set \(a=0\), we get a number of integrals that are given incorrectly in those tables. To make these tiresome differentiations as easy as possible, we can use the following trick. If we set
\[\frac{lc}{\pi}+\frac{c+1}{\pi}\int_{0}^{\infty}\frac{x^{a}-1}{(x-1)(x+c)}dx=\frac{c^{a}-\cos a\pi}{\sin a\pi}=J,\quad \frac{d^{n}J}{da^{n}}=\overset{n}{J},\]
then for \(a=0\) we get
\[\int_{0}^{\infty}\frac{(lx)^{n}dx}{(x-1)(x+c)}=\frac{\pi}{c+1}\overset{n}{J}_{0}.\]
But it is easy to find
\[\begin{gathered}J\pi^{n}\sin\left(a+\frac{n}{2}\right)\pi+n\overset{1}{J}\pi^{n-1}\sin\left(a+\frac{n-1}{2}\right)\pi+\cdots\\ \cdots+n\overset{n-1}{J}\pi \sin(a+\frac{1}{2})\pi+\overset{n}{J}\sin a\pi\\ =\frac{d^{n}(J \sin a\pi)}{da^{n}}=c^{a}(lc)^{n}-\pi^{n}\cos\left(a+\frac{n}{2}\right)\pi,\end{gathered}\]
\NFolio{E52}{26}and for \(a=0\) we get recurrence formulas for the \(J_0\) with even indices and those with odd indices. This gives
\[\begin{gathered}\int_{0}^{\infty}\frac{lxdx}{(x-1)(x+c)}=\frac{(lc)^{2}+\pi\pi}{2(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{2}dx}{(x-1)(x+c)}=\frac{lc((lc)^{2}+\pi\pi)}{3(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{3}dx}{(x-1)(x+c)}=\frac{((lc)^{2}+\pi\pi)^{2}}{4(c+1)},\\ \int_{0}^{\infty}\frac{(lx)^{4}dx}{(x-1)(x+c)}=\frac{lc((lc)^{2}+\pi\pi)(3(lc)^{2}+7\pi\pi)}{5(c+1)\cdot 3},\\ \int_{0}^{\infty}\frac{(lx)^{5}dx}{(x-1)(x+c)}=\frac{((lc)^{2}+\pi\pi)^{2}((lc)^{2}+3\pi\pi)}{6(c+1)},\end{gathered}\]
whereas those tables give the divisors \(1\cdot 2\), \(1\cdot 2\cdot 3\), \(1\cdot 2\cdot 3\cdot 4\), \(1\cdot 2\cdot 3\cdot 4\cdot 5\), \(1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\) in place of the divisors \(2\), \(3\), \(4\), \(5\), \(6\).

\UnitStart{E53}{1}{1853. An Eulerian Integral}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~45 (1853), pp.~370--374}
\NFolio{E53}{370}\ChapTitle{On an Eulerian Integral.}
\Center{(By Dedekind, Ph.D., of Braunschweig.)}
The functions \(\Pi\) and \(\Gamma\) introduced into analysis by Gauss and Legendre are, as is well known, related in such a way that \(\Gamma(a)\) is identical with \(\Pi(a-1)\) as long as \(a\) has a positive value. For negative \(a\), \(\Gamma(a)\) is always infinite, while \(\Pi(a-1)\) remains a well-defined function and becomes infinite and discontinuous only when \(a\) takes one of the values \(0\), \(-1\), \(-2\), and so on. The function \(\Pi\) is defined as an infinite product, \(\Gamma\) as a definite integral. The first definition is unquestionably more comprehensive and gives a deeper insight into the true nature of these functions. For integral calculus, however, it is important to develop an independent theory of these functions without the help of those expansions into infinite products and series. In fact, this has gradually been achieved in full, particularly since Dirichlet (in vol. 15 of this journal) gave so elegant a proof of Gauss's famous multiplication theorem. That paper also uses the theorem
\[\Pi(a-1).\Pi(-a)=\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}=\frac{\pi}{\sin a\pi},\]
for which various mathematicians have given very different proofs, though nearly all make their way through expansions into infinite series. In my inaugural dissertation (Über die Elemente der Theorie der Eulerschen Integrale), printed at Easter 1852, I brought together the principal proofs. I also added a new route there, one that stays entirely within the domain of definite integrals, but to which I could give full rigor only by taking as known the way this integral arises from multiplying \(\Pi(a-1)\) and \(\Pi(-a)\), and the expression for \(\frac{d\log\Pi(a)}{da}\). What follows is a proof based on exactly the same idea but quite independent of other theories, drawing only on the most general theorems on definite integrals.

\NFolio{E53}{371}First we need to recall a lemma that we will use several times later. It is well known that
\[\int\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log\left(\frac{\alpha w+\beta}{\alpha' w+\beta'}\right)}{\alpha\beta'-\alpha'\beta},\]
where the logarithms are hyperbolic. Now if \(\frac{\beta}{\alpha}\) and \(\frac{\beta'}{\alpha'}\) are positive quantities, it follows that
\[\int_{0}^{\infty}\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log\frac{\alpha\beta'}{\alpha'\beta}}{\alpha\beta'-\alpha'\beta},\]
or, if the logarithm is always taken of the absolute value alone,
\[\int_{0}^{\infty}\frac{dw}{(\alpha w+\beta)(\alpha' w+\beta')}=\frac{\log(\alpha\beta')-\log(\alpha'\beta)}{\alpha\beta'-\alpha'\beta}.\tag{1.}\]
This equation holds even when \(\frac{\alpha}{\beta}=\frac{\alpha'}{\beta'}\), if we treat the value that takes the form \(\frac{0}{0}\) according to the rules of differential calculus.

Let us turn now to the subject itself. First, it is easy to see that the given integral
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}=A=\varphi(a)\tag{2.}\]
has a finite value, and a positive one at that, only if \(a\) is a positive proper fraction. For if we split the integral into two others with limits \(0\), \(1\) and \(1\), \(\infty\), and write \(\frac{1}{x}\) in place of \(x\) in the latter, we find
\[A=\int_{0}^{1}\frac{x^{a-1}+x^{-a}}{x+1}dx.\tag{3.}\]
Now since \(\frac{1}{x+1}\) lies between the limits \(1\) and \(\frac{1}{2}\) throughout the interval of integration, \(A\) also lies between the limits
\[\int_{0}^{1}(x^{a-1}+x^{-a})dx\text{ and }\frac{1}{2}\int_{0}^{1}(x^{a-1}+x^{-a})dx.\]
But this integral has a finite and positive value, \(=\frac{1}{a(1-a)}\), only if \(a\) is a positive proper fraction. The same condition is therefore necessary for the integral \(A\) to be finite.

\NFolio{E53}{372}Further, equation (3.) gives us directly the theorem
\[\varphi(a)=\varphi(1-a).\tag{4.}\]
If we differentiate this equation with respect to \(a\) and then set \(a=\frac{1}{2}\), we find
\[\varphi'(\frac{1}{2})=0.\tag{5.}\]
Moreover, as is easy to see, \(\varphi''(\frac{1}{2})\) is positive, so \(\varphi(a)\) reaches a minimum value
\[\varphi(\frac{1}{2})=\int_{0}^{\infty}\frac{x^{-\frac{1}{2}}dx}{x+1}=2\int_{0}^{\infty}\frac{d(\sqrt{x})}{1+(\sqrt{x})^{2}}=\pi\tag{6.}\]
at \(a=\frac{1}{2}\).

If \(w\) denotes a positive quantity, we find, by writing \(\frac{x}{w}\) in place of \(x\) in equation (2.),
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+w}=Aw^{a-1},\tag{7.}\]
and by putting \(\frac{1}{w}\) in place of \(w\),
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{xw+1}=Aw^{-a}.\tag{8.}\]

If we multiply equation (7.) by \(\frac{dw}{w+1}\), integrate with respect to \(w\) from \(0\) to \(\infty\), and recall that, by lemma (1.),
\[\int_{0}^{\infty}\frac{dw}{(w+1)(w+x)}=\frac{\log x}{x-1},\]
we get
\[AA=\int_{0}^{\infty}\frac{x^{a-1}dx}{x-1}\log x.\]
Integrating now with respect to \(a\) from \((1-a)\) to \(a\), we get
\[\int_{1-a}^{a}AAda=\int_{0}^{\infty}\frac{x^{a-1}-x^{-a}}{x-1}dx=\int_{0}^{\infty}\frac{w^{a-1}-w^{-a}}{w-1}dw.\]
Subtracting equation (8.) from (7.), we readily find
\[A\frac{w^{a-1}-w^{-a}}{w-1}=\int_{0}^{\infty}\frac{x^{a-1}(x-1)}{(xw+1)(w+x)}dx.\]
If we then integrate between the limits \(w=0\) and \(w=\infty\) and \NFolio{E53}{373}recall that
\[\int_{0}^{\infty}\frac{dw}{(xw+1)(w+x)}=\frac{2\log x}{xx-1},\]
it follows at once that
\[A\int_{1-a}^{a}AAda=A\int_{0}^{\infty}\frac{w^{a-1}-w^{-a}}{w-1}dw=2\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}\log x.\]

Because \(A\) has the property that \(A=\varphi(a)=\varphi(1-a)\), we have
\[\int_{1-a}^{a}AAda=2\int_{\frac{1}{2}}^{a}AAda.\]
We also have
\[\int_{0}^{\infty}\frac{x^{a-1}dx}{x+1}\log x=\frac{dA}{da},\]
and so at last we get the equation
\[A\int_{\frac{1}{2}}^{a}AAda=\frac{dA}{da},\]
from which we can derive the following by dividing by \(A\) and differentiating with respect to \(a\):
\[AA=\frac{1}{A}\frac{ddA}{da^{2}}-\frac{1}{AA}\left(\frac{dA}{da}\right)^{2}.\]

Since the independent variable \(a\) does not occur in this equation, let us introduce \(\frac{dA}{da}=A'\) as a new variable. This gives
\[AA=\frac{A'dA'}{AdA}-\frac{A'A'}{AA};\quad AdA=\frac{AA.A'dA'-A'A'.AdA}{A^{4}}\]
or
\[d(AA)=\frac{AA.d(A'A')-A'A'.d(AA)}{(AA)^{2}},\]
and the integral of this equation is plainly
\[AA=\text{const.}+\frac{A'A'}{AA}=\text{const.}+\frac{1}{AA}\left(\frac{dA}{da}\right)^{2}.\]

To determine the constant, put \(a=\frac{1}{2}\); by equations (5. and 6.), \(\frac{dA}{da}=0\) and \(A=\pi\) for this value. We thus find \(\pi\pi\) as the value of the constant, and
\[da=\pm\frac{dA}{A\sqrt{(AA-\pi\pi)}}=\mp\frac{1}{\pi}\frac{d\left(\frac{\pi}{A}\right)}{\sqrt{\left(1-\frac{\pi\pi}{AA}\right)}}.\]

\NFolio{E53}{374}If \(c\) denotes a constant, we get
\[a+c=\pm\frac{1}{\pi}\operatorname{arc}\cos\frac{\pi}{A},\quad A=\frac{\pi}{\cos(a+c)\pi}.\]
To find the constant \(c\), put \(a=\frac{1}{2}\) again, from which
\[1=\cos(\frac{1}{2}\pi+c\pi)=-\sin c\pi;\quad \cos c\pi=0\]
and
\[\cos(a+c)\pi=\sin a\pi\]
follow. We therefore get
\[A=\frac{\pi}{\sin a\pi},\]
which was to be proved. This proof also gives us several more related integrals very easily, but I will not pursue that here.

Braunschweig, September 1852.

\UnitStart{E55a}{1}{1855a. A Problem in Probability}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~268--271}
\NFolio{E55a}{268}\ChapTitle{Remarks on a Problem in the Calculus of Probabilities.}
\Center{(By Dedekind, Ph.D., of Göttingen.)}
In one of the earlier issues of the “Philosophical Magazine” for 1854, G. Boole attacked a solution A. Cayley had given to a problem in probability. No doubt others have already recognized the error in this attack, but the following remarks may nevertheless not be unwelcome to those who take an interest in this beautiful theory.

The problem is this: Given the probability \(\alpha\) that a cause \(A\) (which can produce a certain event) comes into operation, and the probability \(p\) that the event occurs when \(A\) acts; likewise the probability \(\beta\) that a cause \(B\) comes into operation, and the probability \(q\) that the event occurs when \(B\) acts: we are to find the probability \(u\) of the event, on the assumption that it can be produced by no cause other than \(A\) and \(B\).

Cayley solves the problem as follows: Let \(\lambda\) be the probability that, when \(A\) acts, the event is actually produced by \(A\); let \(\mu\) be the probability that, when \(B\) acts, the event is actually produced by \(B\); then
\[p=\lambda+(1-\lambda)\mu\beta;\quad q=\mu+(1-\mu)\lambda\alpha.\]
These equations determine \(\lambda\), \(\mu\); and the probability sought is
\[u=\lambda\alpha+\mu\beta-\lambda\mu\alpha\beta.\]

After finding this solution correct in several special cases, Boole tries to show that it leads to a false result in the case \(p=1\), \(q=0\). He says: “It is clear that the probability of the event in this case must be \(=\alpha\). For if cause \(A\) \emph{always} produces the event and cause \(B\) \emph{never} does, and the occurrence of the event cannot be attributed \NFolio{E55a}{269}to any other cause, the probability of the event must equal that of cause \(A\) coming into operation.” Since there can of course be no objection to this statement, and since the solution as Cayley presents it gives either \(u=1\) or \(u=\alpha(1-\beta)\) in this case, Boole concludes that the whole solution must be wrong. He gives the final formula of his own solution, adding special restrictions from which the desired result \(u=\alpha\) can indeed be derived for this case.

Yet it is by no means clear where Cayley could have made a mistake; and in fact his solution is strictly correct (apart from certain restrictions needed to make it \emph{unique}), even in the case just cited. For it is easy to see that \(\alpha(1-\beta)\) agrees with \(\alpha\), since \(\alpha\) can only be zero. For if cause \(A\) could still come into operation, that is, if \(\alpha\) were not zero, then the probability \(q\) of the event (on the assumption that cause \(B\) comes into operation) could not possibly vanish altogether, however small \(p\) might be, so long as it was not zero (but here \(p=1\) was assumed). So the problem as stated is \emph{inconsistent} if \(q=0\) is assumed while \(\alpha\) and \(p\) are both taken to differ from zero. A glance at Cayley’s equations shows this too. When we bear in mind that \(\mu\), \((1-\mu)\), \(\lambda\), \(\alpha\), \emph{by the nature of what they denote}, cannot be \emph{negative}, we see that the \emph{one} equation \(q=0\) implies both \(\mu=0\) and \(\lambda\alpha=0\), and the other equation reduces to \(p=\lambda\). Now if \(p\) differs from zero (it need not be exactly \(=1\)), then \(\alpha\) must also be zero; and the probability sought, \(u\), must always be \(=0\), whether \(q\) or \(p\) or both are \(=0\), just as one would expect.

But even though this objection does not touch the solution above, the solution must still be called \emph{incomplete}: the conditions under which the problem really makes sense have not been stated, and it remains to decide which of the two values of \(u\) that satisfy the equations above to choose. That is what we will do here.

The most symmetric procedure is to eliminate \(\mu\) from the equations for \(q\) and \(u\), and likewise \(\lambda\) from the equations for \(p\) and \(u\). This gives
\[u-\beta q=(1-\beta)\lambda\alpha;\quad u-\alpha p=(1-\alpha)\mu\beta;\tag{1.}\]
\NFolio{E55a}{270}and when we substitute these values of \(\lambda\alpha\), \(\mu\beta\) into the equation for \(u\), we get a quadratic equation whose solution gives
\[u=\frac{1}{2}(1-\alpha\beta+\alpha p+\beta q-\varrho),\tag{2.}\]
where \(\varrho\) is the \emph{still ambiguous} square root of
\[\varrho\varrho=\left\{\begin{aligned}&(1-\alpha\beta+\alpha p+\beta q)^{2}-4(1-\beta)\alpha p\\ &-4(1-\alpha)\beta q-4\alpha p.\beta q.\end{aligned}\right.\]
Now for the problem to be solvable it is \emph{necessary:} first, that \(\varrho\) be \emph{real}, and further, that \(u\) (as a probability) be a \emph{positive proper fraction}. But even this is not \emph{sufficient}; and that is really where the chief interest of the whole problem lies. It would still make no sense if the auxiliary probabilities \(\lambda\), \(\mu\) did not also lie within the limits \(0\) and \(1\), and it is clear that if these \emph{last} conditions hold, the \emph{first} ones must hold as well. We need only, then, state the conditions that express that \(\lambda\), \(\mu\) do not lie outside these limits. This is easy, since we get the values of \(\lambda\), \(\mu\) from equations (1.) by substituting for \(u\) the expression found in (2.). This inquiry leads to the following equations:
\[\begin{aligned}\varrho\varrho&=(1-2\alpha+\alpha\beta+\alpha p-\beta q)^{2}+4\alpha(1-\alpha)(1-\beta)(1-p)\\ &=(1-2\beta+\alpha\beta-\alpha p+\beta q)^{2}+4\beta(1-\beta)(1-\alpha)(1-q)\\ &=(1-\alpha\beta+\alpha p-\beta q)^{2}-4\alpha(1-\beta)(p-\beta q)\\ &=(1-\alpha\beta-\alpha p+\beta q)^{2}-4\beta(1-\alpha)(q-\alpha p).\end{aligned}\]

The first two forms for \(\varrho\varrho\) show that no special condition is needed for \(\varrho\) to be real. But when we put the forms together with the requirements on \(\lambda\), \(\mu\), we find that in expression (2.) for \(u\) we must always take the \emph{positive} square root for \(\varrho\). Finally, comparing the last two forms for \(\varrho\varrho\) with the requirements on \(\lambda\) and \(\mu\), we find that the only conditions \emph{required}, and conditions that are also fully \emph{sufficient}, are that the two differences
\[p-\beta q\text{ and }q-\alpha p\tag{3.}\]
must be \emph{nonnegative}.

So if, to give an example of the problem, we choose four arbitrary numbers for \(\alpha\), \(\beta\), \(p\), \(q\) within the limits \(0\) and \(1\), \NFolio{E55a}{271}we must first check whether they satisfy the two conditions in (3.). In passing, one can hit on an inconsistent example just as often as a suitable one in making such an arbitrary choice: the value of the quadruple integral \(\int\int\int\int d\alpha d\beta dpdq\) is \(=1\) if we extend the integrations over \emph{all} values of the variables between \(0\) and \(1\), but \(=\frac{1}{2}\) if we exclude the values that do not satisfy conditions (3.). This is also easy to see by \emph{geometric} considerations.

In the case \(q=0\) examined by Boole, conditions (3.) reduce to \(\alpha p=0\); then \(\varrho=1-\alpha\beta\), and consequently \(u=0\), in full agreement with the results above. The case \(\alpha=0\) is also of interest. Then \(\varrho=1-\beta q\), and consequently \(u=\beta q\), which is obviously the right result. Here, of course, \(u\) is independent of \(p\), and yet the condition \(p-\beta q\geqq 0\) remains in full force. And although the value of \(p\) carries no weight at all in determining \(u\), it would still be inconsistent to suppose that the probability \(p\) of the event \emph{on the assumption} that cause \(A\) comes into operation is less than the probability \(\beta q\), even though setting \(\alpha=0\) \emph{in fact} rules out that assumption. And with this remark, which I think sheds a striking light on what is peculiar to this kind of problem, I will end my discussion.

Göttingen, July 22, 1854.

\UnitStart{E55b}{1}{1855b. Systems with Three Axes}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~272--275}
\NFolio{E55b}{272}\ChapTitle{A Theorem from the Theory of Coordinate Systems with Three Axes.}
\Center{(By Dedekind, Ph.D., of Göttingen.)}
If the angles \(YOZ\), \(ZOX\), \(XOY\) of a coordinate system with three axes are denoted by \(a\), \(b\), \(c\), the convex angle \(w\) between any two directions \(OM\) and \(OM'\) is determined by the equation
\[\left\{\begin{aligned}&\alpha\alpha'\sin a^{2}+\beta\beta'\sin b^{2}+\gamma\gamma'\sin c^{2}+(\beta\gamma'+\gamma\beta')(\cos b\cos c-\cos a)\\ &+(\gamma\alpha'+\alpha\gamma')(\cos c\cos a-\cos b)+(\alpha\beta'+\beta\alpha')(\cos a\cos b-\cos c)\end{aligned}\right\}=D\cos w,\tag{1.}\]
in which \(\alpha\), \(\beta\), \(\gamma\) are the cosines of the concave angles \(MOX\), \(MOY\), \(MOZ\), just as \(\alpha'\), \(\beta'\), \(\gamma'\) are the cosines of the concave angles \(M'OX\), \(M'OY\), \(M'OZ\), and \(D\) is given by
\[D=1-\cos a^{2}-\cos b^{2}-\cos c^{2}+2\cos a\cos b\cos c.\tag{2.}\]
This familiar theorem includes the further theorem that three direction cosines such as \(\alpha\), \(\beta\), \(\gamma\) must always satisfy the condition
\[\left\{\begin{aligned}&\alpha\alpha\sin a^{2}+\beta\beta\sin b^{2}+\gamma\gamma\sin c^{2}+2\beta\gamma(\cos b\cos c-\cos a)\\ &+2\gamma\alpha(\cos c\cos a-\cos b)+2\alpha\beta(\cos a\cos b-\cos c)\end{aligned}\right\}=D.\tag{3.}\]

If the coordinate system is rectangular, equations (1.) and (3.) reduce to the following two:
\[\begin{aligned}\alpha\alpha'+\beta\beta'+\gamma\gamma'&=\cos w,\\ \alpha\alpha+\beta\beta+\gamma\gamma&=1.\end{aligned}\]
To express, then, that the three lines \(OM\), \(OM'\), \(OM''\) form a second rectangular coordinate system, the following six equations are \emph{necessary:}
\[\left\{\begin{aligned}\alpha\alpha+\beta\beta+\gamma\gamma&=1;\quad&\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''&=0;\\ \alpha'\alpha'+\beta'\beta'+\gamma'\gamma'&=1;\quad&\alpha''\alpha+\beta''\beta+\gamma''\gamma&=0;\\ \alpha''\alpha''+\beta''\beta''+\gamma''\gamma''&=1;\quad&\alpha\alpha'+\beta\beta'+\gamma\gamma'&=0.\end{aligned}\right.\tag{4.}\]
\NFolio{E55b}{273}They are also \emph{sufficient} for this purpose, \emph{provided that the first system is assumed to be rectangular.}

The theorem announced in the title, then, is that this last restriction can be \emph{dropped}: equations (4.) say beyond any doubt \emph{that both systems must be entirely rectangular.} The proof of this remarkable theorem is the subject of the present paper.

First let us set down, without further proof, the familiar consequences of equations (4.), namely
\[\left\{\begin{aligned}\alpha\alpha+\alpha'\alpha'+\alpha''\alpha''&=1;\quad&\beta\gamma+\beta'\gamma'+\beta''\gamma''&=0;\\ \beta\beta+\beta'\beta'+\beta''\beta''&=1;\quad&\gamma\alpha+\gamma'\alpha'+\gamma''\alpha''&=0;\\ \gamma\gamma+\gamma'\gamma'+\gamma''\gamma''&=1;\quad&\alpha\beta+\alpha'\beta'+\alpha''\beta''&=0\end{aligned}\right.\tag{5.}\]
and
\[\left\{\begin{aligned}\beta'\gamma''-\beta''\gamma'&=\varepsilon\alpha;\quad&\gamma'\alpha''-\gamma''\alpha'&=\varepsilon\beta;\quad&\alpha'\beta''-\alpha''\beta'&=\varepsilon\gamma;\\ \beta''\gamma-\beta\gamma''&=\varepsilon\alpha';\quad&\gamma''\alpha-\gamma\alpha''&=\varepsilon\beta';\quad&\alpha''\beta-\alpha\beta''&=\varepsilon\gamma';\\ \beta\gamma'-\beta'\gamma&=\varepsilon\alpha'';\quad&\gamma\alpha'-\gamma'\alpha&=\varepsilon\beta'';\quad&\alpha\beta'-\alpha'\beta&=\varepsilon\gamma'',\end{aligned}\right.\tag{6.}\]
where, as is well known, \(\varepsilon\varepsilon=1\).

The ternary quadratic form
\[F\equiv xx+yy+zz+2yz\cos a+2zx\cos b+2xy\cos c\]
(which, as is well known, expresses the square of the distance of an arbitrary point \((xyz)\) from the origin \(O\) of the coordinate system \(OXYZ\)) has as its \emph{determinant} the expression denoted by \(D\) in (2.) above (the square of the volume of the parallelepiped formed by the three axes \(OX=OY=OZ=1\) as edges), and as its \emph{adjoint} form
\[\begin{aligned}F_1\equiv{}&xx\sin a^{2}+yy\sin b^{2}+zz\sin c^{2}+2yz(\cos b\cos c-\cos a)\\ &+2zx(\cos c\cos a-\cos b)+2xy(\cos a\cos b-\cos c).\end{aligned}\]
Then, as is well known, the determinant of \(F_1\) is the square of that of \(F\), and hence \(=DD\), and the adjoint form \(F_2\) of \(F_1\) is \(\equiv DF\).

If we introduce the notation
\[\begin{gathered}\left\{\begin{aligned}&xx'\sin a^{2}+yy'\sin b^{2}+zz'\sin c^{2}+(yz'+zy')(\cos b\cos c-\cos a)\\ &+(zx'+xz')(\cos c\cos a-\cos b)+(xy'+yx')(\cos a\cos b-\cos c)\end{aligned}\right\}\\ \equiv F_1\begin{pmatrix}x,&y,&z\\ x',&y',&z'\end{pmatrix},\end{gathered}\]
\NFolio{E55b}{274}we have the further identity, familiar from the theory of ternary forms,
\[\begin{gathered}F_1\begin{pmatrix}x,&y,&z\\ x,&y,&z\end{pmatrix}F_1\begin{pmatrix}x',&y',&z'\\ x',&y',&z'\end{pmatrix}-\left[F_1\begin{pmatrix}x,&y,&z\\ x',&y',&z'\end{pmatrix}\right]^{2}\\ \equiv F_2\begin{pmatrix}yz'-zy',&zx'-xz',&xy'-yx'\\ yz'-zy',&zx'-xz',&xy'-yx'\end{pmatrix},\end{gathered}\]
which in the present case becomes
\[\equiv D.F\begin{pmatrix}yz'-zy',&zx'-xz',&xy'-yx'\\ yz'-zy',&zx'-xz',&xy'-yx'\end{pmatrix}.\tag{7.}\]

After these preliminaries the theorem above is now easy to prove. Let \(OXYZ\) be one coordinate system, with angles \(a\), \(b\), \(c\), and \(OMM'M''\) the other, with angles \(m\), \(m'\), \(m''\). Let \(OM\) make angles with the three axes \(OX\), \(OY\), \(OZ\) whose cosines are \(\alpha\), \(\beta\), \(\gamma\), and so on. Then the following six equations hold:
\[\left\{\begin{aligned}&F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha,&\beta,&\gamma\end{pmatrix}=D;\quad F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha',&\beta',&\gamma'\end{pmatrix}=D;\quad F_1\begin{pmatrix}\alpha'',&\beta'',&\gamma''\\ \alpha'',&\beta'',&\gamma''\end{pmatrix}=D;\\ &F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha'',&\beta'',&\gamma''\end{pmatrix}=D\cos m;\quad F_1\begin{pmatrix}\alpha'',&\beta'',&\gamma''\\ \alpha,&\beta,&\gamma\end{pmatrix}=D\cos m';\\ &F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha',&\beta',&\gamma'\end{pmatrix}=D\cos m''.\end{aligned}\right.\tag{8.}\]
These express the relation between any two coordinate systems with three axes in general. But if equations (4.) also hold, and consequently (5. and 6.) as well, then adding the first three equations in (8.) gives
\[\sin a^{2}+\sin b^{2}+\sin c^{2}=3D.\tag{9.}\]
Furthermore, from the theorem in (7.) we get
\[\begin{gathered}F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha,&\beta,&\gamma\end{pmatrix}F_1\begin{pmatrix}\alpha',&\beta',&\gamma'\\ \alpha',&\beta',&\gamma'\end{pmatrix}-\left[F_1\begin{pmatrix}\alpha,&\beta,&\gamma\\ \alpha',&\beta',&\gamma'\end{pmatrix}\right]^{2}\\ \equiv D.F\begin{pmatrix}\beta\gamma'-\beta'\gamma,&\gamma\alpha'-\gamma'\alpha,&\alpha\beta'-\alpha'\beta\\ \beta\gamma'-\beta'\gamma,&\gamma\alpha'-\gamma'\alpha,&\alpha\beta'-\alpha'\beta\end{pmatrix}=D.F\begin{pmatrix}\varepsilon\alpha'',&\varepsilon\beta'',&\varepsilon\gamma''\\ \varepsilon\alpha'',&\varepsilon\beta'',&\varepsilon\gamma''\end{pmatrix},\end{gathered}\]
or
\[\begin{gathered}DD-DD\cos m''^{2}\\ =D(\alpha''\alpha''+\beta''\beta''+\gamma''\gamma''+2\beta''\gamma''\cos a+2\gamma''\alpha''\cos b+2\alpha''\beta''\cos c),\end{gathered}\]
\NFolio{E55b}{275}and thus
\[\begin{aligned}D\sin m^{2}&=1+2\beta\gamma\cos a+2\gamma\alpha\cos b+2\alpha\beta\cos c;\\ D\sin m'^{2}&=1+2\beta'\gamma'\cos a+2\gamma'\alpha'\cos b+2\alpha'\beta'\cos c;\\ D\sin m''^{2}&=1+2\beta''\gamma''\cos a+2\gamma''\alpha''\cos b+2\alpha''\beta''\cos c.\end{aligned}\]
Adding these gives
\[D(\sin m^{2}+\sin m'^{2}+\sin m''^{2})=3.\]
Comparing this relation with the one in (9.) gives
\[(\sin a^{2}+\sin b^{2}+\sin c^{2})(\sin m^{2}+\sin m'^{2}+\sin m''^{2})=3.3,\]
and from this
\[\sin a^{2}=\operatorname{sin}b^{2}=\sin c^{2}=\sin m^{2}=\sin m'^{2}=\sin m''^{2}=1,\]
that is, all six coordinate angles must be \emph{right} angles.

The proof of course assumes that \(D\) differs from zero, that is, that \(OX\), \(OY\), \(OZ\) do not lie in one plane.

Göttingen, July 15, 1854.

\UnitStart{E57a}{1}{1857a. Higher Congruences}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~1--26}
\NFolio{E57a}{1}\ChapTitle{Outline of a Theory of Higher Congruences with Respect to a Real Prime Modulus.}
\Center{(By Mr. Dedekind of Göttingen.)}
I intend to give a simple, connected account of the subject named in the title, which Gauss first raised and which Galois, Serret, and Schönemann later took up again with success. I will keep strictly to the analogy with the elements of number theory. The analogy goes so far, in fact, that apart from a few investigations peculiar to our subject, the proofs from number theory need only a change of wording. I follow exactly the course Dirichlet took in his lectures on number theory (or in his brief account of the theory of complex numbers in vol. 24 of this journal). In view of this, I trust no one will fault me for giving, for the most part, only the main steps of the proofs: greater detail would tire anyone familiar with number theory, which is assumed here.

The theory presented here, whose extensions are obvious, admits many applications, especially to algebra, as I will show in a later paper. For now it seemed best to treat it without bringing in any algebraic principles at all.

\ShortRule
\Head{\SecMark{E57a-h88}{Scope of the Investigation; Definitions and Fundamental Theorems}Scope of the Investigation; Definitions and Fundamental Theorems.}
\Head{\SecMark{E57a-s1}{1}1.}
By a \emph{function} of a variable \(x\) we always mean here a polynomial in \(x\) whose coefficients are real integers. We investigate the properties of such functions with respect to a \emph{modulus} that is a real \emph{prime number} \(p\). Two functions \(A\), \(B\) are called \emph{congruent} with respect to the modulus \(p\), in symbols
\[A\equiv B\Mod{p},\]
\NFolio{E57a}{2}if all the coefficients of the difference \(A-B\), arranged in powers of \(x\), are divisible by \(p\), or, what amounts to the same thing, if the coefficients of like powers of \(x\) in the two functions are pairwise congruent with respect to the modulus \(p\). This congruence, then, is just another way of expressing the \emph{identity}
\[A=B+p.C,\]
where \(C\) is an arbitrary function. The following two theorems follow at once:

In any congruence between two functions, we may replace the variable \(x\) by an arbitrary function of \(x\).

We may differentiate any congruence with respect to the variable \(x\) as often as we please.

The following theorems are just as clear; throughout them we keep the modulus \(p\) fixed:

If \(A\equiv A'\), \(B\equiv B'\), then \(A\pm B\equiv A'\pm B'\), also \(AB\equiv A'B'\), and also \(A^n\equiv A'^n\), where \(n\) is a positive integer. In general, if the two sides of a congruence are polynomials (with integer coefficients) in a series of functions \(A\), \(B\), \(C\), etc., of the variable \(x\), we may replace them (wherever we please) by the corresponding congruent functions \(A'\), \(B'\), \(C'\), etc.

\Head{\SecMark{E57a-s2}{2}2.}
Of the powers of \(x\) in a function, take the highest whose coefficient is not divisible by the modulus. Call its exponent the \emph{degree} of the function. It follows from this definition, which applies to all functions that are not \(\equiv 0\Mod{p}\), that all the infinitely many functions congruent to one another have one and the same degree. Further, if \(\alpha\) is the degree of \(A\) and \(\beta\) the degree of \(B\), then \(\alpha+\beta\) is the degree of \(AB\); for the product of two numerical coefficients not divisible by a prime number \(p\) is likewise not divisible by \(p\). It follows in turn that if \(AB\equiv 0\Mod{p}\), at least one of the two functions \(A\), \(B\) is \(\equiv 0\Mod{p}\); and further, if \(AB\equiv A'B'\), with \(A\equiv A'\) \emph{not} \(\equiv 0\Mod{p}\), then \(B\equiv B'\Mod{p}\), for \(AB\equiv AB'\), or \(A(B-B')\equiv 0\Mod{p}\). This theorem thus gives the condition under which we may divide one congruence by another. Further, it is easy to see that the number of functions of degree \(\alpha\) that are not congruent to one another (\emph{incongruent}) is \((p-1)p^{\alpha}\): the coefficient of \(x^{\alpha}\) can take \(p-1\) and the coefficient of each lower power can take \(p\) \NFolio{E57a}{3}incongruent values modulo \(p\), while the coefficient of each higher power is \(\equiv 0\Mod{p}\). This result also holds for the case \(\alpha=0\), since for the functions that are \(\equiv 0\) there is no question of degree at all.

\Head{\SecMark{E57a-s3}{3}3.}
If \(A\), \(B\), \(C\) are three functions of \(x\) such that \(A\equiv BC\Mod{p}\), then \(B\), \(C\) (or any functions congruent to them) are called \emph{divisors} or \emph{factors} of \(A\) (or of any function congruent to \(A\)) with respect to the modulus \(p\). The following expressions mean the same thing: \(A\) is a \emph{multiple} of \(B\), \(C\); or \(A\) is \emph{divisible} by \(B\), \(C\). Of course, divisibility with respect to a modulus is not to be confused with algebraic divisibility, although the latter always implies the former. Obviously the degree of a divisor \(B\) of \(A\) cannot exceed the degree of \(A\). Every function is divisible by each of the \(p-1\) incongruent functions of degree zero, for each of the latter is congruent to a number \(a\) not divisible by \(p\); if we now choose \(a'\) so that \(aa'\equiv 1\Mod{p}\), then \(A\equiv a.a'A\), where \(A\) is an arbitrary function. Apart from these \(p-1\) functions of degree zero, no other function has the property of being a divisor of every function; for a function of degree greater than zero can no longer be a divisor of the functions of degree zero. So we may (by analogy with similar investigations) call these \(p-1\) incongruent classes of functions of degree zero \emph{units}.

Every function of degree \(\alpha\) can be set congruent to the product of a certain function of degree zero and a function of degree \(\alpha\) in which the coefficient of \(x^{\alpha}\) is \(\equiv 1\Mod{p}\) (such functions will be called \emph{primary}); for if \(a\) is the coefficient of \(x^{\alpha}\) in \(A\), which is not divisible by \(p\), and \(aa'\equiv 1\Mod{p}\), then \(A\equiv a.a'A\), where \(a'A\) is a primary function. — The number of incongruent primary functions of degree \(\alpha\) is \(p^{\alpha}\).

The definition of multiples gives the following two theorems at once: If one function is a multiple of a second, the second a multiple of a third, the third of a fourth, and so on, then each earlier function in the series is a multiple of each later one. — The sum and the difference of two multiples of a function are themselves multiples of that function.

\NFolio{E57a}{4}\Head{\SecMark{E57a-s4}{4}4.}
The following \emph{problem} is of great importance for the investigations to come: To find whether two given functions \(A\), \(A'\) have common divisors modulo \(p\).

First we can show that we can always set up a congruence of the form
\[A\equiv QA'+A''\Mod{p},\]
where \(Q\), \(A''\) are two new functions, the latter, \(A''\), being of lower degree than \(A'\) or even \(\equiv 0\Mod{p}\). For let \(\alpha\) be the degree of \(A\) and \(\alpha'\) that of \(A'\); if \(\alpha<\alpha'\), we need only set \(Q\equiv 0\), \(A''\equiv A\Mod{p}\). But if \(\alpha\geqq\alpha'\), we can choose the number \(q\) so that \(A-qx^{\alpha-\alpha'}.A'\) is of a lower degree \(\alpha_1\) than \(\alpha\). If \(\alpha_1\) is then also \(<\alpha'\), we reach our goal simply by setting \(Q\equiv qx^{\alpha-\alpha'}\); but if \(\alpha_1\geqq\alpha'\), we proceed with the function \(A-qx^{\alpha-\alpha'}.A'\) just as we did with \(A\) in the first step: we choose \(q_1\) so that \(A-qx^{\alpha-\alpha'}.A'-q_1x^{\alpha_1-\alpha'}.A'\) has lower degree than \(\alpha_1\), and so on until we reach a function of lower degree than \(\alpha'\), which must happen after a finite number of operations. We then set
\[Q\equiv qx^{\alpha-\alpha'}+q_1x^{\alpha_1-\alpha'}+\text{etc.}\Mod{p},\]
and \(A''\equiv A-QA'\) is then of lower degree than \(\alpha'\). Which was to be proved.

It follows at once from the congruence just formed that every common divisor of \(A\), \(A'\) is also a divisor of \(A''\), and conversely that every common divisor of \(A'\), \(A''\) must also be a divisor of \(A\). Thus we need only continue the operation and form a system of congruences:
\[\left.\begin{aligned} A&\equiv QA'+A''\\ A'&\equiv Q'A''+A'''\\ \hdotsfor{2}\\ A^{(\nu-2)}&\equiv Q^{(\nu-2)}A^{(\nu-1)}+A^{(\nu)}\\ A^{(\nu-1)}&\equiv Q^{(\nu-1)}A^{(\nu)}\end{aligned}\right\}\Mod{p},\]
in which the degrees \(\alpha'\), \(\alpha''\), etc., form a decreasing series. It follows of itself that after finitely many operations a function \(A^{(\nu-1)}\) must be divisible by the next one, \(A^{(\nu)}\). If we go from the first congruence to the last, we see that every common divisor of \(A\), \(A'\) must also be a divisor of \(A^{(\nu)}\); if we follow the reverse path, we see that \(A^{(\nu)}\) is a divisor \NFolio{E57a}{5}of all the preceding functions and therefore also a common divisor of the two functions \(A\), \(A'\). Let us call \(A^{(\nu)}\) a \emph{greatest} common divisor of \(A\), \(A'\). If we multiply \(A^{(\nu)}\) by an arbitrary function of degree zero (by a unit), the product obviously has the same property as \(A^{(\nu)}\). So there are \(p-1\) incongruent greatest common divisors of the same degree, and a single one of them is primary.

Using the next-to-last congruence to express \(A^{(\nu)}\) in terms of \(A^{(\nu-1)}\) and \(A^{(\nu-2)}\), and the preceding congruences to express these in terms of the preceding functions, we finally come to a congruence of the form
\[G.A+G'.A'\equiv A^{(\nu)}\Mod{p},\]
which is thus always possible if \(A^{(\nu)}\) is a greatest common divisor of \(A\), \(A'\).

\Head{\SecMark{E57a-s5}{5}5.}
If the greatest common divisor \(A^{(\nu)}\) of the functions \(A\), \(A'\) is of degree zero (and thus \(\equiv 1\Mod{p}\) if it is primary), then \(A\), \(A'\) are called \emph{relatively prime} to each other.

This definition gives us the \emph{main theorem:} If \(A\), \(A'\) are two relatively prime functions and \(M\) is an arbitrary function, then every common divisor of the two functions \(AM\), \(A'\) is also a common divisor of \(M\), \(A'\). For if we multiply the series of congruences that connect the functions \(A\), \(A'\), \(A''\ldots A^{(\nu)}\) by \(M\), it follows at once that every common divisor of \(AM\), \(A'\) is also a divisor of \(A''M\), \(A'''M\ldots A^{(\nu)}M\) and hence also (since by assumption \(A^{(\nu)}\) is of degree zero) of \(M\), so it is a common divisor of \(M\), \(A'\). (This also follows at once from the congruence \(GAM+G'MA'\equiv A^{(\nu)}M\).)

The most important special cases of this theorem are the following: If \(M\) too is relatively prime to \(A'\), then the greatest common divisor of \(M\) and \(A'\), and consequently that of \(AM\) and \(A'\), is a function of degree zero; that is, \(AM\) and \(A'\) are relatively prime to each other. From this we get the theorem: If two series of functions are such that each function in one series is relatively prime to each function in the other, the product of all the functions in one series is relatively prime to the product of all the functions in the other.

A second special case is the following. If \(A\) is again relatively prime to \(A'\), and if \(AM\) is divisible by \(A'\), then \(A'\), as a common \NFolio{E57a}{6}divisor of \(AM\), \(A'\), is also a common divisor of \(M\), \(A'\) and hence a divisor of \(M\).

This in turn gives us the following: If each of the functions \(A\), \(B\), \(C\), etc., is relatively prime to every other one, and if a function \(M\) is divisible by each of the functions \(A\), \(B\), \(C\), etc., then \(M\) is also divisible by the product \(ABC\ldots\). For by assumption \(M\equiv GA\) is divisible by \(B\); consequently, since \(A\) is relatively prime to \(B\), we have \(G\equiv HB\), and thus \(M\equiv HAB\), and so on.

\Head{\SecMark{E57a-s6}{6}6.}
A function whose only divisors modulo \(p\) are congruent either to the function itself, to functions of degree zero (that is, units), or to products of the two (for every function has all these divisors) is called (\emph{irreducible} or) a \emph{prime function} modulo \(p\); every other function is called (\emph{reducible} or) \emph{composite}. It is clear that an arbitrary function is either divisible by a given prime function or relatively prime to it. So if a product \(AB\) is divisible by a prime function \(P\), at least one of the factors \(A\), \(B\) is divisible by \(P\) on its own; for if \(A\) is not divisible by \(P\), then \(A\) is relatively prime to \(P\), and hence \(B\) is divisible by \(P\). The same theorem holds for a product of arbitrarily many functions.

It is clear that an arbitrary function \(M\) can be represented as a product of powers of prime functions that are incongruent to one another and finite in number (if the degree of \(M\) is finite); and \emph{essentially} only one such representation is possible. That is, if one decomposition contains \(a\) factors congruent to one and the same prime function \(A\), then any other decomposition will also contain \(a\) factors congruent to that same prime function \(A\) or to a product of \(A\) with a unit. We may take all the prime functions to be primary. If, then,
\[M\equiv zA^aB^bC^c\ldots\Mod{p},\]
where \(z\) is a unit, \(A\), \(B\), \(C\), etc., are incongruent primary prime functions, and \(a\), \(b\), \(c\), etc., are positive integers, then every primary divisor \(D\) of \(M\) is of the form
\[D\equiv A^{a'}B^{b'}C^{c'}\ldots\Mod{p},\]
where \(a'\), \(b'\), \(c'\), etc., denote zero or positive integers that are, \NFolio{E57a}{7}respectively, no greater than \(a\), \(b\), \(c\), etc. The number of incongruent primary divisors of \(M\) is therefore \(=(a+1)(b+1)(c+1)\ldots\).

If a function \(M\) contains a divisor \(D\) \(m\) times, that is, if \(M\equiv GD^m\Mod{p}\), then differentiation gives
\[\frac{dM}{dx}\equiv\left(G.m\frac{dD}{dx}+D\cdot\frac{dG}{dx}\right)D^{m-1}\Mod{p};\]
so the derivative of \(M\) contains the same divisor \(D\) at least \((m-1)\) times (it may contain it more often). Thus if a function is relatively prime to its first derivative, it is congruent to a product of prime functions all incongruent to one another.

\ShortRule
\Head{\SecMark{E57a-h117}{General Theorems on Congruences with Respect to a Double Modulus}General Theorems on Congruences with Respect to a Double Modulus.}
\Head{\SecMark{E57a-s7}{7}7.}
The preceding theorems correspond exactly to those on the divisibility of numbers, in that the whole system of infinitely many functions of one variable congruent to one another modulo \(p\) behaves here like a single definite number in number theory. Each individual function in such a system can fully replace any other in the same system in every respect. Such a function is the representative of the entire class; each class has its own degree, its own divisors, and so on, and all these features belong to each individual member of a class in the same way. The system of infinitely many incongruent classes—infinitely many, since the degree can grow without limit—corresponds to the series of integers in number theory. Congruence of numbers is matched here by congruence of classes of functions with respect to a double modulus, as follows.

Two classes of functions or their representatives \(A\), \(B\) are called \emph{congruent} with respect to the class of functions whose representative is \(M\), in symbols
\[A\equiv B\Modd{p, M}\text{ or }A\equiv B\Mod{M},\]
if the difference \(A-B\) is divisible by \(M\) modulo \(p\).

So such a congruence of two functions \(A\), \(B\) with respect to a third, \(M\), is just another way of expressing the congruence
\[A\equiv B+CM\Mod{p};\]
\NFolio{E57a}{8}and from this we see that we may replace \(A\), \(B\), \(M\) by arbitrary functions \(A'\), \(B'\), \(M'\) congruent modulo \(p\) to the corresponding functions. Further, it is clear that in such a congruence we may replace the variable \(x\) in the three functions \(A\), \(B\), \(M\) by an arbitrary function of \(x\).

The definition of these congruences gives the following theorems: If \(A\equiv A'\Mod{M}\), \(B\equiv B'\Mod{M}\), then \(A\pm B\equiv A'\pm B'\Mod{M}\), also \(AB\equiv A'B'\Mod{M}\), and also \(A^n\equiv A'^n\Mod{M}\), where \(n\) is a positive integer. In general, if the two sides of a congruence modulo \(M\) are polynomials (with integer coefficients) in functions, we may replace any of those functions (wherever we please) by another that is congruent to it modulo \(M\).

Further, if \(AB\equiv 0\Mod{M}\) and \(A\) is relatively prime to \(M\), then \(B\equiv 0\Mod{M}\) as well. More generally, if \(AB\equiv A'B'\Mod{M}\) and \(A\equiv A'\Mod{M}\) and \(A\) is relatively prime to \(M\), then \(B\equiv B'\Mod{M}\).

Finally, if \(A\), \(A'\) are congruent modulo \(M\) and both have lower degree than \(M\), then \(A\), \(A'\) must also be congruent to each other with respect to the single modulus \(p\).

\Head{\SecMark{E57a-s8}{8}8.}
We can now set up a system of functions such that any arbitrary function is congruent to one and only one of them modulo \(M\). Let \(A\) be an arbitrary function. As we showed earlier, we can always set up a congruence of the form
\[A\equiv QM+A'\Mod{p},\]
in which \(A'\) has lower degree than \(M\). So if we set down all the functions of lower degree than \(M\) that are incongruent modulo \(p\), then any arbitrary function is congruent to one and only one of them modulo \(M\), because two functions of lower degree than \(M\) that are incongruent modulo \(p\) are also incongruent with respect to \(M\). If \(\mu\) is the degree of \(M\), then \(p^{\mu}\) is the number of these functions, which thus form a system of the required kind. Let us call each such system a \emph{complete system of incongruent functions} with respect to the modulus \(M\). If we multiply every member of such a system by one and the same function relatively prime to the modulus \(M\), the products form another such system, as is easy to prove.

\NFolio{E57a}{9}\Head{\SecMark{E57a-s9}{9}9.}
Let \(N\), \(N'\), etc., be arbitrary functions, the first of which is not divisible by the modulus \(M\), and let \(n\) be a positive integer. Then the condition
\[Ny^n+N'y^{n-1}+\text{etc.}+N^{(n)}\equiv 0\Mod{M}\]
is called a \emph{congruence of degree \(n\) with one unknown \(y\)}, and every function that satisfies this condition when substituted for \(y\) is called a \emph{root} of the congruence. Once such a root has been found, any function congruent to it modulo \(M\) is also a root; so the main problem is to find all the roots that are incongruent modulo \(M\).

We first consider a congruence of the \emph{first} degree, which can be put in the form
\[Ay\equiv B\Mod{M}.\]
Suppose first that \(A\) is relatively prime to the modulus \(M\). Then (by the closing remark of the preceding article) in each complete system of incongruent functions there is one and only one function \(y\) for which \(Ay\equiv B\); in this case, then, the congruence has only a single root (that is, all roots are congruent to this one modulo \(M\)). But if \(A\) and \(M\) have greatest common divisor \(D\), then if the congruence is to be solvable, \(B\) too must be divisible by \(D\). In this case let \(A\equiv A'D\), \(B\equiv B'D\), \(M\equiv M'D\Mod{p}\). The congruence above then implies
\[A'y\equiv B'\Mod{M'},\]
and conversely this one implies the other. Since \(A'\) is now relatively prime to the modulus \(M'\), the latter congruence has one and only one root \(W\) modulo \(M'\). Every root of the first congruence is therefore of the form
\[y\equiv W+HM'\Mod{p},\]
and every function \(y\) of this form is also a root of the first congruence; and two functions \(W+HM'\), \(W+GM'\) of this form are incongruent modulo \(M\) if and only if \(H\) and \(G\) are incongruent modulo \(D\). Thus in this case the first congruence has as many incongruent roots modulo \(M\) as there are incongruent functions modulo \(D\), namely \(p^{\delta}\) if \(\delta\) is the degree of \(D\).

The solution of the following \emph{problem} is also important for the later investigations: Let \(M\), \(N\) be relatively prime to each other; we are to find the \NFolio{E57a}{10}general form of the functions \(y\) that satisfy \emph{both} congruences \(y\equiv A\Mod{M}\), \(y\equiv B\Mod{N}\). From the first congruence it follows that \(y\equiv A+zM\Mod{p}\), where \(z\) is an arbitrary function, except that it must satisfy the condition \(A+zM\equiv B\Mod{N}\). By what we have just seen, this congruence has a single root modulo \(N\), and from it we get the general solution \(y\equiv W\Mod{MN}\).

\Head{\SecMark{E57a-s10}{10}10.}
Once we have set down a complete system of incongruent functions with respect to the modulus \(M\), the following two questions present themselves: How many of these functions have a given divisor \(D\) in common with \(M\)? And how many of these have \(D\) as their greatest common divisor with \(M\)? — The answers do not depend on the particular choice of the complete system of incongruent functions, since either of two functions congruent to one another modulo \(M\) has the same greatest common divisor with \(M\) as the other.

The first question was answered along the way in the preceding article. Two functions \(GD\), \(HD\) are incongruent with respect to the modulus \(M\equiv ND\) if and only if \(G\), \(H\) are incongruent modulo \(N\). So if \(\nu\) is the degree of \(N\), there are \(p^{\nu}=p^{\mu-\delta}\) functions incongruent modulo \(M\) that have the divisor \(D\) in common with \(M\).

Further, any one of these functions \(GD\) has \(D\) as its greatest common divisor with \(M\) if and only if \(G\) is relatively prime to \(N\). So if in general we denote by \(\varphi(A)\) the number of functions incongruent with respect to \(A\) that are relatively prime to \(A\), then the second number we seek is \(=\varphi(N)\).

Let us now list all the divisors of \(M\), with the restriction that none of them is congruent to the product of another with a unit. For example, we may take all the incongruent \emph{primary} divisors of \(M\). An arbitrary function then has one and only one of these divisors as its greatest common divisor with \(M\). This, together with what precedes, gives the theorem
\[\sum\varphi(N)=p^{\mu},\]
where the sign of summation refers to a system of divisors \(N\) of the function \(M\) defined in this way.

\NFolio{E57a}{11}This theorem gives us at once the expression for \(\varphi(M)\) in the case where \(M\) is congruent to a power \(A^a\) of a single prime function. If \(\alpha\) is the degree of \(A\), the theorem gives us
\[\varphi(1)+\varphi(A)+\varphi(A^2)+\cdots+\varphi(A^{a-1})+\varphi(A^a)=p^{\alpha a}\]
and likewise
\[\varphi(1)+\varphi(A)+\varphi(A^2)+\cdots+\varphi(A^{a-1})=p^{\alpha(a-1)};\]
consequently
\[\varphi(A^a)=p^{\alpha a}-p^{\alpha(a-1)}=p^{\alpha a}\left(1-\frac{1}{p^{\alpha}}\right).\]

But every other case can be reduced to this one by the following theorem: If \(M\), \(N\) are relatively prime to each other, then \(\varphi(MN)=\varphi(M)\varphi(N)\). We can prove it as follows. Form the complete system of functions \(G\) relatively prime to \(M\) and incongruent modulo \(M\), whose number is \(\varphi(M)\); likewise form a corresponding system of \(\varphi(N)\) functions \(H\) for the modulus \(N\), and one such system of \(\varphi(MN)\) functions \(F\) for \(MN\). With the help of the closing remark of the preceding article, we see that each of the \(\varphi(M)\varphi(N)\) combinations of congruences \(y\equiv G\Mod{M}\) and \(y\equiv H\Mod{N}\) has one and only one solution of the form \(y\equiv F\Mod{MN}\), and conversely that each of the \(\varphi(MN)\) congruences of the latter form corresponds to one and only one combination of the former form. It follows at once that \(\varphi(MN)=\varphi(M)\varphi(N)\).

Let \(A\), \(B\), \(C\), etc., be all the mutually incongruent prime functions of degrees \(\alpha\), \(\beta\), \(\gamma\), etc., in that order, that occur as factors in a function \(M\) of degree \(\mu\). We take them so that no one of these prime functions is congruent to the product of another with a unit, which we can arrange, for example, by taking them all to be primary. Then
\[\varphi(M)=p^{\mu}\left(1-\frac{1}{p^{\alpha}}\right)\left(1-\frac{1}{p^{\beta}}\right)\left(1-\frac{1}{p^{\gamma}}\right)\cdots,\]
as follows easily from the preceding theorems.

\Head{\SecMark{E57a-s11}{11}11.}
List the complete system of functions that are relatively prime to \(M\) and incongruent with respect to \(M\), whose number we have denoted by \(\varphi(M)\). If we multiply them all by one and the same \(F\) taken from that collection, the \(\varphi(M)\) products form another such system, so that every member of one system is congruent to one, \NFolio{E57a}{12}and only one, member of the other system modulo \(M\). If we now multiply all these \(\varphi(M)\) congruences together, bearing in mind that the product of the \(\varphi(M)\) functions relatively prime to \(M\) is also relatively prime to \(M\), we get the theorem
\[F^{\varphi(M)}\equiv 1\Mod{M},\]
which corresponds to the generalized form of Fermat’s theorem in number theory.

If \(M\) is a prime function \(P\) of degree \(\pi\), then \(\varphi(P)=p^{\pi}-1\), and consequently
\[F^{p^{\pi}-1}\equiv 1\Mod{P}\]
if \(F\) is a function not divisible by \(P\), while in general, without any restriction on \(F\),
\[F^{p^{\pi}}\equiv F\Mod{P},\]
as is clear at once.

It follows that the solution of the congruence of the first degree
\[Ay\equiv B\Mod{M}\]
in the case where \(A\) is relatively prime to \(M\) is given by the formula
\[y\equiv BA^{\varphi(M)-1}\Mod{M}.\]

\Head{\SecMark{E57a-s12}{12}12.}
We now turn to the special case in which the modulus of the congruences is a \emph{prime function} \(P\) of degree \(\pi\). Then the following \emph{theorem} holds: A congruence \(F(y)=Ny^n+N'y^{n-1}+\text{etc.}\equiv 0\Mod{P}\) can have no more than \(n\) incongruent roots modulo \(P\). — \emph{Proof:} We assume that the theorem has been proved for congruences of degree \(n-1\) and show that it then holds for congruences of degree \(n\) as well. Suppose, then, that our congruence of the \(n\)th degree had more than \(n\) incongruent roots, and hence at least \(n+1\). Let \(W\) be one of them. Then for every other root \(y\) distinct from it,
\[F(y)-F(W)=(y-W)F_1(y)\equiv 0\Mod{P},\]
where \(F_1(y)\) is a polynomial of degree \(n-1\). Since \(y-W\) cannot be \(\equiv 0\Mod{P}\), the congruence \(F_1(y)\equiv 0\Mod{P}\) of degree \(n-1\) would then have at least \(n\) roots, contrary to our assumption. — Now the \NFolio{E57a}{13}theorem for congruences of the first degree was proved earlier, so it holds for every degree.

But if our congruence of the \(n\)th degree actually has \(n\) incongruent roots \(W\), \(W'\), \(W''\), etc., then the coefficients of like powers of \(y\) in the two polynomials
\[\begin{aligned} F(y)&=Ny^n+N'y^{n-1}+\text{etc.}\\ G(y)&=N(y-W)(y-W')(y-W'')\ldots\end{aligned}\]
must be pairwise congruent modulo \(P\); for otherwise the congruence
\[F(y)-G(y)\equiv 0\Mod{P},\]
whose degree is in any case lower than \(n\), would have \(n\) incongruent roots. So it can have no degree at all, that is, all its coefficients must be divisible by \(P\).

Now in the preceding article we saw that the congruence
\[y^{p^{\pi}-1}\equiv 1\Mod{P}\]
is satisfied by each of the \(p^{\pi}-1\) incongruent functions \(F\) relatively prime to \(P\). Hence, \emph{identically},
\[y^{p^{\pi}-1}-1\equiv\prod(y-F)\Mod{P},\]
where \(\prod(y-F)\) denotes the product of all the factors \((y-F)\). From this we get the following theorem, the analogue of Wilson’s theorem in number theory:
\[\prod(F)+1\equiv 0\Mod{P},\]
where \(\prod(F)\) denotes the product of all \(p^{\pi}-1\) functions incongruent modulo \(P\) and not divisible by \(P\). Conversely, \(P\) must be a prime function if this theorem holds. For if \(P\) had a divisor \(D\) other than a unit and of lower degree than \(\pi\), some of the \(p^{\pi}-1\) functions \(F\) would have the divisor \(D\) in common with \(P\) (their number was determined in \Go{en-E57a-s10}{art. 10}). But it would follow from this that the unit also has this divisor, which is impossible.

\ShortRule
\Head{\SecMark{E57a-h148}{Residues of Powers}\Sp{Residues of Powers}.}
\Head{\SecMark{E57a-s13}{13}13.}
Let \(M\) again be an arbitrary modulus, and let \(A\) be relatively prime to it. Then all members of the series \(1\), \(A\), \(A^2\ldots\) in inf.\Qm{2}\Qt{2}{“to infinity”} are also relatively prime to \NFolio{E57a}{14}\(M\); so at some point \(A^{m+n}\equiv A^m\Mod{M}\), and consequently \(A^n\equiv 1\Mod{M}\). If \(a\) is the least value of \(n\) for which this happens, we say that \(A\) \emph{belongs} to the exponent \(a\); and the \(a\) functions
\[1,\quad A,\quad A^2\quad\ldots\quad A^{a-1}\]
are incongruent modulo \(M\), from which it follows that every number \(n\) for which \(A^n\equiv 1\Mod{M}\) must be divisible by \(a\). But by \Go{en-E57a-s11}{art. 11} we have \(A^{\varphi(M)}\equiv 1\Mod{M}\), so \(a\) is a divisor of \(\varphi(M)\). This can easily be proved directly, though, and from it we get a new proof of the theorem \(A^{\varphi(M)}\equiv 1\Mod{M}\). We need only use the familiar method of exhaustion, which divides the \(\varphi(M)\) functions relatively prime to \(M\) into \(\frac{\varphi(M)}{a}\) groups of \(a\) members each, of the general form
\[F,\quad FA,\quad FA^2,\quad\ldots\quad FA^{a-1},\]
where \(F\) is an arbitrary function relatively prime to \(M\); for it is easy to show that any two such groups are either entirely identical or entirely distinct with respect to the modulus \(M\).

We leave the general case and now assume that the modulus is a \emph{prime function} \(P\) of degree \(\pi\). If \(A\) is any function not divisible by \(P\) that belongs to the exponent \(a\) with respect to \(P\), then \(a\) is a divisor of \(p^{\pi}-1\). The question is: Are there in fact functions \(A\) belonging to each divisor \(a\) of \(p^{\pi}-1\)? And how many?~—

Suppose first that there is at least one function \(A\) that belongs to \(a\). Then the \(a\) incongruent functions \(1\), \(A\), \(A^2\), \(\ldots A^{a-1}\) are all the roots of the congruence \(y^a\equiv 1\Mod{P}\). So all the functions belonging to the exponent \(a\) must be congruent to members of this group, and it follows easily that a function \(A^{a'}\) belongs to the exponent \(a\) if and only if \(a'\) is relatively prime to \(a\). If, then, we use the symbol \(\varphi\) in its usual sense in number theory, the number of functions belonging to a divisor \(a\) of \(p^{\pi}-1\) is either \(=0\) or \(=\varphi a\). But each of the \(p^{\pi}-1\) functions not divisible by \(P\) must belong to one and only one of the divisors \(a\), \(a'\), \(a''\ldots\) of \(p^{\pi}-1\), and besides, as is well known, \(\varphi a+\varphi a'+\varphi a''+\text{etc.}=p^{\pi}-1\). So it is easy to see that there are indeed \(\varphi a\) functions belonging to each divisor \(a\) of \(p^{\pi}-1\).

\NFolio{E57a}{15}Thus there are also \(\varphi(p^{\pi}-1)\) incongruent functions not divisible by the modulus \(P\) that belong to the exponent \(p^{\pi}-1\). Let \(G\) be any one of them. The \(p^{\pi}-1\) functions
\[1, G, G^2, G^3,\ldots G^{p^{\pi}-2}\]
are all incongruent, and so they form the complete system of incongruent functions not divisible by \(P\). Thus every function not divisible by \(P\) is congruent to one and only one of them. These \(\varphi(p^{\pi}-1)\) functions \(G\) are called \emph{primitive roots} of the prime function \(P\). If we take one of them, \(G\), as a \emph{base}, and \(F\) is an arbitrary function not divisible by \(P\), we can always write
\[F\equiv G^n\Mod{P},\]
where either \(n=0\) or it is a positive integer \(<p^{\pi}-1\). This number \(n\) is then called the \emph{index} of the function \(F\) with respect to the base \(G\), in symbols
\[F\equiv G^{\operatorname{Ind.}F}\Mod{P}.\]

The following theorems are then clear. In them, \(A\), \(B\) denote functions not divisible by \(P\), and the base of the indices is kept fixed: \(\operatorname{Ind.}(AB)\equiv\operatorname{Ind.}A+\operatorname{Ind.}B\Mod{p^{\pi}-1}\), \(\operatorname{Ind.}(A^n)\equiv n\operatorname{Ind.}A\Mod{p^{\pi}-1}\); further, from \(A\equiv B\Mod{P}\) it follows necessarily that \(\operatorname{Ind.}A=\operatorname{Ind.}B\), and conversely.

Another theorem, which by its nature is independent of the choice of base, reads as follows: If a function \(A\) belongs to the exponent \(a\), then \(\frac{p^{\pi}-1}{a}\) is the greatest common divisor of \(p^{\pi}-1\) and \(\operatorname{Ind.}A\); and conversely.

\ShortRule
\Head{\SecMark{E57a-h157}{Binomial Congruences}Binomial Congruences.}
\Head{\SecMark{E57a-s14}{14}14.}
For the binomial congruence \(y^n\equiv A\Mod{P}\), in which \(A\) denotes a function not divisible by \(P\), to be solvable, we must have \(n\operatorname{Ind.}y\equiv\operatorname{Ind.}A\Mod{p^{\pi}-1}\). Now if \(\delta\) is the greatest common divisor of \(n\) and \(p^{\pi}-1\), then \(\operatorname{Ind.}A\) must also be divisible by \(\delta\) if this congruence is to be possible. In that case it does indeed have \(\delta\) incongruent roots \(\operatorname{Ind.}y\) modulo \(p^{\pi}-1\), with just as many corresponding incongruent roots \(y\) of the binomial congruence modulo \(P\).

\NFolio{E57a}{16}The necessary and sufficient condition for this congruence to be possible, namely that \(\operatorname{Ind.}A\) be divisible by the greatest common divisor \(\delta\) of \(n\) and \(p^{\pi}-1\), is independent of the choice of base and is obviously identical with the condition that \(A\) be a root of the congruence \(y^{\frac{p^{\pi}-1}{\delta}}\equiv 1\Mod{P}\). This criterion could also easily have been derived without the help of the theory of indices. It is now also clear that the given binomial congruence is possible for \(\frac{p^{\pi}-1}{\delta}\) incongruent functions \(A\), and only for these.

\ShortRule
\Head{\SecMark{E57a-h162}{Quadratic Residues}\Sp{Quadratic Residues}.}
\Head{\SecMark{E57a-s15}{15}15.}
If we apply these last results to the case in which \(n=2\) and \(p\) is odd (the case \(p=2\) is easily dealt with), we see that the congruence
\[y^2\equiv A\Mod{P}\]
is possible if and only if \(A\) is one of the \(\frac{1}{2}(p^{\pi}-1)\) roots of the congruence
\[y^{\frac{1}{2}(p^{\pi}-1)}\equiv 1\Mod{P},\]
which we call \emph{quadratic residues} of the prime function \(P\), while the remaining \(\frac{1}{2}(p^{\pi}-1)\) incongruent functions not divisible by \(P\) are called quadratic \emph{non-residues} of \(P\); and whenever \(A\) is a quadratic residue of \(P\), the given congruence has two incongruent roots. The \(\frac{1}{2}(p^{\pi}-1)\) non-residues are obviously the roots of the congruence
\[y^{\frac{1}{2}(p^{\pi}-1)}\equiv -1\Mod{P}.\]

But all these theorems can also be derived directly from the very first principles, and at the same time we get new proofs of the two theorems analogous to those of Fermat and Wilson in number theory. Let \(A\) be a particular one of the \(p^{\pi}-1\) functions not divisible by \(P\). Then to any \(F\) among them there corresponds one and only one \(F'\) such that \(FF'\equiv A\Mod{P}\). Now if, \emph{first}, \(A\) is a quadratic non-residue of \(P\) (that is, if the congruence \(y^2\equiv A\Mod{P}\) is impossible), then \(F\) and \(F'\) are always incongruent, and the system of all \(p^{\pi}-1\) \NFolio{E57a}{17}functions \(F\) splits into \(\frac{1}{2}(p^{\pi}-1)\) pairs \(F\), \(F'\). It follows easily that
\[\prod(F)\equiv A^{\frac{1}{2}(p^{\pi}-1)}\Mod{P},\]
where the sign \(\prod\) has the same meaning as in \Go{en-E57a-s12}{art. 12}. But if, \emph{second}, \(A\) is a quadratic residue, that is, if the congruence \(y^2\equiv A\Mod{P}\) is possible, it is clear that it has two roots of the form \(W\) and \(-W\), and that the product of these two functions is \(\equiv -A\Mod{P}\). The remaining \(p^{\pi}-3\) functions \(F\), as in the first case, split into \(\frac{1}{2}(p^{\pi}-3)\) pairs of incongruent functions \(F\), \(F'\). It follows that in this case
\[\prod(F)\equiv -A^{\frac{1}{2}(p^{\pi}-1)}\Mod{P}.\]
Now since \(1\) is a quadratic residue of \(P\), from the second case we get first the theorem
\[\prod(F)+1\equiv 0\Mod{P},\]
then that
\[A^{\frac{1}{2}(p^{\pi}-1)}\equiv +1\text{ or }\equiv -1\Mod{P}\]
according as \(A\) is a quadratic residue or non-residue of \(P\), and finally that in both cases
\[A^{p^{\pi}-1}\equiv 1\Mod{P}.\]
Finally, the number of quadratic residues is determined as follows. We can divide the \(p^{\pi}-1\) functions \(F\) into \(\frac{1}{2}(p^{\pi}-1)\) pairs of the form \(F\), \(-F\), so that there are at most \(\frac{1}{2}(p^{\pi}-1)\) incongruent squares, and hence at most as many incongruent quadratic residues. But since any two different pairs do in fact give incongruent squares, as is easy to prove, there are indeed \(\frac{1}{2}(p^{\pi}-1)\) quadratic residues and just as many non-residues.

\Head{\SecMark{E57a-s16}{16}16.}
Let the symbol \(\left(\frac{A}{P}\right)\) mean \(+1\) or \(-1\) according as the function \(A\) (which is not divisible by the prime function \(P\)) is a quadratic residue or non-residue of \(P\). The following theorems are then clear:

1) If \(A\equiv B\Mod{P}\), then \(\left(\frac{A}{P}\right)=\left(\frac{B}{P}\right)\).

2) \(\left(\frac{AB}{P}\right)=\left(\frac{A}{P}\right)\left(\frac{B}{P}\right)\), or more generally, the product of an arbitrary number of functions (not divisible by \(P\)) is a quadratic \NFolio{E57a}{18}residue or non-residue according as the number of factors that are non-residues is even or odd.

We can give another criterion as well for deciding whether a function \(A\) is a quadratic residue or non-residue of \(P\). Divide all \(p^{\pi}-1\) functions \(F\) into \(\frac{1}{2}(p^{\pi}-1)\) pairs of the form \(F\), \(-F\), and choose an arbitrary function from each pair. We then get a group of \(\frac{1}{2}(p^{\pi}-1)\) functions \(F\) whose squares are all incongruent, and the remaining functions \(-F\) form another such group. Now multiply every function in one group by the function \(A\), and let \(\mu\) be the number of these products that are congruent to functions in the other group. It is then easy to show that
\[A^{\frac{1}{2}(p^{\pi}-1)}\equiv(-1)^{\mu}\Mod{P},\]
or \(\left(\frac{A}{P}\right)=(-1)^{\mu}\). So \(A\) is a quadratic residue or non-residue of \(P\) according as \(\mu\) is even or odd.

\Head{\SecMark{E57a-s17}{17}17.}
The question “Of which prime functions \(P\) is a given function \(A\) a quadratic residue?” is important for the theory of \emph{quadratic forms} (with functions of one variable \(x\)). By the preceding article, it reduces to the case in which \(A\) is a prime function \(R\) (of degree \(\varrho\)). The analogous question in number theory is, as is well known, answered by what is known as Legendre’s law of reciprocity (first proved by Gauss). This analogy, which has held so far in all the principles and proofs, leaves no doubt that there is a corresponding theorem in our theory. The theorem does indeed take the following form:
\[\left(\frac{P}{R}\right)\left(\frac{R}{P}\right)=\left(\frac{-1}{p}\right)^{\pi.\varrho},\]
where \(P\), \(R\) are \emph{primary} prime functions of degrees \(\pi\), \(\varrho\), respectively, and \(\left(\frac{-1}{p}\right)=(-1)^{\frac{1}{2}(p-1)}\) is the Legendre symbol. The case where \(P\), \(R\) are not primary can be reduced directly to this one. For if \(E\) is any one of the \(p-1\) units, we always have \(\left(\frac{A}{EP}\right)=\left(\frac{A}{P}\right)\), where \(A\) is any function not divisible by \(P\); further, \(\left(\frac{E}{P}\right)=\left(\frac{e}{p}\right)^{\pi}\), \NFolio{E57a}{19}where \(e\) is a number \(\equiv E\Mod{p}\) and \(\left(\frac{e}{p}\right)\) is the Legendre symbol. Both theorems are easy to prove.

The proof of our theorem can follow exactly the same lines as Gauss’s fifth proof of Legendre’s theorem, and then rests on the lemma proved at the end of the preceding article. Consider the complete systems of incongruent functions (except those that are \(\equiv 0\)) with respect to the three moduli \(P\), \(R\), \(PR\), taking in each case the incongruent functions whose degrees are less than that of the corresponding modulus. Divide each of these three systems into two groups of equal size, the first containing all functions \(F\) whose leading coefficient is congruent to one of the numbers \(1\), \(2\), \(\ldots\frac{1}{2}(p-1)\), while the other group contains the remaining functions \(-F\), whose leading coefficient is congruent to one of the numbers \(-1\), \(-2\), \(\ldots -\frac{1}{2}(p-1)\). The further division of the two groups of the third system, the one for the modulus \(PR\), into eight classes each with respect to the moduli \(P\), \(R\), and the deductions from it all the way to the final result that supplies the proof of the theorem, are so like those in the cited paper by Gauss that no one can fail to see how to carry the argument through. And with this we will leave this part of our theory, since its further development follows of itself.

\ShortRule
\Head{\SecMark{E57a-h175}{Determining the Prime Functions}Determining the Prime Functions.}
\Head{\SecMark{E57a-s18}{18}18.}
Let \(P\) be a prime function of degree \(\pi\) and let \(A\) be an arbitrary function. If we form the infinite series \(A\), \(A^p\), \(A^{p^2}\), \(A^{p^3}\ldots\), then of course a member \(A^{p^{m+n}}\) must be congruent to an earlier member \(A^{p^m}\) modulo \(P\) (if \(A\) is congruent to zero or to a unit, we already have \(A^p\equiv A\Mod{P}\)). Further, since in general \(A^{p^{\pi}}\equiv A\Mod{P}\), we may assume that \(m<\pi\). So if we raise the congruence \(A^{p^{m+n}}\equiv A^{p^m}\) to the power \(p^{\pi-m}\), we easily get \(A^{p^n}\equiv A\Mod{P}\). Now let \(\varrho>0\) be the least value of \(n\) for which this happens; we will say that the function \(A\) \emph{fits} the number \(\varrho\). Then the \(\varrho\) functions
\[A,\quad A^p,\quad A^{p^2},\quad\ldots\quad A^{p^{\varrho-1}}\tag{\(\mathfrak{A}\).}\]
\NFolio{E57a}{20}are all incongruent, for \(A^{p^{m+n}}\equiv A^{p^m}\) would again imply \(A^{p^n}\equiv A\). It then follows easily that if \(A^{p^n}\equiv A\), then \(n\) must be divisible by \(\varrho\). So \(\varrho\) is in any case a divisor of \(\pi\).

Now the question is: Are there in fact functions that fit each divisor \(\varrho\) of \(\pi\)? And how many? — First, it is clear that the number of (incongruent) functions that fit \(\varrho\) must be a multiple \(\varrho.\psi(\varrho)\) of \(\varrho\) (not ruling out zero for now). For if \(A\) fits \(\varrho\), then the \(\varrho\) functions in the collection (\(\mathfrak{A}\).) also fit \(\varrho\); likewise the \(\varrho\) functions
\[B, B^p, B^{p^2},\ldots B^{p^{\varrho-1}}\tag{\(\mathfrak{B}\).}\]
if \(B\) fits \(\varrho\). And finally, any two such collections (\(\mathfrak{A}\).) and (\(\mathfrak{B}\).) are either entirely identical or entirely distinct with respect to the modulus \(P\).

Further, it is clear that all functions that fit \(\varrho\) are to be sought among the roots of the congruence
\[y^{p^{\varrho}}\equiv y\Mod{P},\]
and that every root of this congruence fits a particular divisor of \(\varrho\). Finally, this congruence does in fact have \(p^{\varrho}\) incongruent roots, which follows at once from the fact that \(y^{p^{\pi}}-y\) is algebraically divisible by \(y^{p^{\varrho}}-y\). And since these \(p^{\varrho}\) roots also include all the functions that fit an arbitrary divisor \(\delta\) of \(\varrho\), we get the equation
\[\sum\delta.\psi(\delta)=p^{\varrho},\]
where the sign of summation refers to all the divisors \(\delta\) of \(\varrho\). If we now set up this equation for every divisor \(\varrho\) of \(\pi\), we obviously get as many equations as there are unknown numbers \(\psi(\delta)\) to determine. In the case where \(\pi\) is a power \(a^{\alpha}\) of a prime number \(a\), the solution follows at once. For if \(\alpha'\) is one of the numbers \(1\), \(2\), \(3\ldots\alpha\), then
\[\begin{aligned} 1.\psi(1)+a.\psi(a)+\cdots+a^{\alpha'}.\psi(a^{\alpha'})&=p^{a^{\alpha'}}\\ 1.\psi(1)+a.\psi(a)+\cdots+a^{\alpha'-1}\psi(a^{\alpha'-1})&=p^{a^{\alpha'-1}}.\end{aligned}\]
Consequently, \(a^{\alpha'}.\psi(a^{\alpha'})=p^{a^{\alpha'}}-p^{a^{\alpha'-1}}\) is the number of incongruent functions that fit the divisor \(a^{\alpha'}\) of \(\pi=a^{\alpha}\).

But we can also readily write down the general solution of the problem by means of \NFolio{E57a}{21}the following \emph{general theorem:} Let \(f(m)\) and \(F(m)\) be two functions of the integer \(m\) such that the latter is the sum of the values of the former at all divisors of \(m\). Conversely, then, \(f(m)\) can be expressed as an algebraic sum of a series of values of the function \(F(m)\). Let \(a\), \(b\), \(c\ldots\) be all the distinct prime numbers that divide \(m\). Then
\[f(m)=F(m)-\sum F\left(\frac{m}{a}\right)+\sum F\left(\frac{m}{ab}\right)-\sum F\left(\frac{m}{abc}\right)+\cdots,\]
where the signs of summation on the right refer in turn to all combinations of 1, 2, 3, and so on, of the prime numbers \(a\), \(b\), \(c\ldots\). And it is easy to see that the same theorem also holds when the functions \(f\), \(F\) refer to arbitrary elements \(m\), each of which has certain other elements corresponding to it by the same principles by which the divisors of an integer correspond to that integer.

Thus this theorem gives us at once the formula
\[\begin{aligned} \varphi(m)&=m-\sum\frac{m}{a}+\sum\frac{m}{ab}-\sum\frac{m}{abc}+\cdots\\ &=m\left(1-\frac{1}{a}\right)\left(1-\frac{1}{b}\right)\left(1-\frac{1}{c}\right)\cdots\end{aligned}\]
for the function ordinarily used in number theory, starting from the theorem \(\sum\varphi(\delta)=m\), where \(\delta\) is to run through all the divisors of \(m\).

Likewise, from the theorem \(\sum\varphi(N)=p^{\mu}\) proved in \Go{en-E57a-s10}{art. 10} we get the inverse formula
\[\begin{aligned} \varphi(M)&=p^{\mu}-\sum p^{\mu-\alpha}+\sum p^{\mu-(\alpha+\beta)}-\sum p^{\mu-(\alpha+\beta+\gamma)}+\cdots\\ &=p^{\mu}\left(1-\frac{1}{p^{\alpha}}\right)\left(1-\frac{1}{p^{\beta}}\right)\left(1-\frac{1}{p^{\gamma}}\right)\cdots,\end{aligned}\]
for in this case we had \(F(M)=p^{\mu}\).

In our case we have \(f(m)=m.\psi(m)\) and \(F(m)=p^m\), and so we find
\[m.\psi(m)=p^m-\sum p^{\frac{m}{a}}+\sum p^{\frac{m}{ab}}-\sum p^{\frac{m}{abc}}+\cdots\]
as the number of functions incongruent modulo \(P\) that fit the divisor \(m\) of the degree \(\pi\) of \(P\). Here again \(a\), \(b\), \(c\ldots\) denote all the distinct prime numbers that divide \(m\).

\NFolio{E57a}{22}Since this expression depends neither on the multiple \(\pi\) of the number \(m\) nor on the particular nature of the prime function \(P\), we might suspect that it has a more general meaning, as will indeed soon become clear.

\Head{\SecMark{E57a-s19}{19}19.}
\emph{Theorem:} The function \(x^{p^{\pi}}-x\) is congruent modulo \(p\) to the product of all the incongruent primary prime functions whose degrees are divisors of \(\pi\).~—

\emph{Proof:} 1) The function in question cannot contain factors congruent to one another, since its derivative is congruent to a unit.

2) It is divisible by every prime function \(R\) whose degree \(\varrho\) is a divisor of \(\pi\). For \(x^{p^{\varrho}}\equiv x\Mod{R}\), and if we keep raising both sides to the power \(p^{\varrho}\), we get
\[x\equiv x^{p^{\varrho}}\equiv x^{p^{2\varrho}}\equiv\cdots\equiv x^{p^{\pi}}\Mod{R}.\]

3) It cannot contain a prime factor of degree greater than \(\pi\). For if \(f(x)\) is an arbitrary function, then, as is easy to show, for every positive integer \(h\) we have
\[f(x)^{p^h}\equiv f(x^{p^h})\Mod{p}.\]
If, then, \(Q\) is any prime factor of \(x^{p^{\pi}}-x\), we have
\[f(x)^{p^{\pi}}\equiv f(x^{p^{\pi}})\equiv f(x)\Mod{Q}.\]
So all the functions \(f(x)\) incongruent with respect to \(Q\) are roots of the congruence \(y^{p^{\pi}}\equiv y\Mod{Q}\). Consequently the number of these functions incongruent with respect to \(Q\) cannot be greater than \(p^{\pi}\), and consequently the degree of \(Q\) cannot be greater than \(\pi\).

4) The degree of every prime factor of \(x^{p^{\pi}}-x\) is a divisor of \(\pi\). For it follows from 3) that the function \(x\), with respect to a prime function \(Q\) of degree \(\mu\), fits the number \(\mu\) itself (so that the \(\mu\) functions \(x\), \(x^p\), \(x^{p^2}\), \(\ldots x^{p^{\mu-1}}\) are incongruent with respect to \(Q\)). So if \(x^{p^{\pi}}\equiv x\Mod{Q}\), then \(\mu\) must be a divisor of \(\pi\).

5) The function \(x^{p^{\pi}}-x\) therefore contains all the prime functions whose degrees are divisors of \(\pi\), and only those. Further, it contains each only once, and since its leading coefficient is \(\equiv 1\Mod{p}\), it is congruent to the product of all the primary prime functions whose degrees are divisors of \(\pi\). Which was to be proved.

\NFolio{E57a}{23}\Head{\SecMark{E57a-s20}{20}20.}
So if we denote the number of primary prime functions of any degree \(\varrho\) by \(\psi(\varrho)\), then
\[\sum\varrho.\psi(\varrho)=p^{\pi},\]
where the sign of summation refers to all the divisors \(\varrho\) of the number \(\pi\). Comparing this formula with the one in \Go{en-E57a-s18}{art. 18}, where the general solution of such equations was given, we see that the function \(\psi\) has the same value here as there whenever the arguments are the same, and it is now not hard to show that it means the same thing in both investigations.

First we conclude from the form for \(m.\psi(m)\) developed in \Go{en-E57a-s18}{art. 18} that there really are prime functions of every degree \(m\). For if the right-hand side were \(=0\), we could divide it by its last term \(p^{\frac{m}{abc\ldots}}\), from which it would follow that the number 1 could be written as an algebraic sum of a series of powers of a prime number \(p(>1)\). That is impossible, since 1 is not divisible by \(p\); and \(m.\psi(m)\) cannot be negative by its very meaning.

Now let \(P\) be a prime function of degree \(\pi\), and let \(A\) be a function that fits the divisor \(\varrho\) of \(\pi\) with respect to the modulus \(P\). Then the coefficients of all the powers of \(y\) in the product
\[(y-A)(y-A^p)(y-A^{p^2})\ldots(y-A^{p^{\varrho-1}})\]
are congruent to \emph{numbers} modulo \(P\). For every coefficient is a symmetric function of the \(\varrho\) functions \(A\), \(A^p\), \(\ldots A^{p^{\varrho-1}}\) and so remains congruent to itself if \(x\) is replaced by \(x^p\), that is, it is a root of the congruence \(y^p\equiv y\Mod{P}\). In other words, this group of \(\varrho\) functions that fit the divisor \(\varrho\) forms the complete system of roots of a congruence
\[R(y)\equiv 0\Mod{P}\]
of degree \(\varrho\), whose coefficients are independent of \(x\). Conversely, it is also easy to show that if a congruence whose coefficients are independent of \(x\) has a root \(A\) that fits the divisor \(\varrho\) of \(\pi\), it must also have the remaining \(\varrho-1\) functions \(A^p\), \(A^{p^2}\), \(\ldots A^{p^{\varrho-1}}\) as roots (a theorem that can easily be generalized). It follows that \(R(y)\) cannot be decomposed modulo \(p\) into factors of lower degree, \NFolio{E57a}{24}or, in other words, that \(R(x)\) is a prime function of degree \(\varrho\). The congruence
\[y^{p^{\pi}}-y\equiv\prod(y-F)\Mod{P},\]
which holds identically, therefore leads to the decomposition of the function \(y^{p^{\pi}}-y\) into its irreducible factors with respect to the modulus \(p\) if we combine into a single factor, each time, the factors for a group of functions \(F\) that belong together and fit one and the same number. This fully sets out the connection between the considerations in \Go{en-E57a-s18}{art. 18} and the count of prime functions.

\Head{\SecMark{E57a-s21}{21}21.}
Now let \(M\) be an arbitrary function of degree \(\mu\), with
\[M\equiv EA^aB^bC^c\ldots\Mod{p},\]
where \(E\) is a unit and \(A\), \(B\), \(C\), etc., are incongruent primary prime functions of degrees \(\alpha\), \(\beta\), \(\gamma\), etc., in that order. Let \(\pi\) further be any number divisible by all the numbers \(\alpha\), \(\beta\), \(\gamma\), etc., and \(P\) a prime function of degree \(\pi\). Then by what precedes, each of the congruences
\[A(y)\equiv 0\Mod{P},\quad B(y)\equiv 0\Mod{P},\quad\text{etc.}\]
has as many incongruent roots as its degree, and the degree is precisely the number that its roots fit. It follows that we can always set up a congruence of the following form that holds \emph{identically}:
\[M(y)\equiv E\{\prod(y-A')\}^a\{\prod(y-B')\}^b\ldots\Mod{P},\]
where
\[\prod(y-A')=(y-A')(y-A'^p)\ldots(y-A'^{p^{\alpha-1}})\]
and \(A'\) is a function that fits the divisor \(\alpha\) of \(\pi\).

\Head{\SecMark{E57a-s22}{22}22.}
Finally, we can also give a separate expression for the product of all primary prime functions of a given degree \(m\), with the help of a theorem analogous to the one stated without proof in \Go{en-E57a-s18}{art. 18} and easily derived from it by passing to logarithms. The following line of thought leads to it. If \(a\), \(b\) are two positive integers and \(c<b\) is the (nonnegative) remainder when \(a\) is divided by \(b\), then \(x^c-1\) is the remainder left by the algebraic division of \(x^a-1\) by \(x^b-1\); \NFolio{E57a}{25}and this still holds if we substitute any positive integer \(p\) for \(x\). So if \(h\) is the greatest common divisor of \(a\), \(b\), then \(x^h-1\) is algebraically the greatest common divisor of \(x^a-1\), \(x^b-1\); and similarly, in the ordinary sense, \(p^h-1\) is the greatest common divisor of \(p^a-1\), \(p^b-1\). Applying the same theorem again, we find that \(x^{p^h-1}-1\) is algebraically the greatest common divisor of \(x^{p^a-1}-1\), \(x^{p^b-1}-1\), and thus also that \(x^{p^h}-x\) is the greatest common divisor of \(x^{p^a}-x\), \(x^{p^b}-x\).

Now let \(m\) be an arbitrary positive integer divisible by no prime numbers other than \(a\), \(b\), \(c\ldots\). It follows from the preceding principles that
\[(x^{p^m}-x):\prod(x^{p^{\frac{m}{a}}}-x)\times\prod(x^{p^{\frac{m}{ab}}}-x):\prod(x^{p^{\frac{m}{abc}}}-x)\times\cdots\]
is a polynomial. Here the product sign \(\prod\) refers in turn to the various combinations taken 1, 2, 3, and so on at a time; and the alternating division and multiplication signs refer in each case only to the product immediately following.

If we now take \(p\) to be a prime number, it follows from the preceding articles that the polynomial formed according to the rule just described is congruent modulo \(p\) to the product of all the incongruent primary prime functions of degree \(m\). The degree of this function, in agreement with \Go{en-E57a-s18}{art. 18}, is
\[p^m-\sum p^{\frac{m}{a}}+\sum p^{\frac{m}{ab}}-\sum p^{\frac{m}{abc}}+\cdots.\]

The common source of the theorem stated in \Go{en-E57a-s18}{art. 18} and the analogous one just used is as follows. Let \(m\) be an arbitrary integer, and let \(a\), \(b\), \(c\), \(\ldots k\) be all the distinct prime numbers that divide \(m\). Form two separate collections \(D\), \(D'\) of divisors of the number \(m\) according to the following principle. First put all the divisors of the number \(m\) in the collection \(D\); put in the collection \(D'\) all the divisors of \(\frac{m}{a}\), all the divisors of \(\frac{m}{b}\), and so on. Next, back in the collection \(D\), put all the divisors of \(\frac{m}{ab}\), of \(\frac{m}{ac}\), of \(\frac{m}{bc}\), and so on. Then back in the collection \(D'\) put all the divisors of \(\frac{m}{abc}\), and so on, until at last we have also put all the divisors of \(\frac{m}{abc\ldots k}\) in either the collection \(D\) or the collection \(D'\), \NFolio{E57a}{26}according as the number of prime numbers \(a\), \(b\), \(c\), \(\ldots k\) is even or odd. Then it is easy to show that every divisor of the number \(m\) occurs just as often in one collection as in the other, except for the divisor \(m\) itself, which occurs only in the collection \(D\) and only once. A glance is enough to derive from this the inversions of the equations
\[\sum f(\delta)=F(m)\text{ or }\prod f(\delta)=F(m),\]
in which the sign of summation or product sign \(\sum\) or \(\prod\) refers to all the divisors \(\delta\) of an \emph{arbitrary} number \(m\). These solutions are contained in the formulas
\[f(m)=F(m)-\sum F\left(\frac{m}{a}\right)+\sum F\left(\frac{m}{ab}\right)-\text{etc.}\]
or
\[f(m)=F(m):\prod F\left(\frac{m}{a}\right)\times\prod F\left(\frac{m}{ab}\right):\ldots.\]

Göttingen, October 1856.

\UnitStart{E57b}{1}{1857b. Cyclotomic Equations}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~27--30}
\NFolio{E57b}{27}\ChapTitle{Proof of the Irreducibility of Cyclotomic Equations.}
\Center{(By Mr. Dedekind of Göttingen.)}
After Gauss first proved the irreducibility of the equation \(\frac{x^p-1}{x-1}=0\) for the case where \(p\) is a prime number, it was natural to conjecture a similar theorem concerning the division of the circumference of a circle into an arbitrary number \(m\) of equal parts. The theorem would read as follows:

\emph{“The equation of degree \(\varphi(m)\) whose roots are all the \(\varphi(m)\) primitive roots of the equation \(x^m=1\) is irreducible.”}

Gauss’s proof was followed first by a series of other proofs by Kronecker, Schönemann, and Eisenstein, which rest on essentially different principles but all concern the same, simplest case, in which \(m\) is a prime number. Yet it is easy to see that these principles also apply to the case where \(m\) is divisible by just one prime number and is thus a power of that prime, and in particular Kronecker’s and Eisenstein’s proofs were generalized in this sense by Serret. But these principles no longer suffice once the number \(m\) is divisible by several prime numbers, because the equation in question then takes on an essentially different character in several respects. Kronecker was the first to draw attention to this point, in a paper that also contains the first proof of the theorem above, and indeed of a more general theorem. Now although this theorem is not actually necessary for the algebraic solution of the equation \(x^m=1\), since, as is well known, this solution can always be reduced to the case where \(m\) is a power of a single prime number, a new proof of the theorem, distinguished by its simplicity, may perhaps deserve the attention of mathematicians who work in this part of algebra.

\Head{\SecMark{E57b-s1}{1}1.}
The new proof rests on elementary theorems on congruences of higher degrees, and for these I will refer to the preceding \NFolio{E57b}{28}paper on their theory. In addition, I use the following theorem, first proved by Schönemann: If
\[f(x)=(x-\alpha)(x-\beta)\ldots(x-\lambda)\]
is a polynomial with real integer coefficients, \(p\) an absolute prime number, and
\[f_1(x)=(x-\alpha^p)(x-\beta^p)\ldots(x-\lambda^p),\]
then the coefficients of the latter function are likewise real integers and are congruent to the corresponding coefficients of \(f(x)\) modulo \(p\), in symbols
\[f_1(x)\equiv f(x)\Mod{p}.\]
For a direct proof of this theorem, which is really only a very special algebraic application of the theory of higher congruences just mentioned, the following remark may suffice. If we take \(\alpha\), \(\beta\), \(\ldots\lambda\) to be wholly indeterminate quantities and denote any two corresponding coefficients of the functions \(f(x)\) and \(f_1(x)\) by \(A\) and \(A_1\), it is clear that we can set \(A^p=A_1+pA_2\), where \(A_1\) and \(A_2\) are polynomials in \(\alpha\), \(\beta\), \(\ldots\lambda\) with integer coefficients and are at the same time symmetric, and hence (by the fundamental theorem on the transformation of symmetric functions) are also polynomials with integer coefficients in the coefficients \(A\) of \(f(x)\). So if these coefficients are real integers, we get \(A^p\equiv A_1\Mod{p}\), and by Fermat’s theorem we also get \(A\equiv A_1\Mod{p}\), which was to be proved.

\Head{\SecMark{E57b-s2}{2}2.}
Let \(\alpha\) now be any primitive root of the equation \(x^m=1\), and let \(f(x)\) be the irreducible factor of \(x^m-1\) that is divisible by \(x-\alpha\). Its rational coefficients must all be integers if we take the coefficient of the highest power of \(x\) to be one (Disqu. Arithm. art. 42). The theorem to be proved is then identical with the following: \emph{“The roots of the equation \(f(x)=0\) are all the \(\varphi(m)\) primitive \(m\)th roots of unity, and no others.”} The latter part of this theorem is not difficult to prove, but for completeness we will not pass over it here. If \(\alpha^r\) is any root of the equation \(f(x)=0\)—and all its roots are indeed of this form—then it follows in the usual way from the irreducibility of \(f(x)\) that every member of the series \(\alpha^r\), \(\alpha^{r^2}\), \(\alpha^{r^3}\ldots\) is a root of the equation, and that sooner \NFolio{E57b}{29}or later there must be a member \(\alpha^{r^n}\) of this series that is \(=\alpha\). But it follows that \(r^n\equiv 1\Mod{m}\), and so \(r\) is a number relatively prime to \(m\), and consequently \(\alpha^r\) is also a \emph{primitive} \(m\)th root of unity.

Much harder is the proof of the first part, namely that, conversely, every primitive \(m\)th root of unity (that is, every \(\alpha^r\) with \(r\) a number relatively prime to \(m\)) satisfies the equation \(f(x)=0\). But the problem can at once be reduced to the simplest case, in which \(r\) is an absolute prime number, which of course must not divide \(m\). For if we have proved that \(\alpha^r\), \(\alpha^s\) satisfy the equation \(f(x)=0\), then \(\alpha^{r.s}\) must satisfy it as well. For by assumption \(\alpha\) satisfies the rational equation \(f(x^r)=0\), so every other root \(\alpha^s\) of the irreducible equation \(f(x)=0\) must satisfy it too. Obviously, then, it remains only to show that every \(\alpha^p\) satisfies the equation \(f(x)=0\) when \(p\) is an absolute prime number that does not divide \(m\).

\Head{\SecMark{E57b-s3}{3}3.}
To prove this, notice that the roots of the irreducible equation \(f_1(x)=0\) satisfied by \(\alpha^p\) must coincide with the \(p\)th powers of the roots of the equation \(f(x)=0\). For since \(\alpha^p\) is a rational function of \(\alpha\) just as \(\alpha\) is of \(\alpha^p\) (namely \(=(\alpha^p)^{p'}\) if \(pp'\equiv 1\Mod{m}\)), the degrees of the two functions \(f(x)\) and \(f_1(x)\) must be equal. Thus if we write
\[f(x)=(x-\alpha)(x-\beta)\ldots(x-\lambda),\]
then
\[f_1(x)=(x-\alpha^p)(x-\beta^p)\ldots(x-\lambda^p),\]
and consequently by Schönemann’s theorem proved above,
\[f_1(x)\equiv f(x)\Mod{p}.\]
And from this \emph{congruence} between the two functions \(f(x)\) and \(f_1(x)\) their \emph{identity} follows as well. For suppose the two irreducible functions \(f(x)\) and \(f_1(x)\) are not identical. They can then have no common factor, and consequently \(x^m-1\) is divisible by their product, since \(x^m-1\) is divisible both by \(f(x)\) and by \(f_1(x)\). So \(x^m-1\) would be equal to a product of factors of which at least two were congruent to each other modulo \(p\). Then (by \Go{en-E57a-s6}{art. 6} of the preceding paper on higher congruences) the \NFolio{E57b}{30}function \(x^m-1\) would have common divisors modulo \(p\) with its first derivative \(mx^{m-1}\). But since \(m\) is not divisible by \(p\), and consequently \(mx^{m-1}\) is not \(\equiv 0\Mod{p}\) either, the only primary prime factors of \(mx^{m-1}\) modulo \(p\) are those \(\equiv x\); and obviously \(x^m-1\) has no such prime factor modulo \(p\), for otherwise \(x\equiv 0\) would also give \(x^m-1\equiv 0\), which of course is not the case.

Thus the two functions \(f(x)\) and \(f_1(x)\) are identical. So every \(\alpha^p\), and hence every \(\alpha^r\), satisfies one and the same irreducible equation \(f(x)=0\) if \(r\) is a number relatively prime to \(m\). Which was to be proved.

Göttingen, October 1856.

\UnitStart{E59}{1}{1859. Mathematical Communications}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~4 (1859), pp.~346--365}
\NFolio{E59}{346}\ChapTitle{Mathematical Communications}
\Center{by Dr. Richard Dedekind.}
\Head{\SecMark{E59-h220}{I. Derivation of the General Form of Spherical Harmonics}I. Derivation of the General Form of Spherical Harmonics.}
\Head{\SecMark{E59-s1}{1}1.}
Laplace, Jacobi, and Dirichlet have treated this problem in various ways; in what follows we will take a more elementary path. We start from the following definition: “By a spherical harmonic of order \(n\) we mean any polynomial \(Y\) in the three spherical coordinates
\[\cos\Theta,\quad \sin\Theta \cos\varphi,\quad \sin\Theta \sin\varphi\]
for which the partial differential equation
\[n(n+1)\sin\Theta\cdot Y+\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}=0\tag{I}\]
\NFolio{E59}{347}holds.” It is well known that both \(v=\varrho^nY\) and \(v=\varrho^{-(n+1)}Y\) are then solutions of the differential equation
\[\sin\Theta\cdot\frac{d}{d\varrho}\left(\varrho^2\frac{dv}{d\varrho}\right)+\frac{d}{d\Theta}\left(\sin\Theta\frac{dv}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2v}{d\varphi^2}=0\tag{II}\]
or, regarded as functions of the three rectangular Cartesian coordinates \(\xi=\varrho \cos\Theta\), \(\eta=\varrho \sin\Theta \cos\varphi\), \(\zeta=\varrho \sin\Theta \sin\varphi\), of the equation
\[\frac{d^2v}{d\xi^2}+\frac{d^2v}{d\eta^2}+\frac{d^2v}{d\zeta^2}=0.\tag{III}\]
In our investigation, however, we will take only equation (I) as our starting point.

\Head{\SecMark{E59-s2}{2}2.}
Since \(Y\) is to be a polynomial in \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), and hence a sum of terms of the form
\[\mathrm{Const}\cdot \cos\Theta^{\alpha}\sin\Theta^{\beta+\gamma}\cos\varphi^{\beta}\sin\varphi^{\gamma},\]
in which \(\alpha\), \(\beta\), \(\gamma\) are positive integers or zero, and since the identity
\[\cos\Theta^2+(\sin\Theta \cos\varphi)^2+(\sin\Theta \sin\varphi)^2=1\]
lets us rewrite such a function in infinitely many different ways without changing its character, it is useful first to fix a \Sp{normal form} into which every such function can always be put, and in only one way, and which in turn includes no other functions.

The following observation gives us such a form quite easily. As we know from the formulas for turning the products \(2\sin a\sin b\), \(2\cos a\cos b\), \(2\sin a\cos b\) into a sum of two cosines \NFolio{E59}{348}or sines, we can always write, according as \(\gamma\) is even or odd,
\[\cos\varphi^{\beta}\sin\varphi^{\gamma}=a\cos(\beta+\gamma)\varphi+a_1\cos(\beta+\gamma-2)\varphi+a_2\cos(\beta+\gamma-4)\varphi+\ldots\]
or
\[\cos\varphi^{\beta}\sin\varphi^{\gamma}=b\sin(\beta+\gamma)\varphi+b_1\sin(\beta+\gamma-2)\varphi+b_2\sin(\beta+\gamma-4)\varphi+\ldots,\]
where \(a\), \(a_1\), \(a_2\), \(\ldots\) and \(b\), \(b_1\), \(b_2\ldots\) stand for fixed numerical coefficients. Further, since
\[\sin\Theta^{\beta+\gamma}=(1-\cos\Theta^2)\sin\Theta^{\beta+\gamma-2}=(1-\cos\Theta^2)^2\sin\Theta^{\beta+\gamma-4}=\ldots,\]
it is clear that we can put each individual term of a polynomial in \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), and hence the whole function itself, in the form
\[\sum_{s=0}^{s=k}(y_s\cos s\varphi+z_s\sin s\varphi)\sin\Theta^s,\tag{1}\]
where \(y_s\) and \(z_s\) are polynomials in \(\cos\Theta\), and \(k\) denotes the greatest value of \(\beta+\gamma\).

It is well known that there is only one way to put a polynomial in \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\) in this form; that is, two sums of form (1) above can be identical only if their individual terms, and hence also the functions \(y_s\), \(z_s\) in one sum, are identical with their counterparts in the other. The shortest proof is to multiply by \(\cos s\varphi.d\varphi\) or by \(\sin s\varphi.d\varphi\) and integrate between the limits \(0\) and \(2\pi\).

Finally, the converse, that every such sum of form (1) is also a polynomial in \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\), follows at once from de Moivre’s theorem \NFolio{E59}{349}\[\sin\Theta^s\cos s\varphi+i\sin\Theta^s\sin s\varphi=(\sin\Theta \cos\varphi+i\sin\Theta \sin\varphi)^s,\]
where \(i=\sqrt{-1}\).

Thus form (1) is a normal form of the kind we called for above.

\Head{\SecMark{E59-s3}{3}3.}
We must now find the most general form of the polynomials \(y_s\), \(z_s\) in \(\cos\Theta\) for which expression (1) is a spherical harmonic of order \(n\), that is, satisfies the differential equation (I). For short, let us write \(x\) for \(\cos\Theta\) where it occurs in the functions \(y_s\), \(z_s\), so that \(dx=-\sin\Theta.d\Theta\). If we now substitute expression (1) into the differential equation (I), we find (since, by what precedes, the coefficient of \(\cos s\varphi\), like that of \(\sin s\varphi\), must separately be \(=0\) in the resulting equation) that the two polynomials \(y_s\), \(z_s\) in \(x=\cos\Theta\) must be solutions of the \(2\)nd-order linear differential equation
\[[n(n+1)-s(s+1)]u-2(s+1)x\frac{du}{dx}+(1-x^2)\frac{d^2u}{dx^2}=0\quad[s].\]
And conversely, it is clear that expression (1) will then be a spherical harmonic of order \(n\).

We will now study this differential equation \([s]\), but we will also consider the cases in which \(s\) is a \Sp{negative} integer, while always assuming that \(n\) is a positive integer or zero. Differentiating equation \([s]\), we get
\[[n(n+1)-(s+1)(s+2)]\frac{du}{dx}-2(s+2)x\frac{d^2u}{dx^2}+(1-x^2)\frac{d^3u}{dx^3}=0,\]
\NFolio{E59}{350}which gives us the following theorem at once: If \(u\) satisfies equation \([s]\), then \(\frac{du}{dx}\) satisfies equation \([s+1]\), and hence \(\frac{d^ru}{dx^r}\) satisfies equation \([s+r]\), where \(r\) is any positive integer.

Now for \(s=-(n+1)\) we find that the general integral of the equation
\[2nx\frac{du}{dx}+(1-x^2)\frac{d^2u}{dx^2}=0\quad[-(n+1)]\]
is the function
\[c\int(x^2-1)^ndx+c_1.\]
Hence, by the theorem just proved,
\[c\frac{d^{n+s}(x^2-1)^n}{dx^{n+s}}=cD^{n+s}(x^2-1)^n\]
is a solution of equation \([s]\), and this solution is a polynomial in \(x\). It holds for all integer values of \(s\) between \(-n\) and \(+n\).

We still have to prove that for all integer values of \(s\) between \(0\) and \(+n\), every polynomial solution of equation \([s]\) is included in the form just found. For if \(y\) and \(z\) are any two nonzero solutions of equation \([s]\), so that
\[\begin{gathered}[n(n+1)-s(s+1)]y-2(s+1)x\frac{dy}{dx}+(1-x^2)\frac{d^2y}{dx^2}=0\\ [n(n+1)-s(s+1)]z-2(s+1)x\frac{dz}{dx}+(1-x^2)\frac{d^2z}{dx^2}=0,\end{gathered}\]
then it follows at once that
\[-2(s+1)x\left\{z\frac{dy}{dx}-y\frac{dz}{dx}\right\}+(1-x^2)\left\{z\frac{d^2y}{dx^2}-y\frac{d^2z}{dx^2}\right\}=0,\]
and since \NFolio{E59}{351}\[z\frac{d^2y}{dx^2}-y\frac{d^2z}{dx^2}=\frac{d}{dx}\left\{z\frac{dy}{dx}-y\frac{dz}{dx},\right\}\]
integration gives
\[z\frac{dy}{dx}-y\frac{dz}{dx}=\frac{\mathrm{Const}}{(x^2-1)^{s+1}}.\]
Now if \(y\) and \(z\) are polynomials in \(x\), and \(s\) is one of the numbers \(0\), \(1\), \(2\), \(\ldots n\), this equation can hold only if \(\mathrm{Const}=0\); it follows that
\[z\frac{dy}{dx}=y\frac{dz}{dx},\quad z=\mathrm{Const}.y,\]
which was to be proved.

Now that we have found the most general form of the functions \(y_s\), \(z_s\) for a positive \(s\eqqless n\), it remains only to ask whether polynomial solutions of equation \([s]\) also exist for \(s>n\). Suppose \(r\) is the degree of such a solution. Substituting it into the differential equation \([s]\) and comparing the coefficients of \(x^r\), we immediately get the equation
\[n(n+1)-s(s+1)-2(s+1)r-r(r-1)=0\]
or
\[n(n+1)-(r+s)(r+s+1)=0,\]
from which it follows that
\[r+s=n\text{ or }=-(n+1).\]
If, then, \(s>n\), \(r\) would be negative in both cases, so no such solution exists.

In this way we have found
\[Y=\sum_{s=0}^{s=n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)D^{n+s}(x^2-1)^n\cdot \sin\Theta^s\]
as the most general form of a spherical harmonic of order \(n\), with \(\alpha_s\), \(\beta_s\) denoting entirely arbitrary constants, \NFolio{E59}{352}whose number is \(=2n+1\), and with \(x=\cos\Theta\).

\Head{\SecMark{E59-s4}{4}4.}
Although the original problem has been completely solved in what precedes, it will not be out of place to derive the beautiful theorems of Jacobi and others from the same source, the differential equation \([s]\).

If \(s\) is an integer between \(0\) and \(+n\), it follows from the preceding section that
\[D^{n-s}(x^2-1)^n\]
is a solution of the differential equation \([-s]\); this polynomial is plainly divisible by \((x^2-1)^s\). Let us therefore set
\[D^{n-s}(x^2-1)^n=(x^2-1)^sw\]
and try to find the polynomial \(w\).

Leaving aside the particular meaning we gave \(w\), let us substitute the expression \((x^2-1)^sw\) into the differential equation \([-s]\). We find that \(w\) must satisfy equation \([s]\), which gives the general theorem: \Sp{If \(w\) satisfies the differential equation \([s]\), then \((x^2-1)^sw\) satisfies the differential equation \([-s]\), and conversely.}

In our case (where \(0\eqqless s\eqqless+n\)), this means that the polynomial must be
\[w=\mathrm{Const}\cdot D^{n+s}(x^2-1)^n.\]

Substituting this into the preceding equation and comparing the coefficients of \(x^{n+s}\) on both sides, we get Jacobi’s theorem: \NFolio{E59}{353}\[D^{n-s}(x^2-1)^n=\frac{\Pi(n-s)}{\Pi(n+s)}(x^2-1)^sD^{n+s}(x^2-1)^n.\]
It has been proved only for \(0\leqq s\leqq n\), to be sure, but its validity extends at once to the whole interval \(-n\eqqless s\eqqless+n\).

Repeated integration by parts readily gives
\[\begin{aligned}\int_{-1}^{+1}D^m(x^2-1)^mD^n(x^2-1)^ndx&=(-1)^s\int_{-1}^{+1}D^{m-s}(x^2-1)^m.D^{n+s}(x^2-1)^n.dx\\ &=(-1)^m\int_{-1}^{+1}(x^2-1)^mD^{n+m}(x^2-1)^n\cdot dx.\end{aligned}\]
It follows at once that
\[\int_{-1}^{+1}D^m(x^2-1)^mD^n(x^2-1)^ndx=0\]
if \(m>n\), and therefore also, since the left-hand side is symmetric in \(m\) and \(n\), if \(m<n\). But if \(m=n\), it follows that
\[\int_{-1}^{+1}[D^n(x^2-1)^n]^2dx=\Pi(2n)\cdot\int_{-1}^{+1}(1-x^2)^ndx.\]
Now since
\[\int(1-x^2)^ndx=\frac{x(1-x^2)^n}{2n+1}+\frac{2n}{2n+1}\int(1-x^2)^{n-1}dx,\]
we have
\[\int_{-1}^{+1}(1-x^2)^ndx=\frac{2n}{2n+1}\int_{-1}^{+1}(1-x^2)^{n-1}dx=\frac{2n(2n-2)\ldots4.2}{(2n+1)(2n-1)\ldots5.3}.2,\]
and consequently
\[\int_{-1}^{+1}[D^n(x^2-1)^n]^2dx=\frac{2}{2n+1}\cdot[2^n\Pi(n)]^2.\]

Finally, we still need the value of \(D^{n+s}(x^2-1)^n\) at \(x=1\), which we will denote \NFolio{E59}{354}by \(h_s\). Since \(D^{n+s}(x^2-1)^n\) satisfies the differential equation \([s]\), we get
\[[n(n+1)-s(s+1)]h_s-2(s+1)h_{s+1}=0,\]
and hence
\[h_s=\frac{2(s+1)}{(n-s)(n+s+1)}h_{s+1}=\frac{\Pi(n+s)}{\Pi(n-s)}\cdot\frac{2^n\Pi(n)}{2^s\Pi(s)},\]
since \(h_n=\Pi(2n)\).

\Head{\SecMark{E59-s5}{5}5.}
On a sphere of radius \(=1\), let us take a fixed point \(p\) as the pole of a system of polar coordinates, and let \(\Theta\) denote the polar distance \(p\mu\) of any point \(\mu\) on the sphere, and \(\varphi\) the angle that the meridian \(p\mu\) makes with a fixed meridian. Then any function \(f(\Theta,\varphi)\) of \(\Theta\), \(\varphi\) within the limits \(0<\Theta<\pi\), \(0<\varphi<2\pi\) can be regarded as a function of the position of a point \(\mu\) on this sphere. Now let \(\sigma\) be a part of this sphere with an arbitrary boundary, \(ds\) an infinitely small element of its boundary, and \(N\) the inward spherical normal at \(ds\). Further, let \(Y\), \(Z\) be two functions of \(\Theta\), \(\varphi\) which, together with their first partial derivatives, are finite and continuous within the domain \(\sigma\). Then we find that
\[\iint\left\{\frac{d}{d\Theta}\left(Z\sin\Theta\frac{dY}{d\Theta}\right)+\frac{d}{d\varphi}\left(Z\cdot\frac{1}{\sin\Theta}\frac{dY}{d\varphi}\right)\right\}d\Theta d\varphi=-\int Z\frac{dY}{dN}.ds,\]
where the double integral on the left extends over all values \(\Theta\), \(\varphi\) that correspond to points inside \(\sigma\), while on the right the integration extends over the whole boundary \(s\) of \(\sigma\), and \(\frac{dY}{dN}\) denotes the derivative of \(Y\) \NFolio{E59}{355}taken in the direction of the inward normal \(N\). To see that this theorem is true, we need only carry out one integration in each of the two parts on the left.

On the other hand,
\[\begin{gathered}\frac{d}{d\Theta}\left(Z\sin\Theta\frac{dY}{d\Theta}\right)+\frac{d}{d\varphi}\left(Z\frac{1}{\sin\Theta}\frac{dY}{d\varphi}\right)=\\ Z\left\{\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}\right\}+\sin\Theta\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta}\frac{dZ}{d\varphi}\frac{dY}{d\varphi}.\end{gathered}\]
If, then, \(Y\) is a spherical harmonic of order \(n\), so that
\[\frac{d}{d\Theta}\left(\sin\Theta\frac{dY}{d\Theta}\right)+\frac{1}{\sin\Theta}\frac{d^2Y}{d\varphi^2}=-n(n+1)\sin\Theta\cdot Y,\]
we get the following theorem:
\[n(n+1)\int ZYd\sigma-\int\left\{\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta^2}\frac{dZ}{d\varphi}\frac{dY}{d\varphi}\right\}d\sigma=\int Z\frac{dY}{dN}ds,\tag{IV}\]
where \(d\sigma=\sin\Theta d\Theta d\varphi\) denotes an infinitely small element of \(\sigma\), and the integrals on the left are to extend over \(\sigma\), the one on the right over the boundary \(s\) of \(\sigma\). For \(Z=1\) we get
\[n(n+1)\int Yd\sigma=\int\frac{dY}{dN}ds,\tag{V}\]
and this equation is simply a transformation of the fundamental equation (I). Conversely, (I) can be recovered from (V) by taking for \(\sigma\) the surface element \(d\sigma=\sin\Theta d\Theta d\varphi\) bounded by two infinitely close parallel circles (\(\Theta\) and \(\Theta+d\Theta\)) and two infinitely close meridians (\(\varphi\) and \(\varphi+d\varphi\)). But equation (V) expresses a geometric property of the function of position \NFolio{E59}{356}\(Y\) that is entirely independent of the particular system of polar coordinates \((\Theta,\varphi)\) we chose. So if we take any other system of polar coordinates, that is, a new pole \(p'\) and a new initial meridian, and denote by \(\omega\) the new polar distance \(p'\mu\), and by \(\psi\) the angle that the meridian \(p'\mu\) makes with the new initial meridian, then \(Y\), as a function of the new coordinates \(\omega\), \(\psi\), must satisfy the partial differential equation
\[n(n+1)\sin\omega.Y+\frac{d}{d\omega}\left(\sin\omega\cdot\frac{dY}{d\omega}\right)+\frac{1}{\sin\omega}\frac{d^2Y}{d\psi^2}=0.\tag{VI}\]
Further, it is known from the theory of transformations of orthogonal coordinates that each of the three quantities
\[\cos\Theta,\quad \sin\Theta \cos\varphi,\quad \sin\Theta \sin\varphi\]
is a homogeneous linear function of the three quantities
\[\cos\omega,\quad \sin\omega \cos\psi,\quad \sin\omega \sin\psi\]
(and conversely). Thus \(Y\) is also a polynomial in these last three quantities. So we see that the definition of a spherical harmonic originally given is quite independent of the coordinate system on which it is based. If, then, for short, we write \(\lambda\) for \(\cos\omega\), an identity of the following form always holds:
\[\begin{aligned}Y&=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^s\cdot D^{n+s}(x^2-1)^n\\ &=\sum_{0}^{n}(a_s\cos s\psi+b_s\sin s\psi)\sin\omega^s\cdot D^{n+s}(\lambda^2-1)^n.\end{aligned}\]

\Head{\SecMark{E59-s6}{6}6.}
We use the results of the preceding section to solve the following problem: \Sp{Find the most general form of a spherical harmonic of order \(n\)} \NFolio{E59}{357}\[P=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^s\cdot D^{n+s}(x^2-1)^n\]
\Sp{that has a constant value on each individual circle in a system of parallel circles of given position.}

The position of the system of parallel circles is given by the position of their pole \(p'\). If we denote the coordinates \(\Theta\), \(\varphi\) of \(p'\) by \(\Theta'\), \(\varphi'\) and take \(p'\) as the pole of a new system of polar coordinates \(\omega\), \(\psi\), then
\[\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi')=\lambda.\]
Since the spherical harmonic \(P\) is to depend only on \(\omega\) and not on \(\psi\), we have (by the final formula of the preceding section)
\[P=\mathrm{Const}\cdot D^n(\lambda^2-1)^n.\]

It remains, then, to find the coefficients \(\alpha_s\), \(\beta_s\) in the identity
\[D^n(\lambda^2-1)^n=\sum_{0}^{n}(\alpha_s\cos s\varphi+\beta_s\sin s\varphi)\sin\Theta^sD^{n+s}(x^2-1)^n\]
as functions of \(\Theta'\), \(\varphi'\). Now the left-hand side is a polynomial in
\[\lambda=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi'),\]
hence symmetric in \(\Theta\), \(\varphi\) and \(\Theta'\), \(\varphi'\), and thus a spherical harmonic of order \(n\) in \(\Theta'\), \(\varphi'\) as well. We can therefore see in advance that we must have
\[D^n(\lambda^2-1)^n=\sum_{0}^{n}\gamma_s\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^s.D^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi'),\]
where \(\gamma_s\) are fixed numerical coefficients, which alone remain to be determined, and we have set \(x'=\cos\Theta'\).

\NFolio{E59}{358}\Head{\SecMark{E59-s7}{7}7.}
Instead of approaching this problem by noting that the partial derivatives of this spherical harmonic with respect to \(\Theta\) and \(\Theta'\) must be in the same ratio as \(\frac{d\lambda}{d\Theta}\) and \(\frac{d\lambda}{d\Theta'}\), which would also bring us to our goal, we take another path. With the means at our disposal, we first prove the familiar theorem that, if \(Y=f(\Theta,\varphi)\) denotes any spherical harmonic of order \(n\), then
\[\int YD^n(\lambda^2-1)^n\cdot d\sigma=\frac{4\pi}{2n+1}\cdot2^n\Pi(n)\cdot Y',\]
where the integral on the left is to be taken over the \Sp{whole} sphere and \(Y'=f(\Theta',\varphi')\).

To that end, we think of \(Y\) as a function of \(\omega\), \(\psi\) expanded in the form
\[Y=\sum_{0}^{n}(a_s\cos s\psi+b_s\sin s\psi)\sin\omega^s\cdot D^{n+s}(\lambda^2-1)^n\]
and divide the sphere, using these coordinates \(\omega\), \(\psi\), into infinitely small elements \(d\sigma=\sin\omega d\omega d\psi\). We get
\[\begin{aligned}&\int YD^n(\lambda^2-1)^nd\sigma=\int_{0}^{\pi}D^n(\lambda^2-1)^n\sin\omega d\omega\int_{0}^{2\pi}Yd\psi\\ &=\int_{0}^{\pi}D^n(\lambda^2-1)^n\sin\omega d\omega\cdot2\pi\cdot a_0\cdot D^n(\lambda^2-1)^n\\ &=2\pi a_0\int_{-1}^{+1}[D^n(\lambda^2-1)^n]^2d\lambda=\frac{4\pi}{2n+1}\cdot[2^n\Pi(n)]^2\cdot a_0.\end{aligned}\]
But if in the above form for \(Y\) we set the variable \(\omega=0\), and hence \(\lambda=1\), then \(Y=f(\Theta',\varphi')=Y'\), and consequently (\Go{en-E59-s4}{art. 4}) \NFolio{E59}{359}\[Y'=a_0\cdot[D^n(\lambda^2-1)^n]_{\lambda=1}=a_0h_0=a_0\cdot2^n\Pi(n).\]
We therefore get
\[\int YD^n(\lambda^2-1)^nd\sigma=\frac{4\pi}{2n+1}\cdot2^n\Pi(n)\cdot Y',\]
which was to be proved.

This theorem complements the other theorem, that
\[\int ZYd\sigma=0\]
over the \Sp{whole} sphere if \(Z\) and \(Y\) are spherical harmonics of \Sp{different} orders. This follows at once from equation (IV) when we bear in mind that in this case the integral on the right drops out and the second integral on the left is symmetric in \(Y\) and \(Z\). For it follows that
\[n(n+1)\int ZYd\sigma=\int\left\{\frac{dZ}{d\Theta}\frac{dY}{d\Theta}+\frac{1}{\sin\Theta^2}\frac{dZ}{d\varphi}\frac{dY}{d\varphi}\right\}d\sigma=m(m+1)\int ZYd\sigma,\]
where \(m\) is the order of the spherical harmonic \(Z\). If \(m\) and \(n\) are different, the theorem just stated follows at once.

\Head{\SecMark{E59-s8}{8}8.}
We can now easily find the coefficients \(\gamma_s\) in the expansion of \(D^n(\lambda^2-1)^n\) in \Go{en-E59-s6}{art. 6} by a method given by Dirichlet. Indeed, let us use the particular function
\[Y=\cos s\varphi\cdot \sin\Theta^s\cdot D^{n+s}(x^2-1)^n,\]
so that
\[Y'=\cos s\varphi'\cdot \sin\Theta'^s\cdot D^{n+s}(x'^2-1)^n,\]
in the first theorem of the preceding section. If we substitute the expansion of \(D^n(\lambda^2-1)^n\), divide the sphere, using the system of polar coordinates \(\Theta\), \(\varphi\), \NFolio{E59}{360}into infinitely small elements \(d\sigma=\sin\Theta d\Theta d\varphi\), and introduce the variable \(x=\cos\Theta\), we get
\[\int YD^n(\lambda^2-1)^nd\sigma=\gamma_s\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s\varphi'.\frac{2\pi}{2n+1}\cdot\frac{\Pi(n+s)}{\Pi(n-s)}[2^n\Pi(n)]^2\]
for a nonzero \(s\), while for \(s=0\) we must take twice that value. Since this result must be identical with
\[\frac{4\pi}{2n+1}2^n\Pi(n)Y'=\frac{4\pi}{2n+1}.2^n\Pi(n).\cos s\varphi'.\sin\Theta'^sD^{n+s}(x'^2-1)^n,\]
it follows that for nonzero \(s\) we have
\[\gamma_s=2\cdot\frac{1}{2^n\Pi(n)}\cdot\frac{\Pi(n-s)}{\Pi(n+s)},\]
but
\[\gamma_0=\frac{1}{2^n\Pi n}.\]
Hence
\[\begin{gathered}D^n(\lambda^2-1)^n=\\ \frac{2}{2^n\Pi(n)}\sum_{0}^{n}\frac{\Pi(n-s)}{\Pi(n+s)}.\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi'),\end{gathered}\]
except that the term corresponding to \(s=0\) must be halved. This inconvenience is avoided in the form
\[\begin{gathered}D^n(\lambda^2-1)^n=\\ \frac{1}{2^n\Pi(n)}\cdot\sum_{-n}^{+n}\frac{\Pi(n-s)}{\Pi(n+s)}\sin\Theta^sD^{n+s}(x^2-1)^n.\sin\Theta'^sD^{n+s}(x'^2-1)^n.\cos s(\varphi-\varphi'),\end{gathered}\]
which is easily derived from the preceding one.

\Head{\SecMark{E59-s9}{9}9.}
To close, let us note how the last investigation is connected with certain series expansions.

\NFolio{E59}{361}If \(r\) denotes the distance of a point with rectangular coordinates
\[\xi=\varrho \cos\Theta,\quad\eta=\varrho \sin\Theta \cos\varphi,\quad\zeta=\varrho \sin\Theta \sin\varphi\]
from a fixed point, then, as is well known, the function \(v=\frac{1}{r}\) satisfies the partial differential equation (III) and hence also equation (II). If we take as the fixed point a point on the sphere of radius \(=1\) whose coordinates are
\[\xi'=\cos\Theta',\quad\eta'=\sin\Theta'\cos\varphi',\quad\zeta'=\sin\Theta'\sin\varphi',\]
then
\[r^2=1-2\lambda\varrho+\varrho^2,\]
where
\[\lambda=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi').\]
If, then, we expand \(\frac{1}{r}\) in an infinite series,
\[\frac{1}{r}=\frac{1}{\sqrt{1-2\lambda\varrho+\varrho^2}}=\sum_{0}^{\infty}P_n(\lambda)\cdot\varrho^n,\quad\text{ for }\varrho<1\]
with \(P_n(\lambda)\) denoting a polynomial in \(\lambda\), then
\[\frac{1}{r}=\frac{\frac{1}{\varrho}}{\sqrt{1-2\lambda\frac{1}{\varrho}+\left(\frac{1}{\varrho}\right)^2}}=\sum_{0}^{\infty}\frac{P_n(\lambda)}{\varrho^{n+1}}\text{ for }\varrho>1,\]
and \(P_n(\lambda)\) is a polynomial in \(\cos\Theta\), \(\sin\Theta \cos\varphi\), \(\sin\Theta \sin\varphi\) that satisfies the partial differential equation (I) and is therefore a spherical harmonic of order \(n\). But since it contains the variables \(\Theta\), \(\varphi\) only in the form \(\lambda=\cos\omega\), we have (by \Go{en-E59-s6}{art. 6})
\[P_n(\lambda)=\mathrm{Const}\cdot D^n(\lambda^2-1)^n=k_nD^n(\lambda^2-1)^n,\]
where only the constant \(k_n\) remains to be determined. We find it by setting \(\lambda=1\), for that gives \NFolio{E59}{362}\[P_n(1)=k_n\cdot h_0=2^n\Pi(n)\cdot k_n.\]
On the other hand, \(P_n(1)\) is the coefficient of \(\varrho^n\) in the expansion
\[\frac{1}{\sqrt{1-2\varrho+\varrho^2}}=\frac{1}{1-\varrho}=\sum_{0}^{\infty}\varrho^n,\]
so that
\[\begin{gathered}P_n(1)=1,\quad\text{ hence }k_n=\frac{1}{2^n\Pi(n)},\quad\text{ and }\\ P_n(\lambda)=\frac{D^n(\lambda^2-1)^n}{2^n\Pi(n)}.\end{gathered}\]
Using this theorem, we can also write the next-to-last equation of the preceding section as
\[P_n(\lambda)=2\sum_{0}^{n}\frac{\Pi(n-s)}{\Pi(n+s)}\cdot \sin\Theta^sD^sP_n(x).\sin\Theta'^sD^sP_n(x').\cos s(\varphi-\varphi'),\]
with only the term corresponding to \(s=0\) to be halved. Further, the theorem of \Go{en-E59-s7}{art. 7} takes the form
\[\int YP_n(\lambda)\cdot d\sigma=\frac{4\pi}{2n+1}\cdot Y',\]
in which it is usually written. A noteworthy special case is
\[\int P_n(\lambda)P_n(\mu)\cdot d\sigma=\frac{4\pi}{2n+1}\cdot P_n(\nu),\]
where
\[\begin{aligned}\lambda&=\cos\omega=\cos\Theta \cos\Theta'+\sin\Theta \sin\Theta'\cos(\varphi-\varphi')\\ \mu&=\cos\omega'=\cos\Theta \cos\Theta''+\sin\Theta \sin\Theta''\cos(\varphi-\varphi'')\\ \nu&=\cos\omega''=\cos\Theta'\cos\Theta''+\sin\Theta'\sin\Theta''\cos(\varphi'-\varphi'')\end{aligned}\]
are the cosines of the three sides of a spherical triangle whose three vertices are the two fixed points \((\Theta',\varphi')\), \((\Theta'',\varphi'')\) and the moving point \((\Theta,\varphi)\).

\Right{[Zürich, February 1859.]}
\ShortRule
\NFolio{E59}{363}\Head{\SecMark{E59-h262}{II. On the Involutes of a Circle}II. On the Involutes of a Circle.}
Looking at the successive involutes of a circle leads to a simple mechanical construction of the terms of the exponential series which, as far as I know, has not been noticed before. Draw a circle \(K_1\) with radius \(r\) and choose a fixed point \(m_0\) on its circumference, from which to measure the angle of rotation \(\varphi\) (taken as positive in a specified direction). The piece of the circumference from \(m_0\) to the point \(m_1\) corresponding to the angle \(\varphi\) is
\[m_0m_1=r\varphi.\]
If we unwind this piece starting at \(m_0\), then \(m_0\) traces out a piece \(m_0m_2\) of the involute \(K_2\) of the circle, for which
\[m_0m_2=\frac{r\varphi^2}{1\cdot2}.\]
If we unwind this piece in turn, letting the thread start to come away at \(m_0\), then \(m_0\) traces out a piece
\[m_0m_3=\frac{r\varphi^3}{1\cdot2\cdot3}\]
of the involute \(K_3\) of the curve \(K_2\), and so on. The radius \(r\) and the pieces of curve \(m_0m_1\), \(m_0m_2\), \(m_0m_3\), \(\ldots\) are the successive terms of the infinite series into which \(re^{\varphi}\) is expanded.

The simplest way to prove this is to consider complex quantities and their geometric meaning, as follows.

We regard the two real functions \(x_n\) and \(y_n\) of the real variable \(\varphi\), defined by the equation \NFolio{E59}{364}\[x_n+y_ni=re^{\varphi i}+\frac{r\varphi}{1}e^{\left(\varphi-\frac{\pi}{2}\right)i}+\ldots+\frac{r\varphi^{n-1}}{1.2.3\ldots(n-1)}e^{\left(\varphi-(n-1)\frac{\pi}{2}\right)i}\]
\((i=\sqrt{-1})\), as a pair of rectangular coordinates of a point \(m_n\) in a plane. The locus of all these points, corresponding to all real values of \(\varphi\), forms a curve \(K_n\). For \(\varphi=0\) we get the point \(x_n=r\), \(y_n=0\), which we will call \(m_0\); we measure the arc \(s_n=m_0m_n\) of the curve from that point toward the side corresponding to positive values of \(\varphi\). Now for \(h\geqq1\) we have
\[\begin{gathered}d\left(\frac{r\varphi^h}{1.2\ldots h}e^{\left(\varphi-h\frac{\pi}{2}\right)i}\right)=\\ =\frac{r\varphi^{h-1}}{1.2\ldots(h-1)}e^{\left(\varphi-h\frac{\pi}{2}\right)i}d\varphi-\frac{r\varphi^h}{1.2\ldots h}e^{\left(\varphi-(h+1)\frac{\pi}{2}\right)i}d\varphi\end{gathered}\]
and
\[d(re^{\varphi i})=-re^{\left(\varphi-\frac{\pi}{2}\right)i}d\varphi,\]
from which, canceling terms in pairs, we get at once
\[\begin{gathered}dx_n+idy_n=-\frac{r\varphi^{n-1}}{1.2\ldots(n-1)}e^{\left(\varphi-n\frac{\pi}{2}\right)i}d\varphi;\\ ds_n=\frac{r\varphi^{n-1}d\varphi}{1.2\ldots(n-1)};\quad s_n=\frac{r\varphi^n}{1.2\ldots n}=m_0m_n.\end{gathered}\]
It is also clear that \(t_n=\varphi-n\frac{\pi}{2}\) is the inclination of the tangent at the point \(m_n\), taken in the direction in which \(\varphi\) and \(s_n\) \Sp{decrease}. So we can write the first equation as
\[x_n+y_ni=re^{\varphi i}+s_1e^{t_1i}+s_2e^{t_2i}+\ldots+s_{n-1}e^{t_{n-1}i}\]
\NFolio{E59}{365}or
\[x_n+y_ni=x_{n-1}+y_{n-1}i+s_{n-1}e^{t_{n-1}i},\]
which says directly that the curve \(K_n\) is the involute of the curve \(K_{n-1}\).

For \(n=1\) we get the equations
\[x_1=r\cos\varphi,\quad y_1=r\sin\varphi\]
of the circle \(K_1\); for \(n=2\), the equations
\[x_2=r\cos\varphi+r\varphi \sin\varphi;\quad y_2=r\sin\varphi-r\varphi \cos\varphi\]
of the involute \(K_2\) of the circle, and so on.

I will only add that the general equation can also be written
\[\begin{aligned}x_n+y_ni&=re^{\varphi i}\left\{1+\frac{-\varphi i}{1}+\frac{(-\varphi i)^2}{1\cdot2}+\ldots+\frac{(-\varphi i)^{n-1}}{1.2\ldots(n-1)}\right\}\\ &=re^{\varphi i}\left[e^{-\varphi i}\right]_n,\end{aligned}\]
where the last factor on the right denotes the sum of the first \(n\) terms in the expansion of \(e^{-\varphi i}\). However large \(\varphi\) may be, as \(n\) increases without bound we always have \(\lim s_n=0\), \(\lim(x_n+y_ni)=r\); that is, the point \(m_n\) returns ever closer to the point \(m_0\).

\Right{[Zürich, June 23, 1859.]}
\UnitStart{E60a}{1}{1860a. Elements of Probability}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~66--75; here after the \emph{Werke}~I, pp.~88--94}
\NFolio{E60a}{88}\ChapTitle{On the Elements of the Calculus of Probabilities.}
In most textbooks the theorems on so-called compound probabilities are stated as follows: “If \(a\) is the probability of an event \(A\), and \(b\) that of a second event \(B\), then \(a+b\) is the probability that \(A\) \Sp{or} \(B\) occurs, and \(ab\) is the probability that \(A\) \Sp{and} \(B\) occur.” But it is easy to see that at most one of these two theorems can ever be right, and that in countless cases both are false. The reason is that the probability of a compound event by no means depends on the probabilities of the individual events alone, but also on how they are related to each other. The frequent neglect of this point may excuse the following account of so elementary a subject; it will be referred to in a later communication.

\Head{\SecMark{E60a-s1}{1}1.}
In the original definition of the mathematical probability of an event \(A\), one must always start from the assumption that certain elementary cases can be enumerated which satisfy two conditions: first, one of them, and only one, must occur; second, we have no reason to expect any one of these cases to occur rather than another. If both conditions are met, and if \(p\) is the number of these cases in which \(A\) occurs and \(q\) the number of the remaining cases, then the fraction \(\frac{p}{p+q}\) is the measure of the probability with which we expect the event \(A\) to occur. If, on the other hand, one of the two conditions cannot be met, an exact estimate of the probability of \(A\) remains impossible.

If we are now concerned with whether \Sp{two} events \(A\) and \(B\) occur or do not occur (the possibility that they are identical is not excluded), \NFolio{E60a}{89}let us think of all the elementary cases as divided into four groups. Let the number of all elementary cases in which

1. \(A\) and \(B\) occur be \(m\),

2. \(A\) alone occurs be \(p\),

3. \(B\) alone occurs be \(q\),

4. neither \(A\) nor \(B\) occurs be \(n\). Every elementary case belongs to one of these four groups, but only one, so that \(m+p+q+n\) is the number of all the elementary cases. By the preceding definition, then,
\[\begin{aligned} a&=\frac{m+p}{m+p+q+n}\text{ the probability of }A;\\ b&=\frac{m+q}{m+p+q+n}\text{ the probability of }B.\end{aligned}\]
We now see that the probability of an event that depends on whether \(A\) and \(B\) occur or not depends in general on the \Sp{three} ratios between the four numbers \(m\), \(p\), \(q\), \(n\), and is thus not yet fully determined by giving the \Sp{two} numbers \(a\), \(b\) alone. So a \Sp{third} number must be given, an element that serves to characterize the nature of the connection between the two events \(A\) and \(B\). For in general the occurrence of one of these two events will alter the probability of the other. If, for example, the event \(B\) occurs, the probability of \(A\) is now—since the cases in the second and fourth groups are then excluded—
\[\alpha=\frac{m}{m+q}.\]
Similarly, the probability of \(B\) as modified by the certainty of \(A\) is
\[\beta=\frac{m}{m+p}.\]
If in addition to \(a\) and \(b\) one of the two modified probabilities \(\alpha\), \(\beta\) is given, we can find the probability of any event compounded from \(A\) and \(B\). First, there must be a relation between the four numbers \(a\), \(b\), \(\alpha\), \(\beta\), which depend only on the ratios between \(m\), \(p\), \(q\), \(n\); eliminating \(m\), \(p\), \(q\), \(n\) gives
\[a\beta=b\alpha,\tag{1}\]
\NFolio{E60a}{90}and the common value of these two products is
\[\frac{m}{m+p+q+n}=\omega,\]
that is, the probability that \(A\) \Sp{and} \(B\) occur. Further, the probability that \(A\) \Sp{alone} occurs is
\[\frac{p}{m+p+q+n}=a-b\alpha=a(1-\beta)=a-\omega;\tag{2}\]
similarly,
\[\frac{q}{m+p+q+n}=b(1-\alpha)=b-a\beta=b-\omega\tag{3}\]
is the probability that \(B\) \Sp{alone} occurs; and
\[\begin{aligned} \frac{n}{m+p+q+n}&=1-a-b+b\alpha\\ &=1-a-b+a\beta=1-a-b+\omega\end{aligned}\tag{4}\]
is the probability that \Sp{neither} \(A\) \Sp{nor} \(B\) occurs.

Further,
\[\frac{m+n}{m+p+q+n}=1-a-b+2\omega\tag{5}\]
is the probability that neither of the two events \(A\), \(B\) occurs \Sp{alone};
\[\frac{m+p+q}{m+p+q+n}=a+b-b\alpha=a+b-a\beta=a+b-\omega\tag{6}\]
is the probability that \Sp{at least one} of the two events occurs;
\[\frac{p+q+n}{m+p+q+n}=1-b\alpha=1-a\beta=1-\omega\tag{7}\]
is the probability that \Sp{at most one} of the two events occurs;
\[\frac{m+q+n}{m+p+q+n}=1-a+b\alpha=1-a(1-\beta)=1-a+\omega\tag{8}\]
is the probability that \(A\) does \Sp{not occur alone}; and finally
\[\frac{m+p+n}{m+p+q+n}=1-b(1-\alpha)=1-b+a\beta=1-b+\omega\tag{9}\]
is the probability that \(B\) does \Sp{not occur alone}.

To make the meaning of \(\alpha\), \(\beta\) clearer still, let us add a few remarks. We say that two events \(A\) and \(B\) exclude each other when the occurrence \NFolio{E60a}{91}of one makes the occurrence of the other impossible. The arithmetic expression of this is
\[\alpha=0,\quad\beta=0,\quad\omega=0\]
(provided \(a\) and \(b\) are not themselves \(=0\)). Then the probability that at least one of the two events occurs, that is, that one actually occurs, is
\[=a+b.\]
We also say that two events are independent of each other when the occurrence of one has no effect at all on the probability of the other, that is, when
\[\alpha=a,\quad\beta=b,\quad\omega=ab.\]
In this case the probability that at least one of the two events occurs is
\[=a+b-ab.\]
Conversely, we see that the first of the two theorems mentioned at the beginning is right only if the two events exclude each other, and the second only if they are independent of each other. And both theorems are right at the same time only if at least one of the two events is impossible.

Further, if \(\alpha=1\), the occurrence of \(B\) necessarily entails the occurrence of \(A\), and then \(b=a\beta\eqqless a\). If in addition \(\beta=1\), then \(a=b\), and the two events are in a sense identical. But we should keep in mind that, conversely, \(a=b\) does not imply that the events are identical.

\Head{\SecMark{E60a-s2}{2}2.}
There is now no difficulty in extending these theorems to combinations of more than two events. If, for example, \(W_1\), \(W_2\), \(\ldots W_n\) are events any two of which exclude each other, and \(w_1\), \(w_2\), \(\ldots w_n\) are their probabilities, then the sum
\[w_1+w_2+\cdots+w_n\]
is the probability that one of these events occurs, as we can easily see by reasoning from \(n\) to \((n+1)\).

We can often use this theorem to find the probability \(a\) of an event \(A\) without going back to a count of the individual, equally possible elementary cases. \NFolio{E60a}{92}Suppose we have listed various eventualities \(B_1\), \(B_2\), \(\ldots B_n\) that \Sp{exclude each other} and in which the event \(A\) can occur, and have listed them so exhaustively that \(A\) cannot occur under any other eventuality. Let \(b_r\) be the probability that the eventuality \(B_r\) occurs, and let \(\alpha_r\) be the probability that, if \(B_r\) occurs, \(A\) occurs as well. Then
\[a=b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n,\]
for any term \(b_r\alpha_r=w_r\) is the probability of the event \(W_r\) that \(B_r\) and \(A\) occur together, and the event \(A\) is just the occurrence of any one of these \(n\) events \(W_1\ldots W_n\), which exclude each other.

Conversely, once the event \(A\) has actually occurred, we can now also find the probability a posteriori that it occurred as a result of the eventuality \(B_r\). For this probability \(\beta_r\) is nothing other than the probability of \(B_r\) as modified by the certainty of \(A\), so that
\[a\beta_r=b_r\alpha_r,\text{ so }\beta_r=\frac{b_r\alpha_r}{b_1\alpha_1+b_2\alpha_2+\cdots+b_n\alpha_n},\]
and the equation
\[\beta_1+\beta_2+\cdots+\beta_n=1\]
that follows from it merely expresses our original assumption that \(A\) can occur only under \Sp{one} of the eventualities \(B_1\), \(B_2\), \(\ldots B_n\), and under no other. We will use this theorem on probability a posteriori in a later communication.
\[\begin{array}{c||c|c|c|c|c}\hline\hline & 1 & 2 & 3 & 4 & x\\ \hline\hline 1 & (10) & (8) & (1) & (1) & \\ \hline 2 & (8) & (9) & (7) & (6) & \\ \hline 3 & (1) & (7) & (1) & (1) & \\ \hline 4 & (1) & (6) & (1) & (2) & \\ \hline y & & & & &\end{array}\]

An example that will also give us occasion for a further remark may illustrate what precedes. Suppose \NFolio{E60a}{93}16 urns are arranged in a square, forming four columns (\(x=1,\penalty300  2,\penalty300  3,\penalty300  4\)) and four rows (\(y=1,\penalty300  2,\penalty300  3,\penalty300  4\)), with four urns in each. We can then distinguish the individual urns by specifying the column \(x\) and the row \(y\) in which they stand. Suppose each urn contains ten balls, of which as many are white as the number in parentheses indicates (so, for example, urn (\(x=1\), \(y=1\)) contains only white balls, and urn (\(x=4\), \(y=3\)) contains one white and nine black balls). We assume that a draw is as likely to be made from one urn as from any other. Then the probability that a white ball is drawn is
\[a=\sum b_{x,y}\alpha_{x,y}=\frac{1}{16}\sum\alpha_{x,y}=\frac{7}{16},\]
where \(b_{x,y}\) denotes the probability \(\frac{1}{16}\) that the draw is made from urn \((x, y)\), and \(\alpha_{x,y}\) is the probability that the draw, if made from urn \((x, y)\), yields a white ball.

Now suppose, conversely, that a white ball has been drawn without our knowing the urn from which it was drawn. Then the probability a posteriori that this draw was made from urn \((x, y)\) is
\[\beta_{x,y}=\frac{b_{x,y}\alpha_{x,y}}{\sum b_{x,y}\alpha_{x,y}}=\frac{\alpha_{x,y}}{\sum\alpha_{x,y}}=\frac{\alpha_{x,y}}{7}.\]
The draw is therefore most likely to have been made from urn \((1, 1)\); that is, the \Sp{most probable system} of the two unknowns \(x\), \(y\) is the system \(x=1\), \(y=1\).

We often come across the quite mistaken view that the value an unknown quantity takes in the most probable \Sp{system} of \Sp{several} unknowns must also be its most probable value. The example before us shows very plainly that this is not so. For the probability that the draw was made from the first, second, third, or fourth column, that is, that \(x\) has the value 1, 2, 3, or 4, is given, in order, by
\[\frac{2}{7},\quad\frac{3}{7},\quad\frac{1}{7},\quad\frac{1}{7};\]
\NFolio{E60a}{94}and the same numbers (by the symmetry of the table above) also give the probabilities that the unknown \(y\) has the value 1, 2, 3, or 4. Thus we find that the most probable value of \(x\) is 2 and that of \(y\) is 2; and yet we have already seen that the most probable system of values of the two unknowns is the system \(x=1\), \(y=1\). The importance of this remark will become clear in a later communication.

Much the same holds when the values of the unknown quantities fill a domain \Sp{continuously}. If, for example,
\[\frac{1}{2\pi}(x^2+3y^2)e^{-(x^2+y^2)}dxdy\]
is the probability that the abscissa of an unknown point lies in the infinitely small interval between \(x\) and \(x+dx\) and that its ordinate at the same time lies between \(y\) and \(y+dy\), then we find
\[\frac{1}{4\sqrt{\pi}}(2x^2+3)e^{-x^2}dx\]
for the probability that its abscissa lies between \(x\) and \(x+dx\), and similarly
\[\frac{1}{4\sqrt{\pi}}(6y^2+1)e^{-y^2}dy\]
for the probability that its ordinate lies between \(y\) and \(y+dy\). The first probability has a maximum at the two systems
\[x=0,\quad y=\pm 1;\]
the second at the value
\[x=0;\]
the third at the two values
\[y=\pm\sqrt{\frac{5}{6}}.\]
In this case the system of the two most probable values agrees very closely, to be sure, but not entirely, with the most probable system of values.

\UnitStart{E60b}{1}{1860b. Precision of Observations}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~76--83; here after the \emph{Werke}~I, pp.~95--100}
\NFolio{E60b}{95}\ChapTitle{On Determining the Precision of a Method of Observation by the Method of Least Squares.}
In his first justification of the method of least squares, Gauss (Theoria motus corp. coel.) started from the assumption that no matter how many times a quantity is measured directly in the same way, its most probable value is the arithmetic mean of the values found by these measurements. This led him to the expression
\[\frac{h}{\sqrt{\pi}}e^{-h^2t^2}dt\]
for the probability that the value of an error of observation lies in the infinitely small interval between \(t\) and \(t+dt\). In this expression \(h\) is a positive constant that in general takes different values for different methods of observation. Now it is clear that the larger the value of the constant \(h\) for a method of observation, the more reliable the method is. For the probability
\[\frac{h}{\sqrt{\pi}}\int_{-a}^{+a}e^{-h^2t^2}dt=\frac{1}{\sqrt{\pi}}\int_{-ha}^{+ha}e^{-u^2}du\]
that the absolute value of an error does not exceed the positive quantity \(a\) is greater the larger \(h\) is. For this reason Gauss called the quantity \(h\) the \Sp{precision} of the method of observation. In a later paper (Lindenau and Bohnenberger’s Zeitschrift für Astronomie usw., vol. I, 1816) he went on to show how to find the most probable value of the precision of a method of observation if a series of errors of observation \Sp{actually made} is known. For what follows, it will be useful to recall here the path Gauss took to do this, which rests on the theorem on probability a posteriori.

\NFolio{E60b}{96}If \(h\) is the true precision of the method of observation, then the probability that in \(m\) successive observations the errors
\[t_1,\quad t_2,\quad \ldots,\quad t_m\]
are made is
\[\alpha=\left(\frac{h}{\sqrt{\pi}}\right)^m e^{-h^2S}dt_1dt_2\ldots dt_m,\]
where for short we have set
\[S=t_1^2+t_2^2+\cdots+t_m^2.\]
A priori, that is, before any measurement has been made, we have no reason to assign one value \(h\) to the precision of an unknown method of observation rather than another. Consequently, a posteriori, that is, after the errors of observation \(t_1\), \(t_2\), \(\ldots t_m\) have actually been made, the probability of the hypothesis that \(h\) is the true value of the precision is proportional to \(\alpha\), hence proportional to the expression
\[h^me^{-h^2S},\]
which has a maximum at
\[\frac{1}{2h^2}=\frac{S}{m},\quad\text{ hence }h=\sqrt{\frac{m}{2S}}.\]
This, then, is the most probable value of the precision of the method of observation.

In all actual cases, however, things are quite different. What we observe are linear functions
\[v_1,\quad v_2,\quad \ldots\quad v_m\]
of certain unknown quantities \(x\), \(y\), \(z\ldots\), whose number \(n\) is at most the number \(m\) of observations and whose values it is the very purpose of these observations to find. Now if
\[k_1,\quad k_2,\quad \ldots\quad k_m\]
are the values of \(v_1\), \(v_2\), \(\ldots v_m\) supplied by the observations, the method of least squares, deduced from the above probability law for an arbitrary error \(t\), determines the values of the unknowns \(x\), \(y\), \(z\ldots\) by requiring the sum of squares
\[(k_1-v_1)^2+(k_2-v_2)^2+\cdots+(k_m-v_m)^2=\Omega\]
to be a minimum. Now if these really were the true values of the unknowns, the corresponding values of the differences
\[k_1-v_1,\quad k_2-v_2,\quad \ldots\quad k_m-v_m\]
\NFolio{E60b}{97}would also be the true errors of observation, and one might be tempted to find the most probable value of the precision \(h\) by the earlier rule, simply substituting the minimum \(\Omega_0\) of the function \(\Omega\) for \(S\), so that
\[\sqrt{\frac{m}{2\Omega_0}}\]
would have to be taken as the most probable value of \(h\). But the clearest way to see that this formula cannot be right is to consider the case where \(n=m\). Then all the observations made can be satisfied by one and the same system of values \(x\), \(y\), \(z\), \(\ldots\), so that \(\Omega_0\) is \(=0\), and we would get \(h=\infty\), which would mean that the method of observation is most probably absolutely accurate, whereas we are really in a position to judge its precision only when there is a surplus of observations.

In a later paper (Theoria combinationis etc. art. 39), in which he dropped the principle of the arithmetic mean altogether, and with it the above probability law for an error \(t\), Gauss gave the right answer to a similar question (that of the most probable value of the so-called mean error). In the earlier way of putting things, his answer gives the expression
\[\sqrt{\frac{m-n}{2\Omega_0}}\]
as the most probable value of the precision \(h\), so that the minimum \(\Omega_0\) is to be treated as a sum of only \((m-n)\) squared errors. We see that in the case \(n=m\) this formula takes the wholly indeterminate form \(\frac{0}{0}\), and indeed in this case no conclusion about the precision is possible at all.

It seems desirable, then, to derive a proof of this theorem from the above probability law as well, since to my knowledge this has not yet been done satisfactorily\Fn{For example, Wittstein (appendix to the translation of Navier’s Differentialrechnung) starts from the incorrect theorem that, if \(h\) is the true precision, the most probable value of a squared error is \(=\frac{1}{2h^2}\) rather than \(0\).}. The following simple argument leads to it.

\NFolio{E60b}{98}On the hypothesis \(B\) that \(h\), \(x\), \(y\), \(z\), \(\ldots\) are the true values of the precision, of the first unknown, the second, the third, and so on, the probability that for the functions
\[v_1,\quad v_2,\quad \ldots\quad v_m\]
observation gives the values
\[k_1,\quad k_2,\quad \ldots\quad k_m,\]
and that the errors of observation
\[k_1-v_1,\quad k_2-v_2,\quad \ldots\quad k_m-v_m\]
are therefore made, is proportional to the expression
\[h^me^{-h^2\Omega}.\]
Now since \Sp{all} conceivable hypotheses \(B\) are equally probable a priori, the probability of the hypothesis \(B\) a posteriori, that is, once the values \(k_1\), \(k_2\), \(\ldots k_m\) have actually been observed, is proportional to the same expression. It is therefore
\[=Ch^me^{-h^2\Omega}dhdxdydz\ldots,\]
where
\[\frac{1}{C}=\int_{0}^{\infty}dh\int_{-\infty}^{+\infty}dx\int_{-\infty}^{+\infty}dy\int_{-\infty}^{+\infty}dz\ldots h^me^{-h^2\Omega}.\]
Now if we ask for the \Sp{most probable system of values} of \(h\), \(x\), \(y\), \(z\), \(\ldots\), we would have to ask for which values \(h\), \(x\), \(y\), \(z\), \(\ldots\) the expression
\[h^me^{-h^2\Omega}\]
has a maximum. But we are asking for the most probable value of the precision alone, so first we must find the expression for the probability that the value of the precision lies between \(h\) and \(h+dh\). We get it from the above by integrating over all real values of \(x\), \(y\), \(z\), \(\ldots\). Now by familiar theorems
\[\int_{-\infty}^{+\infty}dx\int_{-\infty}^{+\infty}dy\int_{-\infty}^{+\infty}dz\ldots e^{-h^2\Omega}=K\frac{1}{h^n}e^{-h^2\Omega_0},\]
where \(K\) is independent of \(h\), so the probability law for the precision that follows from the observations has the form
\[H.h^{m-n}e^{-h^2\Omega_0}dh,\]
\NFolio{E60b}{99}where
\[\frac{1}{H}=\int_{0}^{\infty}h^{m-n}e^{-h^2\Omega_0}dh.\]
Comparing this form with the earlier one
\[H'h^me^{-h^2S}dh,\quad\text{ where }\quad\frac{1}{H'}=\int_{0}^{\infty}h^me^{-h^2S}dh,\]
which we found when we had \(m\) true errors of observation whose sum of squares was \(=S\), we do indeed find complete agreement if we regard the minimum \(\Omega_0\) of the sum of \(m\) squared errors as a sum of \(m-n\) actual squared errors. Thus the most probable value of the precision really is
\[=\sqrt{\frac{m-n}{2\Omega_0}}.\]

This concludes the main subject of this communication; let us add one final remark. We found a most probable value of \(h\) different from the value that \(h\) takes in the most probable \Sp{system} of values \(h\), \(x\), \(y\), \(z\), \(\ldots\). One might now fear that the most probable values of \(x\), \(y\), \(z\), \(\ldots\), if found by the same principle—that is, by finding the most probable value of each unknown separately—might also depart from the rule prescribed by the method of least squares. But it is easy to see that this fear is unfounded, and that the system of the most probable values of \(x\), \(y\), \(z\), \(\ldots\) agrees with the most probable system of values of these unknowns.

The latter is clearly the one for which the sum of squares \(\Omega\) is a minimum, and that, after all, is precisely the main theorem of the method of least squares. As we know, we find the corresponding values of the \(n\) unknowns \(x\), \(y\), \(z\), \(\ldots\) by putting the function \(\Omega\) in the form
\[\Omega=Y^2+Z^2+\cdots+X^2+\Omega_0,\]
which is always possible. Here \(Y\) is a linear function of all \(n\) unknowns, chosen so that \(\Omega-Y^2\) is independent of \(y\). Similarly, \NFolio{E60b}{100}\(Z\) is a linear function of the remaining \((n-1)\) unknowns, chosen so that \(\Omega-Y^2-Z^2\) is independent of \(y\), \(z\), and so on, until finally \(X\) is a linear function of the \(n\)th unknown \(x\) alone. The values that make \(\Omega\) a minimum are those that satisfy the \(n\) equations
\[X=0,\quad\ldots\quad Z=0,\quad Y=0,\]
and the last term \(\Omega_0\) in this form is clearly the minimum value of \(\Omega\).

Now if we ask for the most probable value of the unknown \(x\) alone, we must first derive the expression for the probability that the value of this unknown lies between the limits \(x\) and \(x+dx\). We get this by integrating the above value
\[Ch^me^{-h^2\Omega}dhdxdydz\ldots\]
over all admissible values of the unknowns \(h\), \(y\), \(z\), \(\ldots\). If we put the sum \(\Omega\) into the form just mentioned, successive integration over the \((n-1)\) unknowns \(y\), \(z\), \(\ldots\) gives
\[C'h^{m-n+1}e^{-h^2(X^2+\Omega_0)}dhdx,\]
where \(C'\) is independent of \(h\) and \(x\). Finally, integrating over \(h\) as well, we get the expression
\[\frac{cdx}{(X^2+\Omega_0)^{\frac{m-n+2}{2}}}\]
for the probability sought, where
\[\frac{1}{c}=\int_{-\infty}^{+\infty}\frac{dx}{(X^2+\Omega_0)^{\frac{m-n+2}{2}}}.\]
It follows that the value of \(x\) for which \(X=0\) is the most probable of all. Thus this value really does agree with the one found by the method of least squares.

\UnitStart{E60c}{1}{1860c. Maxima and Minima}{1}
\Source{\emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~5 (1860), pp.~84--88; here after the \emph{Werke}~I, pp.~101--104}
\NFolio{E60c}{101}\ChapTitle{On the Theory of Maxima and Minima.}
In elementary differential calculus the following theorem is proved:

“If, within a certain domain of values of the independent variables \(x\), \(y\), \(z\), \(\ldots\), the first-order partial derivatives
\[\frac{du}{dx},\quad\frac{du}{dy},\quad\frac{du}{dz},\quad\cdots\]
of a function \(u\) of these variables are everywhere finite and continuous, then a maximum or minimum of \(u\) can occur only where all these derivatives vanish.”

For if, for example, \(\frac{du}{dx}\) has a nonzero value, and we give the variable \(x\) two arbitrarily small changes of opposite signs, \(u\) likewise undergoes changes of opposite signs, so that the corresponding value of \(u\) can be neither a maximum nor a minimum.

We use this theorem to look for the places \(x\), \(y\), \(z\), \(\ldots\) where the function has a maximum or minimum. But this can also happen at places where the partial derivatives become discontinuous, and this case often comes up in quite simple problems. The following example may illustrate this; in it the phenomenon has gone unnoticed until now.

\Sp{Problem}: Three points \(m_1\), \(m_2\), \(m_3\) are given; find a fourth point \(m\) for which the sum of the absolute distances \(mm_1\), \(mm_2\), \(mm_3\) is as small as possible.

\Sp{Solution}. Take an arbitrary rectangular coordinate system in space, call \(x\), \(y\), \(z\) the coordinates of the point \NFolio{E60c}{102}\(m\) we are looking for, and \(r_1\), \(r_2\), \(r_3\) the absolute values of its distances from the three given points \(m_1\), \(m_2\), \(m_3\), so that
\[u=r_1+r_2+r_3\]
is the function of \(x\), \(y\), \(z\) whose minimum value is to be found. Now if we follow the usual rule, we must set
\[\begin{gathered}\frac{dr_1}{dx}+\frac{dr_2}{dx}+\frac{dr_3}{dx}=0,\quad\frac{dr_1}{dy}+\frac{dr_2}{dy}+\frac{dr_3}{dy}=0,\\ \frac{dr_1}{dz}+\frac{dr_2}{dz}+\frac{dr_3}{dz}=0.\end{gathered}\]
But since we can make any of the axes coincide with an arbitrary direction \(h\), these three equations can be combined into the single equation
\[\cos(p_1h)+\cos(p_2h)+\cos(p_3h)=0,\]
in which \(p_1\), \(p_2\), \(p_3\) are the directions from the point \(m\) to \(m_1\), \(m_2\), \(m_3\), and \((p_1h)\), \((p_2h)\), \((p_3h)\) are the angles they make with the \Sp{arbitrary} direction \(h\).

If we take \(h\) perpendicular to \(p_2\) and \(p_3\), it follows that \(h\) is also perpendicular to \(p_1\), so that the three directions \(p_1\), \(p_2\), \(p_3\), and hence the four points \(m\), \(m_1\), \(m_2\), \(m_3\), lie in one plane, as we might have expected anyway.

Further, if we let \(h\) coincide in turn with \(p_1\), \(p_2\), \(p_3\), we get
\[\begin{aligned}1+\cos(p_2p_1)+\cos(p_3p_1)&=0,\\ \cos(p_1p_2)+1+\cos(p_3p_2)&=0,\\ \cos(p_1p_3)+\cos(p_2p_3)+1&=0,\end{aligned}\]
from which it follows that
\[\begin{gathered}\cos(p_2p_3)=\cos(p_3p_1)=\cos(p_1p_2)=-\frac{1}{2}\\ (p_2p_3)=(p_3p_1)=(p_1p_2)=120^{\circ}.\end{gathered}\]

We thus get the familiar answer: construct the point \(m\) in the plane of the three points \(m_1\), \(m_2\), \(m_3\) so that any two of the three directions \(mm_1\), \(mm_2\), \(mm_3\) make an angle of \(120^{\circ}\) with each other. This construction is indeed always possible and gives a completely determined point \(m\), \Sp{provided} none of the three angles of the triangle \(m_1m_2m_3\) is greater than \(120^{\circ}\).

But if one of the three angles of the triangle \(m_1m_2m_3\) is greater than \(120^{\circ}\), this construction is impossible. There is then \NFolio{E60c}{103}no point \(m\) for which any two of the three directions \(mm_1\), \(mm_2\), \(mm_3\) make an angle of \(120^{\circ}\) with each other, and thus no point \(m\) at which the partial derivatives of the function \(u\) vanish at the same time. On the other hand, it is immediately clear from the very definition of the function \(u\), which is always positive and grows without bound as points recede to infinity, that it must have a minimum value somewhere at a finite distance after all. We must conclude that this minimum value occurs at a place where the partial derivatives of \(u\) become \Sp{discontinuous}. Now the derivatives of the absolute distance of an arbitrary point from a fixed point become discontinuous only at the fixed point itself, and \(u\) is a sum of three such absolute distances. So its derivatives become discontinuous only at the three given points \(m_1\), \(m_2\), \(m_3\), and the point \(m\) we are looking for must coincide with one of these three points. Finally, when the angle of the triangle at \(m_1\) is infinitely little \Sp{less} than \(120^{\circ}\), the earlier construction puts the point \(m\) we are looking for infinitely close to \(m_1\), and when this angle is \(=180^{\circ}\) the point we are looking for obviously coincides with \(m_1\). So it is all but certain that for every value of the angle between \(120^{\circ}\) and \(180^{\circ}\) its vertex is the point we are looking for.

This can be confirmed analytically by looking at the infinitely small change in the function \(u\) when the variable point \(m\) moves an infinitely small distance away from the point \(m_1\). For if we take an arbitrary direction \(h\) from the point \(m_1\), making angles \(\alpha\) and \(\beta\) with \(m_1m_2\) and \(m_1m_3\), the derivative of the function \(u\) taken in this direction \(h\) is
\[1-\cos\alpha-\cos\beta=1-2\cos\frac{\alpha+\beta}{2}\cos\frac{\alpha-\beta}{2}.\]
Further, let \(\Theta\) denote the angle between the directions \(m_1m_2\) and \(m_1m_3\), which we assume lies between \(120^{\circ}\) and \(180^{\circ}\). Then from the familiar properties
\[\alpha+\beta+\Theta\leqq 360^{\circ},\quad\alpha+\beta\eqqgtr\Theta\]
of the three angles between three directions it follows that
\[120^{\circ}\geqq\frac{\alpha+\beta}{2}\geqq 60^{\circ},\]
\NFolio{E60c}{104}and hence that
\[-\frac{1}{2}\leqq \cos\frac{\alpha+\beta}{2}\leqq+\frac{1}{2},\]
so that the absolute value of \(2\cos\frac{\alpha+\beta}{2}\cos\frac{\alpha-\beta}{2}\) is a proper fraction. The above derivative is therefore always positive, so \(u\) increases from the point \(m_1\) in every direction, which was to be proved.

Since \(\alpha-\beta\leqq\Theta\) in absolute value, and hence \(\cos\frac{\alpha-\beta}{2}\) is positive, the above derivative can be zero only if
\[\cos\frac{\alpha-\beta}{2}=1;\quad \cos\frac{\alpha+\beta}{2}=+\frac{1}{2},\]
that is, if
\[\alpha=\beta=60^{\circ}\quad\text{ and hence also }\quad\Theta=120^{\circ},\]
so that \(h\) is the bisecting direction between \(m_1m_2\) and \(m_1m_3\). But in this case it is easy to see that the second derivative taken in the same direction has a \Sp{positive} value.

\UnitStart{H61}{1}{1861. Supplement to Dirichlet}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik}~58 (1861), pp.~217--228}
\NFolio{H61}{217}\ChapTitle{Supplement to the Preceding Paper.}
\Center{(By Mr. Dedekind in Zürich.)}
For the present reprint of Dirichlet’s paper, I thought it useful to supply, for the theorems stated in § 9, the calculations that I did not feel free to include in the paper itself. In returning to the subject I have managed to find a new general theorem that expresses a peculiar reciprocity between any two motions of the same liquid ellipsoid that belong together, and includes as a special case the relation between the rotation of one of Jacobi’s ellipsoids with unequal axes and the motion I found for that same ellipsoid.

\Head{\SecMark{H61-s1}{§ 1}§. 1.}
We first investigate the case in which the relations
\[\left\{\begin{aligned}P'&=mn+m'n'+m''n''=0,\\ Q'&=nl+n'l'+n''l''=0,\\ R'&=lm+l'm'+l''m''=0\end{aligned}\right.\tag{1.}\]
hold throughout the motion. As noted in § 9 of the paper, their geometric meaning is that the principal axes of the ellipsoid are always formed by the same elements of the liquid mass. If, as I did in § 4 of the paper, we denote the combinations
\[\begin{aligned}&l^2+l'^2+l''^2&&\text{ by }P,\\ &m^2+m'^2+m''^2&&\text{ by }Q,\\ &n^2+n'^2+n''^2&&\text{ by }R,\end{aligned}\]
hypothesis (1.) gives the following system of relations:
\[\left\{\begin{aligned}l&=P\lambda,&l'&=P\lambda',&l''&=P\lambda'',\\ m&=Q\mu,&m'&=Q\mu',&m''&=Q\mu'',\\ n&=R\nu,&n'&=R\nu',&n''&=R\nu''.\end{aligned}\right.\tag{2.}\]
\NFolio{H61}{218}It is clear that the nine quantities
\[\begin{gathered}\frac{l}{\sqrt{P}},\quad\frac{l'}{\sqrt{P}},\quad\frac{l''}{\sqrt{P}},\\ \frac{m}{\sqrt{Q}},\quad\frac{m'}{\sqrt{Q}},\quad\frac{m''}{\sqrt{Q}},\\ \frac{n}{\sqrt{R}},\quad\frac{n'}{\sqrt{R}},\quad\frac{n''}{\sqrt{R}}\end{gathered}\]
are the coefficients of an orthogonal coordinate transformation, and we have
\[PQR=1.\]
If, then, we set
\[\begin{aligned}x'\sqrt{P}&=lx+l'y+l''z,\\ y'\sqrt{Q}&=mx+m'y+m''z,\\ z'\sqrt{R}&=nx+n'y+n''z,\end{aligned}\]
\(x'\), \(y'\), \(z'\) are the coordinates, in a new rectangular coordinate system, of a point whose coordinates in the original system are \(x\), \(y\), \(z\). Now the coordinates \(x\), \(y\), \(z\) of an element of the liquid vary with time and depend on the initial coordinates \(a\), \(b\), \(c\) of the same element as follows:
\[\begin{aligned}x&=la+mb+nc,\\ y&=l'a+m'b+n'c,\\ z&=l''a+m''b+n''c.\end{aligned}\]
Thus
\[x'=a\sqrt{P},\quad y'=b\sqrt{Q},\quad z'=c\sqrt{R}\]
are the coordinates of the same element at time \(t\) in the new system, which varies with time, and the equation of the surface of the ellipsoid becomes
\[\frac{x'^2}{A^2P}+\frac{y'^2}{B^2Q}+\frac{z'^2}{C^2R}=1,\]
from which the geometric meaning of our hypothesis (1.) given above follows at once. But we also get the value of the potential at the element \((x',y',z')\) or \((a,b,c)\) at time \(t\):
\[\begin{aligned}V&=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\left(1-\frac{x'^2}{A^2P+s}-\frac{y'^2}{B^2Q+s}-\frac{z'^2}{C^2R+s}\right)\\ &=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\left(1-\frac{Pa^2}{A^2P+s}-\frac{Qb^2}{B^2Q+s}-\frac{Rc^2}{C^2R+s}\right),\end{aligned}\]
\NFolio{H61}{219}and hence
\[\begin{aligned}&L=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{P}{A^2P+s},&&M=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{Q}{B^2Q+s},&&N=\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{R}{C^2R+s},\\ &L'=0,&&M'=0,&&N'=0,\end{aligned}\]
where
\[\Delta=\sqrt{\left(1+\frac{s}{A^2P}\right)\left(1+\frac{s}{B^2Q}\right)\left(1+\frac{s}{C^2R}\right)}.\]
The same values follow from the formulas in § 4 of the paper, but it seemed useful to me to derive them directly for our case.

\Head{\SecMark{H61-s2}{§ 2}§. 2.}
Having drawn these immediate consequences from the hypothesis, we now ask when it agrees with the differential equations (a) in § 1 of the paper. A first differentiation, together with the integral relations (I.) (in § 5 of the paper), gives the following equations:
\[\left\{\begin{aligned}m\frac{dn}{dt}+m'\frac{dn'}{dt}+m''\frac{dn''}{dt}&=\frac{1}{2}\mathfrak{A};&n\frac{dm}{dt}+n'\frac{dm'}{dt}+n''\frac{dm''}{dt}&=-\frac{1}{2}\mathfrak{A};\\ n\frac{dl}{dt}+n'\frac{dl'}{dt}+n''\frac{dl''}{dt}&=\frac{1}{2}\mathfrak{B};&l\frac{dn}{dt}+l'\frac{dn'}{dt}+l''\frac{dn''}{dt}&=-\frac{1}{2}\mathfrak{B};\\ l\frac{dm}{dt}+l'\frac{dm'}{dt}+l''\frac{dm''}{dt}&=\frac{1}{2}\mathfrak{C};&m\frac{dl}{dt}+m'\frac{dl'}{dt}+m''\frac{dl''}{dt}&=-\frac{1}{2}\mathfrak{C},\end{aligned}\right.\tag{3.}\]
and hence for the initial state of the motion the relations
\[\left(\frac{dn'}{dt}\right)_0=-\left(\frac{dm''}{dt}\right)_0=\frac{1}{2}\mathfrak{A};\quad\left(\frac{dl''}{dt}\right)_0=-\left(\frac{dn}{dt}\right)_0=\frac{1}{2}\mathfrak{B};\quad\left(\frac{dm}{dt}\right)_0=-\left(\frac{dl'}{dt}\right)_0=\frac{1}{2}\mathfrak{C}.\]
Further, since
\[L'=M'=N'=0,\]
the next differentiation gives
\[\left\{\begin{aligned}\frac{dm}{dt}\frac{dn}{dt}+\frac{dm'}{dt}\frac{dn'}{dt}+\frac{dm''}{dt}\frac{dn''}{dt}&=0,\\ \frac{dn}{dt}\frac{dl}{dt}+\frac{dn'}{dt}\frac{dl'}{dt}+\frac{dn''}{dt}\frac{dl''}{dt}&=0,\\ \frac{dl}{dt}\frac{dm}{dt}+\frac{dl'}{dt}\frac{dm'}{dt}+\frac{dl''}{dt}\frac{dm''}{dt}&=0.\end{aligned}\right.\tag{4.}\]
From these, for the initial state of the motion, we get the relations
\[\mathfrak{B}\mathfrak{C}=2\mathfrak{A}\left\{\left(\frac{dm'}{dt}\right)_0-\left(\frac{dn''}{dt}\right)_0\right\};\quad\mathfrak{C}\mathfrak{A}=2\mathfrak{B}\left\{\left(\frac{dn''}{dt}\right)_0-\left(\frac{dl}{dt}\right)_0\right\};\quad\mathfrak{A}\mathfrak{B}=2\mathfrak{C}\left\{\left(\frac{dl}{dt}\right)_0-\left(\frac{dm'}{dt}\right)_0\right\},\]
\NFolio{H61}{220}and hence also
\[\mathfrak{B}^2\mathfrak{C}^2+\mathfrak{C}^2\mathfrak{A}^2+\mathfrak{A}^2\mathfrak{B}^2=0,\]
that is,
\[\mathfrak{B}\mathfrak{C}=0,\quad\mathfrak{C}\mathfrak{A}=0,\quad\mathfrak{A}\mathfrak{B}=0.\]
So either
\[\mathfrak{A}=0,\quad\mathfrak{B}=0,\quad\mathfrak{C}=0\]
or, for example,
\[\mathfrak{A}=0,\quad\mathfrak{B}=0,\quad\left(\frac{dl}{dt}\right)_0=\left(\frac{dm'}{dt}\right)_0.\]
In both cases we see from equations (3.) that
\[\begin{aligned}l\frac{dn}{dt}+l'\frac{dn'}{dt}+l''\frac{dn''}{dt}&=0,\\ m\frac{dn}{dt}+m'\frac{dn'}{dt}+m''\frac{dn''}{dt}&=0,\end{aligned}\]
so that, using equations (2.), we have
\[dn:dn':dn''=\nu:\nu':\nu''=n:n':n''.\]
It follows that the ratios \(\frac{n}{n''}\), \(\frac{n'}{n''}\) are constant and hence that
\[n=0,\quad n'=0.\tag{5.}\]
From this, together with \(P'=0\), \(Q'=0\), it immediately follows that we must also have
\[m''=0,\quad l''=0.\tag{6.}\]
The requirements of hypothesis (1.) and the consequences (3.) and (4.) drawn from it therefore reduce to the equations
\[R'=lm+l'm'=0;\quad l\frac{dm}{dt}+l'\frac{dm'}{dt}=\frac{1}{2}\mathfrak{C};\quad\frac{dl}{dt}\frac{dm}{dt}+\frac{dl'}{dt}\frac{dm'}{dt}=0.\]
So let us set
\[l'=hl,\quad m=-hm',\]
where \(h\) denotes a new function whose initial value is \(=0\). Introducing these two expressions for \(l'\), \(m\) into the equations last stated gives
\[-lm'\frac{dh}{dt}=\frac{1}{2}\mathfrak{C};\quad\left(l\frac{dm'}{dt}-m'\frac{dl}{dt}\right)\frac{dh}{dt}=0.\]
Then either
\[\begin{gathered}\frac{dh}{dt}=0,\quad h=0,\quad l'=0,\quad m=0,\quad\mathfrak{C}=0,\\ x=la,\quad y=m'b,\quad z=n''c\end{gathered}\]
\NFolio{H61}{221}or, if \(\mathfrak{C}\) is nonzero,
\[\begin{gathered}l\frac{dm'}{dt}=m'\frac{dl}{dt},\quad m'=l,\quad l'=-m,\\ x=la+mb,\quad y=-ma+lb,\quad z=n''c.\end{gathered}\]
The first of these two cases agrees with the one mentioned at the beginning of § 9 of the paper. Denoting the axes \(Al\), \(Bm'\), \(Cn''\) by \(\alpha\), \(\beta\), \(\gamma\), we have the equations
\[\begin{aligned}&\alpha\frac{d^2\alpha}{dt^2}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\alpha^2}{\alpha^2+s};\quad\beta\frac{d^2\beta}{dt^2}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\beta^2}{\beta^2+s};\\ &\gamma\frac{d^2\gamma}{dt^2}=2\sigma-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{\gamma^2}{\gamma^2+s};\quad\alpha\beta\gamma=\text{const.}\end{aligned}\]
for finding them and the function \(\sigma\), where
\[\Delta=\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}.\]

In the second case equations (a) (§ 1 of the paper) reduce to the following five:
\[\begin{aligned}l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}&=\frac{2\sigma}{A^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{A^2+n''s},\\ m\frac{d^2m}{dt^2}+l\frac{d^2l}{dt^2}&=\frac{2\sigma}{B^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{B^2+n''s},\\ n''\frac{d^2n''}{dt^2}&=\frac{2\sigma}{C^2}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''^2}{C^2n''^2+s},\\ l\frac{d^2m}{dt^2}-m\frac{d^2l}{dt^2}&=0,\\ (l^2+m^2)n''&=1,\end{aligned}\]
where
\[\Delta=\sqrt{\left(1+\frac{n''s}{A^2}\right)\left(1+\frac{n''s}{B^2}\right)\left(1+\frac{s}{C^2n''^2}\right)}.\]
Now if \(A=B\), the first two of these equations are identical, and we get the case studied in §§ 6–8 of the paper. But if \(B\) differs from \(A\), a closer investigation, which I will outline shortly, shows that these five equations for the four functions \(l\), \(m\), \(n''\), \(\sigma\) can be satisfied only by a constant
\[n''=1.\]
\NFolio{H61}{222}It then follows that
\[\begin{aligned}&\sigma=\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)}=\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{1}{1+\frac{s}{C^2}},\\ &l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}=-\frac{2\varepsilon\pi}{A^2B^2}\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{s}{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)}=-k^2;\\ &l\frac{d^2m}{dt^2}-m\frac{d^2l}{dt^2}=0;\quad l^2+m^2=1,\end{aligned}\]
where
\[\Delta=\sqrt{\left(1+\frac{s}{A^2}\right)\left(1+\frac{s}{B^2}\right)\left(1+\frac{s}{C^2}\right)}.\]
For the last three equations to agree with one another, we must have
\[\begin{gathered}\frac{d^2l}{dt^2}=-k^2l,\quad\frac{d^2m}{dt^2}=-k^2m,\\ l=\cos kt+\left(\frac{dl}{dt}\right)_0\frac{\sin kt}{k},\quad m=\left(\frac{dm}{dt}\right)_0\frac{\sin kt}{k}.\end{gathered}\]
Finally, from \(l^2+m^2=1\) it follows that
\[\begin{gathered}\left(\frac{dl}{dt}\right)_0=0,\quad\left(\frac{dm}{dt}\right)_0=k,\\ l=\cos kt,\quad m=\sin kt,\end{gathered}\]
where \(k\) can have either sign. This is Jacobi’s theorem.

That \(n''\) really must be constant in this case can be seen as follows, though the details would take up too much space here. The first two of the five equations give \(\sigma\) and \(l\frac{d^2l}{dt^2}+m\frac{d^2m}{dt^2}\) in terms of \(n''\). If we combine these with the last two equations and proceed as in § 6 of the paper, we can eliminate \(l\) and \(m\) completely. We get the following differential equation of the second order:
\[\frac{1}{2n''^2}\frac{d^2n''}{dt^2}-\frac{3}{4n''^3}\left(\frac{dn''}{dt}\right)^2+\omega_0^2n''=2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''s}{(A^2+n''s)(B^2+n''s)}.\]
This equation still has to agree with the third of the five equations,
\[n''\frac{d^2n''}{dt^2}=\frac{2\varepsilon\pi}{C^2}\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{A^2}{A^2+n''s}\cdot\frac{B^2}{B^2+n''s}-2\varepsilon\pi\int_{0}^{\infty}\frac{ds}{\Delta}\cdot\frac{n''^2}{C^2n''^2+s}.\]
But by combining these two equations we derive an equation free of \(\frac{dn''}{dt}\), \(\frac{d^2n''}{dt^2}\), and we can show \NFolio{H61}{223}that it cannot be an identity in \(n''\) on any interval of values bordering on \(n''=1\), however small, whatever the constants of integration and the axes \(A\), \(B\), \(C\) may be. It follows that \(n''\) must be constant.

\Head{\SecMark{H61-s3}{§ 3}§. 3.}
Now, instead of treating the second hypothesis, which is that the relations
\[\begin{aligned}T&=\frac{\lambda'\lambda''}{A^2}+\frac{\mu'\mu''}{B^2}+\frac{\nu'\nu''}{C^2}=0,\\ T'&=\frac{\lambda''\lambda}{A^2}+\frac{\mu''\mu}{B^2}+\frac{\nu''\nu}{C^2}=0,\\ T''&=\frac{\lambda\lambda'}{A^2}+\frac{\mu\mu'}{B^2}+\frac{\nu\nu'}{C^2}=0\end{aligned}\]
hold throughout the motion, in much the same way as the one we have just examined, I prefer to prove a general theorem that reduces this discussion at once to the preceding one. The transformation of the differential equations (a) (§ 1 of the paper) that leads to this result is admittedly somewhat involved, but so far I have not managed to reach it by a shorter path.

By solving the nine differential equations as indicated at the beginning of § 2 of the paper, we get, for example,
\[\left\{\begin{aligned}\frac{d^2l}{dt^2}&=\frac{2\sigma}{A^2}\lambda-2\varepsilon(L\lambda+N'\mu+M'\nu),\\ \frac{d^2m}{dt^2}&=\frac{2\sigma}{B^2}\mu-2\varepsilon(N'\lambda+M\mu+L'\nu),\\ \frac{d^2n}{dt^2}&=\frac{2\sigma}{C^2}\nu-2\varepsilon(M'\lambda+L'\mu+N\nu),\end{aligned}\right.\tag{7.}\]
and from these we get the six other second derivatives by simultaneously adding primes to the letters \(l\), \(m\), \(n\), \(\lambda\), \(\mu\), \(\nu\). Further, if for short we set
\[\begin{aligned}&K=\pi\int_{0}^{\infty}\frac{ds}{\Delta^3}+\left(\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}\right)\pi\int_{0}^{\infty}\frac{sds}{\Delta^3},\\ &K'=\pi\int_{0}^{\infty}\frac{sds}{\Delta^3};\quad K''=\pi\int_{0}^{\infty}\frac{s^2ds}{\Delta^3},\end{aligned}\]
then by § 4 of the paper we have: \NFolio{H61}{224}\[\begin{aligned}L&=\frac{K}{A^2}-\frac{QR-P'^2}{A^4}K'+\frac{P}{A^2B^2C^2}K'',\\ M&=\frac{K}{B^2}-\frac{RP-Q'^2}{B^4}K'+\frac{Q}{A^2B^2C^2}K'',\\ N&=\frac{K}{C^2}-\frac{PQ-R'^2}{C^4}K'+\frac{R}{A^2B^2C^2}K'',\\ L'&=-\frac{Q'R'-P'P}{B^2C^2}K'+\frac{P'}{A^2B^2C^2}K'',\\ M'&=-\frac{R'P'-Q'Q}{C^2A^2}K'+\frac{Q'}{A^2B^2C^2}K'',\\ N'&=-\frac{P'Q'-R'R}{A^2B^2}K'+\frac{R'}{A^2B^2C^2}K''.\end{aligned}\]
From this we find
\[\begin{aligned}L\lambda+N'\mu+M'\nu&=\frac{K}{A^2}\lambda-\frac{K'}{A^2}(S\lambda+T''\lambda'+T'\lambda'')+\frac{K''}{A^2}\frac{l}{B^2C^2},\\ N'\lambda+M\mu+L'\nu&=\frac{K}{B^2}\mu-\frac{K'}{B^2}(S\mu+T''\mu'+T'\mu'')+\frac{K''}{B^2}\frac{m}{C^2A^2},\\ M'\lambda+L'\mu+N\nu&=\frac{K}{C^2}\nu-\frac{K'}{C^2}(S\nu+T''\nu'+T'\nu'')+\frac{K''}{C^2}\frac{n}{A^2B^2}.\end{aligned}\]
If, then, we multiply equations (7.) in order, first by \(A^2l\), \(B^2m\), \(C^2n\), then by \(A^2l'\), \(B^2m'\), \(C^2n'\), and finally by \(A^2l''\), \(B^2m''\), \(C^2n''\), and add each time, we get the following equations:
\[\left\{\begin{aligned}A^2l\frac{d^2l}{dt^2}+B^2m\frac{d^2m}{dt^2}+C^2n\frac{d^2n}{dt^2}&=2\sigma-2\varepsilon\{K-SK'+(S'S''-T^2)K''\},\\ A^2l'\frac{d^2l}{dt^2}+B^2m'\frac{d^2m}{dt^2}+C^2n'\frac{d^2n}{dt^2}&=-2\varepsilon\{-T''K'+(TT'-T''S'')K''\},\\ A^2l''\frac{d^2l}{dt^2}+B^2m''\frac{d^2m}{dt^2}+C^2n''\frac{d^2n}{dt^2}&=-2\varepsilon\{-T'K'+(T''T-T'S')K''\}.\end{aligned}\right.\tag{8.}\]
We need not write out the six other equations we get from these by adding primes (which are not, however, to be added to \(K\), \(K'\), \(K''\)). But I will point out that the three pairs of these equations in which \(\sigma\) is absent from the right-hand side immediately give the three integral relations (II.) (§ 5 of the paper), which come from the principle of areas. Equations (8.) now lead to the proof of a new theorem on the problem treated in Dirichlet’s paper. To this end I introduce the following nine functions of time: \NFolio{H61}{225}\[\begin{aligned}l_1&=l;&m_1&=\frac{A}{B}l';&n_1&=\frac{A}{C}l'';\\ l_1'&=\frac{B}{A}m;&m_1'&=m';&n_1'&=\frac{B}{C}m'';\\ l_1''&=\frac{C}{A}n;&m_1''&=\frac{C}{B}n';&n_1''&=n'',\end{aligned}\]
and carry over each notation introduced earlier for brevity to the combinations that depend in the same way on these new functions, by appending the subscript \(1\), so that, for example,
\[P_1=l_1^2+l_1'^2+l_1''^2.\]
Then we find
\[\begin{aligned}P_1&=B^2C^2(S'S''-T^2);&P_1'&=A^2BC(T'T''-TS),\\ Q_1&=C^2A^2(S''S-T'^2);&Q_1'&=B^2CA(T''T-T'S');\\ R_1&=A^2B^2(SS'-T''^2);&R_1'&=C^2AB(TT'-T''S''),\end{aligned}\]
and further
\[\begin{aligned}Q_1R_1-P_1'^2&=A^2S;&Q_1'R_1'-P_1'P_1&=BCT;\\ R_1P_1-Q_1'^2&=B^2S';&R_1'P_1'-Q_1'Q_1&=CAT';\\ P_1Q_1-R_1'^2&=C^2S'';&P_1'Q_1'-R_1'R_1&=ABT''.\end{aligned}\]
Conversely, since
\[\begin{aligned}l&=l_1;&m&=\frac{A}{B}l_1';&n&=\frac{A}{C}l_1'';\\ l'&=\frac{B}{A}m_1;&m'&=m_1';&n'&=\frac{B}{C}m_1'';\\ l''&=\frac{C}{A}n_1;&m''&=\frac{C}{B}n_1';&n''&=n_1'',\end{aligned}\]
it follows at once that we also have
\[\begin{aligned}&P=B^2C^2(S_1'S_1''-T_1^2);\quad P'=A^2BC(T_1'T_1''-T_1S_1);\\ &\text{etc.}\end{aligned}\]
and
\[\begin{aligned}&QR-P'^2=A^2S_1;\quad Q'R'-P'P=BCT_1;\\ &\text{etc.}\end{aligned}\]
Now we previously had
\[\frac{P}{B^2C^2}+\frac{Q}{C^2A^2}+\frac{R}{A^2B^2}=S'S''-T^2+S''S-T'^2+SS'-T''^2;\]
but by the relations above this expression is also equal to the following: \NFolio{H61}{226}\[S_1'S_1''-T_1^2+S_1''S_1-T_1'^2+S_1S_1'-T_1''^2=\frac{P_1}{B^2C^2}+\frac{Q_1}{C^2A^2}+\frac{R_1}{A^2B^2}.\]
Similarly, we get
\[\begin{aligned}\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}&=S+S'+S''=\\ \frac{Q_1R_1-P_1'^2}{A^2}+\frac{R_1P_1-Q_1'^2}{B^2}+\frac{P_1Q_1-R_1'^2}{C^2}&=S_1+S_1'+S_1'',\end{aligned}\]
hence
\[\begin{gathered}\Delta_1=\Delta,\\ K_1=K,\quad K_1'=K',\quad K_1''=K''\end{gathered}\]
and therefore
\[\begin{aligned}L_1&=\frac{K_1}{A^2}-\frac{Q_1R_1-P_1'^2}{A^4}K_1'+\frac{P_1}{A^2B^2C^2}K_1''\\ &=\frac{K}{A^2}-\frac{S}{A^2}K'+\frac{S'S''-T^2}{A^2}K''\\ &\text{etc.}\\ L_1'&=-\frac{Q_1'R_1'-P_1'P_1}{B^2C^2}K_1'+\frac{P_1'}{A^2B^2C^2}K_1''\\ &=-\frac{T}{BC}K'+\frac{T'T''-TS}{BC}K''\\ &\text{etc.}\end{aligned}\]
It now follows, finally, that equations (8.) can be written as follows:
\[\begin{aligned}l_1\frac{d^2l_1}{dt^2}+l_1'\frac{d^2l_1'}{dt^2}+l_1''\frac{d^2l_1''}{dt^2}&=\frac{2\sigma}{A^2}-2\varepsilon L_1,\\ m_1\frac{d^2l_1}{dt^2}+m_1'\frac{d^2l_1'}{dt^2}+m_1''\frac{d^2l_1''}{dt^2}&=-2\varepsilon N_1',\\ n_1\frac{d^2l_1}{dt^2}+n_1'\frac{d^2l_1'}{dt^2}+n_1''\frac{d^2l_1''}{dt^2}&=-2\varepsilon M_1'.\\ \text{etc.}&.\end{aligned}\]
Since, in addition,
\[\sum\pm l_1m_1'n_1''=\sum\pm lm'n''=1,\]
comparison with equations (a) (§ 1 of the paper) gives the following theorem:

\emph{For every motion of a liquid ellipsoid expressed by the equations}
\[\begin{aligned}x&=la+mb+nc,\\ y&=l'a+m'b+n'c,\\ z&=l''a+m''b+n''c,\end{aligned}\]
\emph{with initial surface given by the equation} \NFolio{H61}{227}\[\frac{a^2}{A^2}+\frac{b^2}{B^2}+\frac{c^2}{C^2}=1,\]
\emph{a change in the initial state of motion gives a corresponding second motion of the same ellipsoid, expressed by the equations}
\[\begin{aligned}x_1&=la+\frac{A}{B}l'b+\frac{A}{C}l''c,\\ y_1&=\frac{B}{A}ma+m'b+\frac{B}{C}m''c,\\ z_1&=\frac{C}{A}na+\frac{C}{B}n'b+n''c.\end{aligned}\]

Let us add just the following general remarks about this theorem. The second motion differs from the first in that the quantities
\[\left(\frac{dm}{dt}\right)_0,\quad\left(\frac{dn}{dt}\right)_0,\quad\left(\frac{dl'}{dt}\right)_0,\quad\left(\frac{dn'}{dt}\right)_0,\quad\left(\frac{dl''}{dt}\right)_0,\quad\left(\frac{dm''}{dt}\right)_0\]
are replaced by the quantities
\[\frac{A}{B}\left(\frac{dl'}{dt}\right)_0,\quad\frac{A}{C}\left(\frac{dl''}{dt}\right)_0,\quad\frac{B}{A}\left(\frac{dm}{dt}\right)_0,\quad\frac{B}{C}\left(\frac{dm''}{dt}\right)_0,\quad\frac{C}{A}\left(\frac{dn}{dt}\right)_0,\quad\frac{C}{B}\left(\frac{dn'}{dt}\right)_0.\]
The two ellipsoids, which coincide initially, are also congruent to one another at every later time, since \(\Delta_1=\Delta\). Any two particles that coincide initially also undergo the same pressure at the same time in the two motions, since \(\sigma\) denotes the same quantity for both motions. This can also be checked easily using the formula given in § 4 of the paper for finding \(\sigma\), since the quantities
\[\frac{QR-P'^2}{A^2}+\frac{RP-Q'^2}{B^2}+\frac{PQ-R'^2}{C^2}\quad\text{ and }\quad\sum\frac{dl}{dt}\frac{d\lambda}{dt}\]
remain unchanged in passing from one motion to the other.

It should also be noted that, since the signs of the axes \(A\), \(B\), \(C\) are arbitrary, there are in each case four such corresponding motions. They are related to one another in the same way as the four motions characterized by the systems of coefficients
\[\begin{gathered}\begin{array}{rrr}l,&m,&n,\\ l',&m',&n',\\ l'',&m'',&n'',\end{array}\quad\begin{array}{rrr}l,&-m,&-n,\\ -l',&m',&n',\\ -l'',&m'',&n'',\end{array}\\ \begin{array}{rrr}l,&-m,&n,\\ -l',&m',&-n',\\ l'',&-m'',&n'',\end{array}\quad\begin{array}{rrr}l,&m,&-n,\\ l',&m',&-n',\\ -l'',&-m'',&n'',\end{array}\end{gathered}\]
\NFolio{H61}{228}which arise from one another by interchanging the positive and negative coordinate directions.

Finally, it is clear that in passing from one motion to the other the integral relations (I.) and (II.) are interchanged, while the integral (III.) that comes from the principle of vis viva remains unchanged (§ 5 of the paper).

Further, if the relations
\[B\left(\frac{dm}{dt}\right)_0=A\left(\frac{dl'}{dt}\right)_0,\quad C\left(\frac{dn}{dt}\right)_0=A\left(\frac{dl''}{dt}\right)_0,\quad B\left(\frac{dm''}{dt}\right)_0=C\left(\frac{dn'}{dt}\right)_0\]
hold for the initial state of the motion, then
\[Bm=Al',\quad Cn=Al'',\quad Bm''=Cn'\]
also hold throughout the motion, and the two motions are identical. In this case the nine differential equations (a.) reduce to just six essentially different ones, and the motion depends on only five arbitrary constants.

\Head{\SecMark{H61-s4}{§ 4}§. 4.}
Now if \(T=0\), \(T'=0\), \(T''=0\) throughout the motion, then in the corresponding motion we always have
\[P_1'=0,\quad Q_1'=0,\quad R_1'=0,\]
and conversely. Thus, by our first investigation, the equations of the latter have either the form
\[x_1=l_1a,\quad y_1=m_1'b,\quad z_1=n_1''c\]
or the form
\[x_1=l_1a+m_1b,\quad y_1=-m_1a+l_1b,\quad z_1=n_1''c;\quad B=A,\]
in both of which cases the original motion has equations of the same form; or, finally, the corresponding motion consists in the uniform rotation
\[x_1=a\cos kt+b\sin kt,\quad y_1=-a\sin kt+b\cos kt,\quad z_1=c\]
of one of Jacobi’s ellipsoids with unequal axes. Then the original motion is expressed by the equations
\[x=a\cos kt-b\frac{A}{B}\sin kt,\quad y=a\frac{B}{A}\sin kt+b\cos kt,\quad z=c,\]
and this is the theorem I communicated at the end of Dirichlet’s paper.

Zürich, August 6, 1860.

\UnitStart{B73}{1}{1873. Bachmann on Cyclotomy}{1}
\Source{\emph{Zeitschrift für Mathematik und Physik}~18 (1873), Literaturzeitung, pp.~14--24}
\NFolio{B73}{14}\ChapTitle{\textbf{Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie.} Academic Lectures by Dr. Paul Bachmann, extraordinary professor at the University of Breslau. Leipzig, B. G. Teubner. 1872.}
I am all the more glad to take up Court Councillor Schlömilch’s invitation to discuss the present work at some length in the “Zeitschrift für Mathematik und Physik,” since I was sincerely delighted to see it appear. For here, for the first time, a vast and highly interesting field is made readily accessible to students of mathematics, with well-chosen limits and a lucid exposition, and with only very modest prior knowledge of algebra and number theory assumed.

Cyclotomy, that is, the theory of equations of the form \(x^m = 1\), where \(m\) denotes a given positive integer, had long furnished many interesting properties of the roots of unity \(x\). \NFolio{B73}{15}But it was Gauss who first traced the theory back to its true principles and thus made it the starting point of a whole new science of immeasurable scope. The seventh section of the “\emph{Disquisitiones Arithmeticae},”\Qm{3}\Qt{3}{“Arithmetical Investigations.”} published in 1801, bears the title “\emph{De aequationibus circuli sectiones definientibus}”\Qm{4}\Qt{4}{“On the Equations Defining the Divisions of the Circle.”} and contains a purely algebraic method for reducing the above equation, which had long been known how to solve by means of trigonometric functions, to other equations of lower degree, and indeed of the lowest possible degree. Here for the first time appears the concept of irreducibility (art. 341), which came to determine the whole course of later algebra. Although Gauss makes little use of it (art. 346), I have no doubt that this basic principle also guided him in discovering the details, and that he chose the synthetic exposition only for the sake of brevity. This is suggested in particular by his weighty words (art. 365): “\emph{omnique rigore demonstrare possumus, has aequationes elevatas nullo modo nec evitari nec ad inferiores reduci posse, etsi limites hujus operis hanc demonstrationem hic tradere non patiantur, quod tamen monendum esse duximus, ne quis adhuc alias sectiones praeter eas quas theoria nostra suggerit, e. g. in 7, 11, 13, 19 etc. partes, ad constructiones geometricas perducere speret, tempusque inutiliter terat}.”\Qm{5}\Qt{5}{“and we can prove with complete rigor that these equations of higher degree can in no way be avoided or reduced to lower ones, although the limits of this work do not permit us to give the proof here. We nevertheless thought this should be pointed out, lest anyone still hope to carry through to geometric constructions any further divisions, for example into 7, 11, 13, 19, etc., parts, beyond those our theory suggests, and waste time to no purpose.”} The assertion they contain is easy to prove in the present state of algebra, especially since Abel and Galois developed and generalized Gauss’s ideas. In fact, the seed Gauss planted has grown into a science that, to give someone unfamiliar with it at least a dim idea of its character, might be called the science of the algebraic kinship of numbers or, to use an expression I have chosen, the science of the kinship of fields. For it turns out that the distinctive nature of an equation, and the possibility of reducing its solution to the solution of other equations, can be clearly understood only if, besides its roots, one also considers infinitely many other numbers that can be derived rationally from one or more of them. Taken together these form precisely what I call a field, namely a system of numbers that reproduce themselves under the four simplest rational operations of arithmetic. In this view, properties of an equation become properties of the corresponding field, and relations between equations appear as kinship between the fields. In particular, when two fields \(A\), \(B\) interpenetrate, they always give rise to another field, their least common multiple or, more briefly, their product \(AB\), whose nature depends essentially on the kinship of the two fields.

\NFolio{B73}{16}Alongside this development of algebra proper, which owes its first impulse to the theory of cyclotomy, and hand in hand with it, number theory has made extraordinary strides. Gauss’s algebraic investigations in cyclotomy already needed a few lemmas from number theory, though very elementary ones. But it soon turned out that, conversely, cyclotomy was an inexhaustible source from which new and substantial benefits kept flowing into number theory. One can say that nearly all the subsequent advances that number theory made in the hands of Gauss, Jacobi, Dirichlet, Eisenstein, Kummer, and Kronecker either owed their very origin to cyclotomy or, what in some cases was still more remarkable, turned out to be connected with it in a way no one had suspected. Among the latter advances are Gauss’s and Dirichlet’s investigations of the class number of quadratic forms; among the former is Gauss’s extension of the concept of an integer, which, when later generalized, led to Kummer’s creation of ideal numbers.

It is surprising, then, that despite the part cyclotomy plays in the history of modern mathematics, as I have just briefly described it, and despite the great fame it enjoys in comparison with other creations of Gauss that are at least as profound—one need only think of the regular polygon of seventeen sides—it is surprising that for all that, no textbook has appeared that presents cyclotomy as a rounded whole, giving full attention to the details explored partly by Gauss and partly by his successors. The author has therefore undertaken a most welcome task in filling this painful gap in our mathematical literature with the present work, and I am glad to add what his name alone sufficiently guarantees: that he has carried it out superbly. For anyone who means to study algebra and its relations to number theory in greater depth, this work will be the best guide. Without assuming much prior knowledge, it takes the reader straight into an exceedingly rich body of material, until now not readily accessible, in which one must thoroughly find one’s bearings before going on to more advanced investigations.

I would now like to make a series of remarks prompted by particular passages or even whole sections of the work. If I single out points at which I mention or recommend a different arrangement or presentation from the one the author follows, I do so by no means to find fault. Anyone who has worked thoroughly on a particular \NFolio{B73}{17}subject—and for 18 years I have devoted myself with special fondness to this part of mathematics—develops certain points of view of their own, which they consider especially valuable while someone else finds them less important; and I grant that much of this is purely a matter of taste. Still, I am glad to take this opportunity to say something about the views I have formed in my long study of the subject and to make a few excursions into related matters, in the hope that some readers will welcome them. I give these remarks here without any connection among them, just as they occurred to me in reading the work, referring only to the passage in question.

\Sp{Lecture 3, Nos. 2 and 3, p. 13.} I think a slight change in order would make the proof of the existence of primitive roots of unity clearer and more precise. Since \(\psi(d)\) is defined as the number of \(n\)th roots of unity that belong to the exponent \(d\), until the contrary has been proved \(\psi(d)\) appears to depend not on \(d\) alone but possibly on \(n\) as well. This leaves room for doubt about whether the summation theorem proved in the preceding lecture can be used to determine \(\psi(d)\), doubt that is dispelled only later by the remarks in no. 3. The investigation probably takes its simplest form if one begins with the concept of primitive roots of unity and defines \(\psi(n)\) as the number of primitive \(n\)th roots of unity.

\Sp{Lecture 4, p. 20.} This lecture introduces the first concepts of what is known as the theory of higher congruences. Going somewhat further and including the most important theorems on prime functions would prove very useful on several later occasions, particularly in Lectures 5, 17, and 18; but of course it would also take up much more space. If one assumes Fermat’s theorem, the proof of Schönemann’s theorem (p. 26) can be shortened by using the theory of the transformation of symmetric functions, which the author does in fact assume is known in several places (e.g., Lecture 5, no. 4).

\Sp{Lecture 5, Nos. 6 and 7.} The statement of a special case of Kronecker’s general irreducibility theorem prompts me to bring out the real nerve of his proof (and of Arndt’s as well). This can be done fairly briefly if one assumes a few general notions about algebraic integers and a few theorems from the theory of ideals, some of which I proved in the second edition of Dirichlet’s Vorlesungen über Zahlentheorie and some of which I stated without proof in the Göttingen “Gelehrten Anzeigen” (September 20, 1871). If \(\mu\) denotes a primitive \(m\)th \NFolio{B73}{18}root of unity, everything turns on the number-theoretic content of the number \((1 - \mu)\). If \(m = 1\), then \(1 - \mu = 0\); but if \(m\) is divisible by a single prime \(p\), and is therefore a power of it, then, as is immediately clear,
\[p = \varepsilon (1 - \mu)^{\varphi(m)},\]
where \(\varepsilon\) is a unit and \(\varphi(m)\) denotes the familiar function of number theory. Finally, if \(m\) is divisible by two or more distinct primes \(p\), \(q \ldots\), then the number \((1 - \mu)\), since it divides all numbers of the form \((1 - \mu^n)\), where \(n\) denotes any positive integer, must by the preceding case divide \(p\), \(q \ldots\) as well, and so be a unit. This can also be inferred directly from the equation whose roots are all the primitive \(m\)th roots of unity. Now let \(a\) be a power of a prime \(p\), and let \(m = ab\), where \(b\) is not divisible by \(p\). As is well known, one gets all the primitive \(m\)th roots of unity, and each only once, by multiplying each primitive root of the equation \(x^a = 1\) by each primitive root of the equation \(x^b = 1\). If \(\alpha\) is a particular one of the former and \(\beta\) a particular one of the latter, Kronecker’s theorem, in a slightly stronger form, reads as follows:

“If the fundamental number or discriminant \(\Delta(\Omega)\) of a field \(\Omega\) is not divisible by the prime \(p\), then the equation \(f(x) = 0\) that is irreducible in \(\Omega\) and is satisfied by \(x = \alpha\beta\) also has as roots all \(\varphi(a)\) products \(\alpha'\beta\) corresponding to the full set of \(\varphi(a)\) primitive roots \(\alpha'\) of the equation \(x^a = 1\).”

The proof rests on the following points. All roots \(\mu\) of the equation \(f(x) = \prod(x - \mu) = 0\) are in any event of the form \(\mu = \alpha'\beta'\), where \(\alpha'\) denotes a primitive root of unity of degree \(a\) and \(\beta'\) one of degree \(b\). Whenever \(\beta'\) is identical with \(\beta\), we have \((\beta - \mu) = \beta(1 - \alpha')\), and hence, materially, that is, apart from a unit factor, \(= (1 - \alpha)\). If, on the other hand, \(\beta'\) differs from \(\beta\), then \((\beta - \mu) = \beta(1 - \alpha'\beta'')\), where \(\beta''\) denotes a root of the equation \(x^b = 1\) other than \(1\), so that by the preliminary remarks \((\beta - \mu)\) is a unit. Thus
\[f(\beta) = \prod(\beta - \mu) = \varepsilon'(1 - \alpha)^n,\]
where \(\varepsilon'\) is a unit and \(n\) denotes the number of roots \(\mu = \alpha'\beta'\) in which \(\beta' = \beta\). So \(f(\beta)\) is divisible by
\[p = \varepsilon(1 - \alpha)^{\varphi(a)}\]
if and only if \(n = \varphi(a)\), that is, if all \(\varphi(a)\) products \(\alpha'\beta\) really are roots of the same equation \(f(x) = 0\) irreducible in \(\Omega\). Now we can prove that the number \(f(\beta)\) is divisible by \(p\) from the assumption that the fundamental number \(\Delta(\Omega)\) of the field \(\Omega\) is not divisible by \(p\), as follows. To begin with, this assumption is the same as saying that \(p\) is not divisible by the square of any prime ideal of the field \(\Omega\), and this in turn is equivalent to assuming that there are infinitely many powers \NFolio{B73}{19}\[s = p^f, p^{2f}, p^{3f} \ldots\]
of the prime \(p\) for which every integer \(\omega\) of the field \(\Omega\) satisfies the congruence
\[\omega^s \equiv \omega, \Mod{p}.\]
Since the coefficients of the function \(f(x)\) are integers \(\omega\) of this kind, it follows that
\[f(\beta)^s \equiv f(\beta^s), \Mod{p}.\]
If one now chooses, as is always possible, the power \(s\) of the prime \(p\) so that \(s \equiv 1 \Mod{b}\), hence \(\beta^s = \beta\), and at the same time \(s \geqq \varphi(a)\), and notes that \(f(\beta)\) contains the factor \((1 - \alpha)\) at least once, so that \(f(\beta)^s\) is divisible by \(p\), it follows that \(f(\beta) \equiv 0, \Mod{p}\) as well, which was to be proved.

Repeated application of this result obviously gives the following theorem, which is only a little more general than Kronecker’s:

“If \(m\) is relatively prime to the fundamental number \(\Delta(\Omega)\) of the field \(\Omega\), then the equation whose roots are all the primitive \(m\)th roots of unity is irreducible in \(\Omega\).”

\Sp{Lecture 6, p. 43.} This lecture begins the theory of cyclotomy proper, which consists essentially in reducing the equation
\[X = \frac{x^p - 1}{x - 1} = 0,\]
where \(p\) denotes a prime, to equations of lower degree. I would like to make a few general remarks here on how the material is arranged and how the investigation proceeds.

Gauss’s exposition falls into two essentially different parts. The first (arts. 342–358) contains the successive decomposition of the system of all \((p - 1)\) roots \(r^k\) of the above equation into what are called periods and sets up the corresponding equations, while the second deals with reducing those equations to pure equations, that is, solving them by radicals. I find this sharp separation extremely useful. The first part deals only with the numbers that can be expressed rationally in terms of \(r\), which form a field \(R\) of degree \((p - 1)\); and, though this does not come out in Gauss’s exposition, it is essentially independent of the existence of primitive roots of congruences. The second part, on the other hand, has to consider these roots and also to introduce an auxiliary field \(S\) of degree \(\varphi(p - 1)\), formed from the roots of the equation \(x^{p-1} = 1\). The actual object of study is the product \(RS\) of the two fields \(R\) and \(S\), which is also the field of degree \((p - 1)\varphi(p - 1)\) formed from the roots of the equation \(x^{p(p-1)} = 1\). This essential difference between the two parts just described would make it \NFolio{B73}{20}seem preferable to me to have the main content of Lectures 9, 15, 16, 17, and 18 follow the seventh immediately.

As for the way the theory is developed, there is no denying that in Gauss’s synthetic exposition the pursuit of brevity won out over the demand that everything be derived from a single algebraic idea. When I first studied cyclotomy thoroughly during the Whitsun holidays of 1855, I struggled for a long time, although I understood the details, before I recognized in irreducibility the principle to which I needed only to put simple, natural questions in order to be driven by necessity to every detail. I filled out these ideas by studying closely the algebraic investigations of Abel and especially Galois, and brought them to a kind of conclusion early in December of that year, when I succeeded in finding the most general relations between any two irreducible equations. I later followed the method I had arrived at in my two winter lecture courses on cyclotomy and higher algebra in 1856–1858, and I still think it is useful for the student as well. Instead of starting directly from the periods, as the author does, following Gauss, ask how many distinct conjugate values a number \(\alpha = F(r)\) contained in \(R\), that is, expressible rationally in terms of \(r\), has when \(r\) is replaced by all \((p - 1)\) roots \(r^k\) of the irreducible equation \(X = 0\). Denote by \(h\) all those \(f\) numbers incongruent \(\Mod{p}\) for which \(F(r^h) = F(r)\). It follows from irreducibility at once that these numbers \(h\) reproduce themselves under multiplication, and hence that they form the full set of roots of the congruence \(h^f \equiv 1 \Mod{p}\), that \(f\) is a divisor of \((p - 1) = ef\), and that \(e\) is the number of genuinely distinct values \(F(r^k)\), each of which occurs \(f\) times. For the full set of \((p - 1)\) exponents \(k\) falls into \(e\) collections of \(f\) exponents \(hn\) each, with the single value \(F(r^n)\) corresponding to each collection. If one asks whether such \(e\)-valued numbers \(\alpha = F(r)\) actually exist, the condition \(F(r) = F(r^h)\) shows that the rational coefficients or coordinates \(a\) in the expression \(\alpha = F(r) = \sum ar^k\), to which every number contained in \(R\) can always be brought, and, by irreducibility, in only one way, must be equal in groups of \(f\). That is, we must have
\[\alpha = a\eta + a_1 \eta_1 + \ldots + a_{e-1} \eta_{e-1},\]
where each of the \(e\) quantities \(\eta\), \(\eta_1 \ldots \eta_{e-1}\) denotes what is called a period, a sum of \(f\) terms \(r^{hn}\). For such a number \(\alpha\) to be genuinely \(e\)-valued, one need only rule out any further equalities in groups among the \(e\) rational numbers \(a\), \(a_1 \ldots a_{e-1}\). \NFolio{B73}{21}Thus the periods themselves are such \(e\)-valued numbers, and conjugate ones at that. It then follows at once that every \(e\)-valued number \(\alpha\) is a root of an irreducible equation of degree \(e\), and that every number \(\beta = f(r)\) satisfying the conditions \(f(r) = f(r^h)\) can be expressed rationally in terms of \(\alpha\) even if it is not \(e\)-valued. Hence all such numbers \(\beta\) form a field \(R_e\) of degree \(e\), which is completely determined by \(e\). The most general result, which contains the whole first part of cyclotomy and is easy to derive in the same way, is this. If \(\alpha\) is an \(e\)-valued number, \(\alpha'\) an \(e'\)-valued number, and \(e''\) the greatest common divisor of \(e\) and \(e' = d'e''\), then \(\alpha'\) satisfies an equation of degree \(d'\) that is irreducible in \(R_e\). The same thing can also be said as follows: the product of the fields \(R_e\) and \(R_{e'}\) is the field \(R_{e'''}\), where \(e'''\) denotes the least common multiple of \(e\), \(e'\); and \(R_{e''}\) is their greatest common divisor. This is only a special case of the general law mentioned above, which can be expressed, at least in part, by the equation
\[(BC, A) = (C, AB)(B, A),\]
where \(A\), \(B\), \(C\) are any three fields, and the symbol \((B, A)\) denotes how many of the numbers contained in \(B\) are independent of one another with respect to \(A\).

In the second part of cyclotomy the question is raised whether the irreducible equations considered in the first part can be solved by radicals, that is, reduced to pure equations. This question makes it necessary to introduce the field \(S\); and once one recognizes that the equation \(X = 0\) is irreducible over \(S\), it is at once clear that the theorems of the first part carry straight over to the new domain. If one now asks for numbers that satisfy pure equations, one is led to all the resolvents and to the use of primitive roots of congruences in just the same way as one was led to the periods in the first part, and every detail follows with the greatest ease.

The author has followed the course just described only in part; but I believe that bringing out the algebraic principles in cyclotomy, which is at once the classical and the simplest example, provides very useful preparation for a deeper study of algebra.

\Sp{Lecture 9, No. 4.} Kronecker’s method for determining the sign \(\varepsilon = \pm 1\) in the equation
\[\varepsilon \prod (x^{2h-1} - x^{p-2h+1}) = \sum \left(\frac{k}{p}\right) x^k + (x^p - 1) f(x)\]
can be shortened by dividing by \((x - 1)^{\frac{p-1}{2}}\) and then setting \(x = 1\).

\NFolio{B73}{22}\Sp{Lecture 14.} Once the laws of reciprocity for cubic and biquadratic residues have been proved in the theories of complex numbers, it is interesting to return to the theory of rational numbers. Although by its nature this subject does not belong in the present work, I would like to give here the following result from a longer work on arbitrary cubic fields, which my official duties prevent me for now from completing and publishing. Let \(k\) denote a rational integer whose cube root is irrational. The equation \(x^3 = k\) then gives rise to a pure cubic field whose fundamental number has the form \(D = -3g^2\), where \(g\) is an integer easily derived from \(k\). If one now asks for all primes \(p\) of the form \(3n + 1\) that do not divide \(k\) and for which the given number \(k\) is a cubic residue, the law of reciprocity leads to the following interesting result, which Gauss already knew in essence and which can be extended to arbitrary cubic fields: all the inequivalent primitive positive quadratic forms \(ax^2 + bxy + cy^2\) in which \(b^2 - 4ac = D\) fall into three divisions with the same number of members, the first of which forms a group whose forms represent all and only those primes \(p\) for which \(k\) is a cubic residue. This result reduces the problem of finding the number of ideal classes of the cubic field to a familiar part of the theory of theta functions.

\Sp{Lectures 17 and 18.} In laying the foundations of the theory of ideal numbers in cyclotomy, the author follows the path Kummer took. In trying to resolve some doubts about the rigor of Kummer’s first exposition, which he later completed, I was first led, in the winter of 1855/56, to the theory of higher congruences, in particular to the decomposition of the function \((x^m - 1)\) into prime functions with respect to arbitrary prime moduli. These theorems, which, if I am not mistaken, were first published by Schönemann and which were also found among the papers Gauss left behind, allow, it seems to me, a simpler foundation for Kummer’s ingenious theory. Let \(X\) retain its earlier meaning, and let \(q\) be a prime different from \(p\) that belongs \(\Mod{p}\) to the divisor \(f\) of \((p - 1) = ef\). Then
\[X \equiv Q_0 Q_1 \ldots Q_{e-1}, \Mod{q},\]
where the \(e\) functions \(Q\) are prime functions of degree \(f\). Denote again by \(h\) all the \(f\) numbers \(1\), \(q\), \(q^2 \ldots q^{f-1}\) incongruent with respect to \(p\) that are the roots of the congruence \(h^f \equiv 1 \Mod{p}\). If \(Q\), \(Q'\) are any two of the \(e\) prime functions, then the congruence
\[Q(y) \equiv 0, \Modd{q, Q'}\]
always has \(f\) incongruent roots \(y \equiv x^{hn}\). If we now write the \(e\) functions as
\[Q \equiv x^f - ux^{f-1} + \ldots, \Mod{q},\]
\NFolio{B73}{23}we get in passing
\[\prod (x - \eta) = F(x) \equiv \prod (x - u), \Mod{q},\]
where \(F(x)\) denotes the function of degree \(e\) that vanishes at the \(e\) periods \(\eta\) of \(f\) terms. But this is by no means necessary for laying the rest of the foundations. For the \(e\) numbers that the author denotes by \(\psi\) can, with exactly the same effect, be replaced by the \(e\) numbers that result from omitting one of the \(e\) factors \(Q(r)\) at a time from the product
\[Q_0(r) Q_1(r) \ldots Q_{e-1}(r) = qf(r).\]
The proof, especially in the theorems on powers of ideal primes, is simpler if one chooses the \(e\) functions \(Q\), as one always can, so that \(f(r)\) is relatively prime to \(q\), that is, so that the function \(f(x)\) is relatively prime to \(X, \Mod{q}\). Instead, one can also use the decomposition of the function \(X\) into \(e\) factors with respect to arbitrarily high powers of \(q\). I should remark here that the author’s definition (on p. 262) of powers of ideal primes leaves a small doubt, easily removed, in that he does not prove that a number which contains a prime factor \(m\) times must certainly also contain it \((m - 1)\) times. For until this is done, it is still conceivable, for example, that a number might contain a prime factor exactly six times and at the same time exactly eight times.

A similar doubtful passage occurs in the general theory of ideals that I presented in the second edition of Dirichlet’s Vorlesungen über Zahlentheorie. The claim that the concept of the powers of a prime ideal is entirely independent of how the latter happens to be defined (§ 163, 4) is not properly justified, but it can easily be proved by the theorems immediately following it. The whole presentation can be considerably simplified by rearranging a few things, and a still greater simplification will probably be achieved by those who come to the material with fresh energy and without preconceptions. Still, I believe I accomplished something useful with this theory, which took me several years of indescribable effort to develop. I am far from wishing to compare its value with that of Kummer’s first creative idea; but quite apart from the aesthetic satisfaction of recognizing that the same simple laws by which numbers are made up of primes in rational number theory reappear in the theory of ideals of every field, the certainty of the general theory has the great practical advantage that one need not seek out the first foundations anew in each particular case, and that it makes it very much easier to discover the special laws. Just how great this \NFolio{B73}{24}benefit is can be seen quite clearly in cyclotomy, the case at hand. The nature of all the ideals that occur here can be worked out—as one can easily check—with a few strokes of the pen from the single remark that the \(p\) numbers \(1\), \(r\), \(r^2 \ldots r^{p-1}\) are certainly incongruent with respect to any prime ideal that does not divide \(p\), since their differences all divide the number \(p\).

I close my already too lengthy remarks on the present work by once again recommending it most warmly for study to all who wish to acquire a thorough and wide-ranging knowledge of cyclotomy and its relations to number theory, and by expressing my thanks to its esteemed author for publishing these lectures of his.

\Sp{Braunschweig}, February 1, 1873.

\Right{R. Dedekind.}
\UnitStart{R76}{1}{1876. Riemann's Collected Works}{1}
\Source{\emph{Göttingische gelehrte Anzeigen} 1876, pp.~961--965; here after the \emph{Werke}~III (1932), pp.~421--423}
\NFolio{R76}{421}\ChapTitle{Notice of the First Edition of Riemann’s Collected Works.}
If in response to an invitation addressed to me I venture to announce the appearance of this work in these pages, it is not my intention to go into its \Sp{contents}. For such a notice has already been written, better than I could have managed, by the actual editor, my highly esteemed friend Heinrich Weber in Königsberg, and will shortly be published elsewhere (in the Repertorium of L. Königsberger and G. Zeuner). The purpose of the following lines is only to tell something of the \Sp{origins} of the edition, which may perhaps be of some interest to the readers of the G. G. A.

Soon after Riemann’s death I received from Mrs. Riemann the honorable commission to go through the scientific papers he had left behind and publish whatever was suitable for publication. I found three papers, namely the one on trigonometric series, the one on the hypotheses of geometry, and the contribution to electrodynamics, finished and in the neatest handwriting, and I hurried to publish them. With few exceptions the rest was in complete disorder, which Riemann’s many journeys made easy to account for. The first thing to do was to examine the contents of the extraordinary number of loose sheets that had accumulated since Riemann’s student days, identify what went together, and put it in order. Only someone who has looked at these papers can have a clear idea of what this preliminary work was like. Most of them contain \NFolio{R76}{422}repeated versions of drafts of papers Riemann had himself published and of preparations for his lectures. In addition there are excerpts from the most varied works, copies of passages that had particularly caught Riemann’s interest, and drafts of letters. Many sheets are covered with formulas without any explanatory text, and sometimes all these things are found together on one and the same folio sheet, written partly from top to bottom and partly in the opposite direction. Under the circumstances my efforts to put the papers in order met with only limited success. And although I had worked through Riemann’s works diligently time and again, I still could not conceal from myself that I did not have all the detailed knowledge needed to decipher the contents of some of the papers, since my own studies were on the whole directed toward a different part of mathematics. So for the time being I contented myself with making fair copies of what I could understand, and was about to publish some of it, particularly the Paris prize essay together with a commentary on its relations to the paper on the hypotheses of geometry, when the preparations needed for a second edition of Dirichlet’s Zahlentheorie interrupted my plans for several years. Soon after I had returned to them, a new idea arose in Göttingen, to bring out a complete collection of Riemann’s works. Clebsch, Riemann’s successor, probably prompted by Wilhelm Weber, had taken up this idea with all his liveliness in the spring of 1872, and when he visited me at Whitsun I was glad to go along with his plan to include the papers Riemann had left behind in the edition as well. At my request Clebsch took charge of the undertaking, and all the papers were sent to him in Göttingen for another review and examination, which for the reasons given above I considered urgently necessary. Soon afterward I was entrusted for three years with an additional office that brought much worry and took up all my energies, and so I myself could play only a small part from then on in the proposed edition. It promised to go ahead quickly, and printing was to begin soon, when the sudden and deeply lamented death of Clebsch in November \NFolio{R76}{423}1872 brought the undertaking to a complete standstill. After a while in which I had heard nothing at all about its progress, I tried to persuade a distinguished mathematician and friend of Clebsch to take his place; unfortunately, he was unable to grant my request for reasons of the greatest weight. So once again matters lay where they were, since I myself was unable, owing to my duties, to take the edition in hand. Finally, with Mrs. Riemann’s consent, in November 1874 I decided to ask Professor H. Weber in Zürich, whose work had shown him to be one of the most penetrating students of Riemann’s creations, to take the great work into his hands all by himself. The less I had hoped that my request would be granted, the greater was my joy when, despite serious reservations, he declared himself ready without conditions to devote his energies wholly to the undertaking. From that moment on it went forward most happily and quickly. Besides carefully reviewing the papers already published, he had to examine once again, and in detail, all the papers Riemann had left behind. This laborious work had the exceedingly fortunate result, among others that would take too long to recount here, that several parts of the papers whose significance had escaped me, or whose value I had not fully appreciated, could be included in the edition or at least put to use in preparing it. It is therefore entirely to Professor Weber’s credit that the work could be put into the hands of the mathematical public so soon and in such completeness. Apart from a few small matters, my own part then extended only to helping revise the proofs.

\Sp{Braunschweig}.

\UnitStart{K85}{1}{1885. Complex Quantities}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1885, pp.~141--159}
\NFolio{K85}{141}\ChapTitle{On the Theory of Complex Quantities Formed from \(n\) Principal Units.}
\Center{By R. Dedekind, nonresident member.}
Mr. Weierstrass’s letter to Mr. Schwarz, published under the same title in no. 10 of the 1884 volume of these Nachrichten, deals with a subject I too have worked on for a time. I was led directly to it by investigating the domains of numbers that I call fields, since the analytic treatment that \NFolio{K85}{142}the theory of fields of finite degree requires can be applied almost word for word to the theory of hypercomplex quantities formed from \(n\) principal units. One need only replace the field of rational numbers, to which the coordinates were restricted in that investigation, by the field of all real numbers or, better, by the field of all complex numbers; by this name I will always mean, in what follows, the ordinary complex numbers now generally in use. The relevant analytic investigations were published in § 159 of the second edition of Dirichlet’s Vorlesungen über Zahlentheorie, which appeared in 1871. They were not carried over into the third edition, because they can be dispensed with in the theory of algebraic numbers and I wanted to lay the foundations of that theory with as few resources as possible. Now in making this transfer I found that no genuinely new individual numbers can be gained in this way. In fact, any system of \(n\) principal units \(e_1\), \(e_2 \ldots e_n\) can always be understood as a system of \(n\) ordinary complex numbers, or rather as the collective representative of \(n\) such systems; and many-valued systems of quantities of this sort have long been at home in our higher algebra. I was content with this result, because I thought I had found in it the meaning and the full confirmation of Gauss’s well-known remark. Now in Mr. Weierstrass’s letter\Fn{pp. 410–411. I cannot agree with the conjecture expressed there about what Gauss meant.} this way of viewing the principal units is touched on, but it is not clearly brought out, as I think it deserves to be, as the very heart of the whole question. Moreover, this view probably gives the most natural explanation of such a phenomenon as the vanishing of the product of two nonvanishing hypercomplex quantities. So I would like to set it out in what follows; this will also yield a small simplification of the admissibility conditions laid down by Mr. Weierstrass.

I would first point out that all relations between hypercomplex quantities, insofar as they go beyond mere addition and subtraction, are completely determined by the coefficients that Mr. Weierstrass denotes by \(\varepsilon_{t,r,s}\) and that I will denote in what follows by \(\eta_{t,rs}\). In equation (5) of his paper they occur as coordinates of the product
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs}.\]
\NFolio{K85}{143}(In what follows I will always use \(\iota\), \(\iota'\), \(\iota'' \ldots\) as summation indices that run through the \(n\) values \(1, 2 \ldots n\). A single sign of summation \(\sum\) always refers to all the \(\iota\), \(\iota'\), \(\iota'' \ldots\) that occur after it, while \(r\), \(s \ldots\) denote fixed indices from the same sequence.) Since the system of principal units is assumed irreducible from the start, or, in other words, since every hypercomplex number
\[x = \sum e_{\iota} \xi_{\iota}\]
has only one, completely determined system of \(n\) coordinates \(\xi_{\iota}\), the requirements
\[e_r e_s = e_s e_r, \quad (e_r e_s) e_t = (e_r e_t) e_s\]
give, as Mr. Weierstrass notes, a number of conditions that the numbers \(\eta_{t,rs}\) must satisfy. They are obviously as follows:
\[\eta_{t,rs} = \eta_{t,sr}\tag{1}\]
\[\sum \eta_{u,t\iota} \eta_{\iota,rs} = \sum \eta_{u,s\iota} \eta_{\iota,rt}, \tag{2}\]
where \(r\), \(s\), \(t\), \(u\) denote any indices from the sequence \(1, 2 \ldots n\). These conditions, to which Mr. Weierstrass adds a few more in the course of his investigation that will be mentioned later, agree completely, as one would expect, with the conditions that arise in the theory of fields of finite degree from the requirement that the numbers reproduce themselves under multiplication.

In the first part of my exposition I will give a way to generate at will infinitely many such systems of numbers \(\eta_{t,rs}\), and in the second part I will prove the converse, that all such systems are generated in this way. I note here that from now on I will speak exclusively of the complex numbers already in general use.

Let a system \(E\) of \(n^2\) numbers \(e_r^{(s)}\) be chosen at will, subject only to the condition that their determinant
\[e = \sum\pm e_1' e_2'' \ldots e_n^{(n)}\tag{3}\]
be nonzero. I now consider a system of \(n\) quantities
\[e_1, e_2 \ldots e_n\tag{4}\]
that is to be understood as many-valued in the sense that it can \NFolio{K85}{144}pass, by \(n\) different substitutions, into the \(n\) specified special systems
\[e_1^{(s)}, e_2^{(s)} \ldots e_n^{(s)}\tag{5}\]
corresponding to the \(n\) distinct values of the index \(s\). These substitutions are, of course, to be understood as assigning simultaneously to each of the \(n\) quantities \(e_r\) the value \(e_r^{(s)}\) with the same index \(r\). All other specializations of the quantities \(e_r\) are to be excluded entirely. We set ourselves the problem of finding all the rational relations between these many-valued quantities \(e_r\) and the completely determined, single-valued numbers, namely all relations that hold for each individual special system (5). Only these relations will be discussed below.

To this end we consider the domain \(G\) of all polynomials in the \(n\) quantities \(e_r\) with fixed numerical coefficients. Under substitution (5) each such function \(x\) takes a corresponding value, which we will denote by \(x^{(s)}\). If these \(n\) values \(x'\), \(x'' \ldots x^{(n)}\) are known, or even chosen arbitrarily, the many-valued quantity \(x\) can always be expressed in one and only one way as a homogeneous linear function of the quantities \(e_r\), that is, in the form
\[x = \sum e_{\iota} \xi_{\iota},\tag{6}\]
where the \(n\) numbers \(\xi_{\iota}\) are each determined as a single value; they will be called the coordinates of the quantity \(x\) with respect to the basis (4). Indeed, by what was said above, the preceding equation means nothing other than that the \(n\) equations
\[x^{(s)} = \sum e_{\iota}^{(s)} \xi_{\iota}\tag{7}\]
corresponding to the \(n\) different indices \(s\) hold. Since the determinant (3) is nonzero, by inverting we get expressions for the \(n\) coordinates of the form
\[\xi_r = \sum f_r^{(\iota)} x^{(\iota)}. \tag{8}\]
The system \(F\) of the \(n^2\) numbers \(f_r^{(s)}\) that appear here is the complement of the given system \(E\). In what follows we always put
\[(r, s) = 1 \text{ or } = 0 \tag{9}\]
according as the indices \(r\), \(s\) are equal or unequal. Then, as is well known, the two complementary systems \(E\), \(F\) satisfy the relations \NFolio{K85}{145}\[\sum e_r^{(\iota)} f_s^{(\iota)} = \sum e_{\iota}^{(r)} f_{\iota}^{(s)} = (r, s). \tag{10}\]

The fact just proved, that the coordinates \(\xi_r\) belonging to a quantity \(x\) are completely determined, also gives the irreducibility of the basis (4), in that the equation
\[\sum e_{\iota} \xi_{\iota} = 0\]
cannot be satisfied by \(n\) fixed numbers \(\xi_{\iota}\) unless they all vanish. Each special system (5), considered on its own, of course never has this irreducibility when \(n > 1\)\Fn{The case \(e = 0\), and, more generally, the investigation of many-valued systems \(e_1\), \(e_2 \ldots e_n\) for which the number of allowed substitutions (5) is smaller or larger than \(n\), can easily be reduced to the case treated here.}.

From what precedes we may now also take the \(n\) numbers \(f_r'\), \(f_r'' \ldots f_r^{(n)}\) as the special values of a quantity \(f_r\) belonging to the same domain \(G\), and so get a basis complementary to the basis (4) and likewise \(n\)-valued:
\[f_1, f_2 \cdots f_n. \tag{11}\]

If we further denote by \(S(x)\) the sum of all the special values of \(x\),
\[S(x) = \sum x^{(\iota)}, \tag{12}\]
then the relation (10) between the two bases can also be written as
\[S(e_r f_s) = (r, s),\tag{13}\]
and since the coordinates \(\xi_r\) of the quantity \(x\) have, by (8), the form
\[\xi_r = S(x f_r),\tag{14}\]
we have in general
\[x = \sum e_{\iota} S(x f_{\iota}). \tag{15}\]

Finally, if we collect terms according to the special values \(x^{(s)}\) and introduce the \(n\) quantities
\[c_r = \sum e_{\iota} f_{\iota}^{(r)},\tag{16}\]
we get the following expression:
\[x = \sum c_{\iota} x^{(\iota)}. \tag{17}\]

The \(n\) quantities \(c_r\), which belong to the same domain \(G\), form in a sense a normal basis of that domain and are defined by \NFolio{K85}{146}\[c_r^{(s)} = (r, s).\tag{18}\]
Following Mr. Weierstrass, one can call the individual \(n\) parts \(c_s x^{(s)}\) corresponding to the individual substitutions the components of the quantity \(x\). If, further, by a divisor of zero one means any quantity \(x\) at least one of whose special values \(x^{(s)}\) vanishes, then, if \(n > 1\), the quantities \(c_r\) are such divisors of zero.

Since, by what precedes, all quantities \(x\) of the domain \(G\), that is, all polynomials in the \(n\) quantities \(e_r\), can be expressed as homogeneous linear functions of them, we can write every product as
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs},\tag{19}\]
where the coordinates \(\eta_{t,rs}\) must satisfy all the conditions (1) and (2) that arise from the equations \(e_r e_s = e_s e_r\) and \((e_r e_s) e_t = (e_r e_t) e_s\). Indeed, it follows from the general expression (14) above for the coordinates of a quantity \(x\) that
\[\eta_{t,rs} = S(e_r e_s f_t),\tag{20}\]
and from this expression for the numbers \(\eta_{t,rs}\) in terms of the given system \(E\) of numbers \(e_r^{(s)}\) it follows at once that all those conditions are identically satisfied, for the sum
\[\begin{aligned} &\sum \eta_{u,t\iota} \eta_{\iota,rs} = \sum e_t^{(\iota')} e_{\iota}^{(\iota')} f_u^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} f_{\iota}^{(\iota'')} \\ &= \sum e_t^{(\iota')} f_u^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} (\iota', \iota'') = \sum e_r^{(\iota')} e_s^{(\iota')} e_t^{(\iota')} f_u^{(\iota')} \\ &= S(e_r e_s e_t f_u) \end{aligned} \tag{21}\]
is symmetric in the three indices \(r\), \(s\), \(t\).

Multiplication of course takes its simplest form when all quantities \(x\) of the domain \(G\) are expressed in the form (17) in terms of the normal basis. For the quantities \(c_r\), as follows from their definition (16), or directly from (18), have the properties
\[c_r c_s = (r, s) c_r, \tag{22}\]
and it follows that, if \(y\) also denotes an arbitrary quantity of the domain \(G\),
\[xy = \sum c_{\iota} x^{(\iota)} y^{(\iota)}, \tag{23}\]
which is self-evident anyway in view of
\[(xy)^{(s)} = x^{(s)} y^{(s)}.\tag{24}\]
\NFolio{K85}{147}It is equally clear that if \(n > 1\), a product \(xy\) of two nonzero quantities \(x\), \(y\) can very well vanish. Indeed, the equation \(xy = 0\) means nothing other than that the equations \(x^{(s)} y^{(s)} = 0\) corresponding to the \(n\) substitutions hold simultaneously, and these can always be satisfied in such a way that each of the quantities \(x\), \(y\) has some vanishing special values but at least one nonzero special value. If \(x\) is a given quantity, one can see at once the range of roots \(y\) of the equation \(xy = 0\). I will not go into the consequences for division of quantities in the domain \(G\) or for the range of roots of equations of higher degree, since Mr. Weierstrass discusses them in detail.~—

I now turn in the second part to my main problem: to show that, conversely, any given system of numbers \(\eta_{t,rs}\) satisfying conditions (1) and (2) and an additional condition to be stated in a moment always arises, in the way described above (20), from one and only one system \(E\) of \(n^2\) numbers \(e_r^{(s)}\) with nonvanishing determinant \(e\). The additional condition is that, if for brevity we put
\[\sigma_r = \sum \eta_{\iota,r\iota}\tag{25}\]
and
\[\tau_{rs} = \tau_{sr} = \sum \sigma_{\iota} \eta_{\iota,rs},\tag{26}\]
the determinant
\[\Delta = \sum\pm \tau_{11} \tau_{22} \ldots \tau_{nn}\tag{27}\]
has a nonzero value. It will become clear later, without my needing to return to it expressly, that this single condition is completely equivalent to the three requirements to which Mr. Weierstrass is led by his investigation of the admissibility of hypercomplex quantities (p. 403). The significance of our condition for the problem is easy to see. If the system of numbers \(\eta_{t,rs}\) has in fact arisen from a system \(E\) in the way specified above (20), then
\[\sigma_r = \sum S(e_r e_{\iota} f_{\iota}) = \sum e_r^{(\iota')} e_{\iota}^{(\iota')} f_{\iota}^{(\iota')} = S(e_r)\tag{28}\]
and \NFolio{K85}{148}\[\tau_{rs} = \sum S(e_{\iota}) S(e_r e_s f_{\iota}) = \sum e_{\iota}^{(\iota')} e_r^{(\iota'')} e_s^{(\iota'')} f_{\iota}^{(\iota'')} = S(e_r e_s),\tag{29}\]
and consequently
\[\Delta = e^2, \tag{30}\]
which makes the necessity of our condition immediately clear. To make the argument easier to follow, I suggest that the reader continue to note what the quantities we introduce would mean if it had already been proved that the numbers \(\eta_{t,rs}\) came from a system \(E\).

The simplest and most fruitful way to bring conditions (1) and (2) together is to introduce \(n\) independent variables \(\xi_1\), \(\xi_2 \ldots \xi_n\) and \(n\) homogeneous polynomials of degree two \(\eta_1\), \(\eta_2 \ldots \eta_n\) by the definition
\[2\eta_t = \sum \eta_{t,\iota\iota'} \xi_{\iota} \xi_{\iota'}.\tag{31}\]
Conditions (1) are then expressed by
\[\eta_{t,rs} = \frac{\partial^2 \eta_t}{\partial \xi_r \partial \xi_s}.\tag{32}\]
If we further put
\[\eta_{r,s} = \frac{\partial \eta_r}{\partial \xi_s} = \sum \eta_{r,s\iota} \xi_{\iota}, \tag{33}\]
then
\[2\eta_r = \sum \eta_{r,\iota} \xi_{\iota},\tag{34}\]
and, if \(d\) denotes a variation (that is, a total differentiation),
\[d\eta_r = \sum \eta_{r,\iota} d\xi_{\iota} = \sum \xi_{\iota} d\eta_{r,\iota}. \tag{35}\]

Further, if \(d'\) is also an arbitrary variation, conditions (2) are summed up in
\[\sum d\eta_{r,\iota} d'\eta_{\iota,s} = \sum d'\eta_{r,\iota} d\eta_{\iota,s}. \tag{36}\]

Everything that follows rests on these conditions and on making the freest possible use of the concept of a variation. These conditions can be given several other forms, which will also be used. Multiplying by \(\xi_s\) and summing over \(s\), we get, by (35),
\[\sum d\eta_{r,\iota} d'\eta_{\iota} = \sum d'\eta_{r,\iota} d\eta_{\iota}. \tag{37}\]
If we further put \(d'\xi_{\iota} = \xi_{\iota}\), we get from (36)
\[\sum \eta_{\iota,s} d\eta_{r,\iota} = \sum \eta_{r,\iota} d\eta_{\iota,s}. \tag{38}\]

We introduce a few more functions, the linear function \NFolio{K85}{149}\[\sigma = \sum \eta_{\iota,\iota} = \sum \sigma_{\iota} \xi_{\iota}, \tag{39}\]
the quadratic function
\[2\tau = 2 \sum \sigma_{\iota} \eta_{\iota} = \sum \tau_{\iota\iota'} \xi_{\iota} \xi_{\iota'}, \tag{40}\]
and the linear functions
\[\tau_r = \frac{\partial \tau}{\partial \xi_r} = \sum \sigma_{\iota} \eta_{\iota,r} = \sum \tau_{r\iota} \xi_{\iota},\tag{41}\]
and begin our investigation.

Since by assumption the determinant (27) formed from the numbers \(\tau_{rs}\) does not vanish, we can completely define a particular variation \(\delta\) by requiring that, for all \(n\) indices \(r\),
\[\delta\tau_r = \sigma_r. \tag{42}\]
The resulting values of the differentials \(\delta\xi_1\), \(\delta\xi_2 \ldots \delta\xi_n\) are fixed constants. Now multiplying (36) by \(\sigma_r\) and summing over \(r\), we get, using (41),
\[\sum d\tau_{\iota} d'\eta_{\iota,s} = \sum d'\tau_{\iota} d\eta_{\iota,s}, \tag{43}\]
and if we put \(d' = \delta\) here and use (42), we get
\[\sum d\tau_{\iota} \delta\eta_{\iota,s} = \sum \sigma_{\iota} d\eta_{\iota,s} = d\tau_s.\]
Now, since \(\Delta\) does not vanish, the \(n\) differentials \(d\tau_1\), \(d\tau_2 \ldots d\tau_n\) are completely independent of one another, and so it obviously follows that
\[\delta\eta_{r,s} = (r, s), \quad \delta\eta_r = \xi_r, \quad \delta\tau = \sigma. \tag{44}\]

An important consequence is that the functional determinant
\[\varphi = \frac{d(\eta_1 \ldots \eta_n)}{d(\xi_1 \ldots \xi_n)} = \sum\pm \eta_{1,1} \eta_{2,2} \ldots \eta_{n,n}\tag{45}\]
cannot vanish identically. For if one assigns each variable \(\xi_r\) the corresponding value \(\delta\xi_r\), then \(\eta_{r,s}\) becomes \(\delta\eta_{r,s} = (r, s)\), and consequently the homogeneous polynomial \(\varphi\) of degree \(n\) takes the value
\[\frac{\delta^n \varphi}{\Pi(n)} = 1\tag{46}\]
(this determinant \(\varphi\) becomes the quantity Mr. Weierstrass denotes by \(\varepsilon\) on p. 397 when one puts \(\xi_r = \beta_r\)).

It follows in turn that, not only for each positive but also for each negative integer \(p\), a corresponding variation \(\delta_p\) \NFolio{K85}{150}can be completely defined by the recursion
\[\delta_{p+1} \xi_r = \delta_p \eta_r, \tag{47}\]
which holds for all \(n\) indices \(r\), with the initial condition \(\delta_0 = \delta\). The remarkable properties of the functions \(\delta_p \xi_r\) so defined (which Mr. Weierstrass denotes by \(\xi_r^{(p)}\)) follow readily from our basic conditions (37). If we put \(d' = \delta_p\), then by (47) we get
\[\sum \delta_p \eta_{r,\iota} d\eta_{\iota} = \sum d\eta_{r,\iota} \delta_{p+1} \xi_{\iota} = \sum \delta_{p+1} \eta_{r,\iota} d\xi_{\iota},\]
and hence, since \(d\) is arbitrary,
\[\delta_{p+1} \eta_{r,s} = \sum \eta_{\iota,s} \delta_p \eta_{r,\iota} = \sum \eta_{r,\iota} \delta_p \eta_{\iota,s}. \tag{48}\]
If we put \(p = -1\) here, it follows by (44) that
\[\sum \eta_{\iota,s} \delta_{-1} \eta_{r,\iota} = \sum \eta_{r,\iota} \delta_{-1} \eta_{\iota,s} = (r, s), \tag{49}\]
so the product
\[\varphi \delta_{-1} \eta_{r,s}\tag{50}\]
is the coefficient of the element \(\eta_{s,r}\) in the determinant \(\varphi\).

More generally, it follows easily from (48), by passing from \(q\) to \(q + 1\), that the theorem
\[\delta_{p+q} \eta_{r,s} = \sum \delta_p \eta_{r,\iota} \delta_q \eta_{\iota,s}\tag{51}\]
holds for any two integers \(p\), \(q\). One can infer in passing that
\[\begin{vmatrix} \delta_p \eta_{1,1} & \ldots & \delta_p \eta_{1,n} \\ \hdotsfor{3} \\ \delta_p \eta_{n,1} & \ldots & \delta_p \eta_{n,n} \end{vmatrix} = \varphi^p,\tag{52}\]
though this already follows from (48) as well.

Multiplying (51) by \(\xi_s\) and summing over \(s\), we get by (35)
\[\delta_{p+q} \eta_r = \sum \delta_p \eta_{r,\iota} \delta_q \eta_{\iota}, \tag{53}\]
and hence, by (47), also
\[\delta_{p+q} \xi_r = \sum \delta_p \eta_{r,\iota} \delta_q \xi_{\iota}. \tag{54}\]

Similarly, from (47) and (48), by passing from \(p\) to \(p \pm 1\), we find that the theorem
\[d\delta_p \xi_r = p \sum \delta_{p-1} \eta_{r,\iota} d\xi_{\iota} = p \sum d\eta_{r,\iota} \delta_{p-1} \xi_{\iota},\tag{55}\]
evident for \(p = 0\), holds in general; from it we get the functional determinant
\[\frac{d(\delta_p \xi_1 \ldots \delta_p \xi_n)}{d(\xi_1 \ldots \xi_n)} = p^n \varphi^{p-1}. \tag{56}\]
\NFolio{K85}{151}If we put \(d = \delta_q\), we get from (55), (54)
\[\delta_q \delta_p \xi_r = p \delta_{p+q-1} \xi_r, \tag{57}\]
and hence also
\[\delta_q \delta_p \lambda = p \delta_{p+q-1} \lambda, \tag{58}\]
if \(\lambda\) denotes an arbitrary homogeneous linear function. If we put \(q = 0\), it follows that
\[\delta \delta_p \lambda = p \delta_{p-1} \lambda,\tag{59}\]
and by repeating the variation \(\delta\), that
\[\delta^m \delta_p \lambda = p(p - 1) \ldots (p - m + 1) \delta_{p-m} \lambda; \tag{60}\]
in particular,
\[\delta^m \delta_{-1} \lambda = (-1)^m \Pi(m) \delta_{-1-m} \lambda. \tag{61}\]

I turn now to a closer look at the determinant \(\varphi\). From the meaning found above for the product (50), we have by a well-known theorem
\[d\varphi = \varphi \sum \delta_{-1} \eta_{\iota,\iota'} d\eta_{\iota',\iota} = \varphi \sum \delta_{-1} \eta_{\iota,\iota'} \eta_{\iota',\iota\iota''} d\xi_{\iota''};\]
but from the basic conditions (36) it follows that
\[\sum \delta_{-1} \eta_{r,\iota'} \eta_{\iota',rs} = \sum \eta_{r,r\iota'} \delta_{-1} \eta_{\iota',s},\]
and this simplifies the preceding differential as follows, using (39) and (41):
\[d\varphi = \varphi \sum \eta_{\iota,\iota\iota'} \delta_{-1} \eta_{\iota',\iota''} d\xi_{\iota''} = \varphi \sum \sigma_{\iota'} \delta_{-1} \eta_{\iota',\iota''} d\xi_{\iota''} = \varphi \sum \delta_{-1} \tau_{\iota''} d\xi_{\iota''}.\]
In other words,
\[d\varphi = \varphi \sum \delta_{-1} \tau_{\iota} d\xi_{\iota} = \varphi \sum d\tau_{\iota} \delta_{-1} \xi_{\iota}, \tag{62}\]
or more briefly still, if the \(n\) differentials \(d\xi_r\) are constant,
\[d\varphi = \varphi \delta_{-1} d\tau, \tag{63}\]
where \(d\tau\) can now be any homogeneous linear function, since \(\Delta\) is nonzero. It follows that the \(n\) functions \(\delta_{-1} \xi_r\) can be expressed in terms of the derivatives of \(\log \varphi\), and conversely the latter in terms of the former. Furthermore, if we put for brevity
\[\varphi_{\mu} = \frac{(-1)^{\mu}}{\Pi(\mu)} \delta^{\mu} \varphi,\tag{64}\]
then repeated application of the operation \(\delta\), with (61) taken into account, gives the theorem
\[d\varphi_m = \sum_{\mu=0}^{\mu=m} \varphi_{\mu} \delta_{\mu-m-1} d\tau. \tag{65}\]
\NFolio{K85}{152}If we bear in mind that, by (46),
\[\varphi_n = (-1)^n, \tag{66}\]
and that all the subsequent \(\varphi_{n+1}\), \(\varphi_{n+2} \ldots\) vanish, we get
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} d\tau = 0, \text{ if } m \geqq n.\]
And since, as already remarked, \(d\tau\) can denote any of the \(n\) variables \(\xi_r\), it follows that for an arbitrary function \(\psi\) we always have
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} \psi = 0, \text{ if } m \geqq n.\]
If we take, for \(p\) an arbitrary integer,
\[\psi = \delta_{p+m+2} \xi_r,\]
it follows by (57) that
\[(p + m + 2) \sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \xi_r = 0, \text{ if } m \geqq n.\]
Now for every given integer \(p\) one can always choose an integer \(m \geqq n\) so that \((p + m + 2)\) does not vanish. It follows that we always have
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \xi_r = 0 \tag{67}\]
and hence that the recursion
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} \delta_{\mu+p} \psi = 0\tag{68}\]
also always holds, with \(\psi\) an arbitrary function.

Suppose now that \(m < n\) in (65). It follows, using (68), that
\[d\varphi_m = -\sum_{\mu=m+1}^{\mu=n} \varphi_{\mu} \delta_{\mu-m-1} d\tau,\]
or equivalently
\[d\varphi_m = -\sum_{\mu=0}^{\mu=n-m-1} \varphi_{\mu+m+1} \delta_{\mu} d\tau.\]
If we put \(d = \delta\) here and recall that \(\delta\tau = \sigma\) and \(\delta\varphi_m = -(m + 1) \varphi_{m+1}\), then on replacing \(m\) by \(m - 1\) we get
\[m\varphi_m = \sum_{\mu=0}^{\mu=n-m} \varphi_{\mu+m} \delta_{\mu} \sigma. \tag{69}\]
\NFolio{K85}{153}This theorem holds for the numbers \(m = 1, 2 \ldots n\) and obviously also for \(m = 0\), by (68). Its significance will become clear in a moment.

We now introduce a characteristic \(\varepsilon\) with the following meaning. If \(\psi\) is any function of the \(n\) variables \(\xi_r\), then \(\varepsilon(\psi)\) is to denote the function of the \(\xi_r\) and of a new variable \(\xi\) that results from replacing every variable \(\xi_r\) in \(\psi\) by the corresponding quantity \((\xi_r - \xi\delta\xi_r)\). Since the \(\delta\xi_r\) are constant, Taylor’s theorem gives, at least for polynomials \(\psi\),
\[\varepsilon(\psi) = \psi - \xi \frac{\delta\psi}{1} + \xi^2 \frac{\delta^2\psi}{1.2} - \xi^3 \frac{\delta^3\psi}{1.2.3} + \ldots,\tag{70}\]
and in general, if the differentials \(d\xi_r\) are constant,
\[d\varepsilon(\psi) = \varepsilon(d\psi) - \varepsilon(\delta\psi) d\xi. \tag{71}\]

Since \(\varphi\) is a polynomial of degree \(n\), we have, by (64),
\[\varepsilon(\varphi) = \varphi + \varphi_1 \xi + \varphi_2 \xi^2 + \ldots + \varphi_n \xi^n. \tag{72}\]
Since, further, \(\varphi\) is the determinant of the linear functions \(\eta_{r,s}\), and since by (44)
\[\varepsilon(\eta_{r,s}) = \eta_{r,s} - (r, s)\xi,\tag{73}\]
we also have
\[\varepsilon(\varphi) = \begin{vmatrix} \eta_{1,1} - (1, 1)\xi & \ldots & \eta_{1,n} - (1, n)\xi \\ \hdotsfor{3} \\ \eta_{n,1} - (n, 1)\xi & \ldots & \eta_{n,n} - (n, n)\xi \end{vmatrix}.\tag{74}\]
Let us now think of \(\varepsilon(\varphi)\), as a polynomial of degree \(n\) in the variable \(\xi\), as decomposed into \(n\) factors of degree one, and accordingly put, since \(\varphi_n = (-1)^n\),
\[\varepsilon(\varphi) = \prod (x - \xi), \tag{75}\]
where the product extends over the \(n\) roots
\[x = x', x'' \ldots x^{(n)},\tag{76}\]
which are functions of the \(n\) variables \(\xi_r\) and always exist in the field of complex numbers by Gauss’s fundamental theorem. Then, by comparing (68), (69), (72) with Newton’s formulas of algebra, we find that for each integer \(p\),
\[\delta_p \sigma = \delta_{p-1} \tau = S(x^p),\tag{77}\]
where the sum \(S\) extends over all \(n\) values of \(x\). \NFolio{K85}{154}Let us further denote by \(D\) the discriminant of \(\varepsilon(\varphi)\), that is, the square of the product of all the differences of the \(n\) quantities \(x\). Then by another well-known theorem,
\[D = \begin{vmatrix} \delta\sigma, & \delta_1\sigma & \ldots & \delta_{n-1}\sigma \\ \delta_1\sigma, & \delta_2\sigma & \ldots & \delta_n\sigma \\ \hdotsfor{4} \\ \delta_{n-1}\sigma, & \delta_n\sigma & \ldots & \delta_{2n-2}\sigma \end{vmatrix}, \tag{78}\]
an expression that can be put in another form. If we multiply the determinant
\[\varrho = \begin{vmatrix} \delta\xi_1 & \ldots & \delta\xi_n \\ \delta_1\xi_1 & \ldots & \delta_1\xi_n \\ \hdotsfor{3} \\ \delta_{n-1}\xi_1 & \ldots & \delta_{n-1}\xi_n \end{vmatrix}\tag{79}\]
by the determinant \(\Delta\) formed from the numbers \(\tau_{rs}\), and note that
\[\sum \tau_{r\iota} \delta_p \xi_{\iota} = \delta_p \tau_r,\]
we get the product
\[\Delta\varrho = \begin{vmatrix} \delta\tau_1 & \ldots & \delta\tau_n \\ \delta_1\tau_1 & \ldots & \delta_1\tau_n \\ \hdotsfor{3} \\ \delta_{n-1}\tau_1 & \ldots & \delta_{n-1}\tau_n \end{vmatrix}.\]
Multiplying again by \(\varrho\), and noting that, by (41) and (54),
\[\sum \delta_p \xi_{\iota} \delta_q \tau_{\iota} = \sum \delta_p \xi_{\iota} \sigma_{\iota'} \delta_q \eta_{\iota',\iota} = \sum \sigma_{\iota'} \delta_{p+q} \xi_{\iota'} = \delta_{p+q} \sigma,\]
we plainly get the theorem
\[D = \Delta\varrho^2. \tag{80}\]
In a similar way it is easy to find from (74) that
\[\varrho\varepsilon(\varphi) = \begin{vmatrix} 1, & \delta\xi_1 & \ldots & \delta\xi_n \\ \xi, & \delta_1\xi_1 & \ldots & \delta_1\xi_n \\ \hdotsfor{4} \\ \xi^n, & \delta_n\xi_1 & \ldots & \delta_n\xi_n \end{vmatrix}. \tag{81}\]

From our assumption that the determinant \(\Delta\) is nonzero, one can now prove with complete rigor—I will return to this below—that the determinant \(\varrho\), and hence the discriminant \(D\) as well, does not vanish identically. One can therefore assign to the \(n\) variables \(\xi_r\) such fixed numerical values \NFolio{K85}{155}that all \(n\) roots \(x\) turn out to be distinct. Once this is done, we define for each of these \(n\) roots \(x\) a corresponding system of \(n\) numbers \(e_1\), \(e_2 \ldots e_n\) by the \(n\) equations
\[x^p = \sum e_{\iota} \delta_p \xi_{\iota} \tag{82}\]
corresponding to the \(n\) values \(p = 0, 1, 2 \ldots (n - 1)\). These equations completely determine the \(n\) quantities \(e_r\) as functions of the root \(x\), since the determinant \(\varrho\) has a nonzero value. First, we find that equation (82) now holds for every positive integer \(p\) (and for every negative one too, if \(\varphi\) is nonzero). In fact, since \(\varepsilon(\varphi)\) vanishes for \(\xi = x\), by (72) \(x^p\) satisfies the same recursion
\[\sum_{\mu=0}^{\mu=n} \varphi_{\mu} x^{\mu+p} = 0\]
that holds by (67) for the quantities \(\delta_p \xi_r\). Suppose, then, that our theorem (82) has been proved for \(n\) successive values
\[p = m, m + 1 \ldots m + n - 1.\]
The agreement of the two recursions, together with the fact that \(\varphi_n\) is nonzero, shows that the theorem holds also for \(p = m + n\), which obviously proves it in general.

Next, for any two indices \(r\), \(s\) from the sequence \(1, 2 \ldots n\), we introduce a corresponding number, likewise dependent on the choice of the root \(x\),
\[e_{rs} = e_{sr} = \sum e_{\iota} \eta_{\iota,rs}.\tag{83}\]
Multiplying by \(\delta_p \xi_r \delta_q \xi_s\) and summing over all the values \(r\), \(s\), we get, by (54) and (82),
\[\begin{aligned} \sum e_{\iota\iota'} \delta_p \xi_{\iota} \delta_q \xi_{\iota'} &= \sum e_{\iota} \eta_{\iota,\iota'\iota''} \delta_p \xi_{\iota'} \delta_q \xi_{\iota''} = \sum e_{\iota} \delta_p \xi_{\iota'} \delta_q \eta_{\iota,\iota'} \\ &= \sum e_{\iota} \delta_{p+q} \xi_{\iota} = x^{p+q} = x^p x^q = \sum e_{\iota} \delta_p \xi_{\iota} e_{\iota'} \delta_q \xi_{\iota'}, \end{aligned}\]
and so
\[\sum (e_{\iota\iota'} - e_{\iota} e_{\iota'}) \delta_p \xi_{\iota} \delta_q \xi_{\iota'} = 0.\]
If here we give \(p\) and \(q\) all the values in the sequence
\[0, 1, 2 \ldots (n - 1),\]
and bear in mind that the determinant \(\varrho\) is nonzero, it follows easily that we always have \(e_{rs} = e_r e_s\), and thus, by (83),
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs}.\tag{84}\]
\NFolio{K85}{156}This brings us back to equation (19) of our first part.

Finally, we substitute for \(x\) all \(n\) distinct roots and denote by \(e_r^{(s)}\) the value of \(e_r\) produced by the root \(x = x^{(s)}\). If we form the determinant of the \(n^2\) numbers (82) corresponding to the values
\[p = 0, 1, 2 \ldots (n - 1),\]
we get
\[\sqrt{D} = \varrho \sum\pm e_1' e_2'' \ldots e_n^{(n)} = \varrho e,\]
and from this, in view of (80),
\[\Delta = e^2. \tag{85}\]
The system \(E\) of numbers \(e_r^{(s)}\) thus computed from the system of numbers \(\eta_{t,rs}\) therefore has a nonzero determinant \(e\).

Since equations (84) hold for each of the \(n\) substitutions \(x = x^{(s)}\), we have constructed from the given numbers \(\eta_{t,rs}\) an \(n\)-valued system of \(n\) quantities \(e_1\), \(e_2 \ldots e_n\), from which in turn our given system of numbers \(\eta_{t,rs}\) is generated in the way described in the first part. This proves that every system of \(n\) principal units of the kind that occurs in Mr. Weierstrass’s investigation can always be understood as an \(n\)-valued system of \(n\) ordinary numbers, in the sense that any rational equation between the \(n\) principal units is true if and only if it holds in each of the special systems \(e_1^{(s)}\), \(e_2^{(s)} \ldots e_n^{(s)}\) we have derived. If one still wants to speak of such hypercomplex quantities as new numbers at all (which I think is inadvisable, because many-valued systems of quantities occur all the time in our higher algebra in exactly the way described here), then it can only be in a very different and indeed infinitely weaker sense than in the tremendous enrichment of the field of real numbers by the addition of imaginary numbers, or in the introduction of Hamilton’s quaternions, which, though their usefulness seems to be confined to a very small field, can nonetheless lay an unconditional claim to novelty as against the other numbers.

It is now also easy to show that the system \(E\) of numbers \(e_r^{(s)}\) we have found—apart from the freedom to \NFolio{K85}{157}permute at will the upper indices corresponding to the individual substitutions—is unique and completely determined. That is, it is always the same, whatever numerical values may otherwise be chosen for the variables \(\xi_r\), provided that a nonzero value of \(\varrho\) corresponds to them. For suppose that, after finding a particular such system and so placing ourselves on the footing assumed in the first part of our investigation, we again let the quantities \(\xi_r\) vary freely and, setting aside the previous meaning of \(x\), now define this quantity, as in (6) of the first part, as the \(n\)-valued linear function
\[x = \sum e_{\iota} \xi_{\iota}.\tag{86}\]
Then it follows from (19) or (84) that
\[xe_r = \sum e_{\iota'} \eta_{\iota',r\iota} \xi_{\iota} = \sum e_{\iota} \eta_{\iota,r}, \tag{87}\]
and if \(\xi\) denotes an arbitrary single-valued quantity,
\[(x - \xi) e_r = \sum e_{\iota} (\eta_{\iota,r} - (\iota, r)\xi). \tag{88}\]
Apply all \(n\) substitutions to this, give \(r\) all \(n\) indices, and form the determinant; after dividing by the nonzero determinant \(e\) and using (74), we get
\[\prod (x - \xi) = \varepsilon(\varphi). \tag{89}\]
Since the function \(\varepsilon(\varphi)\) is already completely determined by the system of numbers \(\eta_{t,rs}\), the same is true of the totality of the \(n\) linear functions \(x\) in (86), and hence of the system \(E\) of their coefficients \(e_r^{(s)}\). At the same time this gives the result from which, in reverse, everything else follows: that \(\varepsilon(\varphi)\), and therefore also
\[\varphi = \prod x,\tag{90}\]
is a product of \(n\) linear factors.~—

In the proof just given that the generating system \(E\) exists and that the function \(\varphi\) can be decomposed into linear factors, I chose the route that has the most points of contact with Mr. Weierstrass’s arguments. In doing so I had to make the special assumption that the determinant \(\varrho\) defined in (79) does not vanish identically. In fact, as I already remarked above, this is a necessary consequence of our basic assumption that the determinant \(\Delta\) has a nonzero value, but despite a number of time-consuming attempts I have not succeeded in proving this not unimportant \NFolio{K85}{158}theorem briefly using only the means developed in the exposition above before it is used, that is, up through (81). Since the analogous question for the function \(\varphi\) is settled in (46) above in the simplest way, by actually giving a system of values \(\xi_r = \delta\xi_r\) derived rationally from the numbers \(\eta_{t,rs}\) for which \(\varphi\) does not vanish, I find this difficulty surprising, and I would be very glad if another mathematician managed to overcome it.

That \(\varrho\) really does not vanish identically when \(\Delta\) is nonzero can now be proved—though post festum\Qm{6}\Qt{6}{“After the feast”, that is, when it is no longer needed.}—by quite a different route, by first showing that the function \(\varphi\) can be decomposed into linear factors. For brevity, however, I will confine myself here to giving only the main points of the proof (cf. § 159, cited above, of the second edition of Dirichlet’s Zahlentheorie). On the assumption, in force throughout what follows, that the differentials \(d\xi_r\), \(d'\xi_r\) are constant, we differentiate (62) once more and, taking into account (55) and the equation
\[\sum d\tau_{\iota} d'\eta_{\iota} = \sum \tau_{\iota} dd'\eta_{\iota},\]
easily derived from (36) or (43), find
\[dd' \log \varphi = -\delta_{-2} \sum \tau_{\iota} dd'\eta_{\iota}. \tag{91}\]
If we define the variation \(d''\), which depends on \(d\) and \(d'\), by the likewise constant differentials
\[d''\xi_r = dd'\eta_r, \tag{92}\]
the result takes the simpler form
\[dd' \log \varphi = -\delta_{-2} d''\tau,\tag{93}\]
from which the theorem
\[dd' \log \varphi = d''\delta \log \varphi\tag{94}\]
follows easily. This is the basis of the proof. (It follows from it already, in passing, that the entire system of numbers \(\eta_{t,rs}\) can be recovered from the function \(\varphi\) and the variation \(\delta\).) First, one easily shows that every polynomial factor \(\psi\) of the function \(\varphi\) has the same property
\[dd' \log \psi = d''\delta \log \psi.\tag{95}\]
Since, further, \NFolio{K85}{159}\[\delta \left( \frac{\psi^2 d''\delta \log \psi}{\delta\psi} \right) = \psi \delta \left( \frac{d''\delta\psi}{\delta\psi} \right),\tag{96}\]
it follows that the polynomial
\[\delta\psi^2 d^2\psi - 2\delta\psi d\psi \delta d\psi + d\psi^2 \delta^2\psi\tag{97}\]
is divisible by \(\psi\). From this, if one takes \(\psi\) to be a product of distinct irreducible or prime functions, one can prove in various ways that \(\varepsilon(\psi)\), and hence also \(\psi\), is a product entirely of linear factors. The same therefore holds for \(\varepsilon(\varphi)\) and \(\varphi\). Finally, if
\[x = \sum e_{\iota} \xi_{\iota}\tag{98}\]
is any one of these linear factors of \(\varphi\), then one can always choose it so that \(\delta x = 1\), and the above theorem
\[dd' \log x = d''\delta \log x,\tag{99}\]
which holds for it too, immediately gives \(dxd'x = d''x\), that is,
\[e_r e_s = \sum e_{\iota} \eta_{\iota,rs}, \tag{100}\]
which is the desired result. That the function \(\varrho\) does not vanish identically, that is, that the \(n\) linear functions \(x\) are distinct from one another, now follows at once from the fact that, as follows easily from (77) or in another way, \(2\tau = S(x^2)\), and that the discriminant \(\Delta\) of this function has a nonzero value.~—

One last remark. From the start I have taken the field of complex numbers as the basis of the investigation, because this makes the exposition much easier. If, as in Mr. Weierstrass’s paper, one wishes to admit only real numbers \(\eta_{t,rs}\) and \(\xi_r\), the only effect on the many-valued system \(e_1\), \(e_2 \ldots e_n\) is that whenever a special system (5) contains imaginary numbers, there is always a second special system consisting of the imaginary numbers conjugate to them.

Braunschweig, February 13, 1885.

\UnitStart{K87}{1}{1887. Explanations}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 1887, pp.~1--7}
\NFolio{K87}{1}\ChapTitle{Explanations on the Theory of So-Called General Complex Quantities.}
\Center{By R. Dedekind, nonresident member.}
Since the appearance of Mr. Weierstrass’s paper on this theory (in the 1884 volume of these Nachrichten, p. 395) and of mine (1885, p. 141), I have often found in conversation and correspondence that the views put forward in the two papers are not distinguished clearly enough. Perhaps my exposition is to blame, and so I would like to come back to the same subject once more. The question is how to read Gauss’s well-known statement:

\NFolio{K87}{2}“The author has reserved for a future occasion a fuller treatment of the subject, which in the present paper is really touched on only in passing. An answer will then also be given to the question why relations between things that present a manifold of more than two dimensions cannot yield still other kinds of quantities admissible in general arithmetic.” (Gauss, Werke, vol. II, p. 178).

Mr. Weierstrass sums up his view in the following words (pp. 410–411, loc. cit.):

“When I set the outcome of the foregoing investigation alongside Gauss’s remark quoted at the beginning, that complex quantities with more than two principal units are inadmissible in general arithmetic, it seems to me that Gauss took the reason for this inadmissibility to be that the product of two quantities, once \(n > 2\), can vanish without either factor having the value zero. For if he had not considered this circumstance an insuperable obstacle to the introduction of general complex quantities into arithmetic, it could scarcely have escaped him that an arithmetic of these quantities can be founded in which all theorems are either identical with those of the arithmetic of ordinary complex quantities or at least have their analogues in it. He would then also no doubt have modified his statement to say that introducing general complex quantities into arithmetic is not inadmissible, but is \Sp{superfluous}. In fact, it follows from the theorem stated above (p. 407) \Sp{that the arithmetic of general complex quantities cannot lead to any result that is not directly derivable from results of the theory of complex quantities with one or two principal units}.”

My view departs considerably from this one (cf. pp. 142, 147, 156, loc. cit.) on the main point: I deny outright that there is anything new about the quantities just called general complex quantities. In our century it is no longer a question of admitting them; on the contrary, they have long been admitted into general arithmetic and used with great success. As I have said, they constitute no new kind of quantity or—to use Gauss’s exact words—no \Sp{other kind} of quantity, but are quite simply identical with the \Sp{many-valued} ordinary numbers familiar everywhere in algebra. It is impossible to distinguish the former from the latter, \NFolio{K87}{3}and if one develops the concept of the latter consistently, they already display the phenomenon mentioned above: a product of nonvanishing factors can very well vanish. In all this I believe I recognize the meaning and the full confirmation of Gauss’s statement.

Since I have nothing to add to the general proofs given in my paper, on which I base my view and which, I am happy to add, are also contained in substance in Mr. Weierstrass’s analytic arguments, I will content myself with illustrating the two different views by a few examples, for examples often have far greater power to convince than a general theory.

Any example for our investigation is completely determined as soon as the products of any two of the principal units have been expressed linearly in terms of those units. I begin by choosing a system of three principal units \(e_1\), \(e_2\), \(e_3\) with the following basic formulas:
\[\begin{array}{rrrr} e_1^2 = & -2e_1 & - e_2 & - 2e_3 \\ e_2^2 = & -2e_1 & - 2e_2 & - e_3 \\ e_3^2 = & -e_1 & - 2e_2 & - 2e_3 \\ e_2 e_3 = & e_1 & + e_2 & \\ e_3 e_1 = & & e_2 & + e_3 \\ e_1 e_2 = & e_1 & & + e_3. \end{array}\]
As one can easily see, they satisfy all the conditions that follow from what is called the associative law of multiplication. If, further, we keep the notation I chose (loc. cit., p. 147), we find
\[\begin{gathered} \sigma_1 = \sigma_2 = \sigma_3 = -1 \\ \tau_{11} = \tau_{22} = \tau_{33} = 5 \\ \tau_{23} = \tau_{31} = \tau_{12} = -2 \\ \Delta = 49, \end{gathered}\]
and since the determinant \(\Delta\) does not vanish, the admissibility conditions laid down by Mr. Weierstrass are satisfied as well. Thus the quantities \(e_1\), \(e_2\), \(e_3\) would indeed form the principal units of an admissible system of complex quantities of the form
\[\xi_1 e_1 + \xi_2 e_2 + \xi_3 e_3,\]
where the coordinates \(\xi_1\), \(\xi_2\), \(\xi_3\) run through all real values. But I cannot believe that Gauss would have seen in this a new (other) kind of quantity. In fact, it is impossible \NFolio{K87}{4}to name a single property, a single fact, that distinguishes these quantities \(e_1\), \(e_2\), \(e_3\) from the three-valued cyclotomic periods
\[e_1 = r + r^{-1}, \quad e_2 = r^2 + r^{-2}, \quad e_3 = r^3 + r^{-3},\]
where \(r\) denotes any root, without distinction, of the equation
\[r^6 + r^5 + r^4 + r^3 + r^2 + r + 1 = 0.\]

Exactly the same is true, as I have shown, in \Sp{every} other example. I give the following two as well:
\[\begin{gathered} e_1^2 = e_1 + e_2 + e_3, \quad e_2^2 = e_3, \quad e_3^2 = e_3, \\ e_2 e_3 = e_2, \quad e_3 e_1 = e_2 + e_3, \quad e_1 e_2 = e_2 + e_3\end{gathered}\]
and
\[\begin{gathered} e_1^2 = e_1 + e_2 + e_3, \quad e_2^2 = e_3, \quad e_3^2 = -e_3, \\ e_2 e_3 = -e_2, \quad e_3 e_1 = -e_2 + e_3, \quad e_1 e_2 = e_2 + e_3. \end{gathered}\]
All the conditions of Weierstrass’s theory are satisfied, but I cannot see the principal units \(e_1\), \(e_2\), \(e_3\) as a new kind of quantity, because they cannot possibly be distinguished from the ordinary many-valued quantities
\[e_1 = 1 + r, \quad e_2 = r, \quad e_3 = r^2,\]
where \(r\) denotes any root of the cubic equation
\[r^3 - r = 0\]
in the first case, and of the equation
\[r^3 + r = 0\]
in the second.

To illustrate how products of nonvanishing factors can vanish in the realm of ordinary but many-valued numbers, I begin with the following remark. If \(r\) is an \(n\)-valued\Fn{If one prefers, one can call \(r\) a \Sp{variable} quantity whose \Sp{domain} is restricted to \(n\) fixed values \(r'\), \(r'' \ldots r^{(n)}\) that are distinct from one another.} number, that is, if \(r\) denotes without distinction any of the \(n\) distinct fixed numerical values
\[r', r'' \ldots r^{(n)},\]
then, to be consistent, if \(\varphi(t)\), \(\psi(t)\) are polynomials in a variable \(t\) with fixed (that is, single-valued) coefficients, the assertion
\[\varphi(r) = \psi(r)\]
\NFolio{K87}{5}will count as true if and only if the \(n\) conditions
\[\varphi(r') = \psi(r'), \quad \varphi(r'') = \psi(r'') \ldots \varphi(r^{(n)}) = \psi(r^{(n)})\]
are \Sp{all} satisfied, that is, if the polynomial \(\varphi(t) - \psi(t)\) is divisible by the polynomial
\[f(t) = (t - r')(t - r'') \ldots (t - r^{(n)}).\]

Thus, for example, if \(r\) is a two-valued quantity that denotes either of the two values \(\pm 1\) without distinction, neither the quantity \(r + 1\) nor the quantity \(r - 1\) vanishes, but their product \(r^2 - 1\) does.

Let no one say that this has been contrived merely to ascribe to the quantities introduced into general arithmetic up to now a property that really belongs only to an entirely new kind of quantity. That is not so at all. If this property of ordinary many-valued quantities is rarely, or perhaps never, mentioned explicitly, that is because the particular nature of most examples keeps it from showing itself at all, whereas in general investigations it is self-evident and for that very reason scarcely deserves a mention. In fact, one of the best-known examples of many-valued numbers comes from the theory of the domains of numbers that I have called fields of finite degree. Here \(r\) denotes any root of a so-called irreducible equation \(f(r) = 0\) whose coefficients are rational numbers, and only rational coefficients are allowed in the quantities \(\varphi(r)\) formed from \(r\) as well. It is solely a consequence of these particular restrictions that a product of two nonvanishing factors \(\varphi(r)\) can likewise never vanish. The best-known special case is probably that of cyclotomy, which Gauss treated in the seventh section of the Disquisitiones Arithmeticae. In art. 339, when \(n\) denotes a prime, \(r\) is understood to denote any root of the equation \(R = 0\), where
\[R = r^{n-1} + r^{n-2} + \text{etc.} + r + 1,\]
and in art. 341 this equation is proved irreducible. As long as \(r\) keeps this meaning of an \((n - 1)\)-valued quantity, it remains true that a product of two nonvanishing factors \(\varphi(r)\) formed using rational coefficients likewise does not vanish, and in transforming numbers \(\varphi(r)\) into \(\psi(r)\) all and only those terms that contain the factor \(R\) may be dropped. But notice that, for readily apparent reasons, Gauss \NFolio{K87}{6}carries out most (though not all) of these transformations so that they remain valid for \(r = 1\) as well, which increases the degree of many-valuedness. In all these cases, therefore, neither the factor \(R\) nor the factor \(r - 1\) counts as vanishing, whereas their product \(r^n - 1\) does. To be sure, this is nowhere mentioned explicitly, but that is how things actually stand.

Geometry, too, can easily lead one to consider many-valued quantities exhibiting the same phenomenon. If, for example, three points \(M'\), \(M''\), \(M'''\) are given by their Cartesian coordinates,
\[\begin{array}{lcrrr} M' & \text{by} & 1, & 0, & 0 \\ M'' & \text{”} & 2, & 1, & 1 \\ M''' & \text{”} & 0, & -1, & 1,\end{array}\]
and the problem is to determine all the algebraic surfaces that pass through all three points, it comes down to finding all the rational equations between three quantities \(e_1\), \(e_2\), \(e_3\) that are satisfied by each of the three systems of three coordinates above. These quantities \(e_1\), \(e_2\), \(e_3\) therefore form a many-valued system of the sort I considered in the first part of my paper (pp. 143–147), and the basic multiplication formulas are those above in the second of my three examples. The only linear equation that holds for \(e_1\), \(e_2\), \(e_3\),
\[e_1 - e_2 = 1,\]
corresponds to the plane through the three points \(M'\), \(M''\), \(M'''\). Of the three linear quantities
\[e_1 - e_2 - e_3, \quad e_2 + e_3, \quad e_2 - e_3,\]
which correspond to the planes through the origin and two of the points \(M'\), \(M''\), \(M'''\) in each case and which, following Mr. Weierstrass, can aptly be called \Sp{divisors of zero}, none vanishes; but the products of any two distinct ones do vanish, as is geometrically self-evident.

Now that I have tried to explain my reading of Gauss’s statement through the foregoing examples, I think I may add the following in its favor. The foundation of Mr. Weierstrass’s investigations (and likewise of mine) into the admissibility of general complex numbers formed linearly from \(n\) principal units is the requirement that the products (independent of the order of the factors) of any two principal units can in turn be expressed linearly in terms of the \NFolio{K87}{7}principal units, and I think it is safe to assume that Gauss started from the same foundation. Compare this with art. 345 of the Disquisitiones Arithmeticae, where Gauss states the theorem, extremely important for cyclotomy, that the products of any two so-called periods can be expressed linearly in terms of the periods. The resemblance between that arithmetical investigation of general complex quantities and this algebraic investigation—admittedly a very special one—of many-valued quantities in cyclotomy is so striking that I am inclined to think Gauss would have noticed it at once and thus come to the idea that those hypothetical complex quantities, too, are nothing \Sp{other} than ordinary but many-valued quantities. Of course, these considerations only make this reading probable; they cannot settle the dispute, and we will probably not get any further, since there seems to be nothing else to go on.

\UnitStart{N34}{1}{1912. Zeller's Proof}{1}
\Source{\emph{Festschrift Heinrich Weber zu seinem siebzigsten Geburtstag} (Leipzig and Berlin: Teubner, 1912), pp.~23--36; here after the \emph{Werke}~II (1931), pp.~340--352}
\NFolio{N31}{340}\ChapTitle{On Zeller’s Proof of the Law of Quadratic Reciprocity.}
The lemma on which Gauss based his third and fifth proofs of the law of reciprocity later became the starting point for many other proofs of the same law\Fn{A very detailed account of these proofs can be found in P. Bachmann (Niedere Zahlentheorie, first part, 1902, pp. 212--286).}. Of all these proofs, the simplest seems to me to be the one Chr. Zeller\Fn{At the time a pastor and district school inspector in Weiler near Schorndorf (Württemberg), later director of the teacher-training seminary in Markgröningen, where he died in 1899 with the rank of senior school councilor.} sent me in a letter of July 8, 1872. The letter ends with the entirely apt words: “So there is no need for those auxiliary quantities that have hitherto been used in proving our theorem and have made the proof cumbersome.” In fact, Zeller dispenses altogether with the greatest integers \([x]\) introduced in Gauss’s third proof and reaches his goal by combining two new observations with Gauss’s lemma. A few months later Zeller had a very similar proof published (in the proceedings of the Berlin Academy for December 16, 1872), in which a third observation takes the place of the second, though to my mind the proof has lost a little of its simplicity as a result. However slight this change may seem, I believe I can show Zeller’s achievement in a clearer light by now making public the substance of that letter, freely recast and with a change of notation.

\ShortRule
To do so we must, of course, briefly recall the familiar facts on which Gauss’s lemma rests, and \NFolio{N31}{341}do so on the understanding that the \Sp{residue} of an integer with respect to an \Sp{odd} modulus \(p>1\) always means its \Sp{absolutely least} residue, the one lying between the limits \(\pm\frac{p}{2}\). Now, if \(q\) is \Sp{relatively prime} to \(p\), let the factor \(h\) run through all the integers
\[1, 2, \cdots, \frac{p-1}{2}\]
of the interval \(0<h<\frac{p}{2}\) and write the products in terms of their residues \(a\) and quotients \(y\) as follows:
\[hq=a+yp\equiv a\Mod{p}. \tag{1}\]
All these residues \(a\) are nonzero and distinct from one another, because two different factors \(h\) always produce two incongruent products \(hq\); moreover, since the sum of two products \(hq\) is never divisible by \(p\) either, even the \Sp{absolute} values of all the residues \(a\) are distinct and thus, taken together, agree exactly with the factors \(h\); each factor \(h\) is also the absolute value of one and only one residue \(a\). If, then, \(P\) denotes the product of all the factors \(h\), and \(m\) the number of residues \(a\) that are \Sp{negative}, then \(P(-1)^m\) is the product of all the residues \(a\), and multiplying all the congruences (1) gives
\[Pq^{\frac{p-1}{2}}\equiv P(-1)^m\Mod{p}.\]

If the odd number \(p\) is now assumed to be a \Sp{prime}, then the product \(P\) is not divisible by \(p\), so
\[q^{\frac{p-1}{2}}\equiv (-1)^m\Mod{p}.\]
The criterion named after Euler, as is well known, says that the power on the left is \(\equiv +1\) or \(\equiv -1\Mod{p}\) according as \(q\) is a quadratic residue or a non-residue modulo \(p\); and if, following Legendre, we denote this positive or negative unit by the symbol \(\left(\frac{q}{p}\right)\), then the equation
\[\left(\frac{q}{p}\right)=(-1)^m\]
\NFolio{N31}{342}expresses the result of the preceding argument\Fn{E. Schering observed that the same equation also holds for Legendre’s symbol as generalized by Jacobi (Monatsbericht der Berliner Akademie, June 22, 1876).}. This is Gauss’s lemma mentioned above.

If \(q\) too is an odd positive \Sp{prime}, the \Sp{law of reciprocity} to be proved is, as is well known, expressed by the equation
\[\left(\frac{p}{q}\right)\left(\frac{q}{p}\right)=(-1)^{\frac{p-1}{2}\frac{q-1}{2}},\]
which now takes a simpler form with the help of Gauss’s lemma. For if the factor \(k\) runs through all the integers
\[1, 2, \cdots, \frac{q-1}{2}\]
of the interval \(0<k<\frac{q}{2}\), and we form the residues \(b\) and quotients \(x\) for the products, as in (1), by writing
\[kp=b+xq\equiv b\Mod{q}, \tag{2}\]
then the absolute values of the residues \(b\) are again all distinct, and in the same way we get
\[\left(\frac{p}{q}\right)=(-1)^n,\]
where \(n\) denotes the number of residues \(b\) that are \Sp{negative}; the theorem to be proved thus plainly becomes the congruence
\[m+n\equiv\frac{p-1}{2}\frac{q-1}{2}\Mod{2}, \tag{3}\]
which can also be put this way: The sum \(m+n\) is \Sp{odd} if and only if \(p\equiv q\equiv -1\Mod{4}\).

\ShortRule
Having recalled this reformulation of the law of reciprocity, which forms the basis of Gauss’s third and fifth proofs, I now want to bring out the two main points on which Zeller’s proof rests. I assume only that \(p\), \(q\) are \Sp{relatively}\Fn{In view of the preceding note, the proof that follows therefore also applies to the generalized law of reciprocity.} prime numbers, both odd, positive \NFolio{N31}{343}and \(>1\); also, as in the Berlin account, \(p\) is to denote the \Sp{smaller} of these two numbers.

Zeller’s \Sp{first} remark comes from comparing the two series (1) and (2): all the equations (1) come from just as many equations (2), simply by rearranging their terms. If, for example, \(p=11\), \(q=27\), we get the series (2), and from it the series (1), in the following table:
\[\begin{array}{r|l} 1\cdot p=+11+0\cdot q & \\ 2\cdot p=-\phantom{0}5+1\cdot q & 1\cdot q=+5+2\cdot p \\ 3\cdot p=+\phantom{0}6+1\cdot q & \\ 4\cdot p=-10+2\cdot q & \\ 5\cdot p=+\phantom{0}1+2\cdot q & 2\cdot q=-1+5\cdot p \\ 6\cdot p=+12+2\cdot q & \\ 7\cdot p=-\phantom{0}4+3\cdot q & 3\cdot q=+4+7\cdot p \\ 8\cdot p=+\phantom{0}7+3\cdot q & \\ 9\cdot p=-\phantom{0}9+4\cdot q & \\ 10\cdot p=+\phantom{0}2+4\cdot q & 4\cdot q=-2+10\cdot p \\ 11\cdot p=+13+4\cdot q & \\ 12\cdot p=-\phantom{0}3+5\cdot q & 5\cdot q=+3+12\cdot p \\ 13\cdot p=+\phantom{0}8+5\cdot q &\end{array}\]

To prove this relation between the two series in general, put each equation (1) in the form
\[yp=-a+hq;\]
from the definition of the numbers \(a\), \(h\) and our assumption \(p<q\) it follows that
\[-\frac{p}{2}<-a<+\frac{p}{2}, \quad p<hq<\frac{p}{2}q,\]
and hence, by addition and division by \(p\), that
\[+\frac{1}{2}<y<\frac{q+1}{2},\]
so also \(0<y<\frac{q}{2}\). Thus every quotient \(y\) occurring in the series (1) is also one of the factors \(k\) in the series (2), and since every number \(-a\) lies between the limits \(\pm\frac{p}{2}\), and so certainly between \(\pm\frac{q}{2}\) as well, \(-a\) is the residue \(b\) of the product \(kp\) in (2) corresponding to this factor \(k=y\), and the quotient satisfies \(x=h\), which was to be proved.

\NFolio{N31}{344}But these residues \(b=-a\), whose number is \(=\frac{p-1}{2}\), exhaust all the residues \(b\) in (2) lying between the limits \(\pm\frac{p}{2}\), since, as noted above, the absolute values of all the residues \(b\) are distinct from one another. The number \(m\) of \Sp{negative} residues \(a\) in (1) is therefore also the number of those \Sp{positive} residues \(b\) in (2) that are \(<\frac{p}{2}\); if we add all \(n\) negative residues \(b\) to these \(m\) positive residues \(b\), then \Sp{the sum \(m+n\) is the number of all residues \(b\) in (2) that the interval}
\[-\frac{q}{2}<b<+\frac{p}{2}\tag{4}\]
\Sp{contains}.

In the example above, \(p=11\), \(q=27\), where \(m=2\), \(n=5\), the seven residues \(b=-10\), \(-9\), \(-5\), \(-4\), \(-3\), \(+1\), \(+2\) lie in the interval (4); the other six residues are \(b=6\), \(7\), \(8\), \(11\), \(12\), \(13\).

Now that the meaning of the sum \(m+n\) for the series (2) has been established, Zeller answers the main question about its parity, whether it is even or odd, by a \Sp{second} observation, whose simple underlying idea is as follows. If in a finite system of elements \(b\) there is a rule that assigns to each \(b\) a definite element \(b'\) of the same system, and does so symmetrically, so that conversely \((b')'=b\), then the number of all the \(b\) clearly has the same parity as the number of cases in which \(b'=b\). For our investigation, which concerns the residues \(b\) in the series (2), Zeller arrives at such a distribution into symmetric pairs \(b\), \(b'\) as follows.

As the factor \(k\) runs through all its values, set
\[k+k'=\frac{q+1}{2}. \tag{5}\]
Then \(k'\) clearly runs through the same values in reverse order, and to each such pair of factors \(k\), \(k'\) there corresponds a pair of residues
\[b\equiv kp, \quad b'\equiv k'p\Mod{q}.\]
Since each residue \(b\) is produced by one and only one factor \(k\), (5) completely determines from \(b\) the factor \(k'\) and hence also the corresponding residue \(b'\); and from the symmetry of equation (5) in \(k\), \(k'\) it follows that conversely \((b')'=b\). \NFolio{N31}{345}Adding the two preceding congruences and taking account of (5) gives the congruence
\[b+b'\equiv\frac{q+1}{2}p\Mod{q},\]
which fully expresses the dependence of the two residues \(b\), \(b'\) on each other in a symmetric pair. But we can trace this still more precisely. By the definition of the residues \(b\), \(b'\), their sum \(b+b'\) certainly lies between the limits \(\pm q\); on the other hand, the product congruent to it is
\[\frac{q+1}{2}p=\frac{p-q}{2}+\frac{p+1}{2}q=\frac{p+q}{2}+\frac{p-1}{2}q, \tag{6}\]
so
\[b+b'\equiv\frac{p-q}{2}\equiv\frac{p+q}{2}\Mod{q},\]
and since by our assumption \(p<q\) the two numbers \(\frac{p\mp q}{2}\) also lie between the limits \(\pm q\), we have
\[\begin{aligned} \text{either } b+b'&=\frac{p-q}{2} \\ \text{or } b+b'&=\frac{p+q}{2}. \end{aligned}\]
In the \Sp{first} case \Sp{both} residues \(b\), \(b'\) are algebraically \(<\frac{p}{2}\); for if for one of them we had, say, \(b'>\frac{p}{2}\), then the other would satisfy \(b<-\frac{q}{2}\), contrary to the definition of \(b\). In the \Sp{second} case \Sp{both} residues are \(>\frac{p}{2}\); for if, for example, we had \(b'<\frac{p}{2}\), then \(b>\frac{q}{2}\), which is again impossible. The two cases are thus sharply separated as follows:
\[\text{I.}\quad b+b'=\frac{p-q}{2}, \quad -\frac{q}{2}<b, b'<+\frac{p}{2}, \tag{7}\]
\[\text{II.}\quad b+b'=\frac{p+q}{2}, \quad +\frac{p}{2}<b, b'<+\frac{q}{2}. \tag{8}\]
At the same time it is clear that in each of these two intervals \(b'\) runs through the same values as \(b\), but in reverse numerical order.

\NFolio{N31}{346}We now consider only the first interval (7), which is identical to the interval in (4) above and consequently contains exactly \(m+n\) residues \(b\). This sum \(m+n\) will therefore always be \Sp{even} if every symmetric pair of residues in (7) consists of \Sp{two unequal} residues \(b\), \(b'\). Furthermore, since \(b=b'\) holds if and only if \(k=k'\) at the same time, this happens in (7) in precisely the one case in which both equalities
\[b=b'=\frac{p-q}{4}, \quad k=k'=\frac{q+1}{4}\]
hold, that is, when
\[p\equiv q\equiv -1\Mod{4};\tag{9}\]
and since every other pair of residues that may occur in (7) consists of two unequal residues \(b\), \(b'\), the sum \(m+n\) is \Sp{odd} in this case (9) and only in this case.

The congruence (3), and with it the \Sp{law of reciprocity}, is now indeed \Sp{proved}.

By way of explanation, let me add the following. If \(q\equiv 1\Mod{4}\), it follows from (5) that \(k=k'\) can never occur; every pair of residues in (7) as well as in (8) will therefore consist of two unequal residues \(b\), \(b'\), so both the number \(m+n\) of residues \(b\) in (7) and the number \(\frac{q-1}{2}-m-n\) of residues \(b\) in (8) are \Sp{even}. If, on the other hand, \(q\equiv -1\Mod{4}\), then \(k=k'\), and hence also \(b=b'\), certainly occurs once, in (7) or (8), according as \(p\equiv -1\) or \(\equiv +1\Mod{4}\).

In the example above, \(p=11\), \(q=27\), where \(m=2\), \(n=5\), the seven residues of the interval (7) fall into the four pairs
\[(b, b')=(-10, +2), (-9, +1), (-5, -3), (-4, -4)\]
with sum \(b+b'=-8\), and the six residues of the interval (8) split into the three pairs
\[(b, b')=(6, 13), (7, 12), (8, 11)\]
with sum \(b+b'=+19\). Since this example satisfies conditions (9), the factor \(k=k'=7\) corresponds to the pair \(b=b'=-4\) in the interval (7), consisting of two equal residues.

\ShortRule
In the foregoing I have presented Zeller’s ingenious proof (based on the letter of July 8, 1872) in a little more detail, because with a minimum of calculation it gives a very clear \NFolio{N31}{347}view of the structure of the two series (1), (2) and how they are connected, and therefore seems especially suitable for presenting to beginners. To make it easy to compare this proof with the very brief Berlin account (of December 16, 1872), I will change the notation chosen in the latter so that it agrees with ours above, and for brevity I will also denote by \(t\) the number of residues \(b\) within the interval
\[-\frac{q}{2}<b<-\frac{p}{2}.\tag{10}\]
An argument almost identical to the first part of the proof above first gives the decomposition
\[m+n=\frac{p-1}{2}+t, \tag{11}\]
and so it is now only a question of when the number \(t\) is even or odd. For this we again distribute the residues \(b\) into symmetric pairs, but in a way that differs substantially from the earlier one, determined by (5), and therefore needs a closer look here. Omit from (2) the largest factor \(k=\frac{q-1}{2}\), to which, by (6) after subtracting \(p\), there corresponds the positive residue \(b=\frac{q-p}{2}\), and set
\[k+k''=\frac{q-1}{2}. \tag{12}\]
Then \(k''\) runs through the same \(\frac{q-3}{2}\) factors as \(k\), and each pair of residues \(b\equiv kp\), \(b''\equiv k''p\Mod{q}\) gives a sum between the limits \(\pm q\):
\[b+b''\equiv\frac{q-1}{2}p\equiv -\frac{p+q}{2}\equiv\frac{q-p}{2}\Mod{q}.\]
Proceeding much as above, we again get two sharply separated intervals
\[\begin{aligned} &\text{III.}\quad b+b''=-\frac{p+q}{2}; \quad -\frac{q}{2}<b, b''<-\frac{p}{2} \\ &\text{IV.}\quad b+b''=+\frac{q-p}{2}; \quad -\frac{p}{2}<b, b''<+\frac{q}{2}, \end{aligned}\]
\NFolio{N31}{348}in which \(b''\) always runs through the same values as \(b\). Since interval III is identical to the interval in (10) and consequently contains \(t\) residues \(b\) (because the one residue that was excluded, \(b=\frac{q-p}{2}\), lies outside this interval), distributing them into symmetric pairs \(b\), \(b''\) shows that this number \(t\) is \Sp{odd} if and only if
\[k=k''=\frac{q-1}{4}, \quad b=b''=-\frac{p+q}{4},\]
which happens if and only if \(q\equiv 1\), \(p\equiv -1\Mod{4}\). Finally, combining this result with the decomposition (11) above and going through the individual cases for the residues of \(p\), \(q\Mod{4}\), the Berlin account likewise reaches the conclusion that the sum \(m+n\) is odd if and only if \(p\equiv q\equiv -1\Mod{4}\), which was to be proved.

For several reasons the earlier proof is probably preferable to this second one. Since the character of the sum \(m+n\Mod{2}\) is the sole object of the investigation, its decomposition (11) into two components looks from the outset like a detour, which makes itself felt again at the end; besides, the distribution of the residues \(b\) into symmetric pairs used here, determined by (12), is less simple than the earlier one, if only because it requires leaving out a factor \(k\) and the corresponding residue \(b\).

\ShortRule
When Zeller sent me his proof, he knew Gauss’s third proof only in the already simplified form in which it appears in §§ 43, 44 of Dirichlet’s Vorlesungen über Zahlentheorie (second edition, 1871). In my reply (of July 13, 1872) I told him how pleased I was with his proof, which heads so straight for its goal, and added a short account of Gauss’s fifth proof, which was apparently still unknown to him. This prompted Zeller to write to me once more (on October 7, 1872); in this letter too there is still no trace of the second symmetry of the series (2) just discussed, which is the nerve of the proof in the Berlin account. But the letter contains twelve further formulas concerning certain sums of the residues \(a\), \(b\) and the quotients \(x\), \(y\) in the series (1), (2), which were, I believe, unknown at the time. These \NFolio{N31}{349}formulas, whose proofs Zeller partly indicates, are really only combinations of six different relations, which I now want to derive as a sequel to Zeller’s first proof. Here I denote the residues \(a\), \(b\) by \(a_1\), \(b_1\) or by \(a_2\), \(b_2\), according as they are negative or positive, and use for the sums of the numbers
\[h, a, a_1, a_2, y; k, b, b_1, b_2, x\]
the notation
\[H, A, A_1, A_2, Y; K, B, B_1, B_2, X\]
in that order.

Since the absolute values \(-a_1\), \(a_2\) of all the residues \(a\) coincide with the factors \(h\), and the absolute values \(-b_1\), \(b_2\) of all the residues \(b\) likewise coincide with the factors \(k\), we first get
\[-A_1+A_2=H=\frac{1}{2}\frac{p+1}{2}\frac{p-1}{2}, \tag{13}\]
\[-B_1+B_2=K=\frac{1}{2}\frac{q+1}{2}\frac{q-1}{2}. \tag{14}\]

Two new equations come from considering the two intervals (7), (8). While the \(m+n\) residues \(b\) in (7) consist of the \(n\) negative residues \(b_1\) and the \(m\) positive numbers \(-a_1\), removing the latter from the residues \(b_2\) leaves the \(\frac{q-1}{2}-m-n\) residues \(b\) in (8). Since \(b'\) runs through the same values as \(b\) in each of the two intervals, summing gives
\[2(B_1-A_1)=\frac{p-q}{2}(m+n), \tag{15}\]
\[2(B_2+A_1)=\frac{p+q}{2}\left(\frac{q-1}{2}-m-n\right). \tag{16}\]
Solving these four equations gives
\[-4A_1=p(m+n)-\frac{p-1}{2}\frac{q-1}{2}, \tag{17}\]
\[-4B_1=q(m+n)-\frac{p-1}{2}\frac{q-1}{2}, \tag{18}\]
\[+4A_2=\frac{2p+q+1}{2}\frac{p-1}{2}-p(m+n), \tag{19}\]
\[+4B_2=\frac{2q+p+1}{2}\frac{q-1}{2}-q(m+n), \tag{20}\]
\NFolio{N31}{350}from which we also get
\[2A=2(A_1+A_2)=\frac{p+q}{2}\frac{p-1}{2}-p(m+n), \tag{21}\]
\[2B=2(B_1+B_2)=\frac{p+q}{2}\frac{q-1}{2}-q(m+n).\tag{22}\]

It is clear that the congruence (3), and hence the law of reciprocity, follows from each of these formulas as well; I should add that this congruence can be replaced by the stronger one
\[m+n\equiv -\frac{p-1}{2}\frac{q-1}{2}\Mod{4},\tag{23}\]
which we readily get by multiplying, for example, equation (17) by \(p\) and noting that \(p^2\equiv 1\), and hence \(p(p-1)\equiv -(p-1)\Mod{8}\).

One point deserves particular emphasis: although all these formulas rest on the explicit assumption \(p<q\), they clearly hold under the opposite assumption \(p>q\) as well, since the expressions for \(B_1\), \(B_2\) and \(B\) come from those for \(A_1\), \(A_2\) and \(A\) by simultaneously interchanging \(p\) and \(q\) (and \(m\) and \(n\)).

Finally, there are several ways to express the sums \(X\), \(Y\) of the quotients \(x\), \(y\) in terms of \(p\), \(q\), \(m\), \(n\) as well. Since the expressions for \(H\), \(A\), \(K\), \(B\) are already known, the natural thing to do is to use the two equations
\[Hq=A+Yp, \quad Kp=B+Xq,\tag{24}\]
which come from summing (1), (2); by the remark just emphasized, it suffices to calculate one of the two sums, say \(X\), since the other, \(Y\), must follow from it by interchanging \(p\) and \(q\). Now (14) and (22) give
\[\begin{aligned} 2(Kp-B)&=\frac{q+1}{2}p\frac{q-1}{2}-\frac{p+q}{2}\frac{q-1}{2}+q(m+n) \\ &=\left(\frac{p-1}{2}\frac{q-1}{2}+m+n\right)q, \end{aligned}\]
and since the sum in parentheses on the right remains \Sp{unchanged} when \(p\) and \(q\) are interchanged, from (24) we get the double equation
\[2X=2Y=\frac{p-1}{2}\frac{q-1}{2}+m+n, \tag{25}\]
\NFolio{N31}{351}which once again contains the law of reciprocity. The congruence (23) also shows that the sum \(X=Y\) is always \Sp{even}.

Another way to determine the sum \(X\) comes from distributing the residues \(b\) into symmetric pairs as prescribed by (5). If we denote by \(x\), \(x'\) the quotients corresponding to the factors \(k\), \(k'\), then
\[kp=b+xq, \quad k'p=b'+x'q,\]
and so
\[(b+b')+(x+x')q=\frac{q+1}{2}p,\]
and from (6), (7), (8) it follows that
\[\begin{aligned} x+x'&=\frac{p+1}{2} \text{ in the interval (7)}, \\ x+x'&=\frac{p-1}{2} \text{ in the interval (8)}. \end{aligned}\]

Now, in both (7) and (8), \(x'\) runs through the same values as \(x\), numbering \(m+n\) in the first and \(\frac{q-1}{2}-m-n\) in the second, so in all we get
\[2X=\frac{p+1}{2}(m+n)+\frac{p-1}{2}\left(\frac{q-1}{2}-m-n\right),\]
which agrees with (25).

This covers the substance of the formulas Zeller sent me in his second letter (of October 7, 1872), in which he also remarks in passing that the quantities \(X\), \(X-n\), \(X-m\) agree respectively with the numbers \(\alpha\), \(\beta\), \(\gamma\) defined in quite a different way in Gauss’s \Sp{fifth} proof (where the symbols \(m\), \(M\), \(n\), \(N\) are to be replaced by their counterparts here, \(p\), \(q\), \(m\), \(n\)); but he does not investigate the connection between the two different definitions.

The equality of the two sums of quotients \(X\), \(Y\) was reached here by a route that presupposes all the earlier results. I should add that this equality holds even when the two odd numbers \(p\), \(q\) have a common divisor, whatever it may be. The shortest way to prove it seems to be the following, in which it is also immaterial which of the numbers \(p\), \(q\) is the \NFolio{N31}{352}smaller. If the factors \(h\), \(k\) run through all their values, the number \(\alpha\) of cases in which the sum of products satisfies
\[hq+kp>\frac{pq}{2}\]
can be determined in two different ways. If we first choose a particular factor \(k\) and put \(kp=b+xq\) as in (2), it is easy to see that this quotient \(x\) is also the number of all factors \(h\) that meet the preceding requirement for this value of \(k\), from which it clearly follows that \(\alpha=X\). If instead we first choose a particular factor \(h\) and put \(hq=a+yp\) as in (1), we get in the same way the answer \(\alpha=Y\); hence \(X=Y\), which was to be proved.

\UnitStart{N35}{1}{XXXV. Theorems on Spaces}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~353--355}
\NFolio{N31}{353}\ChapTitle{General Theorems on Spaces.}
\Head{\SecMark{N35-s1}{§ 1}§ 1.}
A system of points \(p\), \(p'\cdots\) forms a body if, for each point \(p\) of the system, a length \(\delta\) can be specified such that all points whose distance from \(p\) is less than \(\delta\) also belong to the system \(P\). The points \(p\), \(p'\cdots\) lie inside \(P\).

\Head{\SecMark{N35-s2}{§ 2}§ 2.}
If \(P'\) is a body all of whose points are also points of the body \(P\), then \(P'\) is called a \Sp{part} of \(P\).

\Head{\SecMark{N35-s3}{§ 3}§ 3.}
\Sp{Theorem}. All points whose distance from a fixed point \(p\) is less than a given length \(\delta\) form a body (called a ball; \(p\) is called its center, \(\delta\) its radius).

\Sp{Proof}. If \(pp'<\delta\), choose \(\delta'<\delta-pp'\); then all points \(p''\) for which \(p'p''<\delta'\) are also points \(p''\) for which \(pp''<\delta\) (since \(pp''\leqq pp'+p'p''\)).

\NFolio{N31}{354}\Head{\SecMark{N35-s4}{§ 4}§ 4.}
If \(P\) is a body and \(m\) a point about which a ball can be drawn none of whose points lies inside \(P\), we say that the point \(m\) lies \Sp{outside} \(P\).

\Head{\SecMark{N35-s5}{§ 5}§ 5.}
\Sp{Theorem}. If \(P\) is a body and there is at least one point \(m\) outside \(P\), then there are also infinitely many such points outside \(P\), and they form a body.

\Sp{Proof}. Since \(m\) lies outside \(P\), there is a ball \(K\) drawn about \(m\) none of whose points \(m'\) lies inside \(P\). All these points \(m'\) lie outside \(P\); for if \(\delta\) is the radius of \(K\), so that \(mm'<\delta\), draw a ball \(K'\) about \(m'\) with a radius \(\delta'<\delta-mm'\). Then \(K'\) forms a part of \(K\), so \(m'\) lies outside \(P\) (by \Go{en-N35-s4}{§ 4}). That the system \(M\) of all points \(m\) lying outside \(P\) forms a body follows in the same way.

\Head{\SecMark{N35-s6}{§ 6}§ 6.}
If \(P\) is a body and \(\pi\) a point that lies neither inside \(P\) nor outside \(P\), then \(\pi\) is called a boundary point of \(P\).

\Head{\SecMark{N35-s7}{§ 7}§ 7.}
If \(P\) is a body and \(\Pi\) the system of all boundary points \(\pi\) of \(P\) (if there are any at all), then \(\Pi\) is called the \Sp{boundary} of \(P\).

\Head{\SecMark{N35-s8}{§ 8}§ 8.}
\Sp{Theorem}. If none of the points of a body \(P'\) lies inside a body \(P\), then they all lie outside \(P\) as well.

\Sp{Proof}. Let \(m'\) be an arbitrary point of \(P'\). A ball can then be drawn about \(m'\) all of whose points lie inside \(P'\), and hence not inside \(P\). By \Go{en-N35-s4}{§ 4}, \(m'\) lies outside \(P\).

\Head{\SecMark{N35-s9}{§ 9}§ 9.}
\Sp{Theorem}. A system \(\Pi'\) of points \(\pi\) that are all boundary points of a body \(P\) cannot form a body.

\NFolio{N31}{355}\Sp{Proof}. None of the points \(\pi\) of \(\Pi'\) lies inside \(P\) (by \Go{en-N35-s6}{§ 6}). If \(\Pi'\) were a body, all the points \(\pi\) of \(\Pi'\) would lie outside \(P\) (by \Go{en-N35-s8}{§ 8}). But since the points \(\pi\) of \(\Pi'\) are all boundary points of \(P\), this is impossible (by \Go{en-N35-s6}{§ 6}).

\UnitStart{N36}{1}{XXXVI. Continuous Domains}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~356--369}
\NFolio{N31}{356}\ChapTitle{Proof and Applications of a General Theorem on Continuous Domains of Several Dimensions.}
In my work “\Sp{Stetigkeit und irrationale Zahlen}” (§ 5, IV), which appeared in 1872 and has recently been reprinted unchanged, I published the proof of the \Sp{principle} that, ever since the fall of 1858, I had recognized as a firm and at the same time simple foundation for infinitesimal analysis and for the study of all continuous domains, and had always applied with the desired success to the most important questions in this area. The \Sp{principle} is this: If all the real numbers fall into two classes such that every number in the first class is algebraically less than every number in the second, then there is either a greatest number in the first class or a least number in the second.

I first learned that other mathematicians besides me, in particular Weierstrass and G. Cantor, were working on such questions when a paper by Heine (Die Elemente der Funktionenlehre, Crelles Journal, vol. 74) appeared in 1872. Since then, as is well known, the subject has been treated at length and in very different ways in several worthy works, but it seems to me that the proofs given in them do not always take the shortest route. In particular, I think the often used method of bisecting intervals, which to my knowledge comes from Bolzano\Fn{It is probably first found in a short work from 1817, whose title I can no longer give exactly, in which Bolzano tries to prove the theorem that a continuous real function of a real variable on an interval where it takes both positive and negative values must also take the value zero. This work is well worth reading for its excellently written introduction, but at a decisive point (in § 7) the author falls into complete confusion, and the proof fails altogether; without first establishing the continuity of the domain of real numbers it could not in any case succeed. \NPar According to a communication (1892, 12. 19.) from Professor H. A. Schwarz (Grunewald villa colony near Berlin, Hubertusallee 13), who had also lent me this work of Bolzano’s for a time on an earlier occasion, its title is as follows: \NPar Beweis des Lehrsatzes, dass zwischen je zwey Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege\Qm{7}; by Bernard Bolzano. --- For the Abhandlungen der Königl. Gesellschaft der Wissenschaften. --- Prague 1817. --- \NPar Cf. the letter from H. A. Schwarz (1888, 4. 21.) to me and my \Sp{reply} (1888, 4. 25.) with a critique of Bolzano and some proofs. --- \NPar Also: the letter from H. Weber (1892, 11. 18.) with a proof of the existence of a root of every algebraic equation; cf. also my proof in my \Sp{letter} (1878, 6. 23.) to R. Lipschitz. ---}\Qt{7}{The title is given without its first words. In full it is \emph{Rein analytischer Beweis des Lehrsatzes, daß zwischen je zwey Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege}, “Purely Analytic Proof of the Theorem That Between Any Two Values Which Give Results of Opposite Sign There Lies at Least One Real Root of the Equation.”}, too long a \NFolio{N31}{357}detour, on which the goal one is aiming for does not come into view soon enough. Now it is often only a matter of habit and taste whether one prefers one proof or another, and so I will take the liberty of treating below, as an example of my method of proof, a general theorem that allows many applications to familiar cases.

\Head{\SecMark{N36-s1}{§ 1}§ 1.}
I will first discuss a phenomenon that can occur in systems of arbitrary elements, using some concepts and technical terms in the same sense as in my work “\Sp{Was sind und was sollen die Zahlen?}” (Braunschweig, 1888); to understand what follows, though, it should be enough to recall the following. A system \(S\) is determined if all the elements of which it consists are determined. A system \(T\) is called a part of \(S\) if every element of \(T\) is also an element of \(S\), and \(T\) is called a proper part of \(S\) if \(T\) is different from \(S\). A system \(T\) is called a common part of the systems \(A\), \(B\), \(C\cdots\) if \(T\) is a part of each of these systems, and their community means the system of all elements that are elements of each of these systems at once; if there is no such element common to all the systems \(A\), \(B\), \(C\cdots\), then they have no common part and no community. In contrast, there is in every case a system \(M\) compounded from \(A\), \(B\), \(C\cdots\), which is completely determined by the rule that a thing counts as an \NFolio{N31}{358}element of \(M\) if and only if it is an element of at least one of the systems \(A\), \(B\), \(C\cdots\). Instead of the rather cumbersome notation that for certain reasons I used in the work mentioned above, I will here follow Schröder in denoting this system \(M\) by \(A+B+C+\cdots\) and calling it the sum of the systems \(A\), \(B\), \(C\cdots\). Each of the latter is a part of this sum.

I now turn to discuss a concept that I believe is new and that is of particular importance for our investigation. By a \Sp{cut of parts} \(\varphi\) of a system \(S\) I mean a division of all its parts into two kinds, namely \Sp{pure} and \Sp{impure} parts, that satisfies the following three conditions.

1. Every part of \(S\) is either pure or impure, but never both at once.

2. Every part of a pure part is pure.

3. The sum of any two pure parts is pure.

Obviously the last two conditions can also be combined in the following one:

4. The sum of two parts is pure if and only if both parts are pure. Or, in other words: the sum of two parts is impure if and only if at least one of the two parts is impure.

This last formulation recalls the theorem on the vanishing of an arithmetic product and leads to the following characterization of the cut of parts \(\varphi\), which I will use from time to time. If we assign to each part \(A\) of the system \(S\) a number \(\varphi(A)\), which is to be \(=1\) or \(=0\) according as \(A\) is pure or impure, then
\[\varphi(A+B)=\varphi(A)\varphi(B), \tag{5.}\]
where \(A\), \(B\) denote arbitrary parts of \(S\). Conversely, if a \Sp{number} \(\varphi(A)\) corresponds to each part \(A\) of a system \(S\) in such a way that the preceding law 5 is satisfied, then this determines a cut of parts \(\varphi\) of \(S\); for first of all, it follows from \(A+A=A\) that \(\varphi(A)=1\) or \(=0\) must hold, and if we call \(A\) pure or impure according as the former or the latter holds, the three conditions above for a cut of parts really are satisfied.

Let me add the following remarks. Every definite part \(T\) of a system \(S\) \Sp{generates} a cut of parts of \(S\), \NFolio{N31}{359}which is determined by counting any part \(A\) of \(S\) as pure or impure according as \(A\) is or is not a part of \(T\): \(T\) itself is consequently a pure part. At first sight it might also seem that every cut of parts \(\varphi\) of \(S\) must be generated in this way by a definite part \(T\) of \(S\); for since every element of \(S\) is also a part of \(S\) and so is either pure or impure, it is natural to consider the totality \(T\) of all pure elements and to think, by condition 3, that the cut of parts \(\varphi\) is generated by \(T\). But this inference is secure only if \(T\) is a \Sp{finite} system, that is, consists of a finite number of elements. Indeed, what we can infer from property 3 by complete induction (by passing from \(n\) to \(n+1\)) is only that the sum of parts \(A\), \(B\), \(C\cdots\) that are all pure is certainly pure when their number is finite, whereas a sum of infinitely many pure parts may very well be impure. To see this, it is enough to consider the following example: if \(S\) is an infinite system, and we call each part \(A\) of \(S\) pure or impure according as \(A\) is finite or infinite, then the three conditions above for a cut of parts are clearly satisfied; but although all the elements of \(S\) are pure, their totality \(S\) is nevertheless impure. This shows that a cut of parts is by no means determined simply by dividing all the \Sp{elements} into pure and impure ones. One might now perhaps be tempted to modify the concept of a cut of parts so that condition 3 holds for \Sp{every} sum of parts that are all pure; but this would seriously limit the scope of the concept.

A second remark is as follows. The way the principle of continuity stated in the introduction is worded already contains the assumption that each of the two classes there contains at least one number and thus really exists—since otherwise there could be no question at all of comparing the numbers of one class with those of the other. Here, however, in the concept of a cut of parts we will also allow the two cases in which all parts are pure or all are impure. We can then say in general that, if \(T\) is a part of \(S\), every cut of parts \(\varphi\) of the system \(S\) \Sp{contains} a cut of parts \(\psi\) of the system \(T\), completely determined by counting each part \(A\) \NFolio{N31}{360}of \(T\) as pure or impure according as the cut of parts \(\varphi\) declares it pure or impure. Using the characterization by the numbers \(1\) and \(0\) mentioned above, we can also put this by saying that \(\psi(A)=\varphi(A)\) is to hold in general. For our purposes, however, what matters particularly is that conversely, if \(T\) is a proper part of \(S\), every cut of parts \(\psi\) of the system \(T\) can be \Sp{extended} to a cut of parts \(\varphi\) of the system \(S\) in such a way that \(\psi\) is contained in \(\varphi\). Such an extension can be made in different ways, often in infinitely many ways\Fn{The more general question of when and how given cuts of parts of systems \(A\), \(B\), \(C\cdots\) can be combined into a single cut of parts of their sum \(A+B+C+\cdots\) is easy to answer.}; here, however, when we speak simply of the \Sp{extension} \(\varphi\) of the cut of parts \(\psi\), we will always mean only the following kind: each part \(A\) of \(S\) is to count as impure if and only if there is a common part of \(A\) and \(T\) that the cut of parts \(\psi\) declares impure. It is easy to see that this division \(\varphi\) of all the parts of \(S\), based on \(\psi\), really forms a cut of parts of \(S\); for of the three conditions above, the first two are clearly satisfied, and if neither \(A\) nor \(B\) contains an impure part of \(T\), then the same holds of the sum \(A+B\), since every part of the latter is either a part of \(A\), or a part of \(B\), or of the form \(A_1+B_1\), where \(A_1\) is a part of \(A\) and \(B_1\) a part of \(B\). So the third condition is satisfied as well, and \(\varphi\) is a cut of parts of \(S\); clearly \(\psi\) is contained in \(\varphi\).

A third and last remark concerns combining the cut of parts \(\varphi\) of a system \(S\) with any \Sp{mapping} of that system. What such a mapping does, as is well known, is to assign to each definite element \(\mathfrak{a}\) of the system \(S\) an \Sp{image}, that is, a definite element that we will denote by \(\mathfrak{a}'\); if \(A\) is any part of \(S\), we will for brevity mean by the image of \(A\) the system \(A'\) whose elements are the images of all the elements of \(A\). By means of such a mapping, a cut of parts \(\varphi\) of the system \(S\) now gives rise to a definite division \(\varphi'\) of all parts \(P\) of the system \(S'\) into pure and impure parts: we stipulate that \(P\) is to count as impure if and only if there is an impure part \(U\) of \(S\) whose image \(U'\) is a part of \(P\); \NFolio{N31}{361}that this division \(\varphi'\) again forms a cut of parts of the system \(S'\) can be seen in much the same way as in the preceding remark, and so we may leave this proof to the reader.

\Head{\SecMark{N36-s2}{§ 2}§ 2.}
To apply this notion of a cut of parts to systems of numbers—and always only of \Sp{real} numbers—I first give the following definitions. If \(c\) is a number, the sign \([c]\) shall denote the system of all numbers that are \(\leqq c\) in the algebraic sense. If, further, \(h\) denotes a positive number (not zero), I denote by \((c)_h\) the system of all numbers \(x\) satisfying the conditions \(c-h\leqq x\leqq c+h\), and call each such system a \Sp{hull} of \(c\), with \(h\) its radius and \(c\) its center. By the definition of a \Sp{sum} of \Sp{systems} (\Go{en-N36-s1}{§ 1}), we then have
\[[c+h]=[c-h]+(c)_h,\]
where of course the sign \(c+h\) means the arithmetic sum of the numbers \(c\) and \(h\), not merely the system consisting of the two elements \(c\) and \(h\). If \(T\) is any system of numbers, then the number \(c\) is called an \Sp{accompanying number} of \(T\) if every hull of \(c\) contains at least one number of the system \(T\). Clearly every number of the system \(T\) is also an accompanying number of \(T\), and if the converse holds as well, then \(T\) is called a \Sp{self-contained system}\Fn{These concepts of an accompanying number and a self-contained system are to be carefully distinguished from what G. Cantor calls a limit point of a system and a perfect aggregate.}. It is easy to see that the system \(T_0\) of all accompanying numbers of \(T\) is always self-contained. For if \(c_0\) is an accompanying number of \(T_0\), then every hull \((c_0)_h\) contains at least one number of the system \(T_0\), hence an accompanying number \(c\) of the system \(T\). And since the hull \((c)_h\), and therefore also every hull \((c_0)_{2h}\), contains at least one number of the system \(T\), \(c_0\) is itself an accompanying number of \(T\) and so is contained in \(T_0\), which was to be proved. If, further, we call \(T\) a \Sp{bounded} system when there is a number that is greater in absolute value than every number in \(T\), then the following theorem holds:

\Sp{If all parts of a bounded system of numbers \(T\) are divided by a cut of parts \(\psi\) into pure and impure parts, \NFolio{N31}{362}and if \(T\) itself is impure, then there is a least number \(c\) such that every hull of \(c\) contains an impure part of \(T\)}.

The proof takes its simplest form if we \Sp{extend} the cut of parts \(\psi\), following the prescription given in \Go{en-N36-s1}{§ 1}, to a cut of parts \(\varphi\) of the system \(S\) of all numbers, so that the claim of the theorem plainly becomes this: there is a least number \(c\) all of whose hulls are impure. To prove it, divide all numbers \(x\) into two classes \(A\), \(B\), putting \(x\) in \(A\) or in \(B\) according as the system \([x]\) is pure or impure. Since \(T\) is bounded, there is a positive number \(e\) greater in absolute value than every number in \(T\); then \(-e\) belongs to class \(A\), since the system \([-e]\) has no number in common with \(T\) and so is pure. But \(+e\) belongs to \(B\), since the impure system \(T\) is a part of \([e]\), so the latter system is impure too. Thus both classes \(A\), \(B\) exist. Every number \(a\) of class \(A\) is algebraically less than every number \(b\) in \(B\), for if \(a\geqq b\), the pure system \([a]\) would have an impure part \([b]\), contrary to the concept of a cut of parts. By the principle of continuity stated in the introduction, there is therefore a number \(c\) that is either the greatest in \(A\) or the least in \(B\), so that if \(h\) denotes any positive number, \(c-h\) is contained in \(A\) and \(c+h\) in \(B\). Now the impure system \([c+h]\) is the sum of the pure system \([c-h]\) and the hull \((c)_h\), so by the concept of a cut of parts the latter must always be impure. Finally, if \(a<c\), we can choose a positive number \(h\) so that \(a+h\) also belongs to class \(A\), from which it follows that the hull \((a)_h\), as a part of the pure system \([a+h]\), is likewise pure. Thus \(c\) is the least number all of whose hulls are impure, which was to be proved.

The number \(c\) is evidently an accompanying number of the system \(T\); if the latter is self-contained, then \(c\) is itself contained in \(T\).

The theorem just proved covers very many, perhaps all, of the existence theorems usually treated in the theory of functions of \Sp{one} real variable. But we need not go into that here, since later (\Go{en-N36-s4}{§ 4}) we will prove the same theorems for functions of several variables.

\NFolio{N31}{363}\Head{\SecMark{N36-s3}{§ 3}§ 3.}
A quite similar theorem holds for the continuous number space \(S\) of \(n\) dimensions. By an element or point \(\mathfrak{a}\) of this space I mean, as usual, any definite \Sp{sequence} of \(n\) real numbers \(a_1\), \(a_2\cdots a_{n-1}\), \(a_n\), which are to be called the coordinates of \(\mathfrak{a}\). If \(h\) is any positive number (not zero), then \((\mathfrak{a})_h\) is to denote the system of all points whose coordinates \(x_1\), \(x_2\cdots x_n\) satisfy the conditions
\[a_1-h\leqq x_1\leqq a_1+h, \quad a_2-h\leqq x_2\leqq a_2+h, \quad \cdots, \quad a_n-h\leqq x_n\leqq a_n+h,\]
and I call each such system \((\mathfrak{a})_h\) a \Sp{hull} of \(\mathfrak{a}\), with \(h\) its radius and \(\mathfrak{a}\) its center. If \(T\) is any system of points, and thus a part of \(S\), then the point \(\mathfrak{c}\) is called an \Sp{accompanying point} of \(T\) if every hull of \(\mathfrak{c}\) contains at least one point of \(T\). Clearly every point of the system \(T\) is also an accompanying point of \(T\), and if the converse holds as well, then \(T\) is called a \Sp{self-contained} system. It is easy to see (as in \Go{en-N36-s2}{§ 2}) that the system \(T_0\) of all accompanying points of \(T\) is always self-contained. The system \(T\) is called \Sp{bounded} if there is a number greater in absolute value than every coordinate of every point contained in \(T\).

If \(\mathfrak{a}\), \(\mathfrak{b}\) are two different points whose \(r\)th coordinates are denoted by \(a_r\), \(b_r\), respectively, I will call \(\mathfrak{a}\) the \Sp{lower} and \(\mathfrak{b}\) the \Sp{higher} if, in the sequence of differences
\[b_1-a_1, \quad b_2-a_2, \quad \cdots, \quad b_n-a_n,\]
the first that does not vanish has a positive value, and I will denote this briefly by the symbols \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{b}>\mathfrak{a}\)\Fn{The order of the coordinates is essential to this distinction; it can of course be replaced by any other order.}. Of any two distinct points, one is always the lower and the other the higher, and the use of the comparative is justified by the fact that \(\mathfrak{a}<\mathfrak{b}\) and \(\mathfrak{b}<\mathfrak{c}\) always imply \(\mathfrak{a}<\mathfrak{c}\). At the same time it is clear what is meant by calling a point the \Sp{lowest} or the \Sp{highest} point of a system.

When \(n=1\), all these names and notations correspond to those used in \Go{en-N36-s2}{§ 2}; but when \(n>1\), there is also the following. If we suppress the last coordinate \(a_n\) of the point \(\mathfrak{a}\), the sequence of the remaining coordinates \(a_1\), \(a_2\cdots a_{n-1}\) forms a \NFolio{N31}{364}point \(\mathfrak{a}'\) of the number space of \((n-1)\) dimensions. This point \(\mathfrak{a}'\) is to be called the \Sp{image} or \Sp{projection} of the point \(\mathfrak{a}\), and if \(T\) is any part of \(S\), its projection \(T'\) shall mean the system whose elements are the projections of all the points contained in \(T\), which is consequently a part of the whole number space \(S'\) of \((n-1)\) dimensions. The projection of the hull \((\mathfrak{a})_h\) is the hull \((\mathfrak{a}')_h\) of the projection \(\mathfrak{a}'\). Every point \(\mathfrak{a}\) of the space \(S\) is completely determined by specifying its projection \(\mathfrak{a}'\) and its last coordinate \(a_n\), and can therefore be denoted by the symbol \((\mathfrak{a}', a_n)\). More generally, if \(P\) is any part of \(S'\) and \(Q\) any part of the one-dimensional number space, \((P, Q)\) shall denote the system of \Sp{all} points \(\mathfrak{a}\) in \(S\) whose projection \(\mathfrak{a}'\) is contained in \(P\) and whose last coordinate \(a_n\) is contained in \(Q\). We introduce projections in order to prove the following general theorem with the help of complete induction:

I. \Sp{If \(T\) is a bounded system of points in the number space \(S\) of \(n\) dimensions, and all parts of \(T\) are divided by a cut of parts \(\psi\) into pure and impure parts, then, if \(T\) itself is impure, there is a lowest point \(\mathfrak{c}\) such that every hull of \(\mathfrak{c}\) contains an impure part of \(T\)}.

Here too we make the proof easier by \Sp{extending} the cut of parts \(\psi\) of the system \(T\) to a cut of parts \(\varphi\) of the whole number space \(S\) of \(n\) dimensions, following the prescription given in \Go{en-N36-s1}{§ 1}; our theorem thus plainly becomes the following:

If \(T\) is a bounded part of \(S\) and all parts of \(S\) are divided by a cut of parts \(\varphi\) into pure and impure parts in such a way that \(T\) counts as impure and every part that has no point in common with \(T\) counts as pure, then there is a lowest point \(\mathfrak{c}\) all of whose hulls are impure.

This has already been proved for \(n=1\) in \Go{en-N36-s2}{§ 2}, so we need only show that if the theorem is true for the space \(S'\) of \((n-1)\) dimensions, it is also true for the space \(S\) of \(n\) dimensions. To do this, we follow the prescription given at the end of \Go{en-N36-s1}{§ 1} and derive from the cut of parts \(\varphi\) a cut of parts \(\varphi'\) of the space \(S'\) by declaring any part \(P\) of the latter impure if and only if there is an \NFolio{N31}{365}impure part \(U\) of \(S\) whose projection \(U'\) is a part of \(P\). The projection \(T'\) of the bounded and impure part \(T\) of \(S\) is clearly a bounded and impure part of \(S'\), and every part \(P\) of \(S'\) having no point in common with \(T'\) is certainly pure; for every impure part \(U\) of \(S\) has at least one point \(\mathfrak{a}\) in common with \(T\), and its projection \(U'\) cannot therefore be a part of \(P\), since it has at least one point \(\mathfrak{a}'\) in common with \(T'\). If, then, we assume that the theorem stated above holds for the space \(S'\) of \((n-1)\) dimensions, there is in it a \Sp{lowest} point \(\mathfrak{c}'\) all of whose hulls are impure, and so, if \(k\) denotes any positive number, there is always an impure part \(U\) of \(S\) whose projection \(U'\) is a part of the hull \((\mathfrak{c}')_k\). Now if \(Q\) denotes the whole one-dimensional number space, then \(U\) is in any case a part of the system \(((\mathfrak{c}')_k, Q)\), so the latter is also an impure part of the space \(S\). Since \(T\) is bounded, moreover, there is a positive number \(e\) greater in absolute value than every coordinate of every point in \(T\). Thus if we denote by \(E\) the system of all numbers that are algebraically greater than \(e\), then the system \(((\mathfrak{c}')_k, E)\) has no point in common with \(T\) and is therefore pure; since the impure system is given by
\[((\mathfrak{c}')_k, Q)=((\mathfrak{c}')_k, E)+((\mathfrak{c}')_k, [e]),\]
the second system on the right must be impure as well. At the same time it is clear that the system \(((\mathfrak{c}')_k, [-e])\) is pure, since it has no point in common with \(T\). Next we divide all the real numbers \(x\) into two classes \(A\), \(B\). The number \(x\) is to belong to the second class \(B\) if \Sp{every} positive number \(k\) gives an impure system \(((\mathfrak{c}')_k, [x])\); otherwise \(x\) is to belong to the first class \(A\). Clearly \(-e\) is contained in \(A\), but \(+e\) in \(B\), so both classes exist. Every number \(a\) of class \(A\) is algebraically less than every number \(b\) of class \(B\), for if \(a\geqq b\), there would be a pure system \(((\mathfrak{c}')_k, [a])\) with an impure part \(((\mathfrak{c}')_k, [b])\), contrary to the concept of a cut of parts \(\varphi\). By the principle of continuity stated in the introduction, there is therefore a number \(c\) that is either the greatest in \(A\) or the least in \(B\), and we will show that the point \(\mathfrak{c}=(\mathfrak{c}', c)\) determined in this way has the property asserted in the theorem above. If \(h\) denotes any positive number, then \(c-h\) belongs to class \(A\), \NFolio{N31}{366}and consequently there is a positive number \(k\) that generates a pure system \(((\mathfrak{c}')_k, [c-h])\); if \(l\) denotes the smaller of the two numbers \(h\), \(k\), then the system \(((\mathfrak{c}')_l, [c-h])\), as a part of the preceding one, is also pure. Since, on the other hand, \(c+h\) belongs to class \(B\), the system \(((\mathfrak{c}')_l, [c+h])\) is impure, and since it is the sum of the preceding system and the system \(((\mathfrak{c}')_l, (c)_h)\), the latter is impure as well. But because \(l\leqq h\), this last system is a part of the system \(((\mathfrak{c}')_h, (c)_h)=(\mathfrak{c})_h\), and so \Sp{every} hull of the point \(\mathfrak{c}\) is \Sp{impure}. It remains to show that \(\mathfrak{c}\) is the \Sp{lowest} such point, so that every lower point \(\mathfrak{a}\) has at least one pure hull. Certainly \(\mathfrak{a}<\mathfrak{c}\) implies \(\mathfrak{a}'\leqq\mathfrak{c}'\). If first \(\mathfrak{a}'<\mathfrak{c}'\), then by the definition of the point \(\mathfrak{c}'\) and the cut of parts \(\varphi'\) there is at least one pure hull \((\mathfrak{a}')_h\); since this is the projection of the hull \((\mathfrak{a})_h\), the latter must also be pure. But if \(\mathfrak{a}'=\mathfrak{c}'\), then the last coordinate \(a\) of the point \(\mathfrak{a}\) is algebraically less than \(c\); we can therefore choose a positive number \(l\) such that \(a+l\) also belongs to class \(A\). Then there is a positive number \(k\) that generates a pure system \(((\mathfrak{c}')_k, [a+l])\); if \(h\) now denotes the smaller of the two numbers \(k\), \(l\), the hull \((\mathfrak{a})_h\) is also pure as a part of this pure system, which was to be proved.

Now that the theorem has been proved in general, let me add that the point \(\mathfrak{c}\) is an accompanying point of the system \(T\) and is consequently itself contained in \(T\) if that system is self-contained.

\Head{\SecMark{N36-s4}{§ 4}§ 4.}
In the applications that now follow I will confine myself to a few very familiar theorems. In each case the proof comes down to a suitable definition of pure and impure systems satisfying conditions 1 to 4.

II. \Sp{If \(U\) is a definite part of \(T\), there is a lowest point such that each of its hulls contains at least one point of \(U\)}.

This follows at once from Theorem I above (\Go{en-N36-s3}{§ 3}) if we call each part of \(T\) impure or pure according as it contains at least one point of \(U\) or none; for this definition clearly satisfies conditions 1 to 4 (\Go{en-N36-s1}{§ 1}).

\NFolio{N31}{367}The following theorems concern any single-valued real function of the two variables \(x\), \(y\). To each point \(\mathfrak{p}=(x, y)\) of \(T\) there corresponds a definite real \Sp{number} \(\mathfrak{p}'\), which I call the \Sp{image} of the point \(\mathfrak{p}\); and if \(U\) is any part of \(T\), then \(U'\) shall mean the image of \(U\), that is, the totality of the images \(\mathfrak{p}'\) of all the points \(\mathfrak{p}\) contained in \(U\).

III. \Sp{There is a lowest point \((a, b)\) with the following property: if \(c\) is any number of the system \(T'\), then every hull of \((a, b)\) contains at least one point \(\mathfrak{p}\) whose image satisfies \(\mathfrak{p}'\leqq c\)}.

This follows at once from Theorem I if we call each part \(U\) of \(T\) pure or impure according as there is at least one number, or no number, in \(T'\) that is less than every number in \(U'\); for this definition satisfies conditions 1 to 4.

IV. \Sp{If \(c\) is an accompanying value (\Go{en-N36-s2}{§ 2}) of the system \(T'\), there is a lowest point \((a, b)\) with the following property: if \(H\) is any hull of \((a, b)\), then \(c\) is also an accompanying value of the system \(H'\)}.

This follows at once from Theorem I if we call each part \(U\) of \(T\) impure or pure according as \(c\) is or is not an accompanying value of \(U'\); for this definition satisfies conditions 1 to 4.

The mapping (function) is called \Sp{continuous} at the point \(\mathfrak{p}\) if, however small the given positive quantity \(k\), we can always choose a hull \(H\) of \(\mathfrak{p}\) such that all numbers in \(H'\) differ from \(\mathfrak{p}'\) by less than \(k\), and so differ from one another by less than \(2k\). The function is called continuous in \(T\) if it is continuous at every point of \(T\). Theorems III and IV then give the following:

V. \Sp{A function continuous in \(T\) has a least value, and there is a lowest point at which the function takes this minimum value}.

For if there were a number \(c\) in \(T'\) less than \((a, b)'\), where \((a, b)\) denotes the point determined in III, we could choose a hull \(H\) of \((a, b)\) such that all the numbers in \(H'\) were greater than \(c\), contrary to the property of the point \((a, b)\) proved there. Thus \((a, b)'\) is the least number in \(T'\). Nor can there be a lower point \((\alpha, \beta)\) at \NFolio{N31}{368}which the same minimum value \((\alpha, \beta)'=(a, b)'\) occurs, because such a point \((\alpha, \beta)\) certainly has the same property, given in III, as \((a, b)\).

VI. \Sp{If the mapping (function) is continuous in \(T\), then every accompanying value \(c\) of \(T'\) is also a number in \(T'\), and there is a lowest point \((a, b)\) at which the function takes this value \(c=(a, b)'\)}.

For if \((a, b)\) denotes the point determined in IV, then \((a, b)'\) cannot differ from \(c\); otherwise we could choose a hull \(H\) of \((a, b)\) such that all numbers in \(H'\) differed from \(c\) by more than a definite positive quantity, so that \(c\) would not be an accompanying value of \(H'\), contrary to IV. Thus \((a, b)'=c\). Nor can there be a lower point \((\alpha, \beta)\) with image \((\alpha, \beta)'=c\).

VII. \Sp{If a function continuous in \(T\) takes both positive and negative values, there is also a lowest point at which it vanishes}.

This is self-evident if the function vanishes at the origin \((0,0)\). But if \((0,0)'\) is positive (and we may restrict ourselves to this case), a part \(U\) of \(T\) is to be called pure if \(U'\) consists entirely of positive numbers; otherwise \(U\) is to be called impure. Since this definition satisfies conditions 1 to 4, there is (by Theorem I) a lowest point \((a, b)\) such that every one of its hulls \(H\) is impure.

I claim that \((a, b)'=0\). For \((a, b)'\) cannot in any event be positive, since by continuity there would otherwise be pure hulls \(H\) as well. Now suppose \((a, b)'\) is negative. By continuity we can then choose a hull \(H\) such that \(H'\) consists entirely of negative numbers; but since \((a, b)\) is not the origin, there is certainly a point \((\alpha, \beta)\) in \(H\) lower than \((a, b)\), and since \((\alpha, \beta)'\) is negative, every hull of \((\alpha, \beta)\) would also be impure, even though \((a, b)\) is the lowest point with this property. Thus \((a, b)'=0\), and there can be no point lower than \((a, b)\) at which the function vanishes, because once again every hull of such a point is impure, which was to be proved.

\NFolio{N31}{369}I conclude with the following theorem, which is important for the concept of the double integral:

VIII. \Sp{If \(z\) is a function continuous in \(T\), and \(k\) is a positive quantity, then we can choose a positive quantity \(h\), common to all points \(\mathfrak{p}\), such that \(z\) changes by less than \(k\) in every hull \((\mathfrak{p}, h)\)}.

To prove this, let me first make the following remark. If \(\mathfrak{p}\) is a definite point in \(T\), then by the continuity of the function \(z\) there is a hull \((\mathfrak{p}, 2h)\) in which \(z\) changes by less than \(k\). Now consider all the points \(\mathfrak{q}\) of the hull \((\mathfrak{p}, h)\). Every hull \((\mathfrak{q}, h)\) whose radius is \(=h\) is a part of \((\mathfrak{p}, 2h)\), so \(z\) changes by less than \(k\) in each such hull \((\mathfrak{q}, h)\) as well. The system of points \(U=(\mathfrak{p}, h)\) therefore has the property our theorem attributes to all of \(T\): we can enclose all the points of the system \(U\) in hulls of a common radius \(h\) so that \(z\) changes by less than \(k\) in each individual hull. Now suppose our theorem is false. We then call a part of \(T\) pure or impure, however ill-suited that may sound, according as it has or does not have the property just stated. This division clearly satisfies the conditions for a cut of parts, including the last one: if \(h_1\), \(h_2\) are sufficiently small (suitable) radii for the pure systems \(U_1\), \(U_2\), then the smaller of the two numbers \(h_1\), \(h_2\) is a sufficiently small radius for the system compounded from \(U_1\) and \(U_2\). By Theorem I there would therefore have to be at least one point \(\mathfrak{p}\) all of whose hulls are impure, whereas it was shown above that every point \(\mathfrak{p}\) has a pure hull. So \(T\) too must be pure, which was to be proved.

\UnitStart{N37}{1}{XXXVII. System of All Mappings}{1}
\Source{From his papers; first printed in the \emph{Werke}~II (1931), pp.~371--372}
\NFolio{N31}{371}\ChapTitle{Continuous System of All Mappings of the Natural Number Sequence \(N\) into Itself.}
1. Mapping \(\alpha\) of \(N\) into itself. If \(n\) is a natural number, let \(n\alpha\) be the image of \(n\) produced by \(\alpha\); \(n\alpha\) is a natural number.

2. If \(\alpha\), \(\beta\) are mappings of \(N\) into itself and are \Sp{distinct} from one another, there is at least one natural number \(n\) for which the difference \(n\alpha-n\beta\) is nonzero, and among \Sp{these} numbers \(n\) there is a \Sp{least} one \(r\). Then
\[x\alpha=x\beta, \quad \text{ if } \quad x<r,\]
and \(r\alpha-r\beta\) is either positive or negative. In the \Sp{first} case,
\[r\alpha>r\beta,\]
\(\alpha\) is called \Sp{greater than} \(\beta\), and \(\beta\) less than \(\alpha\), in symbols
\[\alpha>\beta \quad \text{ and } \quad \beta<\alpha.\]

In the \Sp{second} case we have \(r\beta>r\alpha\), hence \(\beta>\alpha\), \(\alpha<\beta\). \Sp{Thus}: of two distinct mappings \(\alpha\), \(\beta\), one and only one is always greater than the other.

3. \Sp{Theorem}: If \(\alpha\), \(\beta\), \(\gamma\) are three distinct mappings of \(N\) into itself, and if \(\alpha>\beta\), \(\beta>\gamma\), then also \(\alpha>\gamma\).

\Sp{Proof}: By the two assumptions \(\alpha>\beta\), \(\beta>\gamma\), there are two natural numbers \(r\), \(s\) with the following property:
\[\begin{aligned} r\alpha&>r\beta, \quad x\alpha=x\beta \quad \text{ for } \quad x<r, \\ s\beta&>s\gamma, \quad y\beta=y\gamma \quad \text{ for } \quad y<s. \end{aligned}\]

Now there are two possible cases: either \(r\leqq s\) or \(r>s\). In the \Sp{first} case we have \(r\alpha>r\beta\) and, according as \(r<s\) or \(r=s\), either \(r\beta=r\gamma\) or \(r\beta>r\gamma\), so certainly \(r\alpha>r\gamma\). And since \NFolio{N31}{372}every number \(x\) that is \(<r\) is also \(<s\), we have \(x\alpha=x\beta\) and \(x\beta=x\gamma\), and hence \(x\alpha=x\gamma\). Thus
\[r\alpha>r\gamma \quad \text{ and } \quad x\alpha=x\gamma \quad \text{ for } \quad x<r, \quad \text{ so } \quad \alpha>\gamma,\]
which was to be proved.

In the \Sp{second} case \(r>s\), we have \(s\alpha=s\beta\) and \(s\beta>s\gamma\), and hence \(s\alpha>s\gamma\) as well; and since every number \(y\) that is \(<s\) is also \(<r\), it follows that \(y\alpha=y\beta\) and \(y\beta=y\gamma\), and so \(y\alpha=y\gamma\). Thus
\[s\alpha>s\gamma \quad \text{ and } \quad y\alpha=y\gamma \quad \text{ for } \quad y<s, \quad \text{ so } \quad \alpha>\gamma,\]
which was to be proved.

%% file: appendix.tex
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established term.\par\smallskip
\noindent For the papers up to 1861 we chose words that English books of the nineteenth and the early twentieth century have for the same things. In the pieces from his papers Dedekind makes words of his own: \emph{body}, \emph{cut of parts}, \emph{hull}, \emph{accompanying number}, \emph{self-contained}. The translation keeps them, and the remarks give the word of today.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Functions and integrals}
\TermRow{1}{Eulersches Integral erster, zweiter Art}{Eulerian integral of the first, second kind}{E52-1}{1852, p.~1. \Go{ref-10}{[10] Whittaker and Watson}, p.~241. Today the beta and the gamma function.}
\TermRow{2}{unstetig; Unstetigkeit}{discontinuous; discontinuity}{E52-7}{1852, p.~7. \Go{ref-10}{[10] Whittaker and Watson}, p.~42}
\TermRow{3}{indirekte Operationen}{inverse operations}{E52-1}{1852, p.~1. Subtraction, division, the extraction of roots, integration.}
\TermRow{4}{Derivirte}{derivative}{E57a-7}{1857a, p.~7. \Go{ref-11}{[11] Forsyth}, p.~25 (\emph{differential coefficient})}
\TermRow{5}{Kugelfunction \(n\)ter Ordnung}{spherical harmonic of order \(n\)}{E59-346}{1859, p.~346. \Go{ref-9}{[9] Lamb}, p.~105. Today one says “of degree \(n\)”.}
\TermRow{6}{Normalform}{normal form}{E59-347}{1859, p.~347. \Go{ref-11}{[11] Forsyth}, p.~445}
\TermRow{7}{Ortsfunction}{function of position}{E59-355}{1859, p.~355. A function of the point on the sphere.}
\TermRow{8}{Evolvente; Kreisevolvente}{involute; involute of a circle}{E59-363}{1859, p.~363. The curve drawn by the end of a taut thread that is unwound from another curve.}
\Subhead{Probability and errors}
\TermRow{9}{zusammengesetzte Wahrscheinlichkeit}{compound probability}{E60a-88}{1860a, p.~88. \Go{ref-8}{[8] Merriman}, p.~7 (\emph{compound event}); \Go{ref-7}{[7] Chrystal}, p.~581 (\emph{compound event})}
\TermRow{10}{einander ausschließen}{exclude each other}{E60a-90}{1860a, p.~90. \Go{ref-7}{[7] Chrystal}, p.~575 (\emph{mutually exclusive})}
\TermRow{11}{Eventualität}{eventuality}{E60a-92}{1860a, p.~92. One of several cases that exclude each other.}
\TermRow{12}{Hülfs-Wahrscheinlichkeit}{auxiliary probability}{E55a-269}{1855a, p.~269. Our own rendering.}
\TermRow{13}{Präzision}{precision}{E60b-95}{1860b, p.~95. \Go{ref-8}{[8] Merriman}, p.~34 (\emph{measure of precision})}
\TermRow{14}{wahrscheinlichster Wert}{most probable value}{E60b-95}{1860b, p.~95. \Go{ref-8}{[8] Merriman}, p.~5}
\TermRow{15}{Methode der kleinsten Quadrate}{method of least squares}{E60b-95}{1860b, p.~95. \Go{ref-8}{[8] Merriman}, p.~5}
\TermRow{16}{mittlerer Fehler}{mean error}{E60b-97}{1860b, p.~97. \Go{ref-8}{[8] Merriman}, p.~204. Today the standard deviation of the errors.}
\Subhead{Congruences and cyclotomy}
\TermRow{17}{Function}{function}{E57a-1}{1857a, p.~1. In the first paper of 1857 always a polynomial in \(x\) with integers as coefficients.}
\TermRow{18}{höhere Congruenz}{higher congruence}{E57a-1}{1857a, p.~1. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~222. A congruence between such functions.}
\TermRow{19}{doppelter Modulus}{double modulus}{E57a-7}{1857a, p.~7. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~140. A prime number and a function together.}
\TermRow{20}{Einheit}{unit}{E57a-3}{1857a, p.~3. Here a function that is congruent to a number other than zero.}
\TermRow{21}{primäre Function}{primary function}{E57a-3}{1857a, p.~3. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~240. One in which the coefficient of the highest power is congruent to~1. Today such a polynomial is called monic.}
\TermRow{22}{relativ prim}{relatively prime}{E57a-5}{1857a, p.~5. \Go{ref-3}{[3] Reid}, p.~20 (\emph{prime to each other})}
\TermRow{23}{Primfunction}{prime function}{E57a-5}{1857a, p.~5. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~234; \Go{ref-3}{[3] Reid}, p.~93. Today an irreducible polynomial modulo \(p\).}
\TermRow{24}{zum Exponenten gehören}{belong to the exponent}{E57a-14}{1857a, p.~14. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~107; \Go{ref-3}{[3] Reid}, p.~98 (\emph{appertain to the exponent})}
\TermRow{25}{primitive Wurzel}{primitive root}{E57a-15}{1857a, p.~15. \Go{ref-1}{[1] Mathews}, p.~19; \Go{ref-3}{[3] Reid}, p.~152}
\TermRow{26}{binomische Congruenz}{binomial congruence}{E57a-15}{1857a, p.~15. \Go{ref-1}{[1] Mathews}, p.~22}
\TermRow{27}{quadratischer Rest, Nichtrest}{quadratic residue, non-residue}{E57a-16}{1857a, p.~16. \Go{ref-3}{[3] Reid}, p.~121; \Go{ref-1}{[1] Mathews}, p.~33}
\TermRow{28}{Reciprocitäts-Satz; Reziprozitätssatz}{law of reciprocity}{E57a-18}{1857a, p.~18. \Go{ref-1}{[1] Mathews}, p.~38; \Go{ref-3}{[3] Reid}, p.~135}
\TermRow{29}{passen}{fit}{E57a-19}{1857a, p.~19. Our own rendering. A function fits the number \(\varrho\) when its \(p^{\varrho}\)th power is the first of the powers with the exponents \(p\), \(p^2\), \(p^3\ldots\) that is congruent to it.}
\TermRow{30}{Kreistheilung}{cyclotomy, division of the circle}{E57b-27}{1857b, p.~27. \Go{ref-1}{[1] Mathews}, p.~186; \Go{ref-2}{[2] Smith}, p.~268}
\TermRow{31}{irreductibel}{irreducible}{E57b-27}{1857b, p.~27. \Go{ref-1}{[1] Mathews}, p.~186; \Go{ref-3}{[3] Reid}, p.~157}
\TermRow{32}{Einheitswurzel}{root of unity}{B73-14}{1873, p.~14. \Go{ref-1}{[1] Mathews}, p.~185; \Go{ref-5}{[5] Netto, tr. Cole}, p.~151}
\TermRow{33}{Periode}{period}{B73-19}{1873, p.~19. Gauss's word for certain sums of roots of unity.}
\TermRow{34}{ideale Zahl}{ideal number}{B73-16}{1873, p.~16. \Go{ref-2}{[2] Smith}, p.~405 (\emph{ideal prime factor}). Kummer's notion, from which Dedekind's ideals came.}
\TermRow{35}{Grundzahl}{fundamental number}{B73-18}{1873, p.~18. The discriminant of a field.}
\TermRow{36}{absolut kleinster Rest}{absolutely least residue}{N31-341}{1912, p.~341. The residue between \(-\frac p2\) and \(\frac p2\).}
\Subhead{Geometry and mechanics}
\TermRow{37}{dreiaxiges Coordinatensystem}{coordinate system with three axes}{E55b-272}{1855b, p.~272. The axes need not be at right angles.}
\TermRow{38}{adjungirte Form}{adjoint form}{E55b-273}{1855b, p.~273}
\TermRow{39}{Hauptaxe}{principal axis}{H61-217}{1861, p.~217. \Go{ref-9}{[9] Lamb}, p.~30}
\TermRow{40}{flüssiges Ellipsoid}{liquid ellipsoid}{H61-217}{1861, p.~217. \Go{ref-9}{[9] Lamb}, p.~689. A liquid mass that is held together by its own attraction and always has the shape of an ellipsoid.}
\TermRow{41}{Reciprocität}{reciprocity}{H61-217}{1861, p.~217. \Go{ref-9}{[9] Lamb}, p.~689. Between two motions of the same ellipsoid.}
\Subhead{Complex quantities}
\TermRow{42}{complexe Größe; übercomplexe Größe}{complex quantity; hypercomplex quantity}{K85-142}{1885, p.~142. An element of what is now called an algebra, here always one with a commutative multiplication.}
\TermRow{43}{Haupteinheit}{principal unit}{K85-141}{1885, p.~141. Today an element of the basis of an algebra.}
\TermRow{44}{Gebiet}{domain}{K85-144}{1885, p.~144. All polynomials in the given quantities, today the algebra itself.}
\TermRow{45}{\(n\)-werthig; mehrwerthig}{\(n\)-valued; many-valued}{K85-143}{1885, p.~143. \Go{ref-12}{[12] Harkness and Morley}, p.~159; \Go{ref-11}{[11] Forsyth}, p.~56 (\emph{multiform}). A quantity with \(n\) values at the same time, one for each of \(n\) substitutions.}
\TermRow{46}{complementäre Basis}{complementary basis}{K85-145}{1885, p.~145. Our own rendering. Today the dual basis with respect to the trace.}
\TermRow{47}{Normal-Basis}{normal basis}{K85-145}{1885, p.~145. Our own rendering. Its elements have the value \(1\) under one substitution and \(0\) under the others. In today's Galois theory the word means something else.}
\TermRow{48}{Theiler der Null; Component}{divisor of zero; component}{K85-146}{1885, p.~146}
\Subhead{Systems, spaces, mappings}
\TermRow{49}{System; Teil; echter Teil}{system; part; proper part}{N31-357}{XXXVI, p.~357. Today set, subset, proper subset. “Contained in” is said of elements.}
\TermRow{50}{Gemeinteil; Gemeinheit}{common part; community}{N31-357}{XXXVI, p.~357. Our own rendering. The community of several systems is their intersection. A common part is any part of it.}
\TermRow{51}{Teilschnitt}{cut of parts}{N31-358}{XXXVI, p.~358. Our own rendering. A division of all parts of a system into pure and impure ones, made after the pattern of a cut (\emph{Schnitt}) in the numbers.}
\TermRow{52}{reiner, unreiner Teil}{pure, impure part}{N31-358}{XXXVI, p.~358. Our own rendering. The pure parts form what is now called an ideal of subsets.}
\TermRow{53}{vollständige Induktion}{complete induction}{N31-359}{XXXVI, p.~359. \Go{ref-6}{[6] Dean}, p.~33}
\TermRow{54}{Körper}{body}{N31-353}{XXXV, p.~353. Our own rendering. In the notes on spaces: today an open set. In his theory of numbers the same word means a field.}
\TermRow{55}{Kugel}{ball}{N31-353}{XXXV, p.~353. Without its surface.}
\TermRow{56}{Begrenzung; Grenzpunkt}{boundary; boundary point}{N31-354}{XXXV, p.~354}
\TermRow{57}{mehrfach ausgedehntes stetiges Gebiet}{continuous domain of several dimensions}{N31-356}{XXXVI, p.~356}
\TermRow{58}{Hülle}{hull}{N31-361}{XXXVI, p.~361. Our own rendering. All numbers from \(c-h\) to \(c+h\); in several dimensions a cube, its surface included.}
\TermRow{59}{Beizahl; Beipunkt; Beiwert}{accompanying number, point, value}{N31-361}{XXXVI, p.~361. Our own rendering. Today a point of the closure of the system.}
\TermRow{60}{selbständiges System}{self-contained system}{N31-361}{XXXVI, p.~361. Our own rendering. Today a closed set.}
\TermRow{61}{begrenztes System}{bounded system}{N31-361}{XXXVI, p.~361}
\TermRow{62}{tieferer, höherer Punkt}{lower, higher point}{N31-363}{XXXVI, p.~363. The first coordinate in which the two points differ decides.}
\TermRow{63}{Abbildung; Bild}{mapping; image}{N31-360}{XXXVI, p.~360}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in these writings, and gives today's form. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left; the prints have them on either side. The notes at the foot of the page are numbered through each piece; in the prints they have stars or numbers that begin again on every page. Words that the print spaces out or sets in italics are in italics here. The names of functions, such as \(\sin\), \(\cos\) and \(\lim\), are upright here; the prints mostly set them in italics like the letters. Titles and signatures keep the wording of the print but not its arrangement on the page.\par
\noindent Quotations in a third language stay in that language in the translation. There a raised \textsf{\textbf{\small\textcolor{Ochre}{Q}}} with a number leads to an English version at the foot of the same page. A small circle in the original text marks a \Go{misprints}{misprint}.
\par
\Subhead{Numbers and functions}
\KSym{E55b-272}{1855b, p.~272}{\(\alpha\alpha,\quad\sin a^2\)}{Squares. Like Gauss he writes \(\alpha\alpha\) for \(\alpha^2\), and \(\sin a^2\) means \((\sin a)^2\). In the same way \(\sin\Theta^s\) is \((\sin\Theta)^s\) (\Go{en-f-E59-347}{1859, p.~347}).}
\KSym{E52-7}{1852, p.~7}{\(lx\)}{The natural logarithm of \(x\). In 1853 he writes \(\log\) for it and calls it hyperbolic (\Go{en-f-E53-371}{1853, p.~371}).}
\KSym{E52-2}{1852, p.~2}{\(B(a,b),\quad\Gamma(\mu)\)}{The Eulerian integrals of the first and of the second kind, today the beta and the gamma function. \(B\) by itself is the integral \(\int_0^\infty\frac{x^{b-1}dx}{x+1}\), that is \(B(b,1-b)\).}
\KSym{E53-370}{1853, p.~370}{\(\Pi(a)\)}{Gauss's function, in today's signs \(\Gamma(a+1)\). For a whole number \(n\) it is \(\Pi(n)=1\cdot2\cdots n\) (\Go{en-f-E59-353}{1859, p.~353}, \Go{en-f-K85-149}{1885, p.~149}).}
\KSym{E52-25}{1852, p.~25}{\(\overset{n}{J}\)}{The \(n\)th derivative of \(J\) with respect to \(a\).}
\KSym{E59-349}{1859, p.~349}{\([s]\)}{The differential equation in this line. The number in the brackets is the one that stands for \(s\) in it, so that \([s+1]\) is the same equation with \(s+1\) in place of \(s\).}
\KSym{E59-350}{1859, p.~350}{\(D^{n+s}(x^2-1)^n\)}{The derivative of order \(n+s\) with respect to \(x\).}
\KSym{E59-351}{1859, p.~351}{\(\eqqless,\quad\eqqgtr\)}{Less than or equal to, greater than or equal to; today \(\leq\), \(\geq\).}
\KSym{E59-365}{1859, p.~365}{\(\left[e^{-\varphi i}\right]_n\)}{The sum of the first \(n\) terms of the series for \(e^{-\varphi i}\).}
\Subhead{Probability, maxima and minima}
\KSym{E60a-89}{1860a, p.~89}{\(a,\ b,\ \alpha,\ \beta,\ \omega\)}{\(a\) and \(b\) are the probabilities of the events \(A\) and \(B\), \(\alpha\) is that of \(A\) when \(B\) has occurred, \(\beta\) that of \(B\) when \(A\) has occurred, and \(\omega\) the probability that both occur (\Go{en-f-E60a-90}{1860a, p.~90}). Today \(\alpha=P(A\mid B)\).}
\KSym{E60b-95}{1860b, p.~95}{\(h\)}{The precision. The probability of an error between \(t\) and \(t+dt\) is \(\frac{h}{\sqrt\pi}e^{-h^2t^2}dt\); today's standard deviation is then \(\frac{1}{h\sqrt2}\).}
\KSym{E60b-96}{1860b, p.~96}{\(S,\quad\Omega,\quad\Omega_0\)}{\(S\) is the sum of the squares of the true errors. \(\Omega\) is the same sum as a function of the unknown quantities, and \(\Omega_0\) its least value (\Go{en-f-E60b-97}{1860b, p.~97}). \(m\) is the number of observations and \(n\) that of the unknowns.}
\KSym{E60c-102}{1860c, p.~102}{\((p_1h),\quad(p_1p_2)\)}{The angle between two directions.}
\Subhead{Congruences and fields}
\KSym{E57a-1}{1857a, p.~1}{\(A\equiv B\ (\textup{mod.}\ p)\)}{For functions: all the coefficients of \(A-B\) are divisible by \(p\). In the paper on coordinate systems \(\equiv\) means that two expressions are identical (\Go{en-f-E55b-273}{1855b, p.~273}).}
\KSym{E57a-7}{1857a, p.~7}{\(A\equiv B\ (\textup{modd.}\ p,M)\)}{\(A-B\) is divisible by the function \(M\) modulo \(p\). He also writes \((\textup{mod.}\ M)\) for it.}
\KSym{E57a-10}{1857a, p.~10}{\(\varphi(M)\)}{For a function \(M\): how many functions there are that are incongruent with respect to \(M\) and relatively prime to it. For a whole number \(m\) it is Euler's function (\Go{en-f-E57b-27}{1857b, p.~27}).}
\KSym{E57a-17}{1857a, p.~17}{\(\left(\frac{A}{P}\right)\)}{For functions: \(+1\) or \(-1\) as \(A\) is a quadratic residue or a non-residue of the prime function \(P\). For numbers it is Legendre's sign (\Go{en-f-N31-341}{1912, p.~341}).}
\KSym{E57a-20}{1857a, p.~20}{\(\psi(\varrho)\)}{There are \(\varrho\,\psi(\varrho)\) incongruent functions that fit the number \(\varrho\).}
\KSym{B73-18}{1873, p.~18}{\(\Omega,\quad\Delta(\Omega)\)}{A field, and its discriminant, which he calls its fundamental number.}
\Subhead{The liquid ellipsoid}
\KSym{H61-217}{1861, p.~217}{\(l,\ m,\ n,\ l',\ldots\ n''\)}{The nine functions of the time on which the motion depends: \(x=la+mb+nc\), \(y=l'a+m'b+n'c\), \(z=l''a+m''b+n''c\) (\Go{en-f-H61-218}{1861, p.~218}). Here \(a\), \(b\), \(c\) are the coordinates of a particle at the beginning, and \(x\), \(y\), \(z\) those at the time \(t\). \(A\), \(B\), \(C\) are the semiaxes of the ellipsoid at the beginning.}
\KSym{H61-217}{1861, p.~217}{\(\lambda,\ \mu,\ \nu,\ \lambda',\ldots\ \nu''\)}{The nine functions that solve these equations for \(a\), \(b\), \(c\), as in \(a=\lambda x+\lambda'y+\lambda''z\).}
\KSym{H61-219}{1861, p.~219}{\(\left(\frac{dn'}{dt}\right)_0\)}{The value at the beginning of the motion.}
\Subhead{Complex quantities}
\KSym{K85-142}{1885, p.~142}{\(\eta_{t,rs}\)}{The numbers that give the products of the principal units: \(e_re_s=\sum e_\iota\eta_{\iota,rs}\). Weierstrass writes \(\varepsilon_{t,r,s}\). Today they are called structure constants.}
\KSym{K85-143}{1885, p.~143}{\(\sum,\quad\iota,\ \iota',\ \iota''\)}{A sum without further words runs over all the letters \(\iota\), \(\iota'\), \(\iota''\) behind it, each from \(1\) to \(n\).}
\KSym{K85-143}{1885, p.~143}{\(\sum\pm e_1'e_2''\ldots e_n^{(n)}\)}{A determinant, named by its first term.}
\KSym{K85-144}{1885, p.~144}{\((r,s)\)}{\(1\) when \(r=s\) and otherwise \(0\), today \(\delta_{rs}\).}
\KSym{K85-144}{1885, p.~144}{\(x^{(s)}\)}{The value of the quantity \(x\) under the \(s\)th substitution.}
\KSym{K85-145}{1885, p.~145}{\(S(x)\)}{The sum of the \(n\) values of \(x\), its trace.}
\KSym{K85-148}{1885, p.~148}{\(d,\ d',\ \delta,\ \delta_p\)}{Each means a total differentiation with differentials \(d\xi_r\), \(d'\xi_r\) and so on of its own. \(d\) and \(d'\) are arbitrary; \(\delta\) and \(\delta_p\) are particular ones (\Go{en-f-K85-149}{1885, p.~149}).}
\Subhead{Systems, spaces, mappings}
\KSym{N31-358}{XXXVI, p.~358}{\(A+B+C+\cdots\)}{The system of all elements that belong to at least one of the systems, today \(A\cup B\cup C\cup\cdots\).}
\KSym{N31-358}{XXXVI, p.~358}{\(\varphi(A)\)}{\(1\) when the part \(A\) is pure, \(0\) when it is impure.}
\KSym{N31-361}{XXXVI, p.~361}{\([c],\quad(c)_h\)}{All numbers that are not greater than \(c\); all numbers from \(c-h\) to \(c+h\), these two included.}
\KSym{N31-363}{XXXVI, p.~363}{\((\mathfrak a)_h,\quad\mathfrak a<\mathfrak b\)}{In the space of \(n\) dimensions: all points each of whose coordinates differs from that of \(\mathfrak a\) by at most \(h\), at the end also written \((\mathfrak p,h)\) (\Go{en-f-N31-369}{XXXVI, p.~369}); and the order of the points in which the first coordinate that differs decides, now called the lexicographic order.}
\KSym{N31-364}{XXXVI, p.~364}{\(\mathfrak a',\quad T',\quad(P,Q)\)}{The projection of a point and that of a system on the space of the first \(n-1\) coordinates; and all points whose projection lies in \(P\) and whose last coordinate lies in \(Q\). In the last section \(\mathfrak p'\) is the value of a function at the point \(\mathfrak p\) (\Go{en-f-N31-367}{XXXVI, p.~367}).}
\KSym{N31-371}{XXXVII, p.~371}{\(n\alpha,\quad\alpha>\beta\)}{The number to which the mapping \(\alpha\) takes \(n\); and: at the first number where the two mappings differ, \(\alpha\) has the greater value.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text follows the prints, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. In the dissertation, the papers of 1860, the notice of 1876, the paper of 1912 and the pieces from his papers they are misprints of the collected works, from which the text is taken. The others are those of the first printings; six of them, in the review of 1873, the journal itself corrected. Twelve misprints in the formulas, names and numbers of the papers of 1853 to 1859 were looked up in the \emph{Werke}; four of them are still there, and the list says so. A few are slips of the pen of Dedekind himself. The spelling of the time is no misprint.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{e001}{E52-8}{1852, p.~8}{das}{daß}{}
\Mis{e002}{E52-8}{1852, p.~8}{\(\frac{{}^{\frac{m}{n}-1}dx}{x+1}\)}{\(\frac{x^{\frac{m}{n}-1}dx}{x+1}\)}{the letter has fallen out}
\Mis{e003}{E52-11}{1852, p.~11}{unbestimnte}{unbestimmte}{}
\Mis{e004}{E52-12}{1852, p.~12}{\(\int_a^bf(x)dx\)}{\(\int_a^bf'(x)dx\)}{}
\Mis{e005}{E52-13}{1852, p.~13}{unbestimmten}{bestimmten}{}
\Mis{e006}{E52-13}{1852, p.~13}{nnd}{und}{}
\Mis{e007}{E52-13}{1852, p.~13}{werden, worin}{worin}{the sentence has its verb already}
\Mis{e008}{E52-14}{1852, p.~14}{welcher. das}{welcher das}{}
\Mis{e009}{E52-14}{1852, p.~14}{macht Sind}{macht. Sind}{}
\Mis{e010}{E52-14}{1852, p.~14}{\(f(x,\xi)dx\)}{\(f(x,\xi)d\xi\)}{}
\Mis{e011}{E52-20}{1852, p.~20}{das}{daß}{}
\Mis{e012}{E52-21}{1852, p.~21}{\(\frac{e^{-z}-e^{-zx}}{z}dx\)}{\(\frac{e^{-z}-e^{-zx}}{z}dz\)}{}
\Mis{e013}{E52-22}{1852, p.~22}{\(BBdB\)}{\(BBdb\)}{}
\Mis{e014}{E52-23}{1852, p.~23}{ersten}{zweiten}{it is the function \(\Gamma\) that follows}
\Mis{e015}{E52-23}{1852, p.~23}{\(\frac{x^{b-1}}{x+i}\)}{\(\frac{x^{b-1}}{x\pm i}\)}{the factor is \(x\mp i\)}
\Mis{e016}{E52-25}{1852, p.~25}{\(\frac{d^n(J\sin a\pi)}{dx^n}\)}{\(\frac{d^n(J\sin a\pi)}{da^n}\)}{}
\Mis{e017}{E53-371}{1853, p.~371}{\(\alpha w+\beta)\)}{\(\alpha w+\beta\)}{}
\Mis{e056}{E53-371}{1853, p.~371}{\(x^{-\alpha}\)}{\(x^{-a}\)}{}
\Mis{e018}{E53-372}{1853, p.~372}{dass zufolge}{dass, zufolge}{}
\Mis{e019}{E53-372}{1853, p.~372}{zufolge, des}{zufolge des}{}
\Mis{e020}{E53-373}{1853, p.~373}{\(\int_{a-1}^{a}\)}{\(\int_{1-a}^{a}\)}{still so in the \emph{Werke}}
\Mis{e021}{E55a-268}{1855a, p.~268}{C. Cayley}{A. Cayley}{}
\Mis{e022}{E55a-268}{1855a, p.~268}{Er sagt: Es ist}{Er sagt: „Es ist}{the opening mark stands four lines further down, before “Ereignisses”}
\Mis{e023}{E55a-269}{1855a, p.~269}{„Ereignisses}{Ereignisses}{the quotation begins earlier, after “Er sagt:”}
\Mis{e024}{E55a-270}{1855a, p.~270}{\(4(1-\beta)\alpha p,\)}{\(4(1-\beta)\alpha p\)}{}
\Mis{e025}{E55a-271}{1855a, p.~271}{\(u-0\)}{\(u=0\)}{}
\Mis{e026}{E55a-271}{1855a, p.~271}{von \(q\) unabhängig}{von \(p\) unabhängig}{\(u=\beta q\); still so in the \emph{Werke}}
\Mis{e027}{E55b-275}{1855b, p.~275}{\(\sin m+\sin m'^2\)}{\(\sin m^2+\sin m'^2\)}{still so in the \emph{Werke}}
\Mis{e028}{E55b-275}{1855b, p.~275}{\(\mathit{siu}\,b^2\)}{\(\sin b^2\)}{}
\Mis{e029}{E57a-7}{1857a, p.~7}{\((b+1)(c+1)\)}{\((b+1)(c+1)\ldots\)}{one factor for each prime function}
\Mis{e030}{E57a-15}{1857a, p.~15}{Satz welcher}{Satz, welcher}{}
\Mis{e031}{E57a-15}{1857a, p.~15}{Basis, unabhängig}{Basis unabhängig}{}
\Mis{e057}{E57a-20}{1857a, p.~20}{\(a^{a'}\)}{\(a^{\alpha'}\)}{}
\Mis{e032}{E57b-28}{1857b, p.~28}{Factor \(x^m-1\)}{Factor von \(x^m-1\)}{}
\Mis{e033}{E57b-29}{1857b, p.~29}{Prodnct}{Product}{}
\Mis{e034}{E59-346}{1859, p.~346}{\(\sin\Theta\sin\varphi.\)}{\(\sin\Theta\sin\varphi\)}{}
\Mis{e035}{E59-355}{1859, p.~355}{\(\int Z\frac{dY}{dN}ds.\)}{\(\int Z\frac{dY}{dN}ds,\)}{}
\Mis{e036}{E59-360}{1859, p.~360}{nnd}{und}{}
\Mis{e037}{E59-361}{1859, p.~361}{\(\varrho<1\)}{\(\varrho>1\)}{still so in the \emph{Werke}}
\Mis{e038}{E59-364}{1859, p.~364}{entspricht, Nun}{entspricht. Nun}{}
\Mis{e039}{E59-364}{1859, p.~364}{\(\frac{r\varphi^{n-1}d\varphi}{1.2\ldots(n-1}\)}{\(\frac{r\varphi^{n-1}d\varphi}{1.2\ldots(n-1)}\)}{}
\Mis{e040}{E60a-92}{1860a, p.~92}{\(b\)}{\(b_r\)}{}
\Mis{e041}{E60a-94}{1860a, p.~94}{1, 2, 3 4}{1, 2, 3, 4}{}
\Mis{e042}{E60b-99}{1860b, p.~99}{Wert zu der}{Wert der}{}
\Mis{e043}{H61-219}{1861, p.~219}{\(\left(\frac{dl'}{dt}\right)\)}{\(\left(\frac{dl'}{dt}\right)_0\)}{}
\Mis{e044}{H61-221}{1861, p.~221}{\(\frac{d^2\gamma}{dt}\)}{\(\frac{d^2\gamma}{dt^2}\)}{}
\Mis{e045}{B73-19}{1873, p.~19}{\(w\)}{\(\omega\)}{corrected on p. 43 of the same volume of the journal}
\Mis{e046}{B73-20}{1873, p.~20}{(mod.~\(\beta\))}{(mod.~\(p\))}{corrected on p. 43 of the same volume of the journal}
\Mis{e047}{B73-21}{1873, p.~21}{Ist \(a\)}{Ist \(\alpha\)}{corrected on p. 43 of the same volume of the journal}
\Mis{e048}{B73-21}{1873, p.~21}{eine \(e\)-werthige, \(a'\)}{eine \(e\)-werthige, \(\alpha'\)}{corrected on p. 43 of the same volume of the journal}
\Mis{e049}{B73-22}{1873, p.~22}{(nothing)}{und sich auf beliebige cubische Körper ausdehnen lässt}{corrected on p. 43 of the same volume of the journal}
\Mis{e050}{B73-22}{1873, p.~22}{Functionen \(q\)}{Functionen \(Q\)}{corrected on p. 43 of the same volume of the journal}
\Mis{e051}{B73-23}{1873, p.~23}{beibt}{bleibt}{}
\Mis{e052}{K85-157}{1885, p.~157}{der der \(n\)}{der \(n\)}{printed twice}
\Mis{e053}{K87-7}{1887, p.~7}{wichtitigen}{wichtigen}{}
\Mis{e054}{N31-347}{1912, p.~347}{handelt sich es}{es handelt sich}{}
\Mis{e055}{N31-353}{XXXV, p.~353}{Durchmesser}{Halbmesser}{so in § 5}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some of the results and remarks in these papers, and they give the later places that we have looked up.\par
\Subhead{Probability and errors}
\KSym{E55a-268}{1855a, p.~268}{Boole's problem}{The dispute was carried on in the \emph{Philosophical Magazine}, (4) volumes 6 to 9: A.~Cayley's solution of 1853 (6, p.~259), Boole's attack (7, pp.~29--32), an examination of both by H.~Wilbraham (7, pp.~465--476) and Boole's answers. In 1862 Cayley came back to the question. He gave ``my own solution as completed by Dedekind'', put Boole's beside it, and printed a letter in which Boole grants that the first is correct if certain things are assumed, among them that the two causes are independent of each other. About Boole's own solution the two did not agree (\href{https://doi.org/10.1080/14786446208643266}{23, pp.~352--365}; \emph{Collected Mathematical Papers}~V, pp.~80--84).}
\KSym{E60b-100}{1860b, p.~100}{A law of probability}{The law that he finds here for a single unknown is, apart from the scale, the distribution that is now named after Student, with \(m-n+1\) degrees of freedom. Student published it in 1908 (\href{https://doi.org/10.2307/2331554}{Biometrika~6, 1--25}). Today's rule has \(m-n\) degrees of freedom; the difference comes from Dedekind's assumption that before the observations all values of \(h\) are equally probable. He needed only the place of the greatest value. J.~Lüroth, who refers to him, derived from it in 1876 a new formula for the probable error (\href{https://doi.org/10.1002/asna.18760871402}{Astronomische Nachrichten~87, 209--220}). We owe the connection to J.~Aldrich, who has told the whole story (\href{https://web.archive.org/web/2012/http://www.economics.soton.ac.uk/staff/aldrich/aldrich\%20errors.pdf}{\emph{From 1809 and to 1925: Two Essays on the History of the Theory of Errors}}, University of Southampton, 2011, pp.~7--13).}
\Subhead{Higher congruences and cyclotomy}
\KSym{E57a-1}{1857a, p.~1}{The theory and its continuation}{The later paper that he promises is the next one in the same volume of the journal (\Go{en-f-E57b-27}{1857b, p.~27}). The application to the theory of ideals followed in 1878; that paper is in the volume on \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{ideals, fields and modules}. In 1924 E.~Artin began his paper on quadratic fields in this domain with the words that Dedekind's investigations suggest an extension of the theory: he adjoined the square root of a function and found the laws of the quadratic number fields again. On the same first page he states the analogue of Riemann's hypothesis, which he could confirm in some forty cases (\href{https://doi.org/10.1007/BF01181074}{Math.\ Z.~19, 153--206}). A.~Weil proved it for all algebraic curves over finite fields and announced this in 1941 (\href{https://doi.org/10.1073/pnas.27.7.345}{Proc.\ Nat.\ Acad.\ Sci.\ U.S.A.~27, 345--347}).}
\KSym{E57a-18}{1857a, p.~18}{The law of reciprocity for functions}{It is stated here for the first time. The proof that Dedekind only sketches was published by H.~Kühne in 1902, by means of a lemma like the one at the end of the article before (\href{https://doi.org/10.1515/crll.1902.124.121}{J.\ reine angew.\ Math.~124, 121--133}); Artin proved the law in 1924 through quadratic fields and F.~K.~Schmidt in 1928 through resultants. The history and a full proof are in K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/ugradnumthy/QRcharp.pdf}{\emph{Quadratic Reciprocity in Odd Characteristic}}.}
\KSym{E57a-21}{1857a, p.~21}{The general theorem}{It is now called the Möbius inversion formula. A.~F.~Möbius had used such an inversion in 1832 for series. For sums over the divisors of a number the theorem was stated by Dedekind and, in the same year, by J.~Liouville (L.~E.~Dickson, \href{https://archive.org/details/historyoftheoryo01dick}{\emph{History of the Theory of Numbers}~I}, p.~441).}
\KSym{B73-22}{1873, p.~22}{What Gauss left behind}{Gauss's manuscript on congruences between functions was to be the eighth chapter of the \emph{Disquisitiones Arithmeticae}. It was printed in 1863 in the second volume of his works (pp.~212--242), and the remarks at its end are signed by Dedekind.}
\KSym{E57b-30}{1857b, p.~30}{The proof of irreducibility}{S.~H.~Weintraub has put the proofs side by side: Kronecker's was the first for every \(m\), Dedekind, Landau and Schur gave simpler ones, and the proof that has become the usual one is a variant of Dedekind's (\href{https://doi.org/10.4169/amer.math.monthly.120.06.537}{Amer.\ Math.\ Monthly 120 (2013), 537}). Dedekind came back to the question twice. In the review of Bachmann's book he proves, by means of ideals, that the equation stays irreducible over every field whose discriminant has no factor in common with \(m\) (\Go{en-f-B73-18}{1873, p.~18}). A third proof, of 1894, is in the volume on \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{ideals, fields and modules}. F.~Lemmermeyer has written about the three proofs, and about how the third became the first step in the proof of Artin's law of reciprocity (\href{https://arxiv.org/abs/1202.5776}{arXiv:1202.5776}).}
\KSym{B73-22}{1873, p.~22}{The longer work on cubic fields}{The part on pure cubic fields came out in 1900, with a proof of the theorem that he gives here. It is in the volume on \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{ideals, fields and modules}, and the notes in that volume tell how the theorem was proved for all cubic fields.}
\Subhead{The involutes of the circle}
\KSym{E59-363}{1859, p.~363}{A construction that was found again}{J.~J.~Sylvester took up the successive involutes of a circle in 1868 and was surprised that geometers had not noticed them; this paper, nine years older, had escaped him (\emph{Philosophical Magazine} (4)~36, pp.~295--306 and 459--466; \emph{Collected Mathematical Papers}~II, pp.~630--649). In the 1930s the Russian teacher Y.~S.~Chaikovsky derived the series for sine and cosine from these curves without calculus. L.~S.~Gurin, who had sat in his class, published the proof (\href{https://doi.org/10.1080/00029890.1996.12004805}{Amer.\ Math.\ Monthly 103 (1996), 683--686}; see also V.~N.~Krishnachandran, \href{https://arxiv.org/abs/1610.04825}{arXiv:1610.04825}).}
\Subhead{The liquid ellipsoid}
\KSym{H61-226}{1861, p.~226}{The theorem of reciprocity}{Ellipsoids that keep their place in space while the liquid moves inside them, as in the motion that corresponds to the rotation of one of Jacobi's ellipsoids (\Go{en-f-H61-228}{1861, p.~228}), are now called Dedekind ellipsoids. B.~Riemann, who determined all motions of this kind without change of form in a paper of the same year, saw that the theorem can be read off from the form of his equations (at the end of article~5; the paper is in our edition of his \href{https://hexagonmath.org/2612.05001}{works}). A hundred years later S.~Chandrasekhar took the subject up again for the theory of rotating stars (\href{https://doi.org/10.1086/148195}{Astrophys.\ J.~141 (1965), 1043}). In today's words the theorem says that the equations keep their form when the matrix of the nine functions is transposed (M.~Rodríguez-Olmos and M.~E.~Sousa-Dias, \href{https://arxiv.org/abs/0712.3081}{arXiv:0712.3081}).}
\Subhead{Complex quantities}
\KSym{K85-147}{1885, p.~147}{What is proved here}{In today's words: a commutative algebra of \(n\) dimensions over the complex numbers for which the determinant (27) is not zero is the product of \(n\) copies of the field of complex numbers. J.~H.~M.~Wedderburn determined in 1908 how all algebras are built, without this condition and without the commutative law (\href{https://doi.org/10.1112/plms/s2-6.1.77}{Proc.\ London Math.\ Soc.\ (2)~6, 77--118}). How the letter of Weierstrass and the answers to it led on to the theory of group characters is told by T.~Hawkins (\href{https://doi.org/10.1007/BF00328434}{Arch.\ Hist.\ Exact Sci.~8 (1972), 243--287}).}
\Subhead{Spaces and mappings}
\KSym{N31-353}{XXXV, p.~353}{Open sets}{What he calls a body is an open set, and these few theorems belong to what became general topology. Dedekind told Cantor in a letter of 19~January 1879 that he had written them years before, when he thought of publishing Dirichlet's lectures on the potential. G.~H.~Moore, who has written the history of these notions, remarks that nobody else thought of open sets at that time (\href{https://doi.org/10.1016/j.hm.2008.01.001}{Historia Math.~35 (2008), 220--241}, p.~224).}
\KSym{N31-364}{XXXVI, p.~364}{Theorem I}{The theorem says what is now called the compactness of a bounded and self-contained system. É.~Borel's theorem on coverings (\href{https://doi.org/10.24033/asens.406}{Ann.\ Sci.\ École Norm.\ Sup.\ (3)~12 (1895), 9--55}) follows from it in the same way as Theorem~VIII. Let \(T\) be bounded and self-contained, and let every point of \(T\) lie in one of any number of given bodies. Call a part of \(T\) pure when finitely many of the bodies are enough to cover it. Every point of \(T\) has a hull that lies in one of the bodies and holds only a pure part of \(T\); so \(T\) itself is pure. The piece was written after 19~December 1892, for he quotes a letter of that day (\Go{en-f-N31-356}{XXXVI, p.~356}). The impure parts of a cut form what G.~Choquet introduced in 1947 as a \emph{grille} (C.~R.\ Acad.\ Sci.\ Paris 224, 171--173).}
\KSym{N31-372}{XXXVII, p.~372}{The end that is missing}{The title promises a continuous system, but the sheet, which has the date of 2~January 1891, ends before that. The step can be supplied. Let \(B\) be any system of such mappings. Let \(1\gamma\) be the least of the numbers \(1\beta\) for all \(\beta\) in \(B\); let \(2\gamma\) be the least of the numbers \(2\beta\) for those \(\beta\) for which \(1\beta=1\gamma\); let \(3\gamma\) be the least of the numbers \(3\beta\) for those for which also \(2\beta=2\gamma\); and so on. The mapping \(\gamma\) defined in this way is greater than no mapping in \(B\), and it is the greatest one of which this is true. Hence, when all mappings are divided into two classes such that each in the first is less than each in the second, there is either a greatest one in the first class or a least one in the second. Also there is always a third mapping between two different ones: if \(\alpha<\beta\), and \(r\) is the first number at which they differ, one only has to make the value of \(\alpha\) at \(r+1\) larger. The mapping that takes every number to \(1\) is the least of all, and there is no greatest. The whole system is ordered like the real numbers from \(0\) to \(1\), with \(0\) and without~\(1\).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}}
\GRef{2}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-30}{30}, \Go{g-34}{34}}
\GRef{3}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-31}{31}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18}, \Go{g-19}{19}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}}
\GRef{5}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-32}{32}}
\GRef{6}{Edward T.~Dean, \emph{Dedekind's Treatment of Galois Theory in the Vorlesungen}, Technical Report CMU-PHIL-184 (Pittsburgh: Carnegie Mellon University, 2009). With an English translation of §§~160--166 of the supplement of 1894.\enspace\href{https://www.cmu.edu/dietrich/philosophy/docs/tech-reports/184_Dean.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-53}{53}}
\GRef{7}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9}, \Go{g-10}{10}}
\GRef{8}{Mansfield Merriman, \emph{A Text-Book on the Method of Least Squares}, eighth edition (New York: John Wiley \& Sons, 1910).}{\Go{g-9}{9}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}}
\GRef{9}{Horace Lamb, \emph{Hydrodynamics}, fourth edition (Cambridge: University Press, 1916).}{\Go{g-5}{5}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-41}{41}}
\GRef{10}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-1}{1}, \Go{g-2}{2}}
\GRef{11}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-6}{6}, \Go{g-45}{45}}
\GRef{12}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-45}{45}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds nineteen pieces by Richard Dedekind: his dissertation, the papers up to 1861 that are not about ideals, two reviews, the two papers on complex quantities, the paper of 1912 on Zeller's proof, and three pieces from his papers that were printed only in 1931. Every piece stands in German and in English, in the order of the years.\par
\noindent His theory of ideals and what grew out of it are in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{another volume}. \emph{Stetigkeit und irrationale Zahlen}, \emph{Was sind und was sollen die Zahlen?} and what belongs to them are in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind}{a third}. The remarks that he wrote on papers of Gauss and Riemann stand with those papers in their collected works and are not given here.\par

\Subhead{The author}
\noindent Richard Dedekind was born in Braunschweig on 6~October 1831. In Göttingen he was one of the last students of Gauss, and then a friend and hearer of Dirichlet. He taught in Göttingen, from 1858 in Zürich and from 1862 on in his home town, where he died on 12~February 1916. The papers of 1859 and 1860 appeared in the journal of the Zurich society of naturalists. Robert Fricke, Emmy Noether and Øystein Ore collected his writings (\emph{Gesammelte mathematische Werke}, three volumes, Braunschweig: Vieweg, 1930--1932). The notes that they added are not in this edition.\par

\Subhead{Earlier translations}
\noindent The paper of 1855 on a problem in probability has been translated by \href{https://gtfp.cs.rhul.ac.uk/pulskamp/Boole/Boole.html}{Richard Pulskamp}, among his sources on Boole's work on probability. Of the other pieces we have found no English version. The translation in this volume was made without his.\par

\Subhead{Reading the text}
\noindent The pieces are cited by the year in which they were printed, and where a year has more than one, letters tell them apart. The three pieces from his papers have the Roman numbers of the collected works. The \Go{list-1}{contents} give the page of each piece in both languages. The words at the head of a page open the same piece in the other language. The numbers in the right margin are the page numbers of the print from which the text is taken, and each opens the same page in the other language; for the pieces that follow the collected works these are the pages of the collected works. In the translation a page number stands beside the line in which the page begins, to within a few words.\par

\Subhead{The original text}
\noindent Ten pieces follow the first printing. The dissertation, the three papers of 1860, the notice of 1876 and the paper of 1912 follow the collected works, with their newer spelling, because we did not have a copy of the first printing. The three pieces from his papers were first printed there. From the collected works only Dedekind's own words are taken over.\par
\noindent The text is an AI transcription of 190 printed pages from photographs. Two AI models read each page independently of each other. On 145 pages the two readings were the same, and the 96 differences on the other 45 were decided on enlarged photographs. Then the text was tested. Two other readers received 24 pages chosen at random, into which 48 errors had been put on purpose. They found all of them, and also two misprints of the journal, an~\(a\) for an~\(\alpha\) and the reverse, that both first readings had put right without saying so. Four more readers therefore compared all letters that look alike on the 61 pages where such letters stand together. Thirty of them had been exchanged on purpose; they found these thirty and no further misprint.\par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 57 in all.
\par
\noindent Some habits of the printers are not kept. The names of functions such as \(\sin\) and \(\lim\), mostly set in italics, are upright here, and a small letter~o that stands for a zero in three places is a zero. In the table of the paper on the elements of probability the collected works, according to a note of their editors, corrected slips of the first printing (\Go{en-f-E60a-93}{1860a, p.~93}).\par
\noindent As a further test 37 formulas from the papers of 1852 to 1855 were calculated with numbers, among them all the main results of the dissertation, and the law of probability of 1860 (\Go{en-f-E60b-100}{1860b, p.~100}) was derived a second time. They all came out right.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Dedekind: the patience with which he builds up a theory, the plain words, the care for the reader. The formulas were not given to the model to write. A program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 20 changes had been made on purpose; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 28~December 2026. Claude Opus 5.6 at effort low, in five runs, made the first reading, Claude Sonnet 5.6 at effort low, in five runs, the second. Claude Opus 5.6 at effort high, in six runs, made the two tests of the original text. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the original text, compiled the glossary, the guide to the notation and the notes, made the calculations, and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in five separate runs, then read the English beside the original. Besides the 20 changes made on purpose these readers had 25 remarks on the wording, all of which led to a correction, and 21 on slips in the original. Claude Opus 5.6 at effort max made a few further corrections of its own.
\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{Göttinger Digitalisierungszentrum} (\emph{Journal für die reine und angewandte Mathematik}, \emph{Zeitschrift für Mathematik und Physik}, \emph{Nachrichten} of the Göttingen society, the collected works) and from the \href{https://archive.org}{Internet Archive} (the Zurich \emph{Vierteljahrsschrift}). The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup